\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,needspace,float,array,longtable}
\usepackage{flafter} 
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{navy}{HTML}{143950}
\definecolor{slate}{HTML}{4B6575}
\definecolor{teal}{HTML}{006D66}
\definecolor{rust}{HTML}{984018}
\definecolor{hair}{HTML}{B1C6CB}
\definecolor{inkblue}{HTML}{1E4F6A}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}

\setlist{leftmargin=*,itemsep=2.5pt plus .5pt,topsep=4pt,parsep=0pt}
\renewenvironment{abstract}
  {\begin{center}\bfseries\abstractname\end{center}\begin{quotation}\normalfont\normalsize}
  {\end{quotation}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{proposition}{Proposition}{Propositions}
\crefname{definition}{Definition}{Definitions}
\crefname{observation}{Observation}{Observations}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\ifdefined\AddToHook 
  \AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
  \AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
  \AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
  \AddToHook{env/observation/begin}{\crefalias{theorem}{observation}}
  \AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
  \AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\fi
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\floatstyle{ruled}
\newfloat{algorithm}{tb}{loa}
\floatname{algorithm}{Algorithm}
\crefname{algorithm}{Algorithm}{Algorithms}
\newcommand{\alg}[1]{\textup{\textsc{#1}}}

\newcommand{\Pl}{\mathcal P}                 
\newcommand{\Rs}{\mathcal R}                 
\newcommand{\Tr}{\mathcal T}                 
\DeclareMathOperator{\pend}{end}             
\DeclareMathOperator{\Ch}{Ch}                
\DeclareMathOperator{\Desc}{Desc}            
\DeclareMathOperator{\remh}{rem}             
\DeclareMathOperator{\Lg}{Big}              
\DeclareMathOperator{\rk}{rk}               
\newcommand{\Enc}{\mathrm{Enc}}              
\newcommand{\Out}{\mathrm{Out}}              
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\FF}{\mathbb F}
\newcommand{\Wone}{\mathrm{W[1]}}
\newcommand{\FPT}{\mathrm{FPT}}
\newcommand{\proofparagraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\hypersetup{bookmarksdepth=2,
  pdfauthor={Wenzheng Li},
  pdftitle={The Time Complexity of Approximating Santa Claus},
  pdfsubject={Max-min fair allocation, degree-bounded arborescences, scheduling, and directed Steiner tree}}

\begin{document}

\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
\begin{center}
  \vspace*{0.10in}
  {\LARGE\bfseries The Time Complexity of Approximating Santa Claus\par}
  \vspace{0.25in}
  {\large Wenzheng Li\footnotemark[1]\par}
  \vspace{0.07in}
  {\normalsize University of Bonn, Germany\par}
\end{center}
\footnotetext[1]{\texttt{wzli@uni-bonn.de}}%
\renewcommand{\thefootnote}{\arabic{footnote}}%
\medskip

\begingroup
\setlength{\leftmargini}{.04\linewidth}
\begin{abstract}
In the Santa Claus problem, \(m\) indivisible resources are allocated
to \(n\) players so as to maximize the least value that a player
receives. We determine the time needed to approximate it, up to
lower-order factors in the exponent, for constant ratios and for a
wide range of larger ratios. The lower bounds are conditional.

We give a deterministic \(O(n^\varepsilon)\)-approximation in
\(m^{O(1)}n^{O(1/\varepsilon)}\) time for
\(2\le n^\varepsilon\le n\), and one in
\(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\) time when
\(n^\varepsilon\ge(\log n)^C\), for an absolute constant \(C\). The
first gives the constant factor \(2^{16}\) in
\(m^{O(1)}n^{O(\log n)}\) time. Both extend to monotone submodular
valuations.

Assume fixed-power Weak ETH and fix a small \(\delta>0\). For
constant factors, the exponent \(O(\log n)\) cannot be improved to
\(O((\log n)^{1-\delta})\). For ratios \(n^\varepsilon\) up to
\(2^{(\log n)^{1-\delta}}\), the exponent \(O(1/\sqrt\varepsilon)\)
of the second algorithm cannot be improved to
\(O((1/\varepsilon)^{1/2-\delta})\); for small constant
\(\varepsilon\), time \((n+m)^{(1/\varepsilon)^{1/2-\delta}}\) is
excluded unless the exponent of \(k\)-SUM can be lowered from about
\(k/2\) to \(k^{1-\delta}\). All this holds already for
max--min degree arborescence with one source.

For directed Steiner tree, the exponent \(O(1/\varepsilon)\) of
Charikar et~al.\ for a ratio \(n^{O(\varepsilon)}\) cannot be
improved to \(O((1/\varepsilon)^{1-\delta})\) in these ranges. For
makespan on unrelated machines, no
\((2-\Omega(1))\)-approximation runs in
\(n^{O((\log n)^{1-\delta})}\) time, and we give a
\((2-2^{-16})\)-approximation in \(n^{O(\log n)}\) time when each
machine has two processing times.
\end{abstract}
\endgroup

\vfill
\begin{center}
\begin{minipage}{.92\linewidth}
\small
{\color{black!45}\hrule height .4pt}
\medskip
\textbf{Disclosure.}\enspace
I have worked on this project since September 2026, using
GPT-6, GPT-6.2, \mbox{GPT-6.3}, Claude Opus~5.5, and Claude Fable~5.2
at different stages. For the first algorithm, I contributed ideas
from my earlier work on max--min degree arborescence~\cite{Li26}.
The single-source argument in Part~\ref{part:alg} largely follows
the greedy approach in that paper. The proof for multiple
sources takes a different approach from the one I proposed.
\mbox{GPT-6.3} developed most of the new mathematical arguments.
It worked out the lower bounds and the second algorithm almost
completely on its own.

\smallskip
\noindent
Claude Fable~5.2 wrote this version under my high-level guidance
and with my editorial input, drawing on earlier drafts written with
\mbox{GPT-6.3}, which also reviewed it. The proofs have been checked
by these two systems, each checking the other's work, but not yet in
full by me. I released the first version in response to the
AI-assisted manuscript \emph{It Ain't Easy Being Santa
Claus}~\cite{IAE26}, which reports overlapping results for
polynomial-time algorithms. I will keep refining the paper, and a
more accessible, human-written version will follow.
\end{minipage}
\end{center}

\clearpage
\pdfbookmark[1]{Contents}{paper-contents}
\begingroup
\makeatletter
\renewcommand*{\l@section}{\vskip .12em\@dottedtocline{1}{0pt}{2em}}
\renewcommand*{\l@part}[2]{\addpenalty\@secpenalty
  \addvspace{.95em \@plus\p@}%
  \begingroup\parindent\z@\rightskip\@pnumwidth\parfillskip-\@pnumwidth
  {\leavevmode\bfseries #1\hfil\hb@xt@\@pnumwidth{\hss #2}}\par
  \nobreak\endgroup}
\makeatother
\tableofcontents
\endgroup

\clearpage
\section{Introduction}\label{sec:intro}

In the \emph{Santa Claus problem}, also called \emph{max--min fair
allocation}~\cite{BD05,BS06}, we are given a set \(\Pl\) of \(n\)
players, a set \(\Rs\) of \(m\) indivisible resources, and a value
\(v_{ig}\ge0\) of resource \(g\) for player \(i\). We look for
pairwise disjoint bundles \(A_i\subseteq\Rs\), one for each player,
that maximize
\[
          \min_{i\in\Pl}\ \sum_{g\in A_i}v_{ig},
\]
the value received by the least satisfied player. Write \(\OPT\)
for this maximum. We may assume \(m\ge n\), since otherwise
\(\OPT=0\).

It is NP-hard to approximate \(\OPT\) within a factor below
two~\cite{BD05}, and no stronger NP-hardness is known. On the
other side, Chakrabarty, Chuzhoy, and Khanna~\cite{CCK09} gave an
\(O(m^\varepsilon)\)-approximation in polynomial time for every
fixed \(\varepsilon>0\), with a degree that grows as
\(\varepsilon\) decreases, and a polylogarithmic approximation in
quasipolynomial time. A constant factor remained out of reach even
in quasipolynomial time~\cite{BR23,BLMRS24}. It was obtained
in~\cite{Li26} for max--min degree arborescence, a special case
introduced in~\cite{BCG09} that already contains the main
difficulty.

In all these results a better ratio is bought with more time. This
paper is about the price. We give two algorithms. We then show,
under two hypotheses stated below, that for constant ratios and
for a wide range of larger ratios their running times cannot be
improved by more than lower-order factors in the exponent.

\subsection{Results}\label{sec:results}

To state the results we write the ratio as \(n^\varepsilon\). Here
\(1/\log n\le\varepsilon\le1\) may depend on \(n\), so that
\(n^\varepsilon\) can be any ratio from \(2\) to \(n\). Logarithms
are binary.

\begin{theorem}[Algorithms]\label{thm:alg}
Santa Claus has the following deterministic
\(O(n^\varepsilon)\)-approximations. They also apply to monotone
submodular valuations given by value oracles.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Ratio \(n^\varepsilon\) & Time\\
\midrule
from \(2\) to \(n\) & \(m^{O(1)}n^{O(1/\varepsilon)}\)\\
from \((\log n)^C\) to \(n\) & \(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(C>1\) and the implied constants are absolute. At
\(\varepsilon=1/\log n\) the first algorithm gives every player
value at least \(\OPT/2^{16}\).
\end{theorem}

At \(\varepsilon=1/\log n\) the first row is a constant factor in
\(m^{O(1)}n^{O(\log n)}\) time. This algorithm extends the greedy
search of~\cite{Li26} from arborescences to bundles of arbitrary
values. The second algorithm replaces the exponent
\(1/\varepsilon\) by its square root.
It lets several bundles use the same resource for a while, and
making them disjoint at the end costs a polylogarithmic factor.
A ratio of at least \((\log n)^C\) can absorb this factor.

\paragraph{Lower bounds.}
How much of this time is necessary? Since the refutation of the
Exponential Time Hypothesis, answers to such questions rest on
weaker assumptions about 3-SAT~\cite{kundu}. We use
\emph{fixed-power Weak ETH}: for every fixed \(0<\gamma<1\), no
deterministic algorithm decides 3-SAT on a formula \(F\) with \(v\)
variables in time \(2^{O(v^{1-\gamma})}|F|^{O(1)}\)
\cite[Section~4.1]{kundu}.

\Needspace{13\baselineskip}
\begin{theorem}[Time lower bounds]\label{thm:lower}
Assume fixed-power Weak ETH, and fix \(0<\delta<1\) and \(\xi>0\).
No deterministic algorithm for Santa Claus achieves a ratio in the
left column within the time in the right column.
\begin{center}
\begin{tabular}{@{}p{.53\linewidth}l@{}}
\toprule
Ratio & Time excluded\\
\midrule
\(O((\log n)^{\delta^2/8})\)
   & \(m^{O(1)}n^{O((\log n)^{1-\delta})}\)\\[4pt]
\(n^{O(\varepsilon)}\), where \(n^\varepsilon\) is nondecreasing
in \(n\) and \(1/\log n\le\varepsilon\le(\log n)^{-\xi}\)
   & \(m^{O(1)}n^{O((1/\varepsilon)^{1/2-\delta})}\)\\
\bottomrule
\end{tabular}
\end{center}
Both bounds hold already for max--min degree arborescence on
layered graphs with a single source.
\end{theorem}

The first row answers the first algorithm at a constant ratio. The
exponent \(\log n\) cannot be replaced by \((\log n)^{1-\delta}\),
not even for a ratio of \((\log n)^{o(1)}\). The second row answers
the second algorithm. Wherever both apply, that is for
\(n^\varepsilon\ge(\log n)^C\) and \(\varepsilon\le(\log n)^{-\xi}\),
the exponent \(1/\sqrt\varepsilon\) cannot be replaced by
\((1/\varepsilon)^{1/2-\delta}\). As \(\xi\) is arbitrary, this
covers the polylogarithmic ratios from \((\log n)^C\) upwards and
the ratios \(2^{(\log n)^\beta}\) for every fixed \(0<\beta<1\). At
the ratio
\(2^{\sqrt{\log n}}\), for example, the second algorithm has the
exponent \(O((\log n)^{1/4})\), and no algorithm with this ratio has
the exponent \((\log n)^{1/4-\delta}\).

\paragraph{A constant \(\varepsilon\).}
The second row stops at \(\varepsilon=(\log n)^{-\xi}\). This is a
limit of the hypothesis more than of the proof. Fixed-power Weak
ETH detects a saving of a fixed power of \(\log n\) in the exponent
of \(n\). Once \(1/\varepsilon\) is smaller than every power of
\(\log n\) there is no such power left to save, since the second
algorithm already runs in time
\(m^{O(1)}2^{(\log n)^{1+o(1)}}\). For a
constant \(\varepsilon\) the question is a different one, namely
the degree of a polynomial, and we answer it from a different
starting point.

In \(k\)-SUM we are given \(k\) lists of at most \(M\) integers of
absolute value at most \(M^{2k}\), and we ask whether one integer
can be chosen from each list so that the sum is zero. In \(k\)-XOR
the entries are vectors of \(2k\lceil\log M\rceil\) bits and the
sum is taken over \(\FF_2\). Trying all choices from half of the
lists and looking up the rest solves both problems in time about
\(M^{\lceil k/2\rceil}\).

\begin{theorem}[A constant \(\varepsilon\)]\label{thm:fixed}
Fix \(0<\delta<1/2\). Suppose that for arbitrarily small
\(\varepsilon>0\) there is a deterministic
\(O(n^\varepsilon)\)-approximation for Santa Claus running in time
\(O((n{+}m)^{(1/\varepsilon)^{1/2-\delta}})\). Then for arbitrarily
large \(k\) there are deterministic algorithms that solve \(k\)-SUM
and \(k\)-XOR in time \(O(M^{k^{1-\delta}})\).
\end{theorem}

The theorem is a reduction and assumes nothing. It becomes a lower
bound under the \emph{fixed-power Weak \(k\)-SUM hypothesis}: for
every fixed \(\eta>0\) and every sufficiently large \(k\), no
deterministic algorithm solves \(k\)-SUM in time
\(O(M^{k^{1-\eta}})\).

\begin{corollary}\label{cor:fixed}
Assume the fixed-power Weak \(k\)-SUM hypothesis and fix
\(\delta>0\). For every sufficiently small constant
\(\varepsilon>0\), no deterministic
\(O(n^\varepsilon)\)-approximation for Santa Claus runs in time
\(O((n{+}m)^{(1/\varepsilon)^{1/2-\delta}})\).
\end{corollary}

By \cref{thm:alg} time \((n+m)^{O(1/\sqrt\varepsilon)}\) suffices.
Under the hypothesis, the smallest degree of a polynomial-time
\(O(n^\varepsilon)\)-approximation is therefore
\((1/\varepsilon)^{1/2\pm o(1)}\) as \(\varepsilon\) tends to zero.

Like fixed-power Weak ETH, the hypothesis only says that an exponent
cannot be lowered by a fixed power of its parameter. It asks much
less than the optimality of \(M^{\lceil k/2\rceil}\), which was
recently refuted for odd \(k\), by a randomized algorithm with a
small saving in the exponent~\cite{CIMY26}. An algorithm with exponent \(k/100\), or
\(k/\log k\), would not contradict it. The same hypothesis for
\(k\)-XOR would serve equally well. It is new in this form,
however, and we know of no implication between it and fixed-power
Weak ETH in either direction.

\paragraph{What is settled and what is open.}
\Cref{tab:ratio} puts the three theorems together.

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llll@{}}
\toprule
Ratio & Time achieved & Time excluded & \\
\midrule
constant, up to \((\log n)^{o(1)}\)
  & \(n^{O(\log n)}\) & \(n^{O((\log n)^{1-\delta})}\) & settled\\
\((\log n)^\eta\) with \(0<\eta<C\)
  & \(n^{O(\log n/\log\log n)}\) & \(n^{O((\log n)^{1/2-\delta})}\) & open\\
\(n^\varepsilon\ge(\log n)^C\) with \(\varepsilon\le(\log n)^{-\xi}\)
  & \(n^{O(1/\sqrt\varepsilon)}\) & \(n^{O((1/\varepsilon)^{1/2-\delta})}\) & settled\\
\(n^\varepsilon\) with \(\varepsilon\to0\) more slowly
  & \(n^{O(1/\sqrt\varepsilon)}\) & \(n^{O(1)}\) & open\\
\(n^\varepsilon\) with \(\varepsilon\) constant
  & \((n+m)^{O(1/\sqrt\varepsilon)}\) & \((n+m)^{(1/\varepsilon)^{1/2-\delta}}\) & settled\\
\bottomrule
\end{tabular}
\caption{Running times for Santa Claus by approximation ratio. The
first four rows omit a factor \(m^{O(1)}\). In the last row the
question is the degree of a polynomial, and the bounds are in
\(n+m\). The first three exclusions assume
fixed-power Weak ETH, the third for a nondecreasing ratio as in
\cref{thm:lower}; the last two assume the fixed-power Weak
\(k\)-SUM hypothesis, the last one for small \(\varepsilon\).
``Settled''
means that the exponent is determined up to a factor that is
smaller than every fixed power of it.}
\label{tab:ratio}
\end{table}

In a settled row the exponent is not known more exactly than that.
At a constant ratio, for instance, the time
\(n^{O(\log n/\log\log n)}\) is not excluded.

Two ranges remain open. The first is the range of polylogarithmic
ratios below \((\log n)^C\). For an \(O(\log n)\)-approximation,
for example, our best time is
\(m^{O(1)}n^{O(\log n/\log\log n)}\), and we do not know whether
\(m^{O(1)}n^{O(\sqrt{\log n})}\) suffices. For ratios
\((\log n)^\eta\) with \(\eta<1/8\) it does not, under fixed-power
Weak ETH (\cref{prop:power}). So the square root in the exponent
does not extend to
all polylogarithmic ratios, but we do not know where it starts.
The second open range lies between the last two settled rows,
where \(\varepsilon\) tends to zero more slowly than every power
of \(1/\log n\), as for the ratio \(n^{1/\log\log n}\). For these
ratios we can exclude polynomial time, by \cref{cor:fixed}, and no
more (\cref{sec:larger-ratios}).

\paragraph{Directed Steiner tree.}
Given a directed graph on \(n\) vertices with nonnegative edge
costs, a root and \(t\) terminals, we look for a cheapest subgraph
in which the root reaches every terminal. The recursive greedy
algorithm of Charikar et~al.~\cite{charikar}, with the corrected
height reduction~\cite{zel,hrz}, has ratio
\(O(\varepsilon^{-3}t^\varepsilon)\) in \(n^{O(1/\varepsilon)}\)
time. At \(\varepsilon=1/\log n\) this is a polylogarithmic ratio
in quasipolynomial time, later improved to
\(O(\log^2t/\log\log t)\)~\cite{gll,GN22}. Our constructions apply
to this problem as well, and here they leave no room for a square
root.

\begin{theorem}[Directed Steiner tree]\label{thm:dst}
Fix \(0<\delta<1\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item Assume fixed-power Weak ETH and fix \(\xi>0\). For a
nondecreasing ratio \(n^\varepsilon\) with
\(1/\log n\le\varepsilon\le(\log n)^{-\xi}\), no deterministic
\(n^{O(\varepsilon)}\)-approximation for directed Steiner tree runs
in \(n^{O((1/\varepsilon)^{1-\delta})}\) time. In particular, no
polylogarithmic approximation runs in \(n^{O((\log n)^{1-\delta})}\)
time.
\item Suppose that for arbitrarily small \(\varepsilon>0\) there is
a deterministic \(O(n^\varepsilon)\)-approximation running in time
\(O(n^{(1/\varepsilon)^{1-\delta}})\). Then for arbitrarily large
\(k\) there are deterministic algorithms that solve \(k\)-SUM and
\(k\)-XOR in time \(O(M^{k^{1-\delta/2}})\).
\end{enumerate}
\end{theorem}

Thus, for the ratios \(n^\varepsilon\) in the third and the last
row of \cref{tab:ratio}, the exponent of \(n\) is
\((1/\varepsilon)^{1/2\pm o(1)}\) for Santa Claus and
\((1/\varepsilon)^{1\pm o(1)}\) for directed Steiner tree. Roughly,
a ratio of \(\alpha\) lets a Steiner tree cost \(\alpha\) times too
much once, while it lets a tree of bundles lose a factor \(\alpha\)
at each of its levels. For the ratios \(2^{(\log n)^\beta}\) with a
fixed \(0<\beta<1\) and for polylogarithmic ratios, part~(i) was
found concurrently by Hajiaghayi and Yun~\cite{HY26} and by Belgi
and Nutov~\cite{BN26}, and \cite{HY26} has a bound like part~(ii)
under a stronger hypothesis; see \cref{sec:concurrent}.

\paragraph{Makespan on unrelated machines.}
Given the time each job takes on each machine, we assign all jobs
so as to minimize the largest load. Here \(n\) counts jobs and
machines together. Lenstra, Shmoys, and Tardos~\cite{lst} gave a
factor of two in polynomial time. When each machine has at most
two positive finite processing times, a factor \(\alpha\ge2\) for
Santa Claus gives a factor \(2-1/\alpha\) for
makespan~\cite{BLMRS24}. So \cref{thm:alg} improves on the factor
two for these instances, and \cref{thm:lower} shows what the
improvement costs.

\begin{theorem}[Makespan]\label{thm:makespan}
If each machine has at most two distinct positive finite processing
times, there is a deterministic \((2-2^{-16})\)-approximation in
\(n^{O(\log n)}\) time, and for \((\log n)^C\le n^\varepsilon\le n\)
a deterministic \((2-\Omega(n^{-\varepsilon}))\)-approximation in
\(n^{O(1/\sqrt\varepsilon)}\) time.

Under fixed-power Weak ETH, for fixed \(0<\eta<1\) and \(\delta>0\),
no deterministic \((2-\eta)\)-approximation runs in
\(n^{O((\log n)^{1-\delta})}\) time, even if all processing times
are \(1\), \(K\) or infinite, where \(K\) is part of the input.
\end{theorem}

\paragraph{Polynomial time.}
If we only want to rule out polynomial time, an assumption on the
parameterized complexity of Clique suffices.

\begin{theorem}[Polynomial time]\label{thm:poly}
Suppose a deterministic polynomial-time algorithm achieves a
polylogarithmic approximation for Santa Claus or for directed
Steiner tree, or a \((2-\eta)\)-approximation for makespan for some
fixed \(0<\eta<1\). Then one can decide whether a graph on \(N\)
vertices has a clique of size \(k\) in time \(f(k)N^{O(1)}\), for a
computable function \(f\).
\end{theorem}

Since the exponent of \(N\) does not depend on \(k\), Clique would
be fixed-parameter tractable, that is,
\(\FPT=\Wone\)~\cite{df}. Fixed-power Weak ETH excludes the
approximation algorithms of the theorem as well, because the proof
gives the function \(f(k)=2^{O(k^8\log^4(2k))}\)
(\cref{sec:clique-cons}). For every fixed \(\varepsilon>0\), Santa
Claus
and directed Steiner tree do have polynomial-time
\(O(n^\varepsilon)\)-approximations, whose degree depends on
\(\varepsilon\). A single polynomial-time algorithm with ratio
\(n^{o(1)}\) for either problem would again give \(\FPT=\Wone\),
provided the exponent tends to zero at a computable rate.

\paragraph{Randomized algorithms.}
The algorithms of this paper are deterministic, and the lower
bounds are stated for deterministic algorithms. They hold for
randomized algorithms as well, if the hypotheses are assumed for
randomized algorithms with one-sided error
(Appendix~\ref{app:variants}).

\paragraph{Concurrent work, and the first version.}
The polynomial-time consequences overlap with concurrent
work~\cite{IAE26}, and the bounds for directed Steiner tree with
\cite{HY26,BN26}. Two further concurrent papers are closely
related~\cite{APV26,BLLR26}. We compare all five with our results
in \cref{sec:concurrent}. This is the second version of the paper;
\cref{sec:versions} says what the first one contained and what is
new.

\subsection{Two exponents}\label{sec:two-exponents}

Why does the running time have the form \(n^{O(1/\varepsilon)}\),
and what turns the exponent into its square root? Both answers
start from the shape of an allocation.

\paragraph{An allocation as a tree.}
Suppose that every resource is either \emph{large} for a player,
worth the target by itself, or small. Give a large resource to as
many players as possible. A player who is left out needs a bundle
of many small resources. Some of them are the large resources of
other players, and each of these players must be supplied in turn.
The obligations form a tree in which every node needs many
children, and no resource may occur in it twice.

The tree is seen most clearly when it has to be found in a given
graph. In \emph{max--min degree arborescence}~\cite{BCG09} we are
given a directed graph with a source, and we look for an
arborescence from the source in which every vertex except the
sinks has many children. This is the case of Santa Claus in which
every player except the source has one large resource, its own, and
the edges say which resources are small for
whom~\cite{BCG09,BR23}. Let the graph
have \(n\) vertices in layers, with \(H\) steps from the source to
the sinks. A tree with \(K\) children everywhere has \(K^H\)
distinct sinks, so \(K^H\le n\). If we are content with
\(K/n^\varepsilon\) children we may assume that
\(H<1/\varepsilon\), since otherwise \(K\le n^\varepsilon\) and a
single path will do. So \(1/\varepsilon\) bounds the length of a
\emph{chain of displacements}, which leads from the player left out
to a resource that nobody else needs.

\paragraph{The greedy search.}
The algorithm of~\cite{Li26} grows the tree from the source. At a
vertex it tries the out-neighbours one after another, builds a
subtree below each of them by recursion, and keeps the first
subtrees that it obtains, blocking their vertices for everything
that follows. If a tree with \(K\) children everywhere exists, the
search finds one with \(\lfloor K/4\rfloor\)
(\cref{prop:greedy}). The reason is a
count that returns throughout this paper. Below any path, the
\(K^j\) continuations by \(j\) steps in the unknown tree end at
distinct vertices, so a set of blocked vertices spoils no more of
them than it has members. The recursion has one level for every
step of a chain and tries up to \(n\) vertices at each level. Its
running time is \(n^{O(H)}\), which is \(n^{O(1/\varepsilon)}\) for
the ratio \(n^\varepsilon\) and \(n^{O(\log n)}\) for a constant
ratio.

\paragraph{Where the vertices must be distinct.}
By \cref{thm:lower} the exponent \(\log n\) cannot be lowered by a
fixed power for a constant ratio, already for these trees. Yet
from a
polylogarithmic ratio on, the second algorithm has the exponent
\(1/\sqrt\varepsilon\). What separates the two is seen in a variant
of the problem. Let the tree be allowed to pass through a vertex
several times, continuing differently each time, and require only
that its leaves are distinct sinks. We say that \emph{only the
sinks have capacities} (\cref{def:sinksonly}).

\begin{theorem}[Capacities only at sinks]\label{thm:sinks-intro}
Consider max--min degree arborescence on layered graphs with one
source when only the sinks have capacities.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item For every \(1/\log n\le\varepsilon\le1\) there is a
deterministic \(O(n^\varepsilon)\)-approximation in
\(n^{O(1/\sqrt\varepsilon)}\) time. In particular a constant factor
is obtained in \(n^{O(\sqrt{\log n})}\) time.
\item Assume fixed-power Weak ETH and fix \(\delta>0\). No
deterministic algorithm achieves a constant factor in
\(n^{O((\log n)^{1/2-\delta})}\) time. For the ratios
\(n^\varepsilon\) of the second row of \cref{thm:lower}, none
achieves the ratio \(n^{O(\varepsilon)}\) in
\(n^{O((1/\varepsilon)^{1/2-\delta})}\) time.
\end{enumerate}
\end{theorem}

For this problem the exponent \(1/\sqrt\varepsilon\) is achieved at
every ratio. It is settled, in the sense of \cref{tab:ratio}, for
all ratios from a constant up to \(2^{(\log n)^{1-\xi}}\), the
polylogarithmic ones included, and \cref{thm:fixed,cor:fixed} hold
for this problem as well. At a constant ratio the two problems
compare as follows, where the exclusions assume fixed-power Weak
ETH.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Capacities & Time that suffices & Time excluded\\
\midrule
at all vertices & \(n^{O(\log n)}\)~\cite{Li26}
   & \(n^{O((\log n)^{1-\delta})}\)\\
only at sinks & \(n^{O(\sqrt{\log n})}\)
   & \(n^{O((\log n)^{1/2-\delta})}\)\\
\bottomrule
\end{tabular}
\end{center}
So the capacities of the intermediate vertices account for the
whole difference between the two exponents, and each part of
\cref{thm:sinks-intro} shows how.

An algorithm for the relaxed problem need not follow a chain step
by step. It can decide where a branch will be several layers
further down, choosing among all vertices there, and connect
afterwards by any path. Paths that are put in afterwards may meet,
which is now allowed. What they spoil is the number of children at
the vertices that were skipped, and this is repaired at a loss that
is paid once, however long the chain is. Far from the sinks many
layers can be skipped at a time, and \(O(1/\sqrt\varepsilon)\)
choices along a chain suffice (\cref{sec:sinks}).

A reduction, on the other side, lets a path write down a candidate
solution of a hard problem and tests it afterwards. If all tests
are made at the sinks, the proof counts nothing but sinks. Then it
holds for the relaxed problem too, and by part~(i) it cannot give
more than the square root. To force the exponent \(\log n\), a
reduction has to test at the intermediate layers, and its proof
has to use that the vertices there are distinct
(\cref{sec:intro-lower}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.6cm,y=1cm,font=\small,
    ch/.style={circle,fill=navy,inner sep=0pt,minimum size=5pt},
    op/.style={circle,draw=slate,fill=white,line width=.5pt,
               inner sep=0pt,minimum size=4.4pt},
    lab/.style={font=\footnotesize,inner sep=1pt}]
  \draw[slate,line width=.5pt] (0,1.3) -- (16,1.3);
  \foreach \x in {0,...,16} {\node[ch] at (\x,1.3) {};}
  \node[lab,anchor=west] at (16.7,1.3) {first algorithm};
  \draw[slate,line width=.5pt] (0,0) -- (16,0);
  \foreach \x in {1,2,3,5,6,7,9,10,11,13,14,15}
     {\node[op] at (\x,0) {};}
  \foreach \x in {0,4,8,12,16} {\node[ch] at (\x,0) {};}
  \node[lab,anchor=west] at (16.7,0) {second algorithm};
  \foreach \a/\b in {0/4,4/8,8/12,12/16} {
    \draw[slate,line width=.4pt] (\a+.2,-.3) -- (\a+.2,-.42)
        -- (\b-.2,-.42) -- (\b-.2,-.3);}
  \node[lab] at (2,-.7) {one stretch};
  \node[lab,anchor=base] at (0,1.68) {the player left out};
  \node[lab,anchor=base] at (16,1.68) {a free resource};
\end{tikzpicture}
\caption{A chain of displacements, here with sixteen steps. A
filled dot is a place where the search chooses among all players.
The first algorithm does so at each of the up to \(1/\varepsilon\)
steps. The second decides where the chain will be at the end of a
stretch before it decides how to get there; with about
\(1/\sqrt\varepsilon\) stretches of about \(1/\sqrt\varepsilon\)
steps, the choices and the search inside a stretch each cost an
exponent of \(O(1/\sqrt\varepsilon)\). The picture is schematic;
in \cref{sec:sinks} the stretches are longer far from the
sinks.}\label{fig:chain}
\end{figure}

\paragraph{Allocations.}
In an allocation every resource has capacity one, so Santa Claus
stands with the first line of the comparison above. But the
capacities
of the intermediate resources can be bought off. If no resource is
used by more than \(d\) bundles, and each resource is worth at most
the fraction \(1/(4d)\) of every bundle that uses it, the bundles
can be made disjoint at the loss of a factor \(4d\)
(\cref{lem:halving}). For us \(d\) is polylogarithmic, and
this loss is paid once. A ratio of at least \((\log n)^C\) can afford it, and for
such ratios the second algorithm reaches the exponent of the
relaxed problem. A ratio of \((\log n)^{o(1)}\) cannot, and the
first row of \cref{thm:lower} shows that then no fixed power of
\(\log n\) is saved in the exponent. Where between the two the
capacities cease to matter is the first open question of
\cref{tab:ratio}.

\subsection{The two algorithms}\label{sec:intro-algorithms}

\paragraph{The first algorithm: one displacement at a time.}
The first algorithm (Part~\ref{part:alg}) is the greedy search,
carried from trees in a graph to allocations. Three things are
different there.

A player may have several large resources, and a resource may be
large for several players. So a player whose large resource is
taken need not be supplied with small ones. It can move to another
of its large resources, whose owner then moves or is supplied, and
so on. Who is displaced by a choice is therefore not given by a
graph. It depends on how the players are matched at that moment.
We describe the obligations by \emph{requests}. A matched player
asks for any one of its large resources, and an entry of a bundle
asks for one particular resource. A set of requests can be met if
its members can be matched to distinct resources. When a new entry
does not fit, the request of some player has to give way, and the
search tries every such player in turn, as the greedy search tries
the children of a vertex. The analysis compares with an optimal
allocation that the search does not know, and a request of that
allocation has no fixed player in its way either. The proof does
not follow the matching. It counts the requests of the optimal
allocation that did not fit against the requests that were
present, by an inequality between ranks in the matroid of requests
(\cref{sec:unit}).

Small resources have unequal values, so one entry may be worth more
than everything that a search has taken before. A request gets a
value, which counts for its bundle, and a weight, which measures
what the comparison loses with it (\cref{sec:values}).

Finally, several players may have to live on small resources, and
it is not known which. The number of possible sets is exponential.
For arborescences with several sources, \cite{Li26} solves a linear
program over paths and selects trees that share few vertices by
partial resampling. We use the failures of the search instead.
Searches that fail together, for players who can all be given small
bundles in one allocation, are limited by what the successful
searches have taken. If more of them fail, no allocation gives
small bundles to all these players. This is a linear inequality
that separates the present guess about the set from every true one,
and after polynomially many corrections the guess can be turned
into an allocation (\cref{sec:sources,sec:all-tasks}). The algorithm
solves no linear program, and it is deterministic.

The result is the factor \(2^{16}\) in time
\(m^{O(1)}n^{O(\log n)}\). Asking for bundles that are smaller by a
factor \(n^\varepsilon\) shortens the recursion to
\(O(1/\varepsilon)\) levels, which is the first row of
\cref{thm:alg}. For monotone submodular valuations only the test
of a single entry changes (\cref{sec:submodular}).

\paragraph{The second algorithm: where a chain will be, before how
it gets there.}
The second algorithm (Part~\ref{part:second}) cuts a chain into
stretches, as in \cref{fig:chain}. In a tree with capacities only
at sinks a stretch is any path. In an allocation the stretches of
different chains pass through resources that can be given only
once, and this is where the work lies. Three ideas deal with it.

\emph{Overlap is limited, not forbidden.} During a search the
matching of the players to large resources stays fixed, and the
changes that a bundle forces are written down. A player
who is to get small resources is a \emph{buyer}. It takes a small
resource, and if this is the large resource of another player, that
player moves to another of its large resources or becomes a buyer
in turn. While chains of such purchases are put together, a
resource may be used by several of them, but only a
polylogarithmic number of times. One rounding at the end, of the
kind of the assignment lemma of~\cite{Li26}, makes the bundles
disjoint (\cref{lem:halving}).

\emph{A search returns a distribution.} The search from one buyer
does not return a bundle. It returns a probability distribution on
chains with the following property: after any beginning of a
chain, a given resource is reached \(j\) purchases later with
probability at most \(K^{-j}\), up to a loss. This is the count
behind the greedy search, now required of the output. For
arborescences it is the conditional packing constraint of the path
LP of~\cite{Li26}; constraints of this kind go back
to~\cite{BCG09,BR23}. So the search is asked for a solution of
such a program, with losses, without the time to write down its
variables. The property is what allows a chain to be branched into
the many purchases of a bundle, at every buyer on it
(\cref{sec:allocation}).

\emph{Prices.} Every resource has a price that rises with its use,
and a price can rise much only where it is still low. A search
collects continuations from buyers further on and keeps those that
are cheap. The one rule gives two estimates. The continuations
kept do not use any resource too often, so that their mixture has
the property above. And they have not made much of any feasible
allocation expensive, so that a search which fails although an
allocation exists can be traced to searches further on that failed
as well (\cref{sec:prices}).

A search that asks at every purchase who buys next has the number
of purchases in its exponent, like the first algorithm. The fast
search prepares continuations at places several purchases ahead
and then looks for the way to them. In an allocation the way is
not any path. It has to be cheap at the prices of the moment, and
a place where the prepared continuations do not suffice has to be
left for another one, to which the prices of the failed attempt
point. \Crefrange{sec:fast}{sec:short-search} organize these walks
so that a choice among all buyers is made only
\(O(1/\sqrt\varepsilon)\) times along a chain. The search loses a
small power of \(n^\varepsilon\) in the ratio, and this power has to
exceed the polylogarithmic factors of its analysis and the number
of uses of a resource, which is polylogarithmic as well. This is
the condition \(n^\varepsilon\ge(\log n)^C\).

\subsection{The lower bounds}\label{sec:intro-lower}

All lower bounds are proved for arborescences in layered graphs
and then carried over to allocations, schedules and Steiner trees
(\cref{sec:translate}). A reduction turns an instance of a problem
that is assumed to be hard into a layered graph with \(K^H\)
sinks. If the instance has a solution, the graph has a tree with
\(K\) children everywhere. If not, it has none with \(K/\alpha\)
children, for a gap \(\alpha\) that exceeds the ratio in question.

\paragraph{A path writes a solution.}
The greedy search tries up to \(n^H\) paths in order to find a tree
with at most \(n\) vertices. To see that so much time can be
necessary, we let a path write down a candidate solution of the
hard problem, a truth assignment for instance, piece by piece along
its steps. Then trying all paths includes trying all assignments.
Finding a path and finding a tree are different things, however,
and the reductions rest on the difference. Even when there is no
solution, every sink can be reached. What the paths cannot do is
fit together. Of all the paths that arrive at a vertex a tree
keeps at most one, and we arrange that the paths which write
something false arrive at few vertices.

\paragraph{Asking, and what a wrong answer costs.}
The graph has to be small, so a vertex can hold only a small part
of what a path has written. When a clause is to be checked, most
of the assignment is no longer present, and the path itself is
asked for the bits. A vertex keeps a short record of each table
that was written, made with the help of some of the \(K\) choices
of a step. The record need not reveal the table. But together with
a correct answer it still determines the choices that went into
it, and together with a wrong answer it loses one bit of them
(\cref{sec:encoding}). So the paths with a wrong answer end at half
as many vertices, and several records of a table multiply the
loss. For the reductions from 3-SAT the records must be much
shorter than the tables. We take such an encoding from an identity
of Ball, Podolskii, and Prior~\cite{bpp}, and
Appendix~\ref{app:encoding} gives a weaker one from first
principles that suffices for every exponent of this paper.

A wrong answer is expensive to wait for. Between the choices that
enter a record and the answer lie some number \(\ell\) of steps,
and a tree with \(K/\alpha\) children needs \((K/\alpha)^\ell\)
distinct vertices at the end of them. If the paths with a wrong
answer end at no more than \(\mu K^\ell\) vertices, they can still
make up the fraction \(\mu\alpha^\ell\) of the tree. So the loss
\(1/\mu\) must exceed \(\alpha^\ell\): every step of delay costs a
factor \(\alpha\). The loss is made of
choices, so the degree \(K\) grows with it, and with \(K\) grow the
records and the graph.

\paragraph{Two constructions from 3-SAT.}
Let a path write an assignment of \(v\) variables in \(r\) rows of
\(v/r\) bits. A vertex holds the current row and a record of each
earlier row. If all answers are given at the sinks, the first row
waits for \(r\) steps, a record takes about \(r\log\alpha\) bits,
and up to factors \(v^{o(1)}\)
\[
     \log n\;\approx\;\frac vr+r^2\log\alpha .
\]
For a constant gap the two terms balance at \(r=v^{1/3}\), where
\(\log n\approx v^{2/3}=r^2\). The height of these graphs is about
\(\sqrt{\log n}\), and a running time of
\(n^{O((\log n)^{1/2-\delta})}\) would decide the formula in time
\(2^{v^{1-\Omega(\delta)}}\). For a gap \(n^{\varepsilon}\) the
second term allows \(r\) to be about \(1/\sqrt\varepsilon\), and
this gives the second row of \cref{thm:lower}
(\cref{sec:atsinks,sec:larger}). To check all clauses with few
questions, the assignment is written as the values of a polynomial
of low degree and the clauses are checked together by the
sum-check protocol~\cite{thaler}. Nothing is random here: a
statement about most choices becomes a statement about trees only
through the count of the vertices at which paths end.

These proofs count sinks only, so they give \cref{thm:sinks-intro}(ii),
and for a constant ratio they cannot give more. To reach the
exponent \(\log n\), the questions are asked while the path is
still writing, and the paths with a wrong answer are counted in
the layer of the answer. This uses that the vertices of that layer
are distinct. Some questions must still wait for most of the
height. For these, one wrong answer is made to contradict many
tables at once, so that the losses multiply. With \(h\) levels of
this idea a vertex holds about \(v/r^h+r^{h+1}\) bits, and as \(h\)
grows the excluded exponent approaches \(\log n\)
(\cref{sec:inner}). The graphs grow with a power of the gap, which
is why this construction reaches beyond the square root only for
ratios below \((\log n)^{1/8}\).

\paragraph{Steiner trees.}
The same graphs are instances of directed Steiner tree, with the
sinks as terminals. A tree with a degree requirement can lose a
factor at each of its \(H\) layers, so a loss of \(2^A\) in the
number of sinks below a path yields a gap of only about
\(2^{A/H}\). A Steiner tree pays for a loss once and gets the whole
of \(2^A\). This is the difference between the exponents
\((1/\varepsilon)^{1/2}\) of \cref{thm:lower} and \(1/\varepsilon\)
of \cref{thm:dst}.

\paragraph{A constant \(\varepsilon\).}
For a constant \(\varepsilon\) all algorithms in question run in
polynomial time, and the question is the degree. A hypothesis that
detects a saving of a fixed power in the exponent of a running time
\(2^{v}\) cannot answer it. So the reduction starts from \(k\)
lists, where the running time in question is itself a power of
\(M\) that grows with \(k\). Now the size of the graph must be
\(M^{O(1)}\) with an exponent that does not depend on \(k\). A
vertex has room for the index of one chosen entry and for about
\((\log M)/k\) bits about each of the others. With records of this
size the gap is about \(M^{1/k^2}\). So \(\varepsilon\) is about
\(1/k^2\), and an exponent of \(k^{1-\delta}\) for the lists
corresponds to \((1/\varepsilon)^{1/2-\delta/2}\) for Santa Claus
(\cref{sec:lists}).

\paragraph{Clique.}
For \cref{thm:poly} a path writes the edges of a clique. The height
of the graph depends on the size \(k\) of the clique alone, and the
power of \(N\) in the size of the graph does not depend on \(k\).
This reduction is the shortest and comes first
(\cref{sec:clique}).

\subsection{Related work}\label{sec:related}

\paragraph{Santa Claus.}
Until now the polynomial-time ratios known in terms of the number
of players alone were of the order of \(\sqrt n\). Asadpour and
Saberi~\cite{AS10} obtained \(O(\sqrt n\log^3n)\) by rounding the
configuration LP of Bansal and Sviridenko~\cite{BS06}, whose
integrality gap is \(\Omega(\sqrt n)\), and Chen, Feng, Hu, Li, and
Zhang~\cite{CFHLZ26} recently obtained \(O(\sqrt n)\), also for
submodular and for subadditive valuations. Smaller ratios have been
bought with more time, or with a dependence on the number of
resources. The algorithm of Chakrabarty, Chuzhoy, and
Khanna~\cite{CCK09} has the ratio \(O(m^\varepsilon)\) in
polynomial time for every fixed \(\varepsilon\), and a
polylogarithmic ratio in quasipolynomial time. Bamas, Morell, and
Rohwedder~\cite{BMR25} proved the same for monotone submodular
valuations. For max--min degree arborescence, Bamas and
Rohwedder~\cite{BR23} reached a ratio of \((\log\log n)^{O(1)}\) in
quasipolynomial time, and~\cite{Li26} a constant. \Cref{thm:alg}
contains the latter and extends it to all of Santa Claus. Its
ratios depend on \(n\) alone, the degree of \(m\) in its running
times does not depend on \(\varepsilon\), and its algorithms are
deterministic. On the side of hardness we are aware of nothing
beyond the factor two of~\cite{BD05} for Santa Claus, and the
factor \(\sqrt{e/(e-1)}\) of~\cite{BR23} for max--min degree
arborescence with one source, before the concurrent work of
\cref{sec:concurrent}.

\paragraph{The restricted case.}
Much more is known when every resource has one value for all
players who want it. The configuration LP then has a constant
integrality gap, by Feige~\cite{Fei08} and by Asadpour, Feige, and
Saberi~\cite{AFS12}, who bounded it by four. Haeupler, Saha, and
Srinivasan~\cite{HSS11} made Feige's proof constructive, which gave
the first constant factor in polynomial time. The local search
of~\cite{AFS12} was made to run in quasipolynomial time by
Pol\'a\v{c}ek and Svensson~\cite{PS12} and in polynomial time by
Annamalai, Kalaitzis, and Svensson~\cite{AKS15}, and the ratio
\(4+\varepsilon\) is now obtained in polynomial
time~\cite{CM19}; Davies, Rothvoss, and Zhang~\cite{DRZ20} treat
the problem through matroids. For restricted submodular valuations,
\cite{BGR21} gave a randomized \(O(\log\log n)\)-approximation
and~\cite{Li26} a constant factor in expected polynomial time. In these cases a resource
that is small for one player is large for nobody, so a bundle
never displaces a player, and our first algorithm runs in
deterministic polynomial time with the ratio \(2^{16}\)
(\cref{cor:special}).

\paragraph{Directed Steiner tree.}
The recursive greedy algorithm~\cite{charikar,zel,hrz} achieves the
ratio \(O(\varepsilon^{-3}t^\varepsilon)\) in time
\(n^{O(1/\varepsilon)}\) (\cref{prop:dst-upper}). Polylogarithmic ratios are also obtained
from hierarchies of linear and semidefinite
programs~\cite{Rot11,FKK14}. Grandoni, Laekhanukit, and
Li~\cite{gll} improved the ratio to \(O(\log^2t/\log\log t)\) in
quasipolynomial time and showed that no quasipolynomial-time
algorithm does better, under assumptions that go beyond
\(\mathrm P\ne\mathrm{NP}\); the hardness of a ratio
\(\log^{2-\varepsilon}t\) in polynomial time is due to Halperin and
Krauthgamer~\cite{hk}. Ghuge and Nagarajan~\cite{GN22} obtain the
same ratio in time \(n^{O((\log t)^{1+\gamma})}\) for every fixed
\(\gamma>0\). So the best ratio in quasipolynomial time is known,
under these assumptions.
\Cref{thm:dst} is about the exponent. For no polylogarithmic ratio
can it be lowered to \((\log n)^{1-\delta}\), and for a ratio
\(n^\varepsilon\) that is polylogarithmic or larger the time
\(n^{O(1/\varepsilon)}\) of recursive greedy is the right one up to
lower-order factors in the exponent, in the ranges and under the
hypotheses of the theorem.

\paragraph{Makespan.}
Lenstra, Shmoys, and Tardos~\cite{lst} gave the factor two and
showed that a factor below \(3/2\) is NP-hard. Shchepin and
Vakhania~\cite{SV05} improved the factor to \(2-1/r\) for \(r\)
machines. Bamas et~al.~\cite{BLMRS24} showed that a polynomial-time
factor below two would give a constant factor for Santa Claus, and
that with two values on either side the two questions are
equivalent. \Cref{thm:makespan} is what this equivalence gives
with the algorithms and the lower bounds of the present paper.

\paragraph{Hypotheses and tools.}
Fixed-power Weak ETH is one of the hypotheses put forward
in~\cite{kundu} after the refutation of the Exponential Time
Hypothesis. Problems with \(k\) lists have served as a source of
lower bounds for approximation before, for instance for Dominating
Set in the work of Karthik, Laekhanukit, and
Manurangsi~\cite{KLM18}, there under the hypothesis that the
exponent \(\lceil k/2\rceil\) cannot be improved. That hypothesis
has been refuted for odd \(k\), by a randomized
algorithm~\cite{CIMY26}, while an exponent of
the order of \(k/2\) is still considered plausible~\cite{LL26}.
Ours asks for much less. In the reductions we use an identity of Ball, Podolskii, and
Prior~\cite{bpp}, which Appendix~\ref{app:encoding} replaces by a
weaker one with a complete proof, the sum-check
protocol~\cite{thaler}, and for a constant \(\varepsilon\) the
codes of~\cite{www}. The first algorithm follows the scheme known
as round-or-cut~\cite{CFLP00,CN18}, and the second uses an
averaging sampler~\cite{XZ25,RVW00}.

\subsection{Concurrent work}\label{sec:concurrent}

Five concurrent papers study the same questions. Three of them
treat Santa Claus: \emph{It Ain't
Easy Being Santa Claus}~\cite{IAE26}, Azar, Panigrahi, and
Vardi~\cite{APV26}, and Bamas, Laekhanukit, Li, and
Rohwedder~\cite{BLLR26}. \Cref{tab:concurrent} sets the first two
beside the results of this paper. For the lower bounds a running
time is written as \(2^{(\log n)^p}\), and the table lists the
powers \(p\) that are excluded under fixed-power Weak ETH, which
is called Almost-ETH in~\cite{APV26}. The other two papers,
Hajiaghayi and Yun~\cite{HY26} and Belgi and Nutov~\cite{BN26},
treat directed Steiner tree; we come to them after the table.

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.37\linewidth}lll@{}}
\toprule
 & This paper & \cite{IAE26} & \cite{APV26}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Santa Claus: the ratio obtained in a given time}}\\
in time \(m^{O(1)}n^{O(1/\varepsilon)}\)
  & \(O(n^\varepsilon)\) & \(O(n^\varepsilon+\log^3n)\) & \\
in time \(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\)
  & \(O(n^\varepsilon+(\log n)^C)\)
  & \(O(n^{\sqrt\varepsilon}+\log^3n)\) & \\
\midrule
\multicolumn{4}{@{}l}{\emph{Running times \(2^{(\log n)^p}\) that are excluded}}\\
Santa Claus, constant ratio
  & \(p<2\) & \(p<4/3\) & \(p<7/6\)\\
Santa Claus, polylogarithmic ratio
  & \(p<3/2\) & \(p<4/3\) & \(p<7/6\)\\
Steiner tree, polylogarithmic ratio
  & \(p<2\) & \(p<3/2\) & \(p<5/3\)\\
\midrule
\multicolumn{4}{@{}l}{\emph{A ratio \(n^\varepsilon\) with \(\varepsilon\) constant: the degree in \(n+m\)}}\\
obtained & \(O(1/\sqrt\varepsilon)\) & \(O(1/\varepsilon)\) & \\
excluded & \((1/\varepsilon)^{1/2-\delta}\)
  & \((1/\varepsilon)^{1/6-\delta}\) & \\
\bottomrule
\end{tabular}
\caption{This paper and two concurrent papers. \(C\) is the
constant of \cref{thm:alg}, and \(1/\log n\le\varepsilon\le1\) in
the first two rows. The bounds of~\cite{APV26} are those of its
Theorem~20. The theorems of~\cite{IAE26} are stated for polynomial
time; its column gives what the sizes of its instances yield by
the same calculation, in the last row those of its Lemma~10. The
last row assumes the fixed-power Weak \(k\)-SUM hypothesis; with
\(k\)-XOR in its place the powers are \(\frac12\) and \(\frac14\).}
\label{tab:concurrent}
\end{table}

Each of our three exclusions is matched by an algorithm: by the
first algorithm at a constant ratio, by the second for ratios from
\((\log n)^C\) on, and by recursive greedy for directed Steiner
tree. For a ratio \(2^{(\log n)^\beta}\) with a fixed
\(0<\beta<1\), \cite{APV26} excludes \(p<7/6-\beta/2\) for Santa
Claus and \(p<5/3-\beta\) for directed Steiner tree, and
\cref{thm:lower,thm:dst} exclude \(p<3/2-\beta/2\) and
\(p<2-\beta\).

\paragraph{Directed Steiner tree.}
For this problem the exclusion of every \(p<2-\beta\) at the ratio
\(2^{(\log n)^\beta}\), and of every \(p<2\) at a polylogarithmic
ratio, appears in three papers of 17 and 18~December 2026. It is
Theorem~11.2 of the second version of~\cite{HY26}, Theorem~1.9 of
the first version of this paper (now \cref{thm:dst}(i); see
\cref{sec:versions}), and Theorem~2 of~\cite{BN26}, which states
that it was obtained independently and cites the other two. All
three reductions start from satisfiability and give layered
instances with unit costs and at most three edges at a vertex, and
all three papers observe that recursive greedy attains the bound.
\cite{HY26,BN26} assume the Satisfiability Hypothesis of Stearns
and Hunt, which is equivalent to fixed-power Weak ETH, as
\cite{BN26} recalls. For ratios in general, \cite{HY26} has a bound
on the product of the logarithms of the running time and of the
ratio (its Theorem~11.1), and \cref{thm:dst}(i) is stated here for
every nondecreasing ratio in its range.

For a constant \(\varepsilon\), \cite{HY26} excludes the ratio
\(n^{1/a^{1+\nu}}\) in time \(O(n^a)\), for every fixed \(\nu>0\)
and all large integers \(a\), assuming that \(k\)-SUM cannot be
solved in time \(O(M^{k/3})\) for large even \(k\) (Theorem~C.2
there). These are the degrees of \cref{thm:dst}(ii), which needs
only the weaker fixed-power Weak \(k\)-SUM hypothesis. In the
factor of lower order that theorem is sharper: it has
\(2^{O((\log\log a)^2)}\) in the place of \(a^{\nu}\), where
\cref{sec:lists-cons} has \(2^{O((\log\log k)^3)}\). The
consequence of \cref{thm:poly} for directed Steiner tree, including
a ratio \(n^{o(1)}\) with a computable rate, is Theorem~1.3
of~\cite{HY26}.

\paragraph{What the papers have in common.}
The consequences for polynomial time under \(\FPT\ne\Wone\)
(\cref{thm:poly}) are also in~\cite{IAE26}, by a reduction from
Clique that likewise counts the sinks which inconsistent paths can
reach. Both papers also show that one algorithm for all
\(\varepsilon\) cannot have a degree that stays bounded as
\(\varepsilon\) decreases, unless \(\FPT=\Wone\).
In~\cite{IAE26} an exponent \(o((1/\varepsilon)^{1/6})\) would give
an algorithm for \(k\)-Clique in time \(N^{o(k)}\);
\cref{thm:psi} has the power \(1/4-\delta\) in the place of
\(1/6\), with a factor in the running time that depends on \(k\)
alone, and \cref{thm:fixed} needs no uniformity in
\(\varepsilon\). The reduction from arborescences to Steiner trees of
\cref{prop:backward} has the guarantee of Theorem~3
of~\cite{APV26}, which states the ratio
\(O(h\,t^{1/h}\rho^{h-1})\) for every height \(h\); with the best
\(h\) this is the bound of the proposition. That paper constructs
hard instances of directed
Steiner tree and reaches Santa Claus and makespan through its
reduction, where we construct the trees directly and count their
sinks twice, once for the degree and once for the cost.
\cite{BLLR26} asks a different question. It shows that a
polynomial-time \(n^{o(1)}\)-approximation for Santa Claus, already
with values in \(\{0,1,\infty\}\), or for directed telephone
multicast, would give one for directed Steiner tree.
For the first of these implications \cref{prop:backward} gives a
version that starts from max--min degree arborescence and has an
explicit loss, and \cref{prop:forward} is a converse when only the
sinks have capacities.

\paragraph{What is only in the other papers.}
The results of~\cite{IAE26} come with a formalization in Lean, and
its reduction from Clique has a better dependence on the size of
the clique. \cite{BLLR26} also treats directed telephone multicast
and arborescences with upper bounds on the degrees. \cite{HY26}
also gives a deterministic polynomial-time
\(O(\log n\log k)\)-approximation for group Steiner tree with \(k\)
groups and lower bounds on the size of linear and semidefinite
formulations of directed Steiner tree, and it announces a
formalization in Lean. \cite{BN26} extends its bounds to
node-weighted group Steiner tree.

\subsection{This version and the first}\label{sec:versions}

This is the second version of the paper. The first
version~\cite{Li26b}, of 18~December 2026, has the title \emph{The
Time Complexity of Constant-Factor Approximation for Santa Claus}.
Other papers refer to its statements by their numbers, so
\cref{tab:versions} says where each of them is now. All of them are
in this version, in the same or in a more general form.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.56\linewidth}>{\raggedright\arraybackslash}p{.38\linewidth}@{}}
\toprule
First version & This version\\
\midrule
Theorems 1.1, 1.3 and 1.4: the first algorithm, its tradeoff
between ratio and time, submodular valuations
  & \cref{thm:alg}, first row; \cref{thm:first}\\
Corollary 1.5: the factor \(2-2^{-16}\) for makespan
  & \cref{thm:makespan}\\
Theorems 1.2 and 1.6, Corollary 15.5: no constant factor in time
\(n^{O((\log n)^{1-\delta})}\); ratios up to \(O(\log n)\)
  & \cref{thm:lower}, first row; \cref{prop:power}\\
Theorem 1.7: the ratios \(2^{(\log n)^\beta}\) for Santa Claus and
for makespan
  & \cref{thm:lower}, second row; \cref{thm:larger}\\
Theorem 1.8: capacities only at sinks
  & \cref{thm:sinks-intro}\\
Theorem 1.9: directed Steiner tree
  & \cref{thm:dst}(i); \cref{thm:larger}(iv)\\
Theorem 1.10: polynomial time, by a reduction from Clique
  & \cref{thm:poly}; \cref{thm:clique}\\
\bottomrule
\end{tabular}
\caption{The main statements of the first
version~\cite{Li26b} and their places in this one.}
\label{tab:versions}
\end{table}

\paragraph{What is new.}
\begin{itemize}
\item The second algorithm (\cref{thm:alg}, second row, and
Part~\ref{part:second}). In the first version the first algorithm
was the fastest one for every ratio. For the ratios
\(n^\varepsilon=2^{(\log n)^\beta}\) with a fixed \(0<\beta<1\) the
exponent of \(n\) was only known to lie between
\((1/\varepsilon)^{1/2-\delta}\) and \(O(1/\varepsilon)\), and for
a constant \(\varepsilon\) there was no lower bound on the degree.
The square root was reached there only
for trees with capacities only at sinks (Theorem~1.8 of the first
version, \cref{thm:sinks-intro} here). The second algorithm brings the upper
bound down to \(O(1/\sqrt\varepsilon)\) from the ratio
\((\log n)^C\) on, which settles the exponent in the ranges of
\cref{tab:ratio}. It also gives the approximation for makespan in
time \(n^{O(1/\sqrt\varepsilon)}\) of \cref{thm:makespan}.
\item The bounds for a constant \(\varepsilon\):
\cref{thm:fixed}, \cref{cor:fixed} and \cref{thm:dst}(ii), with the
fixed-power Weak \(k\)-SUM hypothesis.
\item The lower bounds for larger ratios hold for every
nondecreasing ratio \(n^\varepsilon\) in their range; the first
version had them for the ratios \(2^{(\log n)^\beta}\) with a fixed
\(\beta\) and for polylogarithmic ratios.
\item The running times distinguish the \(n\) players from the
\(m\) resources. In the first version \(n\) was the size of the
instance.
\item The comparison with the papers of \cref{sec:concurrent}. The
first version compared with~\cite{IAE26} only.
\end{itemize}
The title has changed because the paper is no longer about constant
factors alone. The proofs of the first version were written again
and are arranged differently, with what the algorithms and the
reductions share collected in \cref{sec:trees}.

\subsection{Organization}\label{sec:organization}

\Cref{sec:trees} is about trees in a layered graph, and the four
parts build on it. The first three can be read in any order,
except that \cref{sec:allocation} takes the estimate of the
sources, the groups and the last rounding step from
\cref{sec:sources}, and \cref{sec:submodular-second} the value test
of \cref{sec:valuetest}. In Part~\ref{part:lower} the reductions
from Clique, from 3-SAT and from \(k\) lists can be read separately
after \cref{sec:query}, except that
\cref{sec:larger,sec:inner,sec:lists} use the encoding and the
tests of \cref{sec:atsinks}. Appendix~\ref{app:notation} is an
index of notation. Logarithms are binary, \(n\ge2\), and running
times are stated without the polynomial factor in the bit length of
the values.

\clearpage
\section{Trees with a degree requirement}\label{sec:trees}

A player who receives no large resource must be given many small
ones. Each of them may be the large resource of another player,
who then needs small resources in turn. The choices made in this
way form a tree in which every vertex has many children, and whose
vertices must be distinct because a resource is given only once.
In the problem of this section the tree is a subgraph of a given
graph, and finding it is the whole problem. All our arguments
start here. The first algorithm (Part~\ref{part:alg}) extends the
search of \cref{sec:greedy} to allocations, the second
(Part~\ref{part:second}) starts from the relaxation of
\cref{sec:sinksonly}, and the lower bounds of
Part~\ref{part:lower} are proved for these trees and then
transferred.

\Cref{sec:paths} fixes the setting and gives the count on which
everything rests. \Cref{sec:greedy} presents the greedy search
of~\cite{Li26}. \Cref{sec:sinksonly} introduces a relaxation in
which only the sinks must be distinct. \Cref{sec:translate}
translates statements about trees into statements about
allocations, schedules, and Steiner trees.

\subsection{Layered graphs, paths, and ends}\label{sec:paths}

Let \(G=(V,E)\) be a directed graph on \(n\) vertices whose vertex
set is divided into layers \(V_0=\{s\},V_1,\ldots,V_H\) with
\(H\ge1\), such that every edge goes from one layer to the next.
The vertex \(s\) is the \emph{source}. We assume that every vertex
outside \(V_H\) has an outgoing edge, so the \emph{sinks} are
exactly the vertices of \(V_H\).

An \emph{arborescence} rooted at \(s\) is a subgraph of \(G\) in
which every vertex is reached from \(s\) by exactly one path. It
has \emph{degree} \(d\) if each of its vertices outside \(V_H\)
has at least \(d\) children. All leaves of such an arborescence are
sinks.

\begin{definition}[Single-source layered MMDA]\label{def:mmda}
Given a layered graph \(G\) as above, find an arborescence rooted
at \(s\) of the largest possible degree. We write \(\OPT(G)\) for
this degree.
\end{definition}

A single path from \(s\) to \(V_H\) is an arborescence of degree
one, so \(\OPT(G)\ge1\). \emph{Max--min degree arborescence} (MMDA)
was introduced by Bateni, Charikar, and Guruswami~\cite{BCG09} for
arbitrary directed graphs and several sources. The layered case
with one source is all we need: our algorithms are for the more
general allocation problem, and our lower bounds hold already
here.

\paragraph{Paths.}
In this section a \emph{path} is a directed path of \(G\) that
starts at \(s\); the path \((s)\) without edges is included. For a
path \(p\) we write \(\pend(p)\) for its last vertex and \(|p|\)
for its number of edges, so \(\pend(p)\in V_{|p|}\). The path is
\emph{terminal} if \(\pend(p)\) is a sink. We write \(p\preceq q\)
if \(p\) is a prefix of \(q\), and call \(p\) a \emph{proper}
prefix if moreover \(p\ne q\). Let \(\Ch(p)\) be the set of
extensions of \(p\) by one edge, and \(\Desc_j(p)\) the set of
extensions by \(j\) edges.

Following~\cite{BCG09,BR23} we describe a tree by the paths from
its root. A set \(\Tr\) of paths is \emph{collision-free} if it
contains \((s)\), contains every prefix of each of its paths, and
no two of its paths have the same end. The paths from \(s\) in an
arborescence form a collision-free set, and every collision-free
set arises in this way from exactly one arborescence. We use the
two words for the same object, and write
\(\Ch_\Tr(p)=\Ch(p)\cap\Tr\) and
\(\Desc^\Tr_j(p)=\Desc_j(p)\cap\Tr\).

Let \(\Tr\) have degree \(d\). At each nonterminal path of \(\Tr\)
we may delete all but \(d\) of its children, together with
everything below them. The result is an arborescence in which
every nonterminal path has exactly \(d\) children. We say that it
is \emph{trimmed} to degree \(d\). In a trimmed arborescence
\begin{equation}\label{eq:trimmed}
   \bigl|\Desc^\Tr_j(p)\bigr|=d^{\,j}
   \qquad\text{for all }p\in\Tr\text{ and }0\le j\le H-|p|.
\end{equation}

\begin{observation}[Ends]\label{obs:ends}
In a collision-free set, at most \(|U|\) paths end in a given set
\(U\) of vertices.
\end{observation}

This holds because different paths of the set have different ends.
It is the only property of arborescences that we use, in the
following two forms.

\begin{corollary}[Height]\label{cor:height}
If \(G\) has an arborescence of degree \(d\ge2\), then
\(d^H\le|V_H|\le n\). In particular \(H\le\log n/\log d\).
\end{corollary}
\begin{proof}
After trimming, \eqref{eq:trimmed} with \(p=(s)\) and \(j=H\) gives
\(d^H\) terminal paths. Their ends are distinct sinks.
\end{proof}

So a tree of degree more than \(n^\varepsilon\) can exist only if
\(H<1/\varepsilon\). The quantity \(1/\varepsilon\) in the running
times of the introduction is this bound on the number of steps
from the source to a sink.

\begin{lemma}[Below a prefix]\label{lem:below}
Let \(\Tr\) be an arborescence trimmed to degree \(d\), let
\(p\in\Tr\), and let \(0\le j\le H-|p|\). For all prices
\(w_v\ge0\) on the vertices,
\[
   \sum_{q\in\Desc^\Tr_j(p)}w_{\pend(q)}
   \;\le\;\sum_{v\in V_{|p|+j}}w_v .
\]
In particular, at most \(|U|\) of the \(d^{\,j}\) paths of
\(\Desc^\Tr_j(p)\) end in a set \(U\) of vertices.
\end{lemma}
\begin{proof}
The paths of \(\Desc^\Tr_j(p)\) end at distinct vertices of
\(V_{|p|+j}\), by \cref{obs:ends}.
\end{proof}

Think of extending \(p\) inside \(\Tr\) by \(j\) steps, choosing a
child uniformly at random each time. By \eqref{eq:trimmed} every
path of \(\Desc^\Tr_j(p)\) is equally likely. The lemma says that
the expected price of its end is at most \(d^{-j}\) times the total
price of the layer. The bound holds below every prefix \(p\), that
is, again after any choices that have already been made. A search
that proceeds from the root needs it in this conditional form.

In the lower bounds the degree is written as \(d=K/\alpha\). If
\(U\) has at most \(\mu K^j\) vertices, then by \cref{lem:below}
\begin{equation}\label{eq:fraction}
   \text{at most a fraction }\mu\,\alpha^{\,j}
   \text{ of the paths of }\Desc^\Tr_j(p)\text{ end in }U .
\end{equation}

\subsection{The greedy search}\label{sec:greedy}

Suppose that \(G\) has an arborescence of degree \(4d\), which we
do not know. We look for one of degree \(d\). The search
of~\cite[Section~3.1]{Li26} builds it from the root. At a path
\(p\) it tries the children of \(p\) one after the other, builds a
subtree of degree \(d\) below each of them by recursion, and keeps
the first \(d\) subtrees that it obtains. The vertices of a subtree
that has been kept are \emph{blocked} for all later calls.
\Cref{alg:greedy} states this for a fixed integer \(d\ge1\).

\begin{algorithm}[t]
\caption{\(\alg{Greedy}(p,U)\), for a path \(p\) and a set \(U\) of
blocked vertices}\label{alg:greedy}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item If \(\pend(p)\in U\), fail. Otherwise, if \(p\) is terminal,
      return \(\{p\}\).
\item Let \(D=\{p\}\). For each \(q\in\Ch(p)\), in a fixed order,
      call \(\alg{Greedy}(q,U\cup\pend(D))\), where \(\pend(D)\) is
      the set of ends of the paths of \(D\). If the call succeeds,
      add the paths it returns to \(D\). Return \(D\) as soon as
      \(d\) calls have succeeded.
\item If no child is left, discard \(D\) and fail.
\end{enumerate}
\end{algorithm}

\begin{proposition}[Greedy search~\cite{Li26}]\label{prop:greedy}
Let \(d\ge1\) be an integer. If \(G\) has an arborescence of degree
\(4d\) rooted at \(s\), then \(\alg{Greedy}((s),\varnothing)\)
returns an arborescence of degree \(d\). No path is the subject of
more than one call, so the running time is \(n^{O(H)}\).
\end{proposition}

Why should the search succeed, when every subtree that is kept
blocks vertices for the trials that follow? At distance \(j\) below
a path \(p\) the unknown arborescence has \((4d)^j\) paths, and
they end at distinct vertices. A kept subtree of degree \(d\) has
only \(d^{\,j-1}\) vertices there (\cref{fig:greedy}). So fewer
than \(d\) kept subtrees block fewer than \(d^{\,j}\) of these
\((4d)^j\) paths. This is not yet a proof. A trial below \(p\) may
fail far down, where subtrees kept by other calls are in its way
as well. So we follow a failed search down the unknown
arborescence, as far as it went, and weigh what we meet. The
weights are those of \cref{lem:stop} below. The lemma is used
again for the lower bounds (\cref{sec:stop}) and for trees with
capacities only at sinks (\cref{sec:skip-search}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.8cm,y=.8cm,font=\small]
  \fill[hair!38] (0,0) -- (-4.6,-3.4) -- (4.6,-3.4) -- cycle;
  \draw[slate,line width=.4pt] (0,0) -- (-4.6,-3.4) (0,0) -- (4.6,-3.4);
  \fill[navy!75] (-0.75,-0.9) -- (-2.05,-3.4) -- (-1.35,-3.4) -- cycle;
  \fill[navy!75] (0.15,-0.9) -- (0.05,-3.4) -- (0.75,-3.4) -- cycle;
  \foreach \x in {-1.05,-0.75,-0.45,-0.15,0.15,0.45,0.75,1.05}
    {\draw[slate,line width=.3pt] (0,0) -- (\x,-0.9);}
  \foreach \x in {-1.05,-0.45,-0.15,0.45,0.75,1.05}
    {\fill[white,draw=slate,line width=.4pt] (\x,-0.9) circle (1.6pt);}
  \foreach \x in {-0.75,0.15}
    {\fill[navy] (\x,-0.9) circle (1.7pt);}
  \fill[navy] (0,0) circle (1.9pt);
  \node[above] at (0,0.05) {\(\pend(p)\)};
  \draw[densely dashed,slate,line width=.5pt] (-3.25,-2.4) -- (3.25,-2.4);
  \draw[slate,line width=.3pt] (1.3,-0.9) -- (4.75,-0.9);
  \draw[slate,line width=.3pt] (3.35,-2.4) -- (4.75,-2.4);
  \node[anchor=west] at (4.85,-0.9)
     {the \(4d\) children of \(p\) in \(\Tr\)};
  \node[anchor=west] at (4.85,-2.15)
     {distance \(j\): \((4d)^j\) paths of \(\Tr\),};
  \node[anchor=west] at (4.85,-2.7)
     {\(d^{\,j-1}\) vertices of each kept subtree};
\end{tikzpicture}
\caption{The count behind the greedy search. The light triangle is
the unknown arborescence \(\Tr\) of degree \(4d\) below a path
\(p\); the dark triangles are subtrees of degree \(d\) that the
search has kept. Fewer than \(d\) kept subtrees leave a child of
\(p\) in \(\Tr\) below which little is blocked.}\label{fig:greedy}
\end{figure}

\begin{lemma}[Stopping a tree]\label{lem:stop}
Consider a finite rooted tree whose root is not a leaf, in which
every node of depth \(i-1\) that is not a leaf has exactly
\(b_i\ge1\) children. Give a node of depth \(j\) the weight
\(\prod_{i\le j}(2/b_i)\). Then the leaves weigh one more than all
other nodes together. In particular, if every leaf is assigned to
one of its proper ancestors, some node is assigned leaves that
weigh more than the node itself.
\end{lemma}
\begin{proof}
Let \(I\) be the weight of the nodes that are not leaves, and
\(Y\) that of the leaves. The children of a node that is not a
leaf weigh twice as much as the node, and every node except the
root is such a child. The root weighs one. So \(I+Y-1=2I\), that
is, \(Y=I+1\). If no node were assigned leaves of more than its
own weight, the leaves would weigh at most \(I\).
\end{proof}

If all \(b_i\) are equal to \(b\), a node at distance \(\ell\)
below a node \(p\) weighs \((2/b)^{\ell}\) times as much as \(p\).

\begin{proof}[Proof of \cref{prop:greedy}]
Fix an arborescence \(\Tr\) of degree \(4d\) and trim it to this
degree. Suppose that the call at \((s)\) fails.

\proofparagraph{The stopped tree.}
A call can fail in step~1, because the end of its path is blocked,
or in step~3, after it has tried every child of its path. The call
at \((s)\) fails in step~3. Define a subtree \(\mathcal S\) of
\(\Tr\) as follows. It contains \((s)\). Whenever it contains a
path \(p\) whose call failed in step~3, it also contains the \(4d\)
children of \(p\) in \(\Tr\). Each of them was tried by the call at
\(p\). If the call at such a child \(q\) failed in step~3, we go
on from \(q\) in the same way. Otherwise \(q\) is a leaf of
\(\mathcal S\). It is a \emph{blocked} leaf if its call failed in
step~1, and a \emph{successful} leaf if its call succeeded; a
terminal path is of one of these two kinds. So every path of
\(\mathcal S\) that is not a leaf has exactly \(4d\) children in
\(\mathcal S\), and its call failed after keeping fewer than \(d\)
subtrees.

\proofparagraph{Every leaf is assigned to a call.}
Assign a successful leaf to its parent, whose call kept the
subtree that the call at the leaf returned. Let \(q\) be a blocked
leaf. A call that fails discards what it has kept. So when the call
at \(q\) was made, the blocked vertices were the ends of the sets
\(D\) of the calls then in progress, and these are the calls at
the proper prefixes of \(q\). The prefixes themselves end in
earlier layers than \(q\). Hence \(\pend(q)\) is a vertex of a
subtree that the call at some proper prefix \(p\) of \(q\) had
kept, and still held when it failed. Assign \(q\) to \(p\).

\proofparagraph{The count.}
Let \(p\) be a path of \(\mathcal S\) that is not a leaf. When its
call failed it held \(i<d\) subtrees, each below a child of \(p\).
In a kept subtree every nonterminal path has exactly \(d\)
children, so these subtrees have \(i\,d^{\,j-1}\) vertices at
distance \(j\) below \(p\). Every leaf assigned to \(p\) ends at
one of these vertices: a successful leaf at the root of a subtree,
a blocked leaf inside one. Different paths of \(\Tr\) have
different ends by \cref{obs:ends}, and because \(G\) is layered, a
leaf that ends at distance \(j\) below \(p\) is at distance \(j\)
from \(p\). In the weights of \cref{lem:stop} with \(b_i=4d\) such
a leaf weighs \((2d)^{-j}\) times as much as \(p\). So the leaves
assigned to \(p\) weigh at most
\[
   i\sum_{j\ge1}\frac{d^{\,j-1}}{(2d)^j}\;=\;\frac id\;<\;1
\]
times as much as \(p\). This holds for every \(p\) and contradicts
\cref{lem:stop}. So the call at \((s)\) succeeds.

\proofparagraph{The output.}
A call with blocked set \(U_0\) returns only paths that end
outside \(U_0\): every call made in its course has a blocked set
that contains \(U_0\), and step~1 tests the end. Within one call,
the subtree of a child is built while the ends of all subtrees
kept before it are blocked. So no two returned paths have the same
end, and every nonterminal one has exactly \(d\) children. The
set returned at the root is an arborescence of degree \(d\).

\proofparagraph{Running time.}
A call at a path \(q\ne(s)\) is made only by the call at the path
obtained from \(q\) by deleting its last edge, and that call tries
each child once. By induction on the length, every path is the
subject of at most one call. There are at most \(n^H\) paths, and
a call takes polynomial time apart from the calls it makes.
\end{proof}

The factor \(4\) is what this accounting gives, up to a small term.
Let the comparison have \(K\) children everywhere, and let a step
divide the weight by \(cd\) for some \(c>1\). If the paths of
\(\mathcal S\) that are not leaves weigh \(I\), the leaves weigh
\(1+(K/(cd)-1)\,I\). A call fails with at most \(d-1\) kept
subtrees, so the leaves that are assigned weigh at most
\((d-1)\,I/(d\,(c-1))\). The argument works as soon as
\(K/(cd)-1\ge(d-1)/(d\,(c-1))\), that is, for
\[
     K\;\ge\;cd+\frac{c\,(d-1)}{c-1} .
\]
For \(c=2\) this is \(K\ge4d-2\). No other \(c\) allows a smaller
integer when \(d\ge2\): the right side is at least
\((\sqrt d+\sqrt{d-1})^2>4d-3\). So \cref{prop:greedy} holds with
\(4d-2\) in the place of \(4d\). We keep the factor \(4\) in what
follows, and use the small term only in the next corollary.

\begin{corollary}\label{cor:greedy}
For every \(1/\log n\le\varepsilon\le1\) there is a deterministic
algorithm for single-source layered MMDA that runs in time
\(n^{O(1/\varepsilon)}\) and returns an arborescence of degree at
least \(\OPT(G)/\max\{5,n^\varepsilon\}\). In particular a
\(5\)-approximation is found in time \(n^{O(\log n)}\).
\end{corollary}
\begin{proof}
If \(H>1/\varepsilon\), then \(\OPT(G)<n^\varepsilon\) by
\cref{cor:height}, and we return a single path. Otherwise we run
\cref{alg:greedy} for every \(1\le d\le n\) and return the result
of the largest successful \(d\), or a single path if there is
none. By \cref{prop:greedy} with \(4d-2\) in the place of \(4d\),
the search succeeds for \(d=\lfloor(\OPT(G)+2)/4\rfloor\) when this
is positive, and \(\OPT(G)\le4d+1\le5d\) for this \(d\). If it is
zero, then \(\OPT(G)=1\), and a single path will do. The running time
is \(n^{O(H)}\). For the last statement take
\(\varepsilon=1/\log n\), where \(n^\varepsilon=2\).
\end{proof}

The search tries all candidates at each of the \(H\) steps of a
path. \Cref{thm:lower} shows that, under fixed-power Weak ETH, no
algorithm with a constant ratio avoids this by more than
lower-order factors in the exponent.

\paragraph{Degrees that depend on the layer.}
The proof did not use that the same number of children is asked
for in every layer.

\begin{corollary}\label{cor:greedy-layers}
Let \(d_1,\ldots,d_H\ge1\) be integers, and let \cref{alg:greedy}
return at a path of length \(i-1\) as soon as \(d_i\) calls have
succeeded. If \(G\) has an arborescence in which every vertex of
\(V_{i-1}\) has at least \(4d_i\) children, for \(1\le i\le H\),
then \(\alg{Greedy}((s),\varnothing)\) returns an arborescence in
which every vertex of \(V_{i-1}\) has exactly \(d_i\) children. The
running time is \(n^{O(H)}\).
\end{corollary}
\begin{proof}
Trim the given arborescence so that a vertex of \(V_{i-1}\) has
exactly \(4d_i\) children, and use \cref{lem:stop} with
\(b_i=4d_i\). A step into layer \(i\) then divides the weight by
\(2d_i\). The call at a path \(p\) of length \(i-1\) fails with
fewer than \(d_i\) kept subtrees, and such a subtree has
\(d_{i+1}\cdots d_{i+j-1}\) vertices at distance \(j\) below \(p\).
So the leaves assigned to \(p\) weigh less than
\[
   d_i\sum_{j=1}^{H-i+1}\frac{d_{i+1}\cdots d_{i+j-1}}
        {(2d_i)(2d_{i+1})\cdots(2d_{i+j-1})}
   \;=\;\sum_{j=1}^{H-i+1}2^{-j}\;<\;1
\]
times as much as \(p\). The rest of the proof is unchanged.
\end{proof}

\paragraph{What the proof uses, and what comes next.}
The algorithm never looks at \(\Tr\). The proof uses two facts
about it: a nonterminal path has \(4d\) children, and at most one
path of \(\Tr\) below a given path ends at a given vertex.
In~\cite[Proposition~3.1]{Li26} the comparison is a feasible
solution \(x\) of the path LP of degree \(K\ge4d\) in place of a
tree, and the two facts are two constraints of this LP: the degree
constraint \(\sum_{q\in\Ch(p)}x_q=Kx_p\), and \emph{conditional
packing},
\[
   \sum_{z\succ p,\ \pend(z)=v}x_z\;\le\;x_p
   \qquad\text{for every path }p\text{ and vertex }v ,
\]
where \(z\succ p\) means that \(p\) is a proper prefix of \(z\).
The proof there weighs a path at distance \(j\) below \(p\) by
\((2d)^{-j}\) as well, in a potential
\(\Psi_p(U)=x_p^{-1}\sum_{j}(2d)^{-j}\sum_{z}x_z\) with the inner
sum over the paths \(z\in\Desc_j(p)\) that end in \(U\), and shows
by induction that a call succeeds as long as the potential of its
blocked set is below one. For a single tree the same weights can
be added up over the whole failed search at once, and this is what
\cref{lem:stop} does.

In this form the count returns three times. In
Part~\ref{part:alg} the comparison is an unknown optimal
allocation, and the children available at a path are no longer
given by a graph: they depend on the choices made before. The
search is still that of \cref{alg:greedy}, and its analysis
follows the failed calls and weighs them in the same way
(\cref{sec:unit-analysis}). In \cref{sec:stop} the tree that is
stopped is a tree of large degree which a lower bound assumes to
exist, and a branch stops at its first error. In \cref{sec:sinks}
the search itself is used once more, as
\cref{cor:greedy-layers}, in a graph from which most layers have
been removed. In Part~\ref{part:second}, finally, the comparison
is a distribution over continuations that satisfies conditional
packing below every prefix, and a search may fail and report where
it was short.

\subsection{Capacities only at sinks}\label{sec:sinksonly}

In an arborescence every vertex is used once. We now drop this
requirement for all vertices except the sinks.

\begin{definition}[Capacities only at sinks]\label{def:sinksonly}
A \emph{solution of degree \(d\) with capacities only at sinks} is
a rooted tree together with a map from its nodes to \(V\) that
sends the root to \(s\) and every edge of the tree to an edge of
\(G\), such that every node mapped outside \(V_H\) has at least
\(d\) children, and different nodes mapped into \(V_H\) are mapped
to different sinks.
\end{definition}

We say \emph{node} for the tree and \emph{vertex} for \(G\). An
arborescence of degree \(d\) is such a solution, with the identity
as the map. In general a vertex outside \(V_H\) may be the image of
many nodes: the tree may arrive at it several times and continue
differently each time. A node \(x\) at depth \(i\) is mapped into
\(V_i\), and we write \(\remh(x)=H-i\) for the number of layers
below its image. The path from the root to \(x\) is mapped to a
path of \(G\), which is terminal if \(x\) is a leaf. As before we
may trim a solution to degree \(d\). It then has \(d^{\,i}\) nodes
at depth \(i\), and its \(d^H\) leaves are mapped to distinct
sinks.

This relaxation shows the two exponents of the introduction on one
and the same graph. A reduction that asks for the answers only at
the sinks counts nothing but sinks, so it also excludes solutions
of the relaxed kind (\cref{lem:charging}). And for the relaxed
problem an algorithm may choose descendants several layers ahead
before it decides how to reach them, which is faster
(Section~\ref{sec:sinks}, using \cref{lem:regroup}). The second
algorithm of this paper does the same for allocations, where
nothing is relaxed, and pays for it in the ratio.

\begin{lemma}[Charging terminal paths]\label{lem:charging}
Let \(K>0\). Assign every terminal path of \(G\) to one of its
proper prefixes. Suppose that for every \(0\le i<H\) and every
path \(p\) of length \(i\), the terminal paths assigned to \(p\)
end in at most \(a_iK^{H-i}\) distinct sinks. If \(G\) has a
solution of degree \(d\) with capacities only at sinks, then
\[
    \sum_{i=0}^{H-1}a_i\Bigl(\frac Kd\Bigr)^{H-i}\;\ge\;1 .
\]
\end{lemma}
\begin{proof}
Trim the solution to degree \(d\). Each of its \(d^H\) leaves
defines a terminal path of \(G\), which is assigned to a prefix of
some length \(i<H\). Charge the leaf to its ancestor at depth
\(i\). The leaves charged to a node at depth \(i\) have distinct
sinks, and their terminal paths are all assigned to the same
prefix, namely the image of the path from the root to that node.
So the node is charged at most \(a_iK^{H-i}\) leaves. There are
\(d^{\,i}\) nodes at depth \(i\), hence
\(d^H\le\sum_{i<H}d^{\,i}a_iK^{H-i}\).
\end{proof}

The count is per node of the tree, and several nodes may have the
same image. This is why the lemma holds for the relaxation. In the
reductions of Part~\ref{part:lower}, \(K\) is the degree of an
arborescence that exists in the yes case, and \(a_i=2^{-A}\) for
all \(i\). With \(d=K/\alpha\) and \(\alpha\ge2\) the sum is less
than \(2^{1-A}\alpha^H\). So
\begin{equation}\label{eq:gap-degree}
   \text{there is no solution of degree }K/\alpha
   \quad\text{whenever}\quad 2\alpha^H\le2^A ,
\end{equation}
with or without capacities at the intermediate vertices. A deficit
of sinks by a factor \(2^A\) below every prefix thus excludes a
loss of about \(2^{A/H}\) in the degree: the loss is taken at each
of the \(H\) layers.

The next lemma goes in the other direction. It produces a solution
from a tree that reaches many sinks with few nodes.

\begin{lemma}[Regrouping]\label{lem:regroup}
Let \(d\ge1\) be an integer. Let a rooted tree be mapped to \(G\)
as in \cref{def:sinksonly}, with its \(t\) leaves mapped to
distinct sinks but with no requirement on the number of children.
If
\[
    \sum_{x}d^{\,\remh(x)}<t ,
\]
where the sum is over the nodes \(x\) that are not leaves, then a
solution of degree \(d\) with capacities only at sinks can be
computed in time polynomial in the size of the tree.
\end{lemma}
\begin{proof}
We process the nodes from the leaves to the root. Each node \(x\)
passes up a collection of trees in which every node that is not a
leaf has exactly \(d\) children, each of them rooted at a node
mapped to the image of \(x\) and with \(d^{\,\remh(x)}\) leaves,
which are leaves of the given tree. A leaf passes up itself. A
node \(x\) that is not a leaf collects the trees passed up by its
children, groups them into sets of \(d\), and for every full set
makes a new root, mapped to the image of \(x\), with the \(d\)
trees of the set below it. It discards the trees that remain,
which are fewer than \(d\) and together have fewer than
\(d\cdot d^{\,\remh(x)-1}=d^{\,\remh(x)}\) leaves.

Fewer than \(t\) leaves are discarded in all. A leaf that is never
discarded belongs to a tree passed up by the root. So the root
passes up at least one tree. Its root is mapped to \(s\), its
edges to edges of \(G\), and its leaves to distinct sinks, so it
is the solution.
\end{proof}

Call \(d^{\,\remh(x)}\) the \emph{cost} of a node \(x\) that is not
a leaf. The lemma asks for a tree that costs less than the number
of sinks it reaches. A solution of degree \(4d\), trimmed, is such
a tree: it has \((4d)^{H-\rho}\) nodes \(x\) with
\(\remh(x)=\rho\), so with \(t=(4d)^H\) leaves it costs
\(t\sum_{\rho=1}^{H}4^{-\rho}<t/3\). Up to the factor \(4\), the
relaxed problem therefore asks for a tree of low cost per sink.
This is its link to directed Steiner tree, which
Appendix~\ref{app:steiner} makes precise in both directions.

\subsection{Allocations, schedules, and Steiner trees}%
\label{sec:translate}

Three constructions carry a statement about \(\OPT(G)\) to the
other problems of this paper. Fix an integer \(K\ge2\).

\paragraph{Allocations.}
The \emph{allocation instance} of \((G,K)\) has one player for
each vertex outside \(V_H\) and one resource for each vertex other
than \(s\). The player at \(u\) has value \(K\) for the resource
at \(u\), if \(u\ne s\), value one for the resource at \(v\)
whenever \(uv\) is an edge, and value zero for every other
resource; values are additive. This is how MMDA arises as a case
of Santa Claus~\cite{BCG09,BR23}. The instance has at most \(n\)
players and fewer than \(n\) resources. Its values lie in
\(\{0,1,K\}\), and the pairs of value \(K\) form a matching that
covers every player except the one at \(s\).

\begin{proposition}[The allocation of a layered graph]\label{prop:alloc}
Let \(\OPT'\) be the optimum of the allocation instance of
\((G,K)\). Then \(\min\{K,\OPT'\}=\min\{K,\OPT(G)\}\).
\end{proposition}
\begin{proof}
Both optima are integers, so it suffices to show for every integer
\(1\le d\le K\) that \(G\) has an arborescence of degree \(d\) if
and only if there is an allocation of value at least \(d\).

Given the arborescence, trim it to degree \(d\). Each of its
vertices outside \(V_H\) takes the resources at its \(d\) children,
and every other player keeps the resource at its own vertex, of
value \(K\ge d\). No resource is given twice, because a vertex of
the arborescence has one parent.

Given the allocation, the player at \(s\) has no resource of value
\(K\), so it holds the resources at \(d\) or more of its
out-neighbours. A player whose own resource has been taken in this
way must likewise hold the resources at \(d\) or more of its
out-neighbours. Proceeding layer by layer we reach a set of
vertices, each with one parent because bundles are disjoint, and
each outside \(V_H\) with at least \(d\) children.
\end{proof}

\paragraph{Schedules.}
In \emph{makespan minimization on unrelated machines}, each job
must be assigned to a machine, a job has a processing time that
depends on the machine, and the largest total processing time on
a machine is to be minimized. The \emph{schedule instance} of
\((G,K)\) has one machine for each vertex. The machine at \(s\)
has \(2K\) jobs of its own, every other vertex outside \(V_H\) has
\(K\), and the sinks have none. A job of \(u\) takes time one on
\(u\) and time \(K\) on each out-neighbour of \(u\), and it cannot
be processed elsewhere.

\begin{proposition}[The schedule of a layered graph]\label{prop:sched}
The optimal makespan of the schedule instance of \((G,K)\) is
\(2K-\min\{K,\OPT(G)\}\).
\end{proposition}
\begin{proof}
Let \(d=\min\{K,\OPT(G)\}\) and trim an arborescence to degree
\(d\). Each of its vertices outside \(V_H\) sends one job to each
of its \(d\) children. The load of \(s\) is then \(2K-d\). Another
vertex of the arborescence outside \(V_H\) receives one job of
size \(K\) and keeps \(K-d\) of its own. A sink receives at most
one job. Every other machine keeps its \(K\) jobs. So the makespan
is \(2K-d\).

Conversely, consider a schedule of makespan \(L\). If \(L\ge2K\)
there is nothing to show, so let \(L<2K\). Then \(L\ge K\), since
otherwise no job could leave its machine and \(s\) would have load
\(2K\). No machine receives two jobs of size
\(K\). The machine at \(s\) keeps at most \(L\) of its jobs and
sends at least \(2K-L\) to distinct out-neighbours. A machine
outside \(V_H\) that receives such a job keeps at most \(L-K\) of
its own, and sends at least \(2K-L\) to distinct out-neighbours.
Keeping \(2K-L\) of these edges at every vertex reached gives an
arborescence of degree \(2K-L\). Hence \(2K-L\le\OPT(G)\), and
\(2K-L\le K\) because \(L\ge K\).
\end{proof}

So if \(\OPT(G)\ge K\) the optimal makespan is \(K\), and if
\(\OPT(G)<K/\alpha\) it exceeds \((2-1/\alpha)K\). Every machine
sees only the processing times \(1\) and \(K\). For these
instances the proposition is a direct form of the equivalence of
Bamas et al.~\cite{BLMRS24} between a factor \(\alpha\) for Santa
Claus with two values and a factor \(2-1/\alpha\) for makespan
with two processing times.

\paragraph{Steiner trees.}
In the \emph{directed Steiner tree} problem we are given a
directed graph with nonnegative edge costs, a root, and a set of
terminals. We look for a subgraph of least cost in which the root
reaches every terminal. For \((G,K)\) the root is \(s\), and an
edge that enters \(V_i\) costs \(K^{H-i}\). This is the number of
sinks below a vertex of \(V_i\) in a tree with \(K\) children
everywhere, so such a tree pays the same at every layer.

\begin{lemma}[The cost of a Steiner tree]\label{lem:steiner}
Let every edge that enters \(V_i\) cost \(K^{H-i}\), for
\(1\le i\le H\).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item An arborescence in which every vertex outside \(V_H\) has
      exactly \(K\) children reaches \(K^H\) sinks and costs
      \(HK^H\).
\item Suppose that the terminal paths of \(G\) are assigned to
      proper prefixes of positive length in such a way that the
      terminal paths assigned to a prefix of length \(i\) end in
      at most \(2^{-A}K^{H-i}\) distinct sinks. Then every
      subgraph in which \(s\) reaches \(t\) sinks costs at least
      \(2^At\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The arborescence has \(K^i\) edges that enter \(V_i\), and
they cost \(K^H\) together.

(b) First prune the subgraph to an arborescence: keep one entering
edge for each vertex that \(s\) reaches, and then delete
everything that leads to none of the \(t\) sinks. The cost does
not increase. Now each of the \(t\) sinks is the end of exactly
one path of the arborescence. This terminal path is assigned to a
prefix of some length \(i\ge1\), and we charge the sink to the
last edge of that prefix. An edge \(e\) of the arborescence that
enters \(V_i\) is the last edge of exactly one of its paths. The
sinks charged to \(e\) are distinct, and their terminal paths are
all assigned to this one path. So there are at most
\(2^{-A}K^{H-i}\) of them, which is \(2^{-A}\) times the cost of
\(e\). Summing over the edges gives \(t\le2^{-A}\) times the cost.
\end{proof}

The order of the two steps in~(b) matters. The hypothesis bounds
the sinks assigned to a prefix, and many paths of \(G\) end with
the same edge. After the pruning every remaining edge belongs to
one prefix.

When \(G\) has \(K^H\) sinks and all of them are terminals, the
optimum is at most \(HK^H\) in case~(a) and at least \(2^AK^H\)
under the hypothesis of~(b). Compare this gap of \(2^A/H\) with
\eqref{eq:gap-degree}, which has the same hypothesis and excludes
a loss of only about \(2^{A/H}\). A deficit of sinks is paid at
every layer by a tree with a degree requirement, and once by a
Steiner tree. This is the source of the two exponents in
\cref{thm:lower,thm:dst}, as Section~\ref{sec:larger} explains.

The costs \(K^{H-i}\) are large, but none exceeds the number of
terminals, so we can afford to replace an edge by a path. The next
proposition does this and also bounds the degrees, at the price of
a factor two in the gap.

\begin{proposition}[Unit costs and small degrees]\label{prop:ports}
Consider an instance of directed Steiner tree on a layered graph
in which all terminals are sinks and all edges that enter the
same layer have the same positive integer cost. In time polynomial
in the size of the graph and the largest cost one can compute a
layered instance with unit costs, in which every vertex has at
most three incident edges, and an integer \(c\) such that the new
optimum \(\OPT'\) and the old optimum \(\OPT\) satisfy
\(c\,\OPT\le\OPT'\le2c\,\OPT\).
\end{proposition}
\begin{proof}
First replace every edge by a path whose length is the cost of the
edge. The graph stays layered and the optimum does not change. So
assume unit costs, and let \(\beta\ge1\) be the least integer such
that no vertex has more than \(2^\beta\) entering or more than
\(2^\beta\) leaving edges.

Replace each vertex by two complete binary trees of depth
\(\beta\): an \emph{in-tree}, with its edges directed towards its
root, and an \emph{out-tree}, with its edges directed away from
its root. Add an edge from the root of the in-tree to the root of
the out-tree. The source gets only an out-tree, and a sink only an
in-tree. Replace each old edge \(xy\) by a path of length
\(c=2\beta+1\) from a leaf of the out-tree of \(x\) to a leaf of
the in-tree of \(y\), using different leaves for different edges.
Finally delete the parts of the binary trees that no path uses.
The new graph is layered, and each of its vertices has at most
three incident edges.

A solution with \(e\) old edges gives a new solution of cost at
most \(2ce\): for each old edge we pay \(c\) for its path, at most
\(\beta\) in the binary tree at each of its two ends, and one for
the edge that joins the two roots at its head. Conversely, the
paths that reach the terminals in a new solution pass through a
set of complete paths of length \(c\) whose old edges form a
solution of the old instance, and these paths alone cost \(c\) for
each such edge.
\end{proof}

The connecting paths have length \(2\beta+1\) and not one, so that
they cost as much as the binary trees. With connecting edges of
length one the two bounds would differ by a factor of order
\(\log n\).

\Cref{tab:translate} collects what a construction of
Part~\ref{part:lower} gives for the four problems.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.38\linewidth}p{.2\linewidth}p{.3\linewidth}@{}}
\toprule
Problem & Yes case & No case\\
\midrule
MMDA, with all capacities or only at sinks
  & degree \(K\) & no degree \(K/\alpha\)\\
Santa Claus with values \(0\), \(1\), \(K\)
  & value at least \(K\) & value below \(K/\alpha\)\\
Makespan with times \(1\), \(K\), \(\infty\)
  & makespan \(K\) & makespan above \((2-1/\alpha)K\)\\
Directed Steiner tree, also with unit costs and three edges
per vertex
  & cost \(HK^H\) & cost at least \(2^AK^H\)\\
\bottomrule
\end{tabular}
\caption{Suppose that \(G\) has \(K^H\) sinks, and either an
arborescence of degree \(K\) through all of them (yes), or an
assignment of its terminal paths to proper prefixes of positive
length with at most \(2^{-A}K^{H-i}\) sinks for a prefix of
length \(i\) (no). The first three rows hold for every
\(\alpha\ge2\) with \(2\alpha^H\le2^A\), by
\eqref{eq:gap-degree} and \cref{prop:alloc,prop:sched}. The last
row is \cref{lem:steiner}. With unit costs and the number \(c\)
of \cref{prop:ports}, the cost is at most \(2cHK^H\) in the yes
case and at least \(c\,2^AK^H\) in the no
case.}\label{tab:translate}
\end{table}

\clearpage
\part{The first algorithm}\label{part:alg}

This part proves the first row of \cref{thm:alg}. The algorithm is
the greedy search of \cref{sec:greedy}, carried from trees to
allocations. Three things stand in the way, and we take them one
at a time.
\begin{itemize}
\item A player who loses a large resource may be able to move to
another one, and need not take small resources at all. Which
resources are free therefore changes with every choice
(\cref{sec:unit}).
\item Small resources have unequal values, so one resource may be
worth more than everything taken before it (Section~4).
\item Several players may have to live on small resources, and it
is not known which (Sections~5 and~6).
\end{itemize}
Section~7 extends the algorithm to submodular valuations and gives
the tradeoff between the ratio and the running time. The notation
of this part is listed in Appendix~\ref{sec:index-first}.

\section{One source, unit small values}\label{sec:unit}

In the allocation instance of a layered graph (\cref{sec:translate})
a player has one large resource, its own. In Santa Claus a player
may have several large resources, and a resource may be large for
several players. We meet this difficulty alone first, in the
following instances.

Let \(T\ge16\) be an integer, and suppose that every value
\(v_{ig}\) is \(0\), \(1\), or at least \(T\). A resource \(g\) is
\emph{large} for \(i\) if \(v_{ig}\ge T\), and a \emph{unit
resource} of \(i\) if \(v_{ig}=1\). Let \(\Lg(i)\) be the set of
large resources of \(i\). The instance has \emph{one source} if the
players can be matched to distinct resources that are large for
them with at most one player left out.

\begin{theorem}[One source, unit small values]\label{thm:unit}
Let \(d=\lfloor T/16\rfloor\). For instances with values in
\(\{0,1\}\cup[T,\infty)\) and one source there is a deterministic
algorithm that either gives every player a large resource or
\(d\) unit resources, or correctly reports that \(\OPT<T\). It runs
in time \(m^{O(1)}n^{O(1+\log n/\log(2d))}\).
\end{theorem}

The allocation instance of a layered graph is of this kind, with
the source as the player left out. There \cref{prop:greedy} gives
the factor \(4\). The further factor \(4\) pays for a step that
trees do not need (\cref{sec:unit-merge}).

For \(d=1\) the theorem asks for a matching of the players to
resources of positive value, which exists if \(\OPT\ge1\). So let
\(d\ge2\). Throughout this section
\[
     q=4d,\qquad D=16d,\qquad p=8d .
\]
A bundle of the comparison has \(D\) unit resources, the search
looks for \(q\), and \(p\) is the factor by which weights decrease
from one step of a chain of displacements to the next. These are
the numbers \(4d\), \(d\) and \(2d\) of \cref{sec:greedy}, with
\(q\) in place of \(d\).

\subsection{The player who starts the search}\label{sec:unit-setting}

\begin{definition}[Feasible sets]\label{def:unit-feasible}
A set \(S\) of players is \emph{feasible} if some allocation gives
every player outside \(S\) one large resource and every \(i\in S\)
a set \(A_i\) of \(D\) unit resources of \(i\).
\end{definition}

If \(\OPT\ge T\) there is a feasible set: in an optimal allocation
let every player who holds a large resource keep just that one;
every other player holds at least \(T\ge D\) unit resources.

Call a player \(s\) a \emph{candidate} if all other players can be
matched to large resources. When a maximum matching leaves one
player out, who that is may depend on the matching. Trying all
matchings is out of the question. We shall see that any one
matching for each candidate will do.

\begin{lemma}[Candidates]\label{lem:unit-candidate}
Suppose that the instance has one source and that not all players
can be matched to large resources. Then every feasible set
contains a candidate.
\end{lemma}
\begin{proof}
Let \(S\) be feasible. The allocation of \cref{def:unit-feasible}
matches the players outside \(S\) to large resources. Augment this
matching to a maximum one. An augmentation may change the resource
of a matched player, but it leaves the player matched. So the one
player who remains unmatched belongs to \(S\), and it is a
candidate.
\end{proof}

So it suffices to show the following. \emph{If \(s\) lies in a
feasible set, then the search for \(s\) succeeds, starting from any
matching \(M\) of the other players.} The search knows only \(M\).
The analysis fixes an allocation that witnesses the feasibility of
\(S\), and this allocation may give the players quite different
large resources.

\subsection{Requests and matching rank}\label{sec:unit-requests}

Fix a candidate \(s\) and a matching \(M\) of
\(A=\Pl\setminus\{s\}\) to large resources. A matched player can be
given any of its large resources. A resource that has entered a
bundle of unit resources is wanted itself. We express the two
obligations by two kinds of requests.
\begin{itemize}
\item The \emph{large request} \(\beta_i\) of a player \(i\in A\)
accepts every resource of \(\Lg(i)\). Let
\(B=\{\beta_i:i\in A\}\).
\item A \emph{small request} \(e\) asks for one resource
\(\operatorname{res}(e)\). The entries of a bundle of unit
resources are small requests.
\end{itemize}
A set of requests is \emph{independent} if its members can be
matched to distinct resources that they accept. Requests are
distinguished even when they ask for the same resource. The
independent sets form a transversal matroid, with rank function
\(\rk\). We write \(X+Y\) for a union and \(X-f+e\) for an
exchange. The set \(B\) is independent. To give a resource to a
bundle we insert a small request. If all requests that are present
can still be met, nothing else changes, though some players may
have to move to another resource. If not, the insertion is possible
only if a large request \(\beta_u\) gives way, and then we must
find a bundle for \(u\). It is not possible at all if the resource
is held by a small request.

We use two facts about circuits. If \(J\) is independent and
\(J+e\) is not, then \(J+e\) contains exactly one minimal dependent
set, its \emph{circuit}; it consists of \(e\) and of the
\(f\in J\) for which \(J-f+e\) is independent. And removing a
member of a circuit from a set that contains the circuit does not
change the rank of the set.

\paragraph{Counting requests that do not fit.}
In the analysis we shall know of many requests that each of them
could not be inserted, at its own moment and into its own
independent set. The circuit of a request tells what was in its
way. The next lemma adds up this information. It asks for no
relation between the sets into which the requests did not fit.

\begin{lemma}[Counting requests]\label{lem:count}
Let \(D_0\) and \(C\) be disjoint sets of requests such that
\(D_0+C\) is independent, and let \(Z\) be a set of requests.
Suppose that every \(e\in C\) lies in a circuit whose other members
belong to \(D_0+Z\). Then \(|C|\le|Z|\).
\end{lemma}
\begin{proof}
By the second fact about circuits, adding a request of \(C\) to a
set that contains \(D_0+Z\) does not raise the rank. Hence
\[
   |D_0|+|C|=\rk(D_0+C)\;\le\;\rk(D_0+Z+C)=\rk(D_0+Z)
   \;\le\;|D_0|+|Z| .
   \qedhere
\]
\end{proof}

A small example shows what the lemma is for. Let \(g_1,g_2\) be the
only large resources of a player \(u\), let \(u\) hold \(g_1\), and
let \(g_2\) be free. Two requests \(e_1,e_2\) of a comparison ask
for \(g_1\) and \(g_2\). At first either of them fits, and both
fit if \(u\) gets a bundle. Now the search takes \(g_1\) by a small
request \(x\), and \(u\) moves to \(g_2\). Then neither fits:
\(e_1\) lies in the circuit \(\{e_1,x\}\), and \(e_2\) in the
circuit \(\{e_2,x,\beta_u\}\). The request \(x\) is in the way of
both, but it can account for one of them only. For the other one
\(u\) has to be counted, and it does not matter for which: the
lemma, with \(D_0=\emptyset\) and \(Z=\{x,\beta_u\}\), counts the
two requests together
(\cref{fig:count}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    rq/.style={draw=navy,rounded corners=2pt,fill=hair!35,
               minimum width=9mm,minimum height=6mm,inner sep=2pt},
    cq/.style={rq,draw=rust,fill=rust!8},
    rs/.style={draw=navy,fill=white,minimum size=6mm,inner sep=1pt},
    ok/.style={navy,line width=.6pt},
    lab/.style={font=\footnotesize,inner sep=2pt}]
  \node[lab] at (1.5,2.2) {before};
  \node[rq] (b1) at (0,1.2) {\(\beta_u\)};
  \node[cq] (e1) at (1.5,1.2) {\(e_1\)};
  \node[cq] (e2) at (3,1.2) {\(e_2\)};
  \node[rs] (g1) at (.75,0) {\(g_1\)};
  \node[rs] (g2) at (2.25,0) {\(g_2\)};
  \draw[ok] (b1)--(g1);
  \draw[ok,densely dashed] (b1)--(g2);
  \draw[rust,densely dotted,line width=.7pt] (e1)--(g1);
  \draw[rust,densely dotted,line width=.7pt] (e2)--(g2);
  \node[lab] at (8.5,2.2) {after the search has taken \(g_1\)};
  \node[rq] (x) at (6.2,1.2) {\(x\)};
  \node[rq] (b2) at (7.7,1.2) {\(\beta_u\)};
  \node[cq] (f1) at (9.3,1.2) {\(e_1\)};
  \node[cq] (f2) at (10.8,1.2) {\(e_2\)};
  \node[rs] (h1) at (7.2,0) {\(g_1\)};
  \node[rs] (h2) at (9.7,0) {\(g_2\)};
  \draw[ok] (x)--(h1);
  \draw[ok] (b2)--(h2);
  \draw[ok,densely dashed] (b2)--(h1);
  \draw[rust,densely dotted,line width=.7pt] (f1)--(h1);
  \draw[rust,densely dotted,line width=.7pt] (f2)--(h2);
\end{tikzpicture}
\caption{The example. Solid lines are the matching of the requests
that are present, dashed lines other resources that \(\beta_u\)
accepts, dotted lines the two requests of the comparison. On the
right the circuits are \(\{e_1,x\}\) and \(\{e_2,x,\beta_u\}\). So
\(x\) and \(\beta_u\) together stand in the way of \(e_1\) and
\(e_2\), and \cref{lem:count} counts two against two.}\label{fig:count}
\end{figure}

\subsection{A copy for every depth, and the search}\label{sec:unit-search}

The search for a bundle of a player tries the unit resources of
the player one by one. Let \(g\) be one of them. If \(g\) can be
freed while all matched players stay matched, we take it. If not,
it can be taken only if some player \(u\) gives up its large
request. We try every such \(u\), find a bundle for \(u\) by
recursion, and only then make the exchange, as in
\cref{alg:greedy}.

In a layered graph the call for a child uses vertices further
down. Here the call for \(u\) might take a resource that lies on
the very alternating path by which we mean to free \(g\). We
therefore give every depth of the recursion its own copy of the
resources and of \(M\). The call for \(u\) works in the next copy,
and the exchange is still available when it returns. The different
uses of a resource in different copies are reconciled afterwards.

\paragraph{Layers.}
There are layers \(1,\ldots,J_0\), where
\(J_0=\lfloor\log_pn\rfloor+1\), so that \(p^{J_0}>n\). Each layer
has a copy of the resources and an independent set \(E_j\) of
requests; initially \(E_j=B\). The sets \(E_j\) together are the
\emph{state} of the search. A bundle \emph{at depth} \(j\) makes
its requests \emph{in layer} \(j+1\). If one of them takes the
place of \(\beta_u\), the bundle that \(u\) gets instead is at
depth \(j+1\), and its own requests are in layer \(j+2\). Layer
\(J_0\) is \emph{far}: there no large request gives way.

\begin{algorithm}[t]
\caption{\(\alg{Bundle}(i,j)\), for a player \(i\) and a depth
\(0\le j<J_0\)}\label{alg:bundle}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Start with an empty bundle for \(i\).
\item For a unit resource \(g\) of \(i\) let \(e\) be the request
for \(g\) in layer \(j+1\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item For every \(g\): if \(E_{j+1}+e\) is independent, add
        \(e\) to \(E_{j+1}\) and go to step~3.
  \item If \(j+1<J_0\): for every \(g\) and every
        \(\beta_u\in E_{j+1}\) such that \(E_{j+1}-\beta_u+e\) is
        independent, call \(\alg{Bundle}(u,j+1)\). If the call
        succeeds, keep its changes, replace \(\beta_u\) by \(e\),
        and go to step~3.
  \end{enumerate}
  If no insertion was made, go to step~4.
\item Add \(e\) to the bundle. If the bundle has \(q\) entries,
      return it. Otherwise repeat step~2.
\item Undo all changes made during this call, those of its
      successful subcalls included, and fail.
\end{enumerate}
\end{algorithm}

\Cref{alg:bundle} is called as \(\alg{Bundle}(s,0)\) with
\(E_j=B\) for every \(j\). In part~(b) the requests \(\beta_u\)
that are tried are the large requests in the circuit of \(e\).
Three properties are immediate. A resource cannot enter a bundle
twice, since two small requests for it are dependent. A call at
depth \(j\) changes the sets of layers above \(j\) only, and its
subcalls those of layers above \(j+1\), so the exchange in layer
\(j+1\) is still possible when a subcall returns. And a failed
subcall leaves no trace. So in the last execution of step~2 of a
call that fails, its \emph{last scan}, all trials are made against
the same state, and no request of \(i\) fits.

\paragraph{What a successful search leaves.}
Once \(u\) has a bundle, \(\beta_u\) is left out of its layer, and
which request caused this no longer matters.

\begin{definition}[Layered allocation]\label{def:unit-layered}
A \emph{layered allocation} consists of a \emph{root bundle} of
\(s\) at depth zero and, for each layer \(j\), a set
\(Y_j\subseteq B\) of \emph{omitted} large requests together with a
\emph{replacement bundle} of \(u\) at depth \(j\) for every
\(\beta_u\in Y_j\). Let \(Z_j\) be the set of the small requests in
layer \(j\) of all its bundles. The layered allocation is
\emph{feasible} if \((B\setminus Y_j)+Z_j\) is independent for
every \(j\).
\end{definition}

When \(\alg{Bundle}(s,0)\) succeeds, the bundles it has kept form a
feasible layered allocation in which every bundle has \(q\)
entries, with \(E_j=(B\setminus Y_j)+Z_j\).

\subsection{Why the search succeeds}\label{sec:unit-analysis}

\paragraph{Weights.}
Layer \(j\) has the weight \(\pi_j=p^{-j}\). A call or a bundle at
depth \(j\), and a request in layer \(j\), have the weight
\(\pi_j\). So a request weighs \(1/p\) of its bundle, and a
replacement bundle weighs as much as the request that made it
necessary. For a call of weight \(w\), a comparison bundle of
\(D=2p\) requests weighs \(2w\), and the \(q\) requests that the
search wants weigh \(w/2\).

\begin{lemma}[Insertions]\label{lem:unit-insert}
Consider a call of weight \(w\). The small requests that were
inserted during the call and are present when it returns, or just
before it undoes its changes, weigh at most \(w\).
\end{lemma}
\begin{proof}
The call has at most \(q\) entries of its own, of weight \(w/p\)
each, which is \(w/2\) together. A subcall whose changes are kept
belongs to one of these entries and has the weight of that entry.
By induction on \(J_0-j\) its insertions weigh no more than the
entry. So the subcalls add at most another \(w/2\).
\end{proof}

\paragraph{The comparison.}
Let \(s\) lie in a feasible set \(S\), and fix an allocation as in
\cref{def:unit-feasible}. For \(i\in S\) the requests for the \(D\)
resources of \(A_i\) are the \emph{comparison requests} of \(i\);
a call \(\alg{Bundle}(i,j)\) has them in layer \(j+1\). The search
does not know them. But they are among the requests that it tries,
and in the last scan of a call that fails none of them fits.

In \cref{sec:greedy} a failed call led on to failed calls at the
children of its vertex in the unknown arborescence. Here a
comparison request has no player attached: who has to give way for
it depends on the matching of the moment, as the example showed.
So we follow the failed calls where they lead, and in each layer
we count the requests that did not fit against what was in their
way.

\begin{lemma}[The search succeeds]\label{lem:unit-success}
If \(s\) lies in a feasible set, \(\alg{Bundle}(s,0)\) succeeds
when \(E_j=B\) for all \(j\). It runs in time
\(m^{O(1)}n^{O(J_0)}\).
\end{lemma}
\begin{proof}
Suppose that the call fails.

\proofparagraph{Marking.}
Mark the call. Treat the depths \(j=0,1,\ldots\) in turn. Let
\(\alg{Bundle}(i,j)\) be marked, with \(i\in S\), and let \(e\) be
a comparison request of \(i\). In the last scan \(e\) did not fit,
so it has a circuit in \(E_{j+1}+e\), with \(E_{j+1}\) as it was in
that scan. If \(j+1<J_0\), every large request \(\beta_u\) of this
circuit led to a call \(\alg{Bundle}(u,j+1)\), and that call
failed. For every player \(u\in S\) that occurs in this way, for
any marked call of depth \(j\) and any of its comparison requests,
mark \emph{one} of these failed calls \(\alg{Bundle}(u,j+1)\), no
matter which. So all marked calls have failed, they are calls for
players of \(S\), and at most one call is marked for a player at a
depth.

\proofparagraph{One layer.}
Fix a layer \(t\). Let \(C\) be the set of the comparison requests
of the marked calls of depth \(t-1\). They are requests in layer
\(t\), and they ask for distinct resources, because the sets
\(A_i\) are disjoint and a player has at most one marked call at
this depth. Let \(D_0=\{\beta_u:u\in A\setminus S\}\). The
allocation itself matches \(D_0+C\), so this set is independent.
Let \(X\) be the union of the sets of small requests that were
present in layer \(t\) at the last scans of the marked calls of
depth \(t-1\). Let \(U\) consist of the \(\beta_u\) for which a
call of \(u\) at depth \(t\) is marked; if \(t=J_0\), let
\(U=B\setminus D_0\). The circuit of a request \(e\in C\) consists,
besides \(e\), of small requests that were present at its scan,
which lie in \(X\), and of large requests, which lie in \(D_0\) or
in \(U\). By \cref{lem:count} with \(Z=X+U\),
\begin{equation}\label{eq:unit-layer}
       |C|\;\le\;|X|+|U| .
\end{equation}
The scans of different marked calls may have seen quite different
sets in layer \(t\). Only their union is used.

\proofparagraph{The sum.}
Multiply \eqref{eq:unit-layer} by \(\pi_t\) and add over the
layers. Let \(F\) be the weight of all marked calls. The sets
\(C\) weigh \(2F\), because a marked call of weight \(w\) has
\(D\) comparison requests of weight \(w/p\). The sets \(U\) of the
layers before the last weigh \(F-1\): they stand for the marked
calls other than the first. In layer \(J_0\) the set \(U\) has
fewer than \(n\) requests and weighs less than \(n\,p^{-J_0}<1\).

For the sets \(X\), recall that a marked call other than the first
was started in the last scan of a marked call, from the state of
that scan, and that the first call started with no small requests.
Going back from the last scan of a marked call to its start, and
from there to the scan in which it was started, we see that every
request of a set \(X\) was inserted during some marked call and
was present at the last scan of that call. By
\cref{lem:unit-insert} these requests weigh at most \(F\), each of
them counted once. Altogether
\[
       2F\;<\;F+(F-1)+1 ,
\]
which is absurd.

\proofparagraph{The running time.}
The work of a call apart from its subcalls is polynomial in \(m\).
Consider a scan that reaches part~(b), and fix a matching of
\(E_{j+1}\) to the resources. A unit resource of \(i\) that is free
in this matching would have been taken in part~(a). One that is
held by a small request leads to no trial, because the circuit of
its request consists of the two requests for it. So only the fewer
than \(n\) resources held by large requests lead to subcalls, for
fewer than \(n\) players each. A scan that reaches part~(b) ends
the call or removes a large request from \(E_{j+1}\), so there are
at most \(n\) of them. A call thus has fewer than \(n^3\) subcalls,
and the depth is at most \(J_0\).
\end{proof}

This is the count of \cref{sec:greedy} once more. The comparison
requests of the marked calls weigh \(2F\). The marked calls below
the first account for \(F-1\) of this. What is left, \(F+1\), would
have to be requests that the search has taken, and these weigh at
most \(F\). The numbers leave no room, as for trees.

Requests that fit without an exchange are taken before any
recursive call is made. This is why the number of subcalls is
bounded in terms of \(n\), and the number of resources enters only
polynomially.

\subsection{Merging the copies}\label{sec:unit-merge}

After a successful search a resource may be requested in several
layers, and whole bundles may coincide. We now bring all requests
into one copy of the resources. Every bundle will keep \(d\) of its
\(q=4d\) entries, and of the replacement bundles only those are
used that turn out to be needed.

The idea is to try to give everyone except \(s\) a large resource
after all. A replacement bundle is brought into use only when a
large request must give way to a small one. Earlier requests have
priority, and the entries of a replacement bundle are later than
the request that made it necessary, so they cannot stand in its
way.

\paragraph{The procedure.}
The \emph{time} of a small request is its layer. The time of a
bundle is its depth; so the entries of a bundle are one unit of
time later than the bundle, and a replacement bundle for
\(\beta_u\in Y_t\) has time \(t\). A bundle is \emph{unused},
\emph{active}, or \emph{failed}. At the beginning the root bundle
is active and all others are unused. The entries of a bundle are
kept in a fixed order. Entries can be \emph{deleted}, for good. The
\emph{current segment} of an active bundle consists of its first
\(d\) entries that are not deleted. A bundle with fewer than \(d\)
such entries has failed.

\begin{algorithm}[t]
\caption{\(\alg{Merge}\), one round}\label{alg:merge}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Let \(J\) consist of the large requests that have no active
replacement bundle. Go through the requests in the current
segments of the active bundles by increasing time. Add a request
to \(J\) if \(J\) stays independent.
\item If all requests were added, stop.
\item Otherwise let \(e\) be the first request that was not added,
\(t\) its time, and \(C\) the circuit of \(J+e\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item If a large request of \(C\) has an unused replacement
        bundle of some time \(t'\ge t\), make one such bundle
        active.
  \item Otherwise delete \(e\). If the root bundle fails by this,
        stop and report failure.
  \end{enumerate}
\end{enumerate}
\end{algorithm}

\Cref{alg:merge} is repeated until it stops. Every round but the
last makes a bundle active or deletes an entry, so there are
polynomially many rounds. A rejection may recur: a replacement
bundle that loses too many entries fails, its large request comes
back, and the old conflict returns. This is why the counting below
is needed. It does not involve the number \(d\), nor that a bundle
has a fixed number of entries; we shall use it again with other
rules for the current segment.

\begin{lemma}[Two counts]\label{lem:two-counts}
Stop \cref{alg:merge} after any round. Call a small request
\emph{used} if it has been in a current segment. For a time \(t\)
let \(n_t\) be the number of used requests of time \(t\), let
\(r_t\) of them be deleted, and let \(v_t=n_t-r_t\). Let \(l_t\) be
the number of active and \(f_t\) the number of failed replacement
bundles of time \(t\). Then for every \(t\)
\[
   \sum_{s\le t}l_s\;\le\;\sum_{s\le t}v_s
   \qquad\text{and}\qquad
   r_t\;\le\;f_t+\sum_{s<t}v_s .
\]
\end{lemma}
\begin{proof}
We follow a set of requests through the rounds. Adding a request
to a set does not lower its rank. A request leaves our sets only
in step~3, as a member of the circuit \(C\), and if all of \(C\)
is in the set just before, the rank does not change. Note that
\(C\) consists of \(e\), of used small requests of time at most
\(t\) that are not deleted, and of large requests without an
active replacement bundle.

For the first count let \(V_s\) be the set of used requests of
time \(s\) that are not deleted, and consider the large requests
without an active replacement bundle of time at most \(t\),
together with \(\bigcup_{s\le t}V_s\). At the beginning this set
contains \(B\). A request leaves it when a small request of time
at most \(t\) is deleted, or when a replacement bundle of time
\(t'\le t\) becomes active. The latter answers a rejection of time
at most \(t'\). In both cases \(C\) lies in the set. So its rank
remains at least \(|B|\). A large request never has two active
replacement bundles, because step~3(a) acts on a request of \(J\).
So the size of the set is
\(|B|-\sum_{s\le t}l_s+\sum_{s\le t}v_s\).

For the second count let \(U_t\) be the set of the
\(\beta_u\in Y_t\) whose replacement bundle of time \(t\) has not
failed, so that \(|Y_t\setminus U_t|=f_t\). Consider
\((B\setminus U_t)\), the requests of \(Z_t\) that are not
deleted, and \(\bigcup_{s<t}V_s\). At the beginning this set
contains \((B\setminus Y_t)+Z_t\), which is independent because
the layered allocation is feasible. A request leaves the set only
when a small request of time at most \(t\) is deleted. Then no
large request of \(C\) lies in \(U_t\): if its replacement bundle
of time \(t\) were active the request would not be in \(J\), and
if it were unused, step~3(a) would have applied, since \(t\) is
not earlier than the rejection. So \(C\) lies in the set, and the
rank remains at least \(|B|-|Y_t|+|Z_t|\). The size is
\(|B|-|U_t|+|Z_t|-r_t+\sum_{s<t}v_s\).
\end{proof}

The second count is the reason why step~3(a) also accepts
replacement bundles of later times.

\begin{lemma}[Merging]\label{lem:unit-merge}
Let \(d\ge2\), and apply \cref{alg:merge} to a feasible layered
allocation in which every bundle has \(4d\) entries. The procedure
does not report failure. When it stops, the large requests without
an active replacement bundle and the requests in the current
segments of the active bundles are independent in one copy of the
resources.
\end{lemma}
\begin{proof}
The second statement is the condition of step~2. Suppose that the
root bundle fails, and stop at that moment. Give a request or a
bundle of time \(t\) the weight \(a^{-t}\) with \(a=2d\), and let
\(\bar l,\bar v,\bar r,\bar f\) be the sums of
\(l_t,v_t,r_t,f_t\) with these weights. The root bundle has weight
one.

Weights decrease with time, so the first count of
\cref{lem:two-counts} gives \(\bar l\le\bar v\). In the second
count a request counted in \(v_s\) is charged at every later time,
with total weight \(1/(a-1)\) of its own. So
\[
     \bar r\;\le\;\bar f+\frac{\bar v}{a-1}.
\]
A bundle that is active or has failed has at most \(d\) used
entries that are not deleted, each of weight \(1/a\) of the
bundle. Hence
\(\bar v\le\frac da(1+\bar f+\bar l)\le\frac12(1+\bar f+\bar v)\),
that is, \(\bar v\le1+\bar f\). A bundle that has failed has more
than \(3d\) deleted entries, so
\(\bar r\ge\frac{3d}{a}(\bar f+1)=\frac32(\bar f+1)\). Together,
since \(a-1\ge3\),
\[
   \tfrac32(\bar f+1)\;\le\;\bar f+\tfrac13(1+\bar f) ,
\]
which is false.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:unit}}{the theorem}}%
\label{sec:unit-proof}

If all players can be matched to large resources, return such a
matching. If \(d=1\), return a matching of the players to
resources of positive value, or report \(\OPT<T\) if there is
none. Otherwise, for each candidate \(s\) take a matching \(M\) of
the other players, put the search into its initial state, and
call \(\alg{Bundle}(s,0)\). If the call succeeds, apply
\cref{alg:merge}. By \cref{lem:unit-merge} it ends with an
independent set. In a matching of this set, \(s\) gets the \(d\)
unit resources of the current segment of its root bundle, every
player with an active replacement bundle gets the \(d\) unit
resources of its current segment, and every other player a large
resource. If the calls for all candidates fail, report
\(\OPT<T\). This is correct: if \(\OPT\ge T\) there is a feasible
set, it contains a candidate by \cref{lem:unit-candidate}, and the
call for this candidate succeeds by \cref{lem:unit-success}.

There are at most \(n\) candidates, the search takes time
\(m^{O(1)}n^{O(J_0)}\) with \(J_0\le1+\log n/\log(8d)\), and the
merging is polynomial. \qed

\paragraph{What the general case adds.}
The proof of this section has the shape of the proof for trees.
The comparison requests stand for the unknown arborescence, and
\cref{lem:count} for the fact that a vertex blocks one path. Its
numbers are those of \cref{sec:greedy}, and they leave no room.
The next section allows unequal values. Its constants are chosen
with room to spare, and this room is what Sections~5 and~6 use
when several players are without a large resource.

\section{Unequal values}\label{sec:values}

With unit values the search could afford to lose one request of
the comparison for each request it inserted. With unequal values a
single lost request may be worth more than everything taken so
far. A request now has two measures. Its \emph{value} counts
towards the bundle that is being built. Its \emph{weight} measures
what is lost with it in the comparison. Within one bundle the two
are proportional, but between bundles the proportion depends on
how the player was reached. The layers get a second index to keep
requests of equal weight together.

Everything else is as in \cref{sec:unit}, and we only say what
changes. We still assume that all players but one can be matched
to large resources.

Fix a trial value \(T>0\) for the optimum. A resource \(g\) is
\emph{large} for \(i\) if \(v_{ig}>T/2^{16}\) and \emph{small} if
\(0<v_{ig}\le T/2^{16}\); pairs of value zero are ignored. As
before, \(\Lg(i)\) is the set of large resources of \(i\), and the
instance has \emph{one source} at target \(T\) if the players can
be matched to large resources with at most one left out.

\begin{proposition}[One source]\label{prop:one-source}
Let \(T>0\), and suppose that the instance has one source at
target \(T\). There is a deterministic algorithm that either gives
every player a bundle of value more than \(T/2^{16}\) or correctly
reports that \(\OPT<T\). It runs in time \(m^{O(1)}n^{O(\log n)}\).
\end{proposition}

A set \(S\) of players is now called \emph{feasible} if some
allocation gives every player outside \(S\) one large resource and
every \(i\in S\) a set \(A_i\) of small resources of total value
at least \(T\). If \(\OPT\ge T\) there is a feasible set, and
\cref{lem:unit-candidate} holds with the same proof. So again it
suffices to show that the search for a candidate \(s\) in a
feasible set succeeds from any matching \(M\) of the other
players. Requests, independence and \cref{lem:count} are as in
\cref{sec:unit-requests}.

\subsection{The values of a bundle}\label{sec:assigned}

We measure values in units of \(T/2^{13}\). Let
\[
     \sigma=2^{13}\qquad\text{and}\qquad
     F_i(A)=\frac\sigma T\sum_{g\in A}v_{ig}.
\]
In these units the target is \(\sigma=8192\), the promise is
\(1/8\), and a small resource is worth at most \(1/8\). A
\emph{small bundle} of a player \(i\) is a list of entries. An
entry \(e\) consists of a small resource
\(\operatorname{res}(e)\) of \(i\) and an \emph{assigned value}
\(2^{-k(e)}\) with an integer \(k(e)\ge4\). The value of the list
is the sum of its assigned values. Lists will be shortened, also
by removing entries from the middle, and for every sublist \(J\)
we require
\begin{equation}\label{eq:sublist}
    \sum_{e\in J}2^{-k(e)}\;\le\;
    F_i\bigl(\{\operatorname{res}(e):e\in J\}\bigr).
\end{equation}
For the additive values of this section a bundle has distinct
resources, and the assigned value of \(g\) for \(i\) is half its
value, rounded down to a power of two:
\begin{equation}\label{eq:additive}
     2^{-k}\;\le\;\tfrac12F_i(\{g\})\;<\;2^{1-k}.
\end{equation}
So an entry is worth at most \(1/16\), and a list keeps more than
a quarter of the value of its resources. Powers of two are used so
that the product of the assigned values along a chain of
displacements is recorded by a sum of exponents.

\paragraph{The three properties used.}
The search and its analysis use the assigned values only through
the following properties. For additive values they hold by
\eqref{eq:additive}. Section~7 will change the test, and nothing
else, for submodular valuations.
\begin{enumerate}[label=\textup{(V\arabic*)},leftmargin=2.6em]
\item\label{V1} Every bundle that the search builds satisfies
\eqref{eq:sublist}.
\item\label{V2} For every set of small resources of \(i\), of
value \(x\), there is a list of distinct resources of the set with
assigned values of total at least \(x/4\). This list and its
sublists are \emph{comparison lists} of \(i\).
\item\label{V3} A \emph{value test} decides whether a resource may
be added to the current bundle with a proposed value. If the
current bundle has value \(x\), the entries of any one comparison
list that the test refuses have total value at most \(x\). For
additive values the test accepts the value \eqref{eq:additive} of
every small resource.
\end{enumerate}

A comparison set \(A_i\) of value \(T\) thus gives a comparison
list of value at least \(\sigma/4=2048\). The search will stop at
the value \(264\). These two numbers take the places of \(D\) and
\(q\) in \cref{sec:unit}.

\subsection{Scale and depth}\label{sec:layers}

For unit values the depth of a request determined its weight. Now
each step along a chain of displacements multiplies the weight by
a factor proportional to the assigned value of the resource
taken. So the weight is determined by the length of the chain and
the product of its assigned values, and since these are powers of
two, by the length and the sum of the exponents.

A \emph{layer} \(c=(\ell,j)\) has a \emph{scale} \(\ell\) and a
\emph{depth} \(j\). Each layer has a copy of the resources and of
\(M\). A bundle \emph{at} layer \((\ell,j)\) makes its request of
value \(2^{-k}\) \emph{in} layer
\begin{equation}\label{eq:placement}
        (\ell+k,\;j+1).
\end{equation}
If the request takes the place of \(\beta_u\), the replacement
bundle of \(u\) is at the layer of the request, and its own
requests are at depth \(j+2\). For a discount \(a>1\) per unit of
depth let
\[
       w_a(\ell,j)=2^{-\ell}a^{-j}
\]
be the weight of the layer, of the bundles at it, and of the
requests in it. A request of value \(2^{-k}\) then weighs
\(2^{-k}/a\) of its bundle, and a replacement bundle weighs as
much as the request that made it necessary. Two requests in one
layer weigh the same for every \(a\). This is what an exchange
needs, and it leaves the discount free; the search and the merging
will use different ones.

\paragraph{Two cutoffs.}
A player may need about \(m\) resources of value about \(T/m\)
each. If \(m\) is much larger than any power of \(n\), a cutoff at
scale \(O(\log n)\) would lose such a bundle. On the other hand at
most \(n\) entries in a layer can displace a player. So the search
stops making recursive calls earlier than it stops taking
resources. Let
\[
   I=\max\{3,\lceil\log n\rceil\}\qquad\text{and}\qquad
   I^{+}=17I+\lceil\log m\rceil .
\]
All requests lie in layers of the grid \(\{0,\ldots,I^{+}\}^2\),
and a search starts at a layer of \(\{0,\ldots,I\}^2\); for one
source it starts at \((0,0)\). A layer is \emph{far} if its scale
exceeds \(17I\). In a far layer no large request gives way.

\paragraph{Layered allocations.}
\Cref{def:unit-layered} is used with layers \(c\) of the grid in
place of depths: root bundles at layers of
\(\{0,\ldots,I\}^2\), sets \(Y_c\subseteq B\) of omitted large
requests with a replacement bundle at \(c\) for every member, the
set \(Z_c\) of the small requests in layer \(c\), and feasibility
means that \((B\setminus Y_c)+Z_c\) is independent for every
\(c\). The layered allocation has \emph{value} \(x\) if every
bundle has value at least \(x\). Every bundle is kept in the order
of nonincreasing assigned values.

\subsection{The search}\label{sec:search}

Every layer \(c\) has an independent set \(E_c\) of requests,
initially \(B\). \Cref{alg:bundle-values} differs from
\cref{alg:bundle} in three places: a resource is tried with a
value, which fixes the layer of the request; recursive calls are
made only for requests outside the far layers; and the search
stops at a value, not at a number of entries.

\begin{algorithm}[H]
\caption{\(\alg{Bundle}(i,(\ell,j))\), with values}%
\label{alg:bundle-values}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Start with an empty list for \(i\).
\item Consider the pairs \((g,k)\) such that \(g\) is a small
resource of \(i\), the value test accepts \(2^{-k}\) for \(g\),
and \(c=(\ell+k,j+1)\) is a layer of the grid. Let \(e\) be the
request for \(g\) in layer \(c\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item For every pair: if \(E_c+e\) is independent, add \(e\) to
        \(E_c\) and go to step~3.
  \item For every pair with \(\ell+k\le17I\) and every
        \(\beta_u\in E_c\) such that \(E_c-\beta_u+e\) is
        independent, call \(\alg{Bundle}(u,c)\). If the call
        succeeds, keep its changes, replace \(\beta_u\) by \(e\),
        and go to step~3.
  \end{enumerate}
  If no insertion was made, go to step~4.
\item Append the entry to the list. If the list has value at
      least \(264\), return it. Otherwise repeat step~2.
\item Undo all changes made during this call, those of its
      successful subcalls included, and fail.
\end{enumerate}
\end{algorithm}

The remarks after \cref{alg:bundle} apply. For additive values the
value of a resource fixes the layer in which it is requested, so a
resource cannot enter a bundle twice, and \ref{V1} holds. A
successful call from the initial state leaves a feasible layered
allocation of value \(264\). One fact is new. Before an insertion
the list has value below \(264\), and an entry is worth at most
\(1/16\). So
\begin{equation}\label{eq:stop}
   \text{a bundle of the search has value less than }264+\tfrac1{16}.
\end{equation}

\subsection{Why the search succeeds}\label{sec:values-analysis}

\paragraph{Weights.}
The analysis of the search uses the discount \(p=1024\), that is,
the weights
\[
       \pi(\ell,j)=2^{-\ell}p^{-j}.
\]
For a call of weight \(w\), entries of total value \(x\) weigh
\(xw/p\). A comparison list of value \(2048=2p\) weighs \(2w\),
and by \eqref{eq:stop} a bundle of the search weighs less than
\(\tau w\), where
\[
     \tau=\frac{264+1/16}{1024}<\frac7{27}
     \qquad\text{and}\qquad
     \Delta=\frac\tau{1-\tau}\le\frac7{20}.
\]

\begin{lemma}[Insertions]\label{lem:insert}
Consider a call of weight \(w\). The small requests that were
inserted during the call and are present when it returns, or just
before it undoes its changes, weigh at most \(\Delta w\).
\end{lemma}
\begin{proof}
As for \cref{lem:unit-insert}. The entries of the call weigh at
most \(\tau w\). The subcalls whose changes are kept have the
weights of their entries, so they weigh at most \(\tau w\)
together, their entries at most \(\tau^2w\), and so on. The sum is
\((\tau+\tau^2+\cdots)w=\Delta w\).
\end{proof}

\paragraph{The comparison.}
Let \(S\) be a feasible set, and fix an allocation that shows it.
For each \(i\in S\) fix one comparison list \(\Lambda_i\) of
\(A_i\), of value at least \(2p\), by \ref{V2}. Its entries are the
\emph{comparison entries} of \(i\). A call for \(i\) at a layer
\((\ell,j)\) has the entry of value \(2^{-k}\) as a request in the
layer \((\ell+k,j+1)\). The same list is used for \(i\) wherever
\(i\) occurs, with the same values. So a comparison entry that
arrives in a layer can have come from one layer only.

The next lemma is the counterpart of \cref{lem:unit-success}. It is
stated for several calls that fail from the same state, which
Section~5 needs: one earlier insertion may be in the way of all of
them, and it must be charged once.

\begin{lemma}[Failed searches]\label{lem:failed}
Let \(S\) be feasible, let \(0\le j\le I\), and let \(\mathcal N\)
be a nonempty set of pairs \((i,\ell)\) with \(i\in S\) and
\(0\le\ell\le I\). Suppose that every call
\(\alg{Bundle}(i,(\ell,j))\) with \((i,\ell)\in\mathcal N\) fails
when it is started from one and the same state. Let \(W\) be the
weight of the small requests in this state, and
\(F_0=\sum_{(i,\ell)\in\mathcal N}\pi(\ell,j)\). Then
\[
        W\;\ge\;\tfrac43\,F_0 .
\]
\end{lemma}
\begin{proof}
\proofparagraph{Marking.}
We proceed as in the proof of \cref{lem:unit-success}. Mark the
calls of the statement, and treat the depths in turn. For a marked
call of a player \(i\) consider, at its last scan, the comparison
entries of \(i\) that the value test accepts and whose requests lie
in the grid. Such a request \(e\), in a layer \(c\), did not fit,
so it has a circuit in \(E_c+e\). If \(c\) is not far, every large
request \(\beta_u\) of the circuit led to a call
\(\alg{Bundle}(u,c)\), and that call failed. For every pair
\((u,c)\) with \(u\in S\) that occurs in this way at the present
depth, mark one of these failed calls. So at most one call is
marked for a player at a layer.

\proofparagraph{One layer.}
Fix a layer \(c=(\ell,t)\) with \(t>j\). Let \(C_c\) be the set of
the requests considered in \(c\), from all marked calls of depth
\(t-1\). An entry of value \(2^{-k}\) can have come only from the
call of its player at \((\ell-k,t-1)\), and at most one such call
is marked. So \(C_c\) consists of distinct entries of the lists
\(\Lambda_i\). These ask for distinct resources, and with
\(D_0=\{\beta_u:u\in A\setminus S\}\) the set \(D_0+C_c\) is
independent, because the allocation matches it. Let \(X_c\) be the
union of the sets of small requests that were present in \(c\) at
the last scans of the marked calls of depth \(t-1\). Let \(U_c\)
consist of the \(\beta_u\) for which a call at \(c\) is marked; if
\(c\) is far, let \(U_c=B\setminus D_0\). As in
\cref{sec:unit-analysis}, the circuit of every request of \(C_c\)
lies in \(D_0+X_c+U_c\) apart from the request itself, and
\cref{lem:count} gives
\begin{equation}\label{eq:layer-count}
       |C_c|\;\le\;|X_c|+|U_c| .
\end{equation}

\proofparagraph{The sum.}
Multiply \eqref{eq:layer-count} by \(\pi(c)\) and add over the
layers of depth above \(j\). Let \(F\) be the weight of all marked
calls.

The lists of the marked calls weigh at least \(2F\). Of this the
value test refuses at most \(\frac{264}{1024}F=\frac{33}{128}F\), by
\ref{V3}, because the bundle of a call has value below \(264\) at
its last scan. Let \(w_{\rm out}\) be the weight of the entries
that fall outside the grid. Then the sets \(C_c\) weigh at least
\(2F-\frac{33}{128}F-w_{\rm out}\).

A marked call that is not in the statement was started in the last
scan of a marked call, from the state of that scan. So, as in
\cref{sec:unit-analysis}, every request of a set \(X_c\) was
present in the state of the statement, or it was inserted during a
marked call and was present at the last scan of that call. By
\cref{lem:insert} the sets \(X_c\) weigh at most \(W+\Delta F\),
each request counted once.

The sets \(U_c\) of the layers that are not far stand for the
marked calls outside the statement, and weigh \(F-F_0\). Let
\(w_{\rm far}\) be the weight of the sets \(U_c\) of the far
layers. Altogether
\begin{equation}\label{eq:failed-count}
   2F\;\le\;\tfrac{33}{128}F+W+\Delta F+(F-F_0)
        +w_{\rm out}+w_{\rm far} .
\end{equation}

\proofparagraph{The two cutoffs.}
A far layer has a scale above \(17I\), and there \(|U_c|\le n\). A
request outside the grid has a scale above \(I^{+}\); indeed a
depth \(j+d>I^{+}\) forces a scale of at least \(4d>I^{+}\), as
\(j\le I\). By the argument for \(C_c\), the entries that arrive at
one depth and scale are distinct, so there are at most \(m\) of
them. Summing over the scales and over the depths \(j+d\) with
\(d\ge1\),
\[
   w_{\rm out}+w_{\rm far}\;\le\;
   \sum_{d\ge1}p^{-(j+d)}\bigl(m\,2^{-I^{+}}+n\,2^{-17I}\bigr)
   \;\le\;p^{-j}\,2^{-16I}\;\le\;\frac{F_0}{32} ,
\]
because every call of the statement weighs at least
\(p^{-j}2^{-I}\), and \(I\ge3\).

\proofparagraph{The end.}
Since \(\frac{33}{128}+\frac7{20}+\frac1{32}<\frac23\) and
\(F\ge F_0\), \eqref{eq:failed-count} gives
\(W\ge F_0+\frac13F\ge\frac43F_0\).
\end{proof}

The term \(m\,2^{-I^{+}}\) is the reason for the
\(\lceil\log m\rceil\) further scales. Only the term
\(n\,2^{-17I}\) counts requests that could have continued the
recursion.

Inequality \eqref{eq:failed-count} is the count of
\cref{sec:greedy} with the calls of the statement in place of the
root. The comparison lists of the marked calls ask for \(2F\). The
marked calls outside the statement account for \(F-F_0\). The
rest, \(F+F_0\), is more than the marked calls themselves can have
put in the way, so some of it must have been there before. For one
source the bound \(W\ge F_0\) would do, as in \cref{sec:unit}. The
surplus \(F_0/3\) is used in Section~5.

\begin{corollary}\label{cor:success}
If \(s\) lies in a feasible set, \(\alg{Bundle}(s,(0,0))\) succeeds
when \(E_c=B\) for every layer \(c\). A call of
\cref{alg:bundle-values} takes time \(m^{O(1)}n^{O(\log n)}\).
\end{corollary}
\begin{proof}
If the call failed, \cref{lem:failed} with
\(\mathcal N=\{(s,0)\}\), \(j=0\) and \(W=0\) would give
\(0\ge4/3\).

The running time is bounded as in \cref{lem:unit-success}. In a
scan that reaches part~(b), and for one layer of its subcalls,
only the resources held by large requests in a matching of \(E_c\)
lead to subcalls, which gives fewer than \(n^2\) trials. There are
at most \(17I+1\) such layers. A scan that reaches part~(b) ends
the call or removes a large request from one of them. So a call
has \(O(n^3I^2)\) subcalls. Each subcall is at a scale larger by at
least four, and none starts beyond scale \(17I\), so the depth of
the recursion is \(O(I)\).
\end{proof}

\subsection{Merging in two steps}\label{sec:merge}

After a successful search we have a feasible layered allocation of
value \(264\). Merging needs only the value \(8\). For one source
the difference is spare; Sections~5 and~6 spend it. As in
\cref{sec:unit-merge} all requests are brought into one copy of
the resources, now in two steps, because an earlier request can
cause a loss at every later time of its copy, and the weights of
those times must add up to a fraction of its own. No single order
of the whole grid gives such a geometric sum: the layers
\((4,I)\), \((6,I-1)\), \(\ldots\), \((2I+2,1)\) all have the same
weight \(w_4\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llllccc@{}}
\toprule
Step & Copies & Time & Weight of a layer
     & \(x_{\rm in}\) & \(x_{\rm out}\) & \((a,\theta)\)\\
\midrule
merging depths & one for each scale & depth
     & \(2^{-\ell}4^{-j}\) & \(8\) & \(2\) & \((4,4)\)\\
merging scales & one & scale
     & \(2^{-\ell}\) & \(2\) & \(3/8\) & \((2,1)\)\\
\bottomrule
\end{tabular}
\end{center}

In each step every bundle has a copy and a time, its entries have
later times, and a replacement bundle has the copy and the time of
the large request it replaces. In the table \(a\) is the factor by
which the weight drops per unit of time within a copy, and an
entry of value \(x\) weighs \(x/\theta\) of its bundle. In the
first step the layer \((\ell,j)\) is time \(j\) of copy \(\ell\).
In the second step there is one copy, and a bundle that was active
in copy \(\ell\) at the end of the first step has time \(\ell\);
its entries of value \(2^{-k}\) have time \(\ell+k\).

\paragraph{The procedure.}
\Cref{alg:merge} is applied with two changes. The current segment
of an active bundle is the shortest initial part of its list,
deleted entries left out, that has value at least \(x_{\rm out}\),
and a bundle fails when what remains of it is worth less. And
step~1 is carried out in every copy, with the large requests that
have no active replacement bundle in that copy; step~3 takes the
first request that was not added in some copy, and step~3(a) looks
for an unused replacement bundle in the same copy.

The lists are ordered by nonincreasing value, the entries are
powers of two of at most \(1/16\), and \(x_{\rm out}\) is a
multiple of \(1/16\). So the partial sums of a list cannot pass
\(x_{\rm out}\) without meeting it, and a current segment has
value exactly \(x_{\rm out}\).

\Cref{lem:two-counts} holds for the requests and the replacement
bundles of each copy. Its proof followed the requests of one copy
through the rounds, and it used neither the rule for the current
segment nor that the entries of a bundle lie in the same copy.

\begin{lemma}[Merging]\label{lem:merge}
From a feasible layered allocation of value \(8\) with one root
bundle one can compute in polynomial time a set \(Y\) of large
requests and small bundles of value \(3/8\), one for each
\(\beta_u\in Y\), a bundle of \(u\), and one that is a sublist of
the root bundle, such that the large requests outside \(Y\) and
the entries of these bundles are independent in one copy of the
resources.
\end{lemma}
\begin{proof}
It suffices to show that neither step reports failure. When the
first step stops, the bundles that are active, cut down to their
current segments, form a feasible layered allocation of value
\(2\) for the second step, with scales as layers. When the second
step stops, its active bundles and their current segments are as
claimed.

Suppose that the root bundle fails in one of the steps, and stop
at that moment. Weigh the counts of \cref{lem:two-counts} by the
weights of the table and add them over all copies and times; this
gives \(\bar l,\bar v,\bar r,\bar f\). Let \(\bar g>0\) be the
weight of the root bundle. As in the proof of
\cref{lem:unit-merge}, the two counts give
\[
    \bar l\le\bar v
    \qquad\text{and}\qquad
    \bar r\le\bar f+\frac{\bar v}{a-1}.
\]
A bundle that is active or has failed has used entries that are
not deleted of value at most \(x_{\rm out}\). So
\(\bar v\le\frac{x_{\rm out}}\theta(\bar g+\bar f+\bar l)\), and
with \(\bar l\le\bar v\) this gives
\(\bar v\le x_{\rm out}(\bar g+\bar f)/(\theta-x_{\rm out})\). A
bundle that has failed has lost more than
\(x_{\rm in}-x_{\rm out}\) of its value, so
\(\bar r\ge\frac{x_{\rm in}-x_{\rm out}}\theta(\bar f+\bar g)\).
Together
\begin{equation}\label{eq:merge-ineq}
   \frac{x_{\rm in}-x_{\rm out}}\theta\,(\bar f+\bar g)
   \;\le\;\bar f+\frac{x_{\rm out}}{(a-1)(\theta-x_{\rm out})}\,
          (\bar g+\bar f).
\end{equation}
In the first step this reads
\(\frac32(\bar f+\bar g)\le\bar f+\frac13(\bar g+\bar f)\), and in
the second
\(\frac{13}8(\bar f+\bar g)\le\bar f+\frac35(\bar g+\bar f)\). Both
are false.
\end{proof}

The first step would work with any input value above \(22/3\). In
the second step \(13/8\) exceeds \(8/5\) only barely, and \(3/8\)
is the largest multiple of \(1/16\) for which the output value
\(x\) satisfies \(x^2-3x+1\ge0\), which is what
\eqref{eq:merge-ineq} needs there.

\subsection{Proof of \texorpdfstring{\cref{prop:one-source}}{the proposition}}%
\label{sec:one-source-proof}

If all players can be matched to large resources, return such a
matching. Otherwise, for each candidate \(s\), take a matching
\(M\) of the other players, put the search into its initial
state, and call \(\alg{Bundle}(s,(0,0))\). If the call succeeds,
apply \cref{lem:merge}, and give \(s\) its bundle, every player
\(u\) with \(\beta_u\in Y\) its bundle, and every other player a
large resource. If all calls fail, report \(\OPT<T\).

A small bundle of the result has assigned value at least \(3/8\),
hence by \ref{V1} a value of at least \(3T/2^{16}\), and a large
resource is worth more than \(T/2^{16}\). If \(\OPT\ge T\) there
is a feasible set, it contains a candidate, and the call for it
succeeds by \cref{cor:success}. There are at most \(n\) candidates,
a call takes time \(m^{O(1)}n^{O(\log n)}\), and the merging is
polynomial. \qed

\paragraph{The chain of values.}
In units of \(T/2^{13}\) the numbers of this section are
\[
   8192\;\longrightarrow\;2048\;\longrightarrow\;264
   \;\longrightarrow\;8\;\longrightarrow\;2\;\longrightarrow\;
   \tfrac38 .
\]
A bundle of the comparison has value \(8192\). Its comparison list
has value \(2048=2p\) and weighs twice as much as the call for its
player. The search
stops at \(264\), which is about a quarter of \(p\). Merging starts
from \(8\), keeps \(2\) after the depths and \(3/8\) after the
scales, and the promise is \(1/8\). The step from \(264\) to \(8\)
is not used for one source. It is the room in which several
sources are served.

\section{Several sources}\label{sec:sources}

With one source there were at most \(n\) candidates, and each was
tried from a fresh matching of all other players. Now let a maximum
matching of the players to large resources leave several players
out. Then it is not known which players are to live on small
resources. An allocation of value \(T\) may give small resources to
more players than the matching leaves out, and the number of
possible sets is exponential. And even a known set could not be
served one player after another as in \cref{sec:values}: a bundle
that is kept for one player takes resources, and the next search
does not start from the state for which \cref{cor:success} was
proved.

Both difficulties are met by reading \cref{lem:failed} as an
inequality. Calls that fail together, for players of one feasible
set, need small requests of \(4/3\) of their weight to be present
already, and a successful call leaves at most \(\Delta\) times its
weight. So
the calls that have succeeded bound the calls that fail afterwards,
provided that the players of the failed calls can all be served in
one allocation (\cref{lem:failures}). A set of failures that is too
large for this bound is information: no feasible set contains all
these players. The algorithm keeps a number \(x_i\in[0,1]\) for
every player, an estimate of who is to receive small resources, and
uses each such piece of information to correct it.

\begin{proposition}[Fixed target]\label{prop:fixed}
Let \(T>0\). There is a deterministic algorithm that either gives
every player a bundle of value more than \(T/2^{16}\) or correctly
reports that \(\OPT<T\). It runs in time \(m^{O(1)}n^{O(\log n)}\).
\end{proposition}

Large and small resources, the units of value, feasible sets,
requests and layers are those of \cref{sec:values}. For a vector
\(x\) indexed by the players and a set \(U\) of players let
\(x(U)=\sum_{i\in U}x_i\), and let \(\ind_U\) be the indicator
vector of \(U\).

\subsection{What failed searches say}\label{sec:failures}

Sections~3 and~4 had a matching of all players but one and
searched for that player. From now on \(A\) is any set of players,
\(M\) is a matching of \(A\) to large resources, and
\(B=\{\beta_i:i\in A\}\). In the initial state \(E_c=B\) for every
layer. A
\emph{root call} is a call \(\alg{Bundle}(i,c)\) from outside the
recursion, for any player \(i\) and a layer
\(c\in\{0,\ldots,I\}^2\). If \(i\in A\), its large request stays
where it is, and the root bundle is wanted in addition.

Nothing in \cref{alg:bundle-values}, in
\cref{lem:count,lem:insert,lem:failed}, or
in the running time of \cref{cor:success} used that \(A\) consists
of all players but one, or which player a call is for. Root calls
may also be made one after another. If the changes of the
successful ones are kept, every set \(E_c\) consists of the large
requests that have not been replaced and of the small requests of
the bundles kept. So these bundles form a feasible
layered allocation of value \(264\), with a root bundle for every
successful root call.

\begin{lemma}[Failures in a feasible set]\label{lem:failures}
Let \(S\) be feasible, let \(0\le j\le I\), and let \(\mathcal N\)
be a set of pairs \((i,\ell)\) with \(i\in S\) and
\(0\le\ell\le I\). Suppose that the small requests of the present
state have total weight \(W\) in the weights \(p^{\,j}\pi\), and
that each of the calls \(\alg{Bundle}(i,(\ell,j))\) with
\((i,\ell)\in\mathcal N\) fails when it is started from this state.
Then
\[
   \frac43\sum_{(i,\ell)\in\mathcal N}2^{-\ell}\;\le\;W .
\]
\end{lemma}
\begin{proof}
This is \cref{lem:failed}, multiplied by \(p^{\,j}\): a call at
\((\ell,j)\) has the weight \(2^{-\ell}\) in the weights
\(p^{\,j}\pi\).
\end{proof}

For example, let \(k\) root calls at the layer \((0,0)\) have
succeeded. They have weight one, so \(W\le\Delta k\le\frac7{20}k\)
by \cref{lem:insert}. Hence at most \(\frac{21}{80}k\) of the
players for which a call at \((0,0)\) now fails can belong to one
feasible set. Each success accounts for about a quarter of a
failure.

Two features of the lemma shape the algorithm. First, the failed
players are counted \emph{together}. Counted one by one, the same
insertion could be in the way of each of them, and the successes
would bound nothing. They can be counted together because they lie
in one feasible set, so that their comparison lists come from one
allocation and ask for distinct resources. Second, the calls have
a common depth, and the weights are scaled to it. An insertion
made by a root call of larger depth then counts with a small
factor, and one made by a root call of smaller depth with a large
factor. The search will therefore go through the depths in
decreasing order.

\subsection{An estimate and two tests}\label{sec:estimate}

\Cref{lem:failures} is about a feasible set, and we know none. We
keep a vector \(x\in[0,1]^{\Pl}\) as an estimate of the indicator
vector of a feasible set: \(x_i\) is the part of player \(i\) that
is to live on small resources, and \(1-x_i\) the part that is to
receive a large resource. In a linear relaxation these numbers
would be sums of the variables that describe the bundles. Here
they are all there is. We try to turn \(x\) into an allocation,
and when the attempt fails we ask for a reason of the following
kind.

\begin{definition}[Separating vector]\label{def:separating}
A vector \(\zeta\in[-1,1]^{\Pl}\) is \emph{separating} for \(x\) if
\[
     \zeta\cdot(\ind_S-x)\;\ge\;\frac1{256}
     \qquad\text{for every feasible set }S .
\]
\end{definition}

A convex combination of indicator vectors of feasible sets has no
separating vector. A step in the direction of a separating vector
brings \(x\) closer to all these indicator vectors at once.

\begin{lemma}[Update]\label{lem:update}
Let \(\zeta\) be separating for \(x\), and let \(x'\) arise from
\(x+\zeta/(256n)\) by moving every coordinate to the nearest point
of \([0,1]\). Then for every feasible set \(S\)
\[
   \lVert x'-\ind_S\rVert^2\;\le\;
   \lVert x-\ind_S\rVert^2-\frac1{256^2\,n}.
\]
So if a feasible set exists, at most \(256^2n^2\) such steps can
be made from \(x=0\).
\end{lemma}
\begin{proof}
Moving the coordinates into \([0,1]\) does not increase the
distance to a point of the cube. Since
\(\lVert\zeta\rVert^2\le n\),
\[
  \Bigl\lVert x+\frac{\zeta}{256n}-\ind_S\Bigr\rVert^2
  =\lVert x-\ind_S\rVert^2
   -\frac{2\,\zeta\cdot(\ind_S-x)}{256n}
   +\frac{\lVert\zeta\rVert^2}{(256n)^2}
  \;\le\;\lVert x-\ind_S\rVert^2-\frac{2}{256^2n}+\frac1{256^2n}.
\]
At the start \(\lVert x-\ind_S\rVert^2=|S|\le n\).
\end{proof}

This is the scheme known as round-or-cut
\cite{CFLP00,CN18}: one tries to round a point, and a failure of
the rounding yields an inequality that separates the point from
all integral solutions. The point is usually moved by the
ellipsoid method. Here the margin \(1/256\) is a constant and the
vectors are bounded, so steps of a fixed length suffice.

\paragraph{The two tests.}
The estimate can be wrong in two ways, and each has its test.

It can be too small. The parts \(1-x_i\) must be matched to large
resources. If demand of more than \(\frac1{256}\) in all cannot be
met, some set \(U\) of players has too few large resources: every
feasible set contains more than \(x(U)+\frac1{256}\) players of
\(U\), and \(\ind_U\) is separating. A smaller deficit need not
give a separating vector, and it is added to the estimate
(\cref{sec:matching-test}).

It can be too large. From the fractional matching of the first
test we form disjoint \emph{groups} of players, each with
\(x(\Gamma)\ge\frac16-\frac1{256}\), and ask the search for a
small bundle for one player of each group, whichever it finds.
Suppose that all members of some groups fail. By
\cref{lem:failures} a feasible set has few members in these
groups, compared with the groups that have been served. If more
than twice as many groups have failed as have been served, this is
less than what \(x\) puts on them, and the negative of their
indicator vector, suitably scaled, is separating
(\cref{sec:search-tasks}).

This is where the algorithm departs from~\cite{Li26}. There
several sources are served through the path LP: its solution gives
a distribution over trees for every source, and partial resampling
selects trees that share few vertices. Here \(x\) is the only
estimate that the algorithm keeps, the players that receive small
bundles are chosen by the search, and the algorithm is
deterministic.

\Cref{alg:fixed} puts the steps together.
\Cref{sec:matching-test,sec:groups,sec:grouped} describe them, and
the lemma behind step~4 takes the rest of this section and
Section~6.

\begin{algorithm}[t]
\caption{\(\alg{FixedTarget}(T)\)}\label{alg:fixed}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Let \(x=0\).
\item \emph{Matching test} (\cref{sec:matching-test}). If the test
returns a separating vector, update \(x\) by \cref{lem:update} and
repeat this step. Otherwise it returns a fractional matching.
\item \emph{Groups} (\cref{lem:groups}). Compute a set \(A\) of
players, a matching \(M\) of \(A\) to large resources, and the
groups. If there is no group, return \(M\).
\item \emph{Grouped problem} (\cref{lem:grouped}). Ask for a large
resource or a small bundle for every player of \(A\) and, in
addition, for a small bundle for one player of each group. If the
answer is a separating vector, update \(x\) and go to step~2.
\item \emph{Assembly} (\cref{lem:halving}). Give two large
resources in all to every player without a small bundle, using
every resource at most twice, and keep one of every two.
\end{enumerate}
After more than \(256^2n^2\) updates, stop and report that
\(\OPT<T\).
\end{algorithm}

\subsection{The matching test}\label{sec:matching-test}

Join every player \(i\) to the resources of \(\Lg(i)\), give \(i\)
the demand \(1-x_i\) and every resource the capacity one, and
compute a fractional matching of maximum total value by a maximum
flow. For a set \(U\) of players let
\(N(U)=\bigcup_{i\in U}\Lg(i)\).

Suppose that the demand that is not met exceeds \(1/256\) in
total. Then a minimum cut gives a set \(U\) of players with
\[
     \sum_{i\in U}(1-x_i)\;>\;|N(U)|+\frac1{256}.
\]
For a feasible set \(S\), the players of \(U\setminus S\) hold
distinct large resources, all of them in \(N(U)\). So
\(|U|-|U\cap S|\le|N(U)|\), and therefore
\(\ind_U\cdot(\ind_S-x)=|U\cap S|-x(U)>1/256\). The test returns
\(\zeta=\ind_U\).

Otherwise raise every \(x_i\) by the demand of \(i\) that is not
met, and call the result \(y\). Then \(y\in[0,1]^{\Pl}\) and
\(\lVert y-x\rVert_1\le1/256\), and the fractional matching meets
every demand \(1-y_i\) exactly.

\subsection{Groups}\label{sec:groups}

The search needs a matching to start from, and the estimate does
not say who is to be left out of it. Consider the simplest case:
the players come in pairs, and the two players of a pair share
their only large resource, which is of no value to anybody else.
One small bundle is needed for each
pair, and it does not matter who receives it, since the other
player takes the shared resource. So the choice can be left to the
search, which may try both.

For a fractional matching in general, the clustering of Bansal and
Sviridenko~\cite{BS06} gives a similar structure: trees in which
every resource is shared by two players and any one player can be
the one left out. We need two things more. A failure to serve a
group must count against \(x\), so a group needs a constant mass
\(x(\Gamma)\). And the small bundles that the search finds may
contain the very resources by which the other players were to be
matched. Such conflicts are resolved at the end, by letting every
resource be used twice and keeping one of every two uses
(\cref{sec:grouped}). For this a player without a small bundle
needs two large resources. A player of \(A\) will have one from
the search and needs one more. A player outside \(A\) that is not
chosen for its group needs two. This is the reason for the two
cases in the following lemma, and for cutting a tree into two
groups.

\begin{lemma}[Groups]\label{lem:groups}
From the fractional matching of \cref{sec:matching-test} one can
compute in polynomial time a set \(A\) of players, a matching
\(M\) of \(A\) to large resources, and pairwise disjoint nonempty
sets of players, the \emph{groups}, with
\(x(\Gamma)\ge\frac16-\frac1{256}\) for every group \(\Gamma\),
such that the following holds. Let \(R\) consist of one player
from each group. Then distinct large resources can be assigned,
in polynomial time, so that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item every player of \(A\setminus R\) receives one resource, and
\item every player outside \(A\cup R\) receives two.
\end{enumerate}
If there is no group, then \(A=\Pl\).
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    pl/.style={draw=navy,circle,minimum size=15pt,inner sep=0pt,
               line width=.5pt},
    keep/.style={-{Stealth[length=2mm]},navy,line width=.6pt},
    rev/.style={-{Stealth[length=2.2mm]},rust,line width=1pt}]
\foreach \dx/\which in {0/0,7.6/1}{
  \begin{scope}[xshift=\dx cm]
  \node[pl,fill=hair!75] (u) at (0,0) {\(u\)};
  \node[pl,fill=hair!75] (l) at (-1.35,-.9) {};
  \node[pl,fill=white]   (r) at (1.35,-.9) {};
  \node[pl,fill=hair!75] (a) at (-2.4,-1.8) {\(a\)};
  \node[pl,fill=hair!75] (c) at (-.6,-1.8) {};
  \node[pl,fill=white]   (b) at (2.4,-1.8) {\(b\)};
  \node[pl,fill=white]   (d) at (.6,-1.8) {};
  \draw[keep] (l)--(c);
  \draw[keep] (r)--(d);
  \ifnum\which=0
    \draw[keep] (u)--(l); \draw[keep] (l)--(a);
    \draw[keep] (u)--(r); \draw[keep] (r)--(b);
    \node[slate] at (0,.75) {the matching \(M\)};
  \else
    \draw[rev] (a)--(l); \draw[rev] (l)--(u);
    \draw[rev] (b)--(r); \draw[rev] (r)--(u);
    \node[slate] at (0,.75) {after \(a\) and \(b\) are chosen};
  \fi
  \end{scope}
}
\end{tikzpicture}
\caption{A tree in the proof of \cref{lem:groups}. An edge is a
large resource of its two ends, and the arrow points to the player
that receives it. On the left every player but the centre \(u\) is
matched. The shaded players form one group and the white ones the
other. On the right the paths from \(u\) to the chosen players
\(a\) and \(b\) are reversed: \(u\) has two resources, \(a\) and
\(b\) have none, and every other player still has one.}
\label{fig:groups}
\end{figure}

\begin{proof}
Suppose for a moment that every resource is shared by two players
and that the resources, as edges between their players, form a
tree. Directing all edges away from a player \(u\) gives every
other player a resource. Reversing the path from \(u\) to a player
\(a\) gives \(u\) a resource and takes one from \(a\). To give
\(u\) two resources we reverse two paths, into different branches
at \(u\). We first bring the fractional matching into this form.

Let \(\lambda_{ig}\ge0\) be the fractional matching. It lives on
pairs with \(g\in\Lg(i)\), and \(\sum_g\lambda_{ig}=1-y_i\) for
every player and \(\sum_i\lambda_{ig}\le1\) for every resource.
Its \emph{support} is the bipartite graph of the pairs with
\(\lambda_{ig}>0\).

\proofparagraph{A forest.}
On a cycle of the support, add and subtract alternately the
largest amount that keeps all values nonnegative. The sums at the
vertices do not change, and an edge disappears. Repeat this until
the support is a forest.

\proofparagraph{Resources with at most one neighbour.}
Delete such a resource. If it has a neighbour \(i\), put the pair
into \(M\) and delete \(i\) as well, with its edges. Repeat while
possible. A player that remains has lost no edge, since a resource
is deleted only together with its last neighbour. So every
remaining player \(i\) still has edges of total value \(1-y_i\),
and every remaining resource has at least two neighbours.

\proofparagraph{Resources with two neighbours.}
Root every component of the remaining forest at a player. At every
resource keep the edge to its parent and one edge of largest value
to a child, and delete its other edges. A deleted edge has value
at most \(1/2\), because the resource has another edge of at least
this value. A player keeps the edges to its children. It can lose
only the edge to its parent, and then it becomes the root of one
of the new trees.

Let \(Q\) be the set of players of a new tree; it may be a single
player. Each of its resources has two neighbours, so there are
\(|Q|-1\) of them, and the values on the edges of the tree sum to
at most \(|Q|-1\). Only the root has lost an edge. Hence
\[
    \sum_{i\in Q}(1-y_i)\;\le\;|Q|-1+\frac12,
    \qquad\text{that is,}\qquad Y:=y(Q)\;\ge\;\frac12 .
\]

\proofparagraph{The matching.}
Regard every resource of the tree as an edge between its two
players. Let \(u\) be a \emph{centre} of the mass \(y\): every
component of the tree without \(u\) has mass at most \(Y/2\). To
find one, start at any player and move into a component of mass
more than \(Y/2\) as long as there is one; no edge is crossed
twice. Give every edge to its end farther from \(u\). This matches
all players of \(Q\) but \(u\). Add these pairs to \(M\), and let
\(A\) be the set of the players that \(M\) matches. The players
left out are the centres. If no tree remained after the second
step, every player is matched.

\proofparagraph{The groups.}
If \(y_u\ge Y/3\), the tree gives the single group \(\{u\}\).
Otherwise call \(\{u\}\) and each component of the tree without
\(u\) an \emph{item}. Every item has mass at most \(Y/2\). Divide
the items into two groups of mass at least \(Y/3\) each: if an
item has mass at least \(Y/3\), it is one group and the rest the
other; if not, collect items until their mass reaches \(Y/3\), and
it is then less than \(2Y/3\). In all cases
\[
    x(\Gamma)\;\ge\;y(\Gamma)-\lVert y-x\rVert_1
    \;\ge\;\frac Y3-\frac1{256}\;\ge\;\frac16-\frac1{256}.
\]

\proofparagraph{The assignment.}
The players matched in the second step keep their resources.
Consider a tree with centre \(u\). If \(u\in R\), all other
players of the tree keep the resources they have in \(M\); a
second chosen player of the tree simply does not use its own.
If \(u\notin R\), the tree has two groups, and the players \(a\)
and \(b\) chosen from them lie in different components of the tree
without \(u\). The paths from \(u\) to \(a\) and to \(b\) meet only
in \(u\). Reverse the assignment on both
(\cref{fig:groups}). Then \(a\) and \(b\) have lost their
resources, every player between has exchanged one large resource
for another, and \(u\) has received two. Every edge is a large
resource of both its ends.
\end{proof}

\subsection{The grouped problem and the assembly}\label{sec:grouped}

There are now two reasons to give a player a small bundle. The
search may have taken its large resource, or the player was chosen
for its group. A player can be in both positions, and the two
obligations are kept apart, so that the solution can be combined
with the assignment of \cref{lem:groups} whoever is chosen.

\begin{definition}[Grouped problem]\label{def:grouped}
Let \(A\) be a set of players and let groups be given. A
\emph{solution of the grouped problem} consists of pairwise
disjoint sets of resources of two kinds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item Every player \(i\in A\) receives one resource of \(\Lg(i)\)
or a small bundle of value at least \(3/8\).
\item In every group one player receives a small bundle of value
at least \(3/8\). If this player belongs to \(A\), the bundle is in
addition to what it receives under~(i).
\end{enumerate}
\end{definition}

Here a small bundle is a list of distinct small resources of the
player with assigned values that satisfy \eqref{eq:sublist}.

\begin{lemma}[Grouped problem]\label{lem:grouped}
Let \(M\) be a matching of a set \(A\) of players to large
resources, let pairwise disjoint nonempty groups be given, and let
\(x\in[0,1]^{\Pl}\) satisfy \(x(\Gamma)\ge\frac16-\frac1{256}\) for
every group \(\Gamma\). A deterministic algorithm returns a
solution of the grouped problem or a vector that is separating for
\(x\). It runs in time \(m^{O(1)}n^{O(\log n)}\), and the entries
of the vector are rational numbers of \(O(\log n)\) bits.
\end{lemma}

The matching is part of the input because the search starts from
it; a solution need not agree with it. The groups come from the
estimate, and a feasible set is under no obligation to meet a
particular group. So a failure to serve one group refutes nothing.
Only failures on many groups together, each of mass at least
\(\frac16-\frac1{256}\), separate \(x\) from the feasible sets.
The lemma is proved in \cref{sec:tasks,sec:search-tasks} and in
Section~6.

\paragraph{One of every two.}
Let \(R\) be the set of the players that receive the bundles of
the groups in a solution. The assignment of \cref{lem:groups} for
\(R\) gives a second large resource to every player that holds one
in the solution, and two to every player that has nothing. A
resource may now be used twice, once in the solution and once in
the assignment. The next lemma keeps one of every two uses. We
state it for resources that are already used up to \(d\) times,
since the second algorithm ends with the same step for a large
\(d\). It is of the same kind as the assignment lemma
of~\cite{Li26}, which makes trees disjoint that share every vertex
a bounded number of times.

\begin{lemma}[Rounding with bounded multiplicity]\label{lem:halving}
Let \(A\) and the groups be as in \cref{lem:groups}, let \(R\)
consist of one player from each group, and let \(d\ge1\). Suppose
that every player of \(R\) has a list of small resources, that
every player of \(A\setminus R\) has such a list or \(d\) large
resources, counted with multiplicity, and that no resource occurs
more than \(d\) times in all. Suppose further that every list has
assigned value at least \(V\), with entries of at most \(\mu\)
each, and that distinct resources of a list are worth at least the
sum of their assigned values. Then one can compute in polynomial
time an allocation in which every player has one large resource or
a bundle of value at least
\[
       \frac{V-(2d-1)\mu}{2d}.
\]
\end{lemma}
\begin{proof}
Keep one list for every player that has one, and discard what else
the player has. Take \(d\) copies of the assignment of
\cref{lem:groups} for \(R\), and give them to the players without
a list. A player of \(A\setminus R\) without a list now has \(2d\)
large resources, and so has every player outside \(A\cup R\). No
resource occurs more than \(2d\) times.

The \(2d\) large resources of a player form one \emph{block}.
Order every list by nonincreasing assigned value,
\(a_1\ge\cdots\ge a_l\), and cut it into blocks of \(2d\)
consecutive entries, dropping an incomplete last block. Any \(k\)
blocks contain \(2dk\) occurrences of resources and hence at least
\(k\) distinct resources. By Hall's theorem the blocks have
distinct representatives.

The representative of the \(j\)-th block of a list has assigned
value at least \(a_{2dj}\), which is at least each of the next
\(2d-1\) entries. Hence
\[
   \sum_{j\ge1}a_{2dj}\;\ge\;\frac1{2d}\sum_{h\ge2d}a_h
   \;\ge\;\frac{V-(2d-1)\mu}{2d}.
\]
The representatives of a list are distinct, so they are worth at
least this much. A player with a block of large resources gets its
representative.
\end{proof}

For a solution of the grouped problem \(d=1\), \(V=3/8\) and
\(\mu=1/16\), and \eqref{eq:sublist} is the assumption on distinct
resources. A small bundle that is kept is therefore worth at least
\[
     \frac12\Bigl(\frac38-\frac1{16}\Bigr)=\frac5{32}
\]
in the units of \cref{sec:assigned}, that is, \(5T/2^{18}\), and a
large resource is worth more than \(T/2^{16}\). The difference
between \(5/32\) and \(1/8\) is used in Section~7.

\begin{proof}[Proof of \cref{prop:fixed}, given \cref{lem:grouped}]
Run \cref{alg:fixed}. If step~3 finds no group, \(M\) gives every
player a large resource. If step~4 returns a solution, step~5
gives every player more than \(T/2^{16}\), as we have just seen.
Otherwise the round ends with a separating vector, from the
matching test or from \cref{lem:grouped}. By \cref{lem:update}
this happens at most \(256^2n^2\) times if there is a feasible set.
So if the algorithm makes more updates, there is none, and
\(\OPT<T\).

Apart from the call of \cref{lem:grouped} a round takes polynomial
time. The separating vectors have entries of \(O(\log n)\) bits, so
after polynomially many updates the entries of \(x\) have
polynomially many bits.
\end{proof}

\subsection{Tasks}\label{sec:tasks}

It remains to prove \cref{lem:grouped}. Fix \(A\), \(M\), the
groups and \(x\) as in that lemma. We shall build a layered
allocation and merge it as in \cref{sec:merge}. In the merging a
bundle can fail. With one root this was excluded by a count. With
several roots the same count bounds the total weight of the
bundles that fail, but all the losses could fall on the root
bundle of one group. So every group gets a root bundle at every
starting layer. When one of them fails in the merging, a root
bundle of the same group that is one step earlier, and weighs
more, takes its place, and the count will show that the earliest
one does not fail (Section~6).

A \emph{task} is a pair \((\Gamma,c)\) of a group and a layer
\(c\in\{0,\ldots,I\}^2\). A layered allocation \emph{serves} the
task if a player of \(\Gamma\) has a root bundle at \(c\). A
layered allocation \emph{for} a set of tasks has exactly one such
root bundle for every task of the set and no other root bundles.
The tasks of one group may be served by different players; only
one of their bundles survives the merging.

Tasks are counted by weight, and the weight of a task depends only
on its layer:
\[
     w(\ell,j)=w_z(\ell,j)=2^{-\ell}z^{-j},\qquad z=128 .
\]
For a set \(\mathcal C\) of tasks let \(\lVert\mathcal C\rVert\) be
its total weight. Every task weighs at least
\begin{equation}\label{eq:omega}
       \omega=2^{-8I},
\end{equation}
and all tasks together weigh less than \(3n\), since there are at
most \(n\) groups and \(\sum_cw(c)<3\). Inside a search the
weights are still \(\pi\), with the discount \(p=1024\) per unit
of depth. The value of \(z\) is dictated by Section~6, where the
stopping value of the search appears as \(264=8+2z\). The present
section uses only that \(p=8z\).

\begin{lemma}[Search]\label{lem:search}
For every nonempty set \(\mathcal C\) of tasks, a deterministic
algorithm returns a feasible layered allocation of value \(264\)
for a subset of \(\mathcal C\) of weight at least
\(\lVert\mathcal C\rVert/3\), or a vector that is separating for
\(x\). It runs in time \(m^{O(1)}n^{O(\log n)}\), and the entries
of the vector have \(O(\log n)\) bits.
\end{lemma}

\begin{lemma}[All tasks]\label{lem:all-tasks}
With polynomially many calls of the algorithm of \cref{lem:search}
and polynomial additional time one obtains a feasible layered
allocation of value \(8\) for the set of all tasks, or a
separating vector returned by one of the calls.
\end{lemma}

\begin{lemma}[Merging for all tasks]\label{lem:merge-tasks}
From a feasible layered allocation of value \(8\) for the set of
all tasks one can compute in polynomial time a solution of the
grouped problem.
\end{lemma}

\Cref{lem:search} is proved in \cref{sec:search-tasks}, and
\cref{lem:all-tasks,lem:merge-tasks} in Section~6.
\Cref{lem:grouped} follows: a vector that is separating for \(x\)
is so whatever set of tasks the call was for, and otherwise
\cref{lem:merge-tasks} is applied to the allocation of
\cref{lem:all-tasks}.

\paragraph{The values.}
The following table collects what happens to the value of a small
bundle, in the units of \cref{sec:assigned}. Each loss is incurred
once. In particular a bundle of value \(264\) is found at every
node of the search, however deep the recursion.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Stage & What is served & Value\\
\midrule
a feasible set & its players & \(8192\)\\
comparison lists \ref{V2} & the same players & \(2048\)\\
the search (\cref{lem:search}) & a third of any set of tasks, by weight & \(264\)\\
all tasks (\cref{lem:all-tasks}) & every group at every starting layer & \(8\)\\
merging the depths & every group at every starting scale & \(2\)\\
merging the scales & every group & \(3/8\)\\
one of every two (\cref{lem:halving}) & every player without a large resource & \(5/32\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The search for a set of tasks}\label{sec:search-tasks}

\Cref{alg:search} keeps the bundles of the successful root calls
while it tries the remaining tasks, and it takes the depths in
decreasing order, for the reason given after \cref{lem:failures}.
When the tasks of depth \(j\) are tried, the state contains the
insertions of root calls at depths \(t\ge j\). In the weights of
\cref{lem:failures} such a call counts with the factor
\(p^{-(t-j)}\), while its task weighs \(z^{-(t-j)}\) times a task
of depth \(j\). So a success at a larger depth costs less than its
task weighs, by the factor \((z/p)^{t-j}=8^{-(t-j)}\). In the other
order a success would cost more by powers of \(8\).

\begin{algorithm}[H]
\caption{\(\alg{Search}(\mathcal C)\), for a nonempty set
\(\mathcal C\) of tasks}\label{alg:search}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Put the search into its initial state. For
\(j=I,I-1,\ldots,0\): go through the tasks
\((\Gamma,(\ell,j))\in\mathcal C\) that are not served and through
the players \(i\in\Gamma\), and call
\(\alg{Bundle}(i,(\ell,j))\). After a success keep the changes, let
the bundle be the root bundle of the task, and begin the scan of
depth \(j\) again. Go on to depth \(j-1\) after a complete scan
without a success. As soon as the served tasks weigh at least
\(\lVert\mathcal C\rVert/3\), return the allocation.
\item If the served tasks weigh less than
\(\lVert\mathcal C\rVert/3\) at the end, return
\(-h/\lVert\mathcal C\rVert\), where \(h_i\) is the total weight of
the tasks of \(\mathcal C\) that are not served and whose group
contains \(i\).
\end{enumerate}
\end{algorithm}

\begin{proof}[Proof of \cref{lem:search}]
Let \(\kappa=\lVert\mathcal C\rVert\). If \cref{alg:search} returns
an allocation, it is a feasible layered allocation of value
\(264\) for the served tasks (\cref{sec:failures}), and these
weigh at least \(\kappa/3\). Suppose that it returns a vector. Let
\(\gamma_t\) be the weight of the served tasks of depth \(t\), so
that \(\gamma=\sum_t\gamma_t<\kappa/3\). Fix a feasible set \(S\),
and let
\[
   \eta_j=\sum w(\ell,j)\,|\Gamma\cap S| ,
\]
where the sum is over the tasks \((\Gamma,(\ell,j))\in\mathcal C\)
that are not served. Then \(h\cdot\ind_S=\sum_j\eta_j\).

\proofparagraph{One depth.}
We claim that for every \(j\)
\begin{equation}\label{eq:depth}
   \frac43\,\eta_j\;\le\;\Delta\sum_{t=j}^{I}8^{-(t-j)}\gamma_t .
\end{equation}
Consider the last scan of depth \(j\). It ended without a success.
So the calls \(\alg{Bundle}(i,(\ell,j))\) failed for all tasks
\((\Gamma,(\ell,j))\in\mathcal C\) that are not served and all
\(i\in\Gamma\), and since a failed call restores the state, they
all started from the same state. Let \(\mathcal N\) be the set of
the pairs \((i,\ell)\) with \(i\in\Gamma\cap S\) for such a task.
The groups are disjoint, so different tasks give different pairs,
and \(\sum_{(i,\ell)\in\mathcal N}2^{-\ell}=z^{\,j}\eta_j\).

The small requests in this state were inserted by the root calls
that had succeeded, at depths \(t\ge j\). Such a call at
\((\ell,t)\) has the weight \(2^{-\ell}p^{-t}\), so by
\cref{lem:insert} its insertions weigh at most
\(\Delta\,2^{-\ell}p^{\,j-t}\) in the weights \(p^{\,j}\pi\). Since
\(p=8z\), this is \(\Delta\,z^{\,j}\,8^{-(t-j)}w(\ell,t)\). Now
\cref{lem:failures} gives \eqref{eq:depth}, multiplied by
\(z^{\,j}\).

\proofparagraph{All depths.}
Add \eqref{eq:depth} over \(j\). The weight \(\gamma_t\) occurs
with the factors \(8^{-(t-j)}\), \(j\le t\), whose sum is less than
\(8/7\). With \(\Delta\le7/20\) we get
\[
   h\cdot\ind_S=\sum_j\eta_j\;\le\;
   \frac34\cdot\frac87\cdot\frac7{20}\,\gamma
   \;=\;\frac3{10}\,\gamma .
\]

\proofparagraph{The estimate.}
On the other hand \(x(\Gamma)\ge\frac16-\frac1{256}\) for every
group, and the tasks that are not served weigh \(\kappa-\gamma\).
So \(h\cdot x\ge(\frac16-\frac1{256})(\kappa-\gamma)\). Since
\(\gamma<\kappa/3\),
\[
   \frac{h\cdot(x-\ind_S)}{\kappa}\;>\;
   \Bigl(\frac16-\frac1{256}\Bigr)\frac23
      -\frac3{10}\cdot\frac13\;>\;\frac1{256}.
\]
So \(\zeta=-h/\kappa\) is separating for \(x\). Its entries lie in
\([-1,0]\), since a player lies in at most one group and the tasks
of one group in \(\mathcal C\) weigh at most \(\kappa\). The weights
of the tasks are multiples of \(\omega\), and \(\kappa<3n\), so the
entries have \(O(\log n)\) bits.

\proofparagraph{Running time.}
The scan of a depth is repeated only after a task has been served,
so \cref{alg:search} makes polynomially many root calls, and each
takes time \(m^{O(1)}n^{O(\log n)}\) by \cref{cor:success}.
\end{proof}

\paragraph{Where the constants meet.}
In units of \(1/11520\) the last inequality of the proof reads
\(1250-1152>45\). Its first term is the mass of a group, a third
of a tree of mass at least \(1/2\), for the two thirds of the
weight that are not served. The second is the bound on the
failures in a feasible set:
\(\frac3{10}=\frac34\cdot\frac87\cdot\frac7{20}\) comes from the
\(4/3\) of \cref{lem:failed}, from \(z/p=1/8\), and from the weight
\(\Delta\) of the insertions. With the factor one in place of
\(4/3\), which is all that one source needs, the second term would
be \(\frac25\cdot\frac13\), and the inequality would fail.

\paragraph{What remains.}
\Cref{lem:search} is the only place where bundles are compared
with an allocation that we do not know, and it applies to a search
that starts from the initial state. To serve all tasks, Section~6
makes several such searches. Each may use resources that an
earlier one has taken, and nothing says that the bundles found so
far fit into one allocation with those still to be found. Fitting
them together is the last step of the first algorithm.

\section{Serving all tasks}\label{sec:all-tasks}

Two lemmas of \cref{sec:tasks} are still to be proved.
\Cref{lem:merge-tasks}, the merging, needs only a small addition
to \cref{sec:merge}. We give it first, because it shows what the
tasks at all the starting layers are for. The rest of the section
proves \cref{lem:all-tasks}: every task can be served. This is
where the difference between the stopping value \(264\) of the
search and the value \(8\) needed by the merging is spent.

\subsection{Merging with a root bundle at every layer}%
\label{sec:merge-tasks}

Let a feasible layered allocation of value \(8\) for the set of
all tasks be given. We merge it by the two steps of
\cref{sec:merge}, with the same parameters. With several root
bundles the count of \cref{lem:merge} still bounds the weight of
the bundles that fail, but it does not say which they are. So the
root bundles are divided into \emph{families}, and of each family
one member is active at a time.
\begin{itemize}
\item In the first step the copies are the scales and the time is
the depth. A family consists of the root bundles of the tasks
\((\Gamma,(\ell,j))\), \(0\le j\le I\), for one group \(\Gamma\)
and one scale \(\ell\le I\). They lie in copy \(\ell\) and have the
times \(0,\ldots,I\).
\item The first step will leave one root bundle of every family.
In the second step, where the time is the scale, the root bundles
left for one group form a family, with the times \(0,\ldots,I\).
\end{itemize}
At the start the latest member of every family is active and all
other bundles are unused. Step~3(b) of \cref{alg:merge} is
changed: when a root bundle of time \(s\ge1\) fails, the member of
its family of time \(s-1\) becomes active, and the procedure
reports failure only when a root bundle of time zero fails.

\begin{lemma}[A root bundle of every family]\label{lem:families}
Neither step reports failure. When a step stops, one root bundle
of every family is active.
\end{lemma}
\begin{proof}
A family always has one active member until a member of time zero
fails, so the second statement follows from the first.
\Cref{lem:two-counts} holds in every copy as before: its proof
follows sets of requests through the rounds, and a root bundle
that becomes active adds requests to these sets and removes none.

Suppose that a step reports failure, and stop at that moment.
Define \(\bar l,\bar v,\bar r,\bar f\) as in the proof of
\cref{lem:merge}, and let \(\bar g>0\) be the weight of the root
bundles that have failed. As there,
\(\bar l\le\bar v\) and \(\bar r\le\bar f+\bar v/(a-1)\).

We claim that the root bundles that have been active weigh at most
\(a\bar g\). A root bundle that became active after the start
weighs \(a\) times as much as the failed one whose place it took.
The root bundle of time zero that failed last has no successor,
and we charge to it the root bundles that were active at the
start. In the first step these weigh less than
\(n\cdot2\cdot4^{-I}\le2\cdot2^{-I}\), and a root bundle of time
zero weighs at least \(2^{-I}\). In the second step they weigh at most
\(n2^{-I}\le1\), which is the weight of a root bundle of time
zero. In both steps this is at most \(a\) times the root bundle
charged.

A bundle that is active or has failed has used entries that are
not deleted of value at most \(x_{\rm out}\), and a bundle that
has failed has lost more than \(x_{\rm in}-x_{\rm out}\). So
\(\bar v\le\frac{x_{\rm out}}\theta(a\bar g+\bar f+\bar l)\), which
with \(\bar l\le\bar v\) gives
\(\bar v\le x_{\rm out}(a\bar g+\bar f)/(\theta-x_{\rm out})\),
and \(\bar r\ge\frac{x_{\rm in}-x_{\rm out}}\theta(\bar f+\bar g)\).
Together
\[
   \frac{x_{\rm in}-x_{\rm out}}\theta\,(\bar f+\bar g)
   \;\le\;\bar f+\frac{x_{\rm out}}{(a-1)(\theta-x_{\rm out})}\,
          (a\bar g+\bar f).
\]
In the first step this reads
\(\frac32(\bar f+\bar g)\le\frac43\bar f+\frac43\bar g\), and in
the second
\(\frac{13}8(\bar f+\bar g)\le\frac85\bar f+\frac65\bar g\). Both
are false.
\end{proof}

\begin{proof}[Proof of \cref{lem:merge-tasks}]
When the second step stops, the large requests without an active
replacement bundle and the current segments of the active bundles
are independent in one copy of the resources. Match them. A player
of \(A\) whose large request is among them receives a large
resource, and every other player of \(A\) the current segment of
its replacement bundle. In every group the player of the active
root bundle receives its current segment in addition. The segments
have assigned value \(3/8\), and they satisfy \eqref{eq:sublist}
because lists have only been shortened. This is a solution of the
grouped problem.
\end{proof}

\subsection{Why the search cannot simply be repeated}%
\label{sec:repeat}

By \cref{lem:search} one search serves a third of any set of
tasks, by weight. If the tasks it serves could be kept while the
search is repeated for the others, \(O(\log n)\) repetitions would
serve them all. But the bound of \cref{lem:failures} counts
everything that has been inserted since the initial state. A
search that went on from a state which holds the bundles of earlier
tasks would have all of them on the right-hand side, and they may
weigh far more than the tasks at hand. So every search starts from the initial
state. Nothing then keeps its bundles away from the resources of
the bundles found before. A new bundle may lie entirely inside old
ones.

Two numbers show why old and new bundles can be reconciled
nevertheless. In the weights \(w\) of the tasks, entries of value
\(v\) weigh \(v/128\) times as much as their bundle.
\begin{itemize}
\item An old bundle is cut down to the value \(8\). What it keeps
weighs \(1/16\) of the bundle.
\item A new bundle has value \(264=8+2\cdot128\). To leave it
less than \(8\), requests of more than twice its weight must be
denied.
\end{itemize}
So if most of a new allocation is lost to old bundles, the old
tasks outweigh the new ones, by more than four to one as we shall
see. Then the old tasks are offered again, together with the new
ones, to a search on more than five times the weight. A success
for an old task is useful as well: the task moves to its new
bundle, the old bundle is released, and the new allocation gets
another chance.

In these weights the bundles of a search are heavy. The entries of
a bundle of value \(264\) weigh more than twice the bundle, and so
may the replacement bundles they call for, at every further depth
again. This is why a bundle is cut down to the value \(8\) as soon
as it is kept, and why replacement bundles that are no longer
needed are given up.

From here on the search is a black box. What remains is about
matchings, and of the valuations it uses only \eqref{eq:sublist}.

\subsection{Fitting and stacking}\label{sec:fitting}

For sets \(P\) and \(D\) of requests in one layer let
\[
     \rk(P\mid D)=\rk(P+D)-\rk(D)
\]
be the \emph{gain} of \(P\) over \(D\). It does not increase when
\(D\) grows. If \(\rk(P\mid D)=|P|\), every subset of \(P\) has
full gain over every subset of \(D\), and \(P\) can be matched in
addition to any maximal independent subset of \(D\).

Let \(X=(X_c)\) be a family of small requests, a set \(X_c\) for
every layer \(c\). These are requests that an allocation has to
respect: the entries of bundles kept earlier, and later also
entries that are protected for a bundle without being used. So two
requests of \(X_c\) may ask for the same resource. We write
\(X'\subseteq X\) and \(X+X'\) layer by layer. The weight
\(\lVert X\rVert\) is the sum of the weights \(w(c)\) of the
layers of its requests, and a bundle at \(c\) weighs \(w(c)\).

\begin{definition}[Fitting]\label{def:fits}
A layered allocation with small requests \(Z_c\) and omitted large
requests \(Y_c\) \emph{fits over} \(X\) if for every layer \(c\)
\begin{equation}\label{eq:fits}
    \rk\bigl(Z_c\mid X_c+(B\setminus Y_c)\bigr)=|Z_c| .
\end{equation}
\end{definition}

For empty \(X\) this is feasibility. In general it says that the
requests of the allocation can be matched in addition to whatever
is matched of \(X_c\) and of the large requests that remain. The
property is kept when requests are removed from \(X\) or entries
from the bundles. In particular a root bundle may be deleted while
its replacement bundles stay.

\begin{lemma}[Stacking]\label{lem:stack}
Let \(\Lambda^1\) fit over \(X\), let \(Z^1\) be the family of its
small requests, and let \(\Lambda^2\) fit over \(X+Z^1\). Suppose
that they serve disjoint sets of tasks. Then their union fits over
\(X\). Here the union omits in every layer what either of them
omits, and of two replacement bundles for the same large request
in the same layer it keeps one.
\end{lemma}
\begin{proof}
Fix a layer \(c\), and let \(Y_c=Y^1_c\cup Y^2_c\) and
\(D=X_c+(B\setminus Y_c)\). Then
\[
   \rk(Z^1_c+Z^2_c\mid D)
   =\rk(Z^1_c\mid D)+\rk(Z^2_c\mid D+Z^1_c)
   =|Z^1_c|+|Z^2_c| ,
\]
since \(D\) is contained in \(X_c+(B\setminus Y^1_c)\), and
\(D+Z^1_c\) in \(X_c+Z^1_c+(B\setminus Y^2_c)\). Discarding a
bundle removes entries.
\end{proof}

So allocations can be stacked one upon the other if each fits over
the requests of those below it.

\subsection{Trimming}\label{sec:trim}

Fix a layered allocation \(\Lambda\), in our use the result of a
search, with small requests \(Z_c\) and omitted large requests
\(Y_c\). It is to be cut down to the value \(8\) so that it fits
over a family \(X\). Later some requests of \(X\) will be
withdrawn, and \(\Lambda\) will be cut down again, from the same
lists.

\paragraph{What has to be protected.}
Suppose that a bundle of \(\Lambda\) must skip its first entry
because \(X\) holds the resource. It goes further down its list to
make up the value. Later the request of \(X\) may be withdrawn,
because its task has moved to another bundle. Then our bundle
should take its first entry back and release a later one. This
would be impossible if the task that moved had been allowed to
take the first entry for its new bundle. So a bundle \emph{protects} the
whole initial segment of its list up to the last entry it needs,
the skipped entries included, and a bundle that falls short
protects its whole list. When requests of \(X\) are withdrawn, the
entries in use may change in either direction, but the protected
segment can only shrink (\cref{lem:monotone}).

\paragraph{The two passes.}
A replacement bundle does two things. It provides for its player,
and it allows a large request to be omitted, which makes room for
a bundle one step above. \Cref{alg:trim} first decides which
replacement bundles are possible, going up from the deepest
layers. Then it goes down from the roots and keeps only those that
are needed.

Fix an order of the bundles of \(\Lambda\) and an order of \(B\);
the entries of a bundle are in their order of nonincreasing value.
This orders every \(Z_c\), independently of \(X\). As in
\cref{sec:merge}, a shortest initial segment in which the admitted
entries have value at least \(8\) has value exactly \(8\) in them.

\paragraph{One rule for both passes.}
For an ordered list \(C\) of requests and a set \(D\) of requests
let \(\operatorname{Scan}(C\mid D)\) consist of the members of
\(C\) that have gain one over \(D\) together with \emph{all}
members of \(C\) before them. A member that is not selected
changes no rank, so it does no harm in the later tests, and
keeping it there makes two scans of the same list comparable:
\begin{equation}\label{eq:scan}
   |\operatorname{Scan}(C\mid D)|=\rk(C\mid D)
   \qquad\text{and}\qquad
   \operatorname{Scan}(C\mid D)\subseteq\operatorname{Scan}(C\mid D')
   \quad\text{for }D'\subseteq D .
\end{equation}
The first holds because the gains add up along the list, and the
second because a gain does not increase when the set grows. The
selected members have full gain over \(D\), and a request that is
added to \(D\) removes at most one member from the scan.

\begin{algorithm}[H]
\caption{\(\alg{Trim}(\Lambda,X)\)}\label{alg:trim}
\emph{Upward pass.} For the layers \(c\) in order of decreasing
depth:
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item A bundle at \(c\) is \emph{successful} if its admitted
entries have value at least \(8\). Its \emph{protected segment} is
then the shortest initial segment of its list in which the
admitted entries have value \(8\). The protected segment of a
bundle that is not successful is its whole list.
\item Let \(S_c\) consist of the large requests whose replacement
bundle at \(c\) is successful, and let
\(D_c=X_c+(B\setminus S_c)\).
\item \emph{Admit} the requests of
\(\operatorname{Scan}(Z_c\mid D_c)\), and \emph{reject} the other
requests of \(Z_c\).
\end{enumerate}
\emph{Downward pass.} Root bundles and bundles that are not
successful are \emph{retained}. For the layers \(c\) in order of
increasing depth:
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt,resume]
\item Let \(\mathcal A_c(X)\) consist of the requests in layer
\(c\) that lie in protected segments of retained bundles.
\item \emph{Restore} the requests of
\(\operatorname{Scan}(B\mid D_c+\mathcal A_c(X))\). They belong to
\(S_c\), since \(B\setminus S_c\) is part of \(D_c\). The
replacement bundle at \(c\) of a request of \(S_c\) that is not
restored is retained.
\end{enumerate}
\emph{Output.} The allocation \(\Lambda_X\) consists of the
retained successful bundles, each cut down to the admitted entries
of its protected segment. In layer \(c\) it omits the requests of
\(S_c\) that were not restored. The family \(\mathcal A(X)\)
consists of the protected segments of all retained bundles.
\end{algorithm}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    adm/.style={draw=navy,fill=hair!70,line width=.5pt},
    rej/.style={draw=navy,fill=slate!70,line width=.5pt},
    fre/.style={draw=slate,dashed,line width=.5pt},
    lab/.style={font=\footnotesize,inner sep=0pt},
    brk/.style={navy,line width=.5pt}]
  \node[anchor=west] at (0,.28) {with \(X\)};
  \draw[adm] (2.6,0) rectangle (3.5,.56);  \node[lab] at (3.05,.28) {\(e_1\)};
  \draw[rej] (3.6,0) rectangle (4.5,.56);  \node[lab,white] at (4.05,.28) {\(e_2\)};
  \draw[adm] (4.6,0) rectangle (5.5,.56);  \node[lab] at (5.05,.28) {\(e_3\)};
  \draw[adm] (5.6,0) rectangle (8.2,.56);  \node[lab] at (6.9,.28) {\(e_4,\ldots,e_{128}\)};
  \draw[adm] (8.3,0) rectangle (9.2,.56);  \node[lab] at (8.75,.28) {\(e_{129}\)};
  \draw[fre] (9.3,0) rectangle (10.2,.56); \node[lab] at (9.75,.28) {\(e_{130}\)};
  \draw[fre] (10.3,0) rectangle (11.2,.56);\node[lab] at (10.75,.28) {\(e_{131}\)};
  \draw[brk] (2.6,.68)--(2.6,.8)--(9.2,.8)--(9.2,.68);
  \node[lab,navy] at (5.9,1.02) {protected segment};
  \draw[-{Stealth[length=1.8mm]},navy,line width=.5pt] (5.05,-.06)--(5.05,-.74);
  \draw[adm] (4.0,-1.3) rectangle (6.1,-.8); \node[lab] at (5.05,-1.05) {bundle of \(u\)};
  \node[lab,navy] at (5.05,-1.55) {retained};
  \draw[-{Stealth[length=1.8mm]},slate,line width=.5pt] (10.75,-.06)--(10.75,-.74);
  \draw[fre] (9.7,-1.3) rectangle (11.8,-.8); \node[lab] at (10.75,-1.05) {bundle of \(u'\)};
  \node[lab,slate] at (10.75,-1.55) {given up};
  \node[anchor=west] at (0,-2.72) {with \(X'\subseteq X\)};
  \draw[adm] (2.6,-3) rectangle (3.5,-2.44);  \node[lab] at (3.05,-2.72) {\(e_1\)};
  \draw[adm] (3.6,-3) rectangle (4.5,-2.44);  \node[lab] at (4.05,-2.72) {\(e_2\)};
  \draw[adm] (4.6,-3) rectangle (5.5,-2.44);  \node[lab] at (5.05,-2.72) {\(e_3\)};
  \draw[adm] (5.6,-3) rectangle (8.2,-2.44);  \node[lab] at (6.9,-2.72) {\(e_4,\ldots,e_{128}\)};
  \draw[fre] (8.3,-3) rectangle (9.2,-2.44);  \node[lab] at (8.75,-2.72) {\(e_{129}\)};
  \draw[fre] (9.3,-3) rectangle (10.2,-2.44); \node[lab] at (9.75,-2.72) {\(e_{130}\)};
  \draw[fre] (10.3,-3) rectangle (11.2,-2.44);\node[lab] at (10.75,-2.72) {\(e_{131}\)};
  \draw[brk] (2.6,-2.32)--(2.6,-2.2)--(8.2,-2.2)--(8.2,-2.32);
  \draw[adm] (2.6,-3.75) rectangle (2.95,-3.5); \node[lab,anchor=west] at (3.05,-3.63) {admitted};
  \draw[rej] (5.0,-3.75) rectangle (5.35,-3.5); \node[lab,anchor=west] at (5.45,-3.63) {rejected, protected};
  \draw[fre] (8.9,-3.75) rectangle (9.25,-3.5); \node[lab,anchor=west] at (9.35,-3.63) {not protected};
\end{tikzpicture}
\caption{Trimming a root bundle of \(131\) entries of value
\(1/16\) each. Above, \(X\) denies \(e_2\). The value \(8\) is
reached with \(e_{129}\), and the protected segment ends there.
The entry \(e_3\) takes the only large resource of \(u\), so the
replacement bundle of \(u\) is retained. The entry \(e_{131}\)
would take that of \(u'\), but it is not protected; the large
request of \(u'\) is restored and its replacement bundle given up.
Below, the request that denied \(e_2\) has been withdrawn, and
\(e_2\) takes the place of \(e_{129}\). The new protected segment
lies in the old one.}
\label{fig:trim}
\end{figure}

\begin{lemma}[Trimming]\label{lem:monotone}
\textup{(i)} \(\Lambda_X\) is a layered allocation of value \(8\)
that fits over \(X\), and its requests belong to
\(\mathcal A(X)\).

\textup{(ii)} If \(X'\subseteq X\), then
\(\mathcal A(X')\subseteq\mathcal A(X)\), and every task that
\(\Lambda_X\) serves is served by \(\Lambda_{X'}\).
\end{lemma}

The two inclusions of~(ii) go in opposite directions. With fewer
earlier requests more entries are admitted, the segments that
must be protected become shorter, and more replacement bundles can
be given up (\cref{fig:trim}).

\begin{proof}
\proofparagraph{Fitting.}
Fix a layer \(c\). Let \(Z^X_c\) be the set of the requests of
\(\Lambda_X\) in it and \(R_c\) the set of the restored requests.
The requests of \(Z^X_c\) were admitted, so they have full gain
over \(D_c\): \(\rk(Z^X_c\mid D_c)=|Z^X_c|\).
In the same way
\(\rk(R_c\mid D_c+\mathcal A_c(X))=|R_c|\), and since
\(Z^X_c\subseteq\mathcal A_c(X)\) also
\(\rk(R_c\mid D_c+Z^X_c)=|R_c|\). Hence
\(\rk(Z^X_c+R_c\mid D_c)=|Z^X_c|+|R_c|\), and therefore
\(\rk(Z^X_c\mid D_c+R_c)=|Z^X_c|\). Now
\(D_c+R_c=X_c+(B\setminus(S_c\setminus R_c))\), and
\(S_c\setminus R_c\) is what \(\Lambda_X\) omits in this layer.
This is \eqref{eq:fits}. The other claims of~(i) are part of the
construction.

\proofparagraph{The upward pass.}
Mark the run with \(X'\) by primes. We claim that every request
admitted with \(X\) is admitted with \(X'\). Suppose that this
holds in the layers deeper than \(c\). Then a bundle at \(c\) that
was successful is still successful, so \(S'_c\supseteq S_c\) and
\(D'_c\subseteq D_c\). By \eqref{eq:scan} for the list \(Z_c\), the
admissions of layer \(c\) persist.

Consequently a successful bundle reaches the value \(8\) at least
as early as before, and a bundle that was not successful had its
whole list protected. In both cases the new protected segment is
contained in the old one.

\proofparagraph{The downward pass.}
We claim that every bundle retained with \(X'\) was retained with
\(X\). Root bundles are retained in both runs, and a bundle that
is not successful with \(X'\) was not successful with \(X\).
Suppose that the claim holds for the bundles whose requests lie in
a layer \(c\). With the inclusion of the protected segments this
gives \(\mathcal A_c(X')\subseteq\mathcal A_c(X)\), hence
\(D'_c+\mathcal A_c(X')\subseteq D_c+\mathcal A_c(X)\). By
\eqref{eq:scan} for the list \(B\), which is the same in both
runs, every request restored with \(X\) is restored with \(X'\).
So a successful replacement bundle at \(c\) whose request is not
restored with \(X'\) was not successful with \(X\), or its request
was not restored with \(X\). Either way it was retained with
\(X\). This proves the claim for the bundles at \(c\), and by
induction on the depth
\(\mathcal A(X')\subseteq\mathcal A(X)\).

A root bundle that is successful with \(X\) is successful with
\(X'\), and root bundles are retained. So \(\Lambda_{X'}\) serves
every task that \(\Lambda_X\) serves.
\end{proof}

\subsection{The weight of what is protected}\label{sec:trim-weights}

Two things are needed. Old bundles that have been trimmed should
leave little in the way of a new allocation. And when many bundles
of a new allocation fail in the trimming, much must have been in
their way. Both are statements about weights, and they are the two
numbers \(1/16\) and \(2\) of \cref{sec:repeat}.

\begin{lemma}[Weights in trimming]\label{lem:trim-weights}
Let \(x_0=\lVert X\rVert\) and
\(a_0=\lVert\mathcal A(X)\rVert\), and let \(b_0\) be the weight
of the root bundles of \(\Lambda\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Suppose that \(\Lambda\) has value \(8\) and fits over
\(X\). Then \(\alg{Trim}(\Lambda,X)\) admits every request,
\(\Lambda_X\) serves every task of \(\Lambda\), the family
\(\mathcal A(X)\) consists of the requests of \(\Lambda_X\), and
\begin{equation}\label{eq:old}
       a_0\;\le\;\frac{b_0+x_0}{15}.
\end{equation}
If root bundles are deleted from \(\Lambda\), all replacement
bundles being kept, then \(\mathcal A(X)\) can only shrink.
\item Suppose that \(\Lambda\) is feasible and has value \(264\),
and let \(f_0\) be the weight of its root bundles that are not
successful in \(\alg{Trim}(\Lambda,X)\). Then
\begin{equation}\label{eq:new}
       2f_0\;\le\;x_0
       \qquad\text{and}\qquad
       a_0\;\le\;\frac{b_0}{15}+\frac73\,(x_0-f_0).
\end{equation}
\end{enumerate}
\end{lemma}

The two inequalities of \eqref{eq:new} are used together. If many
root bundles fail, much weight was in the way. And what must be
protected is bounded by the part of \(x_0\) for which the failed
root bundles do not account. A failed root bundle costs its whole
list, but it uses up rejections that could otherwise have made
replacement bundles fail.

\begin{proof}
\proofparagraph{Retained replacement bundles.}
In both cases the successful replacement bundles that are retained
at a layer \(c\) number at most \(|X_c|+|\mathcal A_c(X)|\).
Indeed a scan of \(B\) over \(B\setminus S_c\) alone would
restore all of \(S_c\), because \(B\) is independent, and by
\eqref{eq:scan} every request of \(X_c\) and of
\(\mathcal A_c(X)\) that is added to this set takes away at most
one restored request. A bundle at \(c\) weighs as much as a
request in \(c\). Hence
\begin{equation}\label{eq:retained}
  \text{the retained successful replacement bundles weigh at most }
  x_0+a_0 .
\end{equation}

\proofparagraph{Part (i).}
Every request is admitted. To see this go through the layers in
the order of the upward pass. If the claim holds below \(c\), all
bundles at \(c\) are successful, so \(S_c=Y_c\), and
\eqref{eq:fits} says that all of \(Z_c\) is admitted. Hence all
bundles are successful, every protected segment consists of
admitted entries of value exactly \(8\), and \(\mathcal A(X)\) is
the set of the requests of \(\Lambda_X\). The protected segment of
a bundle weighs \(1/16\) of the bundle. The retained bundles are
the root bundles and those of \eqref{eq:retained}, so
\(16a_0\le b_0+x_0+a_0\), which is \eqref{eq:old}.

If root bundles are deleted, everything is admitted as before, and
the protected segments of the remaining bundles are the same. In
the downward pass fewer bundles are retained, by the induction of
the proof of \cref{lem:monotone}: the sets \(\mathcal A_c\) can only
shrink, and by \eqref{eq:scan} every restoration persists.

\proofparagraph{Part (ii).}
Let \(r_0\) be the weight of the rejected requests and \(f_1\) the
weight of the replacement bundles that are not successful. In a
layer \(c\) feasibility gives
\(\rk(Z_c\mid B\setminus Y_c)=|Z_c|\). The set \(D_c\) arises from
\(B\setminus Y_c\) by adding \(X_c\) and one large request for
every replacement bundle at \(c\) that is not successful. Each
request added lowers the gain of \(Z_c\) by at most one, and by
\eqref{eq:scan} the number of rejections in the layer is
\(|Z_c|-\rk(Z_c\mid D_c)\).
With weights this gives \(r_0\le x_0+f_1\).

A bundle that is not successful had value at least \(264\) and has
less than \(8\) in admitted entries. So its rejected entries weigh
more than \(256/128=2\) times the bundle, and
\[
    2(f_0+f_1)\;\le\;r_0\;\le\;x_0+f_1,
    \qquad\text{that is,}\qquad 2f_0+f_1\;\le\;x_0 .
\]
This contains the first inequality of \eqref{eq:new}.

The protected requests are of two kinds. The rejected ones weigh
at most \(r_0\). The admitted ones weigh at most \(1/16\) of each
retained bundle, successful or not. The retained bundles are the
root bundles, the replacement bundles that are not successful, and
those of \eqref{eq:retained}. Hence
\[
   16a_0\;\le\;16r_0+b_0+f_1+x_0+a_0,
   \qquad
   15a_0\;\le\;b_0+17(x_0+f_1)\;\le\;b_0+34(x_0-f_0),
\]
where the last step uses \(f_1\le x_0-2f_0\). Since
\(34/15<7/3\), this is the second inequality.
\end{proof}

\subsection{Augmentation}\label{sec:augment}

Let \(\Lambda^0\) be an allocation of value \(8\) for the tasks
served so far, the \emph{old} tasks, and let \(\mathcal C\) be a
set of \emph{new} tasks, of weight \(\kappa\). We want to keep all
old tasks and to serve a constant fraction of \(\kappa\).

One search for \(\mathcal C\) gives an allocation \(\Lambda\) that
serves a third of \(\kappa\); its lists are kept throughout. Let
the old tasks weigh \(\mu\). By \eqref{eq:old} the old bundles,
trimmed, leave requests of weight about \(\mu/15\), and by
\eqref{eq:new} these make root bundles of \(\Lambda\) of weight at
most \(\mu/30\) fail. So if \(\mu\) is at most a few times
\(\kappa\), a constant fraction of \(\kappa\) survives the
trimming of \(\Lambda\).

If too little survives, the old tasks are offered again together
with the new ones, in a recursive call. That call has to respect
the old requests and everything that is protected in \(\Lambda\).
It may serve enough new tasks itself. Otherwise it has found new
bundles for many old tasks. These tasks are \emph{moved}: their
old bundles are given up, and the same lists of \(\Lambda\) are
trimmed again.

In \cref{alg:augment}, \(W\) is the family of requests that a call
inherits and cannot withdraw, \(\mathcal U\) is the set of the old
tasks that are still served by their old bundles, and
\(\mathcal J\) is the allocation that serves the moved tasks.

\begin{algorithm}[H]
\caption{\(\alg{Augment}(W,\Lambda^0,\mathcal C)\). Here \(W\) is
a family of requests, \(\Lambda^0\) a layered allocation of value
\(8\) that fits over \(W\), and \(\mathcal C\) a nonempty set of
tasks that \(\Lambda^0\) does not serve;
\(\kappa=\lVert\mathcal C\rVert\).}\label{alg:augment}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Let \(\Lambda=\alg{Search}(\mathcal C)\). Let \(\mathcal J\)
be the empty allocation and \(\mathcal U\) the set of all tasks of
\(\Lambda^0\).
\item Repeat:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item Let \(\Lambda'\) be the allocation that \(\alg{Trim}\)
  returns for \(W\) and for \(\Lambda^0\) without the root bundles
  of the tasks outside \(\mathcal U\). Let \(Z'\) be the family of
  its requests, and \(X=W+Z'\).
  \item Compute \(\Lambda_X\) and \(\mathcal A(X)\) by
  \(\alg{Trim}(\Lambda,X)\). If \(\Lambda_X\) serves tasks of
  weight at least \(\kappa/15\), stack \(\Lambda'\), \(\Lambda_X\)
  and \(\mathcal J\) in this order and return the result.
  \item Let \(\mathcal J'=\alg{Augment}\bigl(X+\mathcal A(X),\,
  \mathcal J,\,\mathcal C\cup\mathcal U\bigr)\). If \(\mathcal J'\)
  serves tasks of \(\mathcal C\) of weight at least \(\kappa/15\),
  delete from it the root bundles of the tasks of \(\mathcal U\),
  stack \(\Lambda'\) and the result, and return. Otherwise delete
  from \(\mathcal J'\) the root bundles of the tasks of
  \(\mathcal C\), call the result \(\mathcal J\), and remove from
  \(\mathcal U\) the tasks that \(\mathcal J\) serves.
  \end{enumerate}
\end{enumerate}
If a call of \(\alg{Search}\) at any level returns a separating
vector, return this vector.
\end{algorithm}

The recursion builds \(\mathcal J\) before it is known which new
tasks can be kept. In the stack it nevertheless comes last:
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Allocation & Serves & Fits over\\
\midrule
\(\Lambda'\) & the old tasks still in \(\mathcal U\) & \(W\)\\
\(\Lambda_X\) & the new tasks that survive the trimming & \(X=W+Z'\)\\
\(\mathcal J\) & the old tasks that were moved & \(X+\mathcal A(X)\)\\
\bottomrule
\end{tabular}
\end{center}
The last line is the invariant of the algorithm. A moved task has
to leave room for every request that is protected in \(\Lambda\),
also for those that come into use only in a later round.

A call requires that \(W\) weighs at most a quarter of the tasks
offered. This is why the recursive call is for
\(\mathcal C\cup\mathcal U\) and not for \(\mathcal C\). What is
protected in \(\Lambda\) may weigh more than \(\kappa\), since a
bundle that falls short protects its whole list. But when
step~2(c) is reached, the tasks of \(\mathcal U\) weigh more than
four times as much as those of \(\mathcal C\), and the protected
weight is small against that.

\begin{lemma}[Augmentation]\label{lem:augment}
Suppose that \(\lVert W\rVert\le\kappa/4\) in \cref{alg:augment}.
Then the algorithm returns a separating vector, or a layered
allocation of value \(8\) that fits over \(W\) and serves all
tasks of \(\Lambda^0\) and tasks of \(\mathcal C\) of weight at
least \(\kappa/15\). It makes at most \(2(3n/\kappa)^2\) calls of
\(\alg{Search}\) and polynomial further work for each of them.
\end{lemma}
\begin{proof}
A separating vector ends the computation, so suppose that none is
found. We use induction on \(\kappa\) downwards: a recursive call
will be seen to be for tasks of weight more than \(5\kappa\), and
all tasks together weigh less than \(3n\). In a round let
\(\mu=\lVert\mathcal U\rVert\).

\proofparagraph{The invariant.}
At step~2(b), \(\mathcal J\) serves exactly the moved tasks, has
value \(8\), and fits over \(X+\mathcal A(X)\). This holds at the
start, where \(\mathcal J\) is empty. Suppose that it holds in a
round that goes on to the next. The recursive call was for the
allocation \(\mathcal J\) and the family \(X+\mathcal A(X)\), so
\(\mathcal J'\) fits over this family and serves the moved tasks
and some tasks of \(\mathcal C\cup\mathcal U\). Without its root
bundles for \(\mathcal C\) it serves exactly the tasks that are
moved now. In the next round root bundles are deleted from the
allocation that is trimmed in step~2(a). By
\cref{lem:trim-weights}(i) the family \(Z'\) can only shrink, so
\(X\) shrinks, and by \cref{lem:monotone} so does
\(\mathcal A(X)\). The new \(\mathcal J\) fits over the smaller
family.

\proofparagraph{What is returned.}
By \cref{lem:trim-weights}(i), \(\Lambda'\) fits over \(W\) and
serves all tasks of \(\mathcal U\). By \cref{lem:monotone},
\(\Lambda_X\) fits over \(X=W+Z'\) and its requests lie in
\(\mathcal A(X)\). By the invariant \(\mathcal J\) fits over
\(X+\mathcal A(X)\). So the three can be stacked in step~2(b)
(\cref{lem:stack}), and the result serves the tasks of
\(\mathcal U\), the moved tasks, and tasks of \(\mathcal C\) of
weight at least \(\kappa/15\). In step~2(c), \(\mathcal J'\) fits
over \(X+\mathcal A(X)\), which contains \(W+Z'\). Without its
root bundles for \(\mathcal U\) it serves the moved tasks and
tasks of \(\mathcal C\) of weight at least \(\kappa/15\), and it
can be stacked on \(\Lambda'\).

\proofparagraph{The weight in a recursive call.}
Suppose that step~2(c) is reached. The allocation trimmed in
step~2(a) has root bundles of weight \(\mu\), so by \eqref{eq:old}
\[
   x_0=\lVert X\rVert\;\le\;
   \lVert W\rVert+\frac{\mu+\lVert W\rVert}{15}
   \;\le\;\frac{4\kappa+\mu}{15}.
\]
The root bundles of \(\Lambda\) weigh \(b_0\ge\kappa/3\), and
those that are successful weigh less than \(\kappa/15\). So
\(f_0>4\kappa/15\), and \(x_0\ge2f_0\) by \eqref{eq:new}. Comparing
the two bounds on \(x_0\) we get
\begin{equation}\label{eq:mularge}
    \mu>4\kappa\qquad\text{and}\qquad x_0-f_0<\frac\mu{15}.
\end{equation}
By \eqref{eq:new} and \(b_0\le\kappa\),
\[
  \lVert X+\mathcal A(X)\rVert
  \;\le\;x_0+\frac{b_0}{15}+\frac73(x_0-f_0)
  \;<\;\frac{4\kappa+\mu}{15}+\frac\kappa{15}
       +\frac73\cdot\frac\mu{15}
  \;=\;\frac{3\kappa+2\mu}9\;<\;\frac{\kappa+\mu}4 ,
\]
the last because \(\mu>3\kappa\). So the recursive call, which is
for tasks of weight \(\kappa+\mu\), satisfies the hypothesis of
the lemma. Its other requirements are the invariant.

\proofparagraph{Progress.}
A recursive call serves tasks of \(\mathcal C\cup\mathcal U\) of
weight at least \((\kappa+\mu)/15\). If at least \(\kappa/15\) of
this comes from \(\mathcal C\), the call of step~2(c) returns.
Otherwise more than \(\mu/15\) comes from \(\mathcal U\); these
tasks are moved, and at most \(\frac{14}{15}\mu\) remains. By
\eqref{eq:mularge}, step~2(b) returns once \(\mu\le4\kappa\).
Since \(\mu<3n\) and \(\kappa\ge\omega\), there are \(O(\log n)\)
rounds.

\proofparagraph{The number of searches.}
Let \(\mu_1>\mu_2>\cdots>\mu_l\) be the weights of \(\mathcal U\)
at the recursive calls. Then \(\mu_l>4\kappa\) and
\(\mu_s\ge\frac{15}{14}\mu_{s+1}\), so
\[
   \sum_{s=1}^{l}\Bigl(\frac\kappa{\kappa+\mu_s}\Bigr)^2
   \;\le\;\frac1{16}\sum_{t\ge0}\Bigl(\frac{14}{15}\Bigr)^{2t}
   =\frac{225}{464}<\frac12 .
\]
By induction the recursive calls make at most
\(\sum_s2\bigl(3n/(\kappa+\mu_s)\bigr)^2<(3n/\kappa)^2\) calls of
\(\alg{Search}\), and step~1 makes one more, which is also at most
\((3n/\kappa)^2\). Since
\(\kappa\ge\omega\), this number is polynomial. The allocations
have polynomial size, the families of requests grow by
polynomially many requests at each of the \(O(\log n)\) levels of
the recursion, and all ranks are computed by bipartite matching.
\end{proof}

The recursion stays small for two reasons. One level down, the
weight offered to the search is more than five times as large.
And the successive recursive calls of one call see geometrically
decreasing weights of old tasks, so that their costs can be added
without a factor for the number of rounds.

\subsection{All tasks}\label{sec:all-tasks-proof}

\begin{proof}[Proof of \cref{lem:all-tasks}]
Start with the empty allocation. As long as some task is not
served, apply \cref{lem:augment} with empty \(W\) to the present
allocation and the set of all tasks that are not served. Unless a
separating vector is returned, the weight of the tasks that are
not served drops to at most \(14/15\) of what it was. It is less
than \(3n\) at the start and at least \(\omega\) as long as it is
positive, so \(O(\log n)\) applications suffice. The result fits
over the empty family, so it is feasible.
\end{proof}

With \cref{lem:all-tasks,lem:merge-tasks} the proof of
\cref{lem:grouped}, and with it of \cref{prop:fixed}, is complete.
In the order of their use the procedures are
\[
  \alg{FixedTarget}\;\to\;\alg{Augment}\;\to\;\alg{Search}
  \;\to\;\alg{Bundle},
\]
each calling the next polynomially often, followed by the merging
and the assignment of \cref{lem:halving}. Only the recursion of
\(\alg{Bundle}\) takes more than polynomial time.

\paragraph{The stopping value.}
The difference between \(264\) and \(8\) is now accounted for. A
bundle that is kept needs the value \(8\). The search is asked for
\(8+2z\), so that a bundle is lost in the trimming only to
requests of twice its weight. The stopping value serves two
opposite needs. If the search took much more, the insertions of a
successful call would explain too many failures, and the
inequality at the end of \cref{sec:sources} would fail. If it took
less, a new allocation could be destroyed by old tasks that weigh
too little for the recursive call.

This is also why the same lists are weighed with two discounts.
Among the tasks, a bundle of value \(264\) weighs less than its
entries. Inside a search the discount is \(p=8z\), and there even
the requests of a whole successful call with all its subcalls
weigh at most \(7/20\) of the call (\cref{lem:insert}).

\section{Submodular values and the tradeoff}\label{sec:submodular}

Three things separate \cref{prop:fixed} from the first row of
\cref{thm:alg}. The valuations may be monotone submodular. The
ratio may be traded for running time. And the optimum is not
known. Each needs only a local change. The first concerns nothing
but the value test of \cref{sec:assigned}. The second concerns
only the threshold above which one resource is enough for a
player. The third is a search over polynomially many targets.

A valuation \(f\colon2^{\Rs}\to\mathbb Q_{\ge0}\) is
\emph{monotone} if \(f(S)\le f(S')\) for \(S\subseteq S'\), and
\emph{submodular} if the marginal value
\(f(g\mid S)=f(S\cup\{g\})-f(S)\) does not increase when \(S\)
grows. We assume \(f(\emptyset)=0\); otherwise subtract
\(f_i(\emptyset)\) and give player \(i\) a private resource of this
value. The valuations are given by value oracles. A call of an
oracle counts as one step, and the bit length of the values enters
the running times polynomially.

\begin{theorem}[The first algorithm]\label{thm:first}
Let the valuations be monotone and submodular, and let
\(0\le b\le\lceil\log n\rceil\) be an integer. There is a
deterministic algorithm that gives every player value at least
\(\OPT/2^{16+b}\) in time \(m^{O(1)}n^{O(1+\log n/(b+4))}\).

In particular, the ratio \(2^{16}\) is obtained in time
\(m^{O(1)}n^{O(\log n)}\), and for
\(1/\log n\le\varepsilon\le1\) the ratio
\(2^{16}n^{\varepsilon}\) in time
\(m^{O(1)}n^{O(1/\varepsilon)}\).
\end{theorem}

\subsection{Submodular valuations and the value test}%
\label{sec:valuetest}

Large and small resources are told apart by their values as single
resources: for a target \(T\), a resource \(g\) is large for \(i\)
if \(f_i(\{g\})>T/2^{16}\) and small if
\(0<f_i(\{g\})\le T/2^{16}\). A resource with \(f_i(\{g\})=0\) has
marginal value zero in every set and is ignored. The units are as
before, \(F_i=\sigma f_i/T\), and a set \(S\) of players is
feasible if some allocation gives every player outside \(S\) one
large resource and every \(i\in S\) a set \(A_i\) of small
resources with \(f_i(A_i)\ge T\). If \(\OPT\ge T\) there is a
feasible set: in an optimal allocation a player that holds a large
resource keeps only that one, and every other player holds a set
of value at least \(T\) of resources that are small or ignored.

Sections~4 to~6 used the valuations only through the three
properties of \cref{sec:assigned}: the inequality
\eqref{eq:sublist} for the sublists of a bundle \ref{V1}, a
comparison list worth a quarter of its set \ref{V2}, and the bound
on what the value test refuses \ref{V3}. So it suffices to provide
these three for submodular valuations.

\paragraph{Why a test is needed.}
For additive values a resource had one assigned value, half its
value rounded down to a power of two. Now what a resource adds
depends on what the bundle already holds. A comparison list
credits each of its resources with half of what the resource adds
to those before it, in an order that the search does not know. So
the search has to be ready to take a resource at any value that is
not too large for it, and the same resource may enter a bundle
several times, with different values and in different layers.

Diminishing returns go a long way towards \ref{V1}: a resource
that is credited with what it added when it entered the list adds
at least as much when earlier entries are deleted. The difficulty
is \ref{V3}. Let \(g\) and \(h\) be worth \(1/8\) each and \(1/8\)
together. Suppose that the search takes \(g\) with the assigned
value \(1/64\), because only the layer of that value has room for
it. If \(g\) now counts as part of the bundle, \(h\) adds nothing
and is refused even at the value \(1/16\). The search has gained
\(1/64\) and a comparison list has lost four times as much. The
remedy is to let \(g\) count only as far as it was credited: it
enters the bundle to one eighth. This yields the gain \(1/64\) and
leaves \(h\) seven eighths of its value. The allocation is not
affected by this; the search still asks for the whole resource.

\paragraph{The test.}
Fix a call for a player, and write \(F\) for its valuation in the
units. For a probability distribution \(\mu\) on sets of resources
let
\[
     F(\mu)=\E_{S\sim\mu}F(S)
     \qquad\text{and}\qquad
     F(g\mid\mu)=\E_{S\sim\mu}F(g\mid S).
\]
The call keeps such a distribution, of finite support. At the
start all its mass is on the empty set.
\begin{itemize}
\item The value test accepts the value \(2^{-k}\) for \(g\) if
\(F(g\mid\mu)\ge2^{-k}\).
\item When an entry \((g,2^{-k})\) is appended to the list, go
through the sets \(S\) of the support in order of decreasing
\(F(g\mid S)\) and replace \(S\) by \(S\cup\{g\}\), on all of its
mass or, for the last set, on a part of it, until \(F(\mu)\) has
increased by exactly \(2^{-k}\).
\end{itemize}
The update is possible because adding \(g\) on all the mass would
raise \(F(\mu)\) by \(F(g\mid\mu)\). So \(F(\mu)\) is always the
value of the list. Sets only grow, so no \(F(g\mid\mu)\)
increases, and a value that has been refused stays refused during
the call.

An update adds at most one set to the support. The mass that is
moved for the last set is a quotient of a value still to be gained
by a marginal value, so a common denominator of the masses grows by
a factor of polynomial bit length with every update. A call makes
polynomially many updates, since a pair \((g,k)\) enters its list
once. Hence the test takes polynomial time.

\subsection{What one list can exclude}\label{sec:loss}

Fix a set \(A\). When a resource enters a list, a part of what it
adds may be available in \(A\) as well. The rest reduces what can
still be gained by adding \(A\) afterwards. Over the whole list
this reduction cannot exceed \(F(A)\). Both \ref{V1} and \ref{V3}
are instances of this one remark. We state it with amounts
\(c_a\le1\) and a factor \(\gamma\), which the second algorithm
needs in \cref{sec:submodular-second}; here all amounts are one and \(\gamma\) is
\(1\) or \(2\).

\begin{lemma}[Loss of marginal value]\label{lem:loss}
Let \(\gamma>0\), and let \((g_a,v_a)\), \(a=1,2,\ldots\), be a
list of resources \(g_a\) with numbers \(v_a\ge0\) and amounts
\(c_a\in[0,1]\). Consider a random process that starts with the
empty set and at step \(a\) adds \(g_a\) to the current set with
probability at most \(c_a\), in such a way that the expected
increase of the value at step \(a\) is at least
\(\gamma c_av_a\). Then for every distribution \(\nu\) on sets
\begin{equation}\label{eq:loss}
    \sum_ac_a\bigl(\gamma v_a-F(g_a\mid\nu)\bigr)_{+}
    \;\le\;F(\nu).
\end{equation}
In particular:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item for every set \(J\) of steps,
\(\gamma\sum_{a\in J}c_av_a\le F(\{g_a:a\in J\})\);
\item if \(F(g_a\mid\nu)<d\,v_a\) for all \(a\in J\), where
\(0<d<\gamma\), then
\((\gamma-d)\sum_{a\in J}c_av_a\le F(\nu)\).
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(\nu\) be concentrated on one set \(A\) first. For the current
set \(S\) of the process consider \(F(S\cup A)-F(S)\), the gain
that \(A\) can still bring. It is \(F(A)\) at the start, it never
increases, and it is never negative. When \(g_a\) is added, it
drops by
\[
      F(g_a\mid S)-F(g_a\mid S\cup A).
\]
The expectation of the first term, counted when \(g_a\) is added,
is at least \(\gamma c_av_a\). The second term is at most
\(F(g_a\mid A)\), and \(g_a\) is added with probability at most
\(c_a\). So the expected drop at step \(a\) is at least
\(c_a(\gamma v_a-F(g_a\mid A))_{+}\), and all drops together are
at most \(F(A)\). This is \eqref{eq:loss} for a single set. For a
distribution \(\nu\) average over \(A\sim\nu\); the positive part
of an average is at most the average of the positive parts.

For~(a) take for \(\nu\) the set \(A=\{g_a:a\in J\}\), over which
the resources of \(J\) have marginal value zero, and keep the
steps of \(J\). For~(b) keep the steps of \(J\) as well.
\end{proof}

The update of the value test is such a process with amounts one
and \(\gamma=1\): choose a point of the unit of mass at random and
follow its set. At an update the set receives the resource with
some probability, and the expected increase is the increase of
\(F(\mu)\), which is the assigned value of the entry.

\paragraph{Comparison lists.}
Let \(D\) be a set of small resources of the player, in any order
\(g_1,g_2,\ldots\). The entry of \(g_a\) gets the assigned value
\(2^{-k}\) with
\begin{equation}\label{eq:half}
     2^{-k}\;\le\;\tfrac12F\bigl(g_a\mid\{g_1,\ldots,g_{a-1}\}\bigr)
     \;<\;2^{1-k},
\end{equation}
and a resource whose marginal value is zero gets no entry. A small
resource is worth at most \(1/8\), so \(k\ge4\). The marginal
values add up to \(F(D)\), so the list is worth more than
\(F(D)/4\). This is \ref{V2}. Adding the resources of the list in
their order is a process as in \cref{lem:loss} with amounts one
and \(\gamma=2\), and it involves no chance.

\begin{lemma}[Assigned values]\label{lem:assigned}
With the value test of \cref{sec:valuetest} and the comparison
lists \eqref{eq:half}, the properties \ref{V1}, \ref{V2} and
\ref{V3} hold for monotone submodular valuations.
\end{lemma}
\begin{proof}
\ref{V2} was shown above. For \ref{V1} apply
\cref{lem:loss}(a) to the list of the search, with \(\gamma=1\).
This gives \eqref{eq:sublist} for every sublist, also when a
resource occurs in it more than once. For \ref{V3} apply
\cref{lem:loss}(b) to a comparison list, with \(\gamma=2\), and
take for \(\nu\) the distribution \(\mu\) of the search. A refused
entry has \(F(g_a\mid\mu)<v_a\), so \(d=1\), and the refused
entries of the list are worth at most \(F(\mu)\), which is the
value of the bundle so far.
\end{proof}

The two properties come from the two sides of one inequality. In
\ref{V1} the list of the search is the process and a sublist
supplies the set. In \ref{V3} a comparison list is the process and
the search supplies the distribution. The factor two of
\eqref{eq:half} is what leaves a margin in the second case.
Additive values did not need it there, since their test refuses
nothing; in \eqref{eq:additive} the same factor only keeps the
entries small.

All constants are thus as for additive values, and from here on
the two cases are treated together.

\subsection{The threshold for one resource}\label{sec:threshold}

The target \(T\) has been used in two ways. A player of a feasible
set has small resources of value \(T\), and one resource is enough
for a player when it is worth more than \(T/2^{16}\). We now
separate the two. The comparison keeps its value \(T\), and only
the threshold is lowered. Let \(b\ge0\) be an integer. A resource
\(g\) is now large for \(i\) if
\[
    F_i(\{g\})>2^{-3-b},\qquad\text{that is,}\qquad
    f_i(\{g\})>\frac T{2^{16+b}},
\]
and small if its value is positive and at most this. Feasible sets
are defined with the new notions, and assigned values are
\(2^{-k}\) with \(k\ge4+b\); both \eqref{eq:additive} and
\eqref{eq:half} give such values. For \(b=0\) this is the
algorithm of Sections~4 to~6.

\begin{proposition}[Fixed target and threshold]\label{prop:threshold}
Let \(T>0\) and let \(0\le b\le\lceil\log n\rceil\) be an integer.
The algorithm either reports correctly that \(\OPT<T\), or it
returns an allocation in which every player \(i\) has
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item a resource \(g\) with \(f_i(\{g\})>T/2^{16+b}\), or
\item a bundle of value at least \(\frac54\,T/2^{16}\).
\end{enumerate}
It runs in time \(m^{O(1)}n^{O(1+\log n/(b+4))}\). If no resource
is small for one player and large for another, it runs in
polynomial time.
\end{proposition}
\begin{proof}
\proofparagraph{Correctness.}
Sections~4 to~6 used of the threshold only that an entry is worth
at most \(1/16\), and of the valuations only \ref{V1} to \ref{V3}.
So their proofs apply, with \cref{lem:assigned}. If
\(\OPT\ge T\) there is a feasible set for the new threshold, and
the algorithm returns an allocation. A player with a large
resource has~(i). A player with a small bundle has value at least
\(5/32\) in the units by \cref{lem:halving}, which is~(ii).

\proofparagraph{Running time.}
The estimate \(x\) is updated polynomially often, and between two
updates there are polynomially many searches with polynomially
many root calls each (\cref{lem:augment,lem:search}). A call of
\(\alg{Bundle}\) has \(O(n^3I^2)\) subcalls (\cref{cor:success}).
Each subcall is at a scale larger by at least \(4+b\), and none
starts beyond the scale \(17I\). So the recursion has depth at most
\(17I/(4+b)+1\), and the time is
\(m^{O(1)}(n^3I^2)^{O(1+I/(b+4))}\).

\proofparagraph{The polynomial case.}
Let \(e\) be a request for a resource \(g\) that is large for no
player. In a matching of \(E_c\), \(g\) is free or held by a small
request, since no large request accepts it. In the first case
\(e\) fits, and in the second its circuit consists of the two
requests for \(g\). So no large request lies in the circuit of
\(e\), and \(e\) causes no recursive call. If no
resource is small for one player and large for another, this holds
for every small request. Then a call of \(\alg{Bundle}\) never
calls itself, and all other steps are polynomial.
\end{proof}

\paragraph{Where the tradeoff comes from.}
The loss \(2^b\) is borne only by the players who end with a
single resource; a small bundle is worth as much as before. What
the lower threshold buys is that small resources are worth less.
Every step of a chain of displacements then moves on by at least
\(4+b\) scales, of about \(17\log n\) that are available. This is
the height bound \(d^H\le n\) of \cref{cor:height} again, with
\(d=2^{4+b}\) and \(n^{17}\) in place of \(n\): there a larger
degree forced a shorter path, here a smaller share of one resource
in a bundle forces a shorter chain of recursive calls.

\subsection{The target}\label{sec:target}

\begin{proof}[Proof of \cref{thm:first}]
Fix \(b\). The algorithm of \cref{prop:threshold} may return an
allocation also for a target above the optimum. So it suffices to
try targets of which one is close to the optimum from below. For a
player with a small bundle there is a factor \(5/4\) to spare, and
a geometric sequence of targets will do. For a player with one
large resource there is nothing to spare, but there the targets at
which a resource becomes large can be listed.

Let \(V\) be the largest number such that the players can be
matched to distinct resources that they value at \(V\) or more as
single resources, and \(V=0\) if there is no such matching with
positive values. A monotone submodular valuation with
\(f(\emptyset)=0\) satisfies \(f(A)\le\sum_{g\in A}f(\{g\})\).
So every bundle of an optimal allocation contains a resource of
value at least \(\OPT/m\), and these resources are distinct. Hence
\[
       V\;\le\;\OPT\;\le\;mV .
\]
If \(V=0\), return any allocation. Otherwise apply
\cref{prop:threshold} to all targets in
\[
  \bigl\{V\,(5/4)^{j}:-1\le j\le\lceil\log_{5/4}m\rceil\bigr\}
  \;\cup\;
  \bigl\{2^{16+b}f_i(\{g\}):i\in\Pl,\ g\in\Rs\bigr\}
\]
that are positive, and return the best allocation found.

Let \(T\) be the largest target that is smaller than \(\OPT\). The
first set begins below \(V\) and ends at \(mV\) or above, so
\(\frac54T\ge\OPT\). For the target \(T\) the algorithm returns an
allocation. A player with a small bundle has value at least
\(\frac54T/2^{16}\ge\OPT/2^{16}\). A player with one large
resource \(g\) has \(2^{16+b}f_i(\{g\})>T\). The left side is a
target, so by the choice of \(T\) it is at least \(\OPT\), and the
player has value at least \(\OPT/2^{16+b}\).

There are polynomially many targets, which proves the first
statement. For the second take \(b=0\), and for
\(1/\log n\le\varepsilon\le1\) take
\(b=\lceil\varepsilon\lfloor\log n\rfloor\rceil-1\). Then
\(b<\varepsilon\log n<b+2\), so \(2^b\le n^\varepsilon\) and
\(\log n/(b+4)\le1/\varepsilon\). At \(\varepsilon=1/\log n\) this
is \(b=0\) again.
\end{proof}

The slack between \(5/32\) and \(1/8\) of \cref{sec:grouped} has
gone into the factor \(5/4\) between consecutive targets. So the
search for the target costs nothing in the ratio.

\subsection{Special cases}\label{sec:special}

\begin{corollary}\label{cor:special}
\textup{(i)} Suppose that every resource \(g\) has a value
\(v_g\) such that \(f_i(\{g\})\in\{0,v_g\}\) for all players
\(i\). Then the ratio \(2^{16}\) is obtained in deterministic
polynomial time. This includes the valuations
\(f_i(A)=f(A\cap\Gamma_i)\) for a monotone submodular \(f\) and
sets \(\Gamma_i\) of resources.

\textup{(ii)} Suppose that the valuations are additive with values
\(0\), \(1\), or at least \(K\), for an integer \(K\ge2\). For the
target \(T=K\) and \(b=0\) the algorithm of \cref{prop:threshold}
runs in time \(m^{O(1)}n^{O(1+\log n/\log K)}\).

\textup{(iii)} Generalized max--min degree arborescence on graphs
with \(n\) vertices has a deterministic \(2^{16}\)-approximation in
time \(n^{O(\log n)}\).
\end{corollary}

Case~(i) with additive values is the restricted assignment case of
Santa Claus, for which polynomial-time algorithms with much
smaller constants are known~\cite{AKS15}. For restricted
submodular valuations, \cite{BGR21} gave a randomized
\(O(\log\log n)\)-approximation and \cite{Li26} a constant factor
in expected polynomial time; the statement here is deterministic.
Case~(ii) is the setting of \cref{sec:unit} with any number of
sources. It is polynomial for \(K\ge n^{\varepsilon}\) with a fixed
\(\varepsilon>0\).

\begin{proof}
(i) For every target a resource is large for all players that
value it, or small for all of them. So every call of
\cref{prop:threshold} takes polynomial time.

(ii) If \(K<2^{16}\), one unit is more than \(K/2^{16}\), and a
matching of the players to resources of positive value is
returned if there is one. Otherwise a unit resource has
\(F_i(\{g\})=2^{13}/K\), and by \eqref{eq:additive} its assigned
value is \(2^{-k}\) with \(k=\lceil\log K\rceil-12\ge\frac14\log
K\). So every step of a chain moves on by \(k\) scales, and the
recursion has depth \(O(1+\log n/\log K)\).

(iii) In this problem~\cite{Li26} the edges of a directed graph
have positive weights, some vertices are sinks, and disjoint
\emph{blocks} of vertices are given. One vertex of every block is
to be chosen as a root; the other vertices of the blocks are not
used. The arborescences from the roots must be vertex-disjoint,
their leaves must be sinks, and the smallest total weight of the
tree edges that leave a vertex which is not a sink is to be
maximized. A block that contains a sink is settled by choosing the
sink, so let no block contain one.

Let \(\Lambda\) be the largest total weight of the edges leaving a
vertex. Make a player of every vertex that is not a sink, and a
resource of every vertex outside the blocks. A player \(u\) values
the resource of \(v\) at the weight of the edge \(uv\), and its own
resource, if it has one, at \(\Lambda\). For every block add one
resource fewer than it has vertices, each worth \(\Lambda\) to the
vertices of the block. All other values are zero.

Arborescences of value \(D\) give an allocation of value \(D\): a
vertex with children takes the resources of its children, the
vertices of a block that are not chosen take the resources of the
block, and every other player keeps its own resource. Conversely
let an allocation of value \(D>0\) be given. In every block some
vertex has no resource of the block. It has no resource of its own
either, so it holds resources of out-neighbours of weight at least
\(D\); make it a root with these as children. A child that is not
a sink has lost its own resource and holds resources of
out-neighbours of weight at least \(D\) in turn, and so on. A
resource is held by one player, so the arborescences are disjoint.
Thus the two optima are equal, and \cref{thm:first} applies with
\(b=0\).
\end{proof}

For generalized max--min degree arborescence the algorithm
of~\cite{Li26} is randomized, runs in expected time
\(n^{O(\log n)}\), and loses an additive term of the order of the
largest edge weight besides the constant factor. Here there is no
additive term.

\paragraph{The constant.}
It is NP-hard to approximate Santa Claus within a factor below
two~\cite{BD05}. So an algorithm with a ratio below two and
quasipolynomial running time would decide 3-SAT in time
\(2^{(\log v)^{O(1)}}\) for formulas with \(v\) variables and no
repeated clauses, against fixed-power Weak ETH. The best ratio
that can be obtained in quasipolynomial time therefore lies
between \(2\) and \(2^{16}\), and we do not know where. We have
not tried to make the constant small. The lower bounds of the next
part are about the exponent.

\paragraph{The first algorithm in one paragraph.}
A player without a large resource takes small ones. Each of them
can be freed while all other players keep a large resource,
possibly another one than before; or some player has to give its
large resource up, and is then served in turn, at the next depth.
The search is greedy: it keeps the first entries that it obtains,
and it stops at a fraction of what an optimal allocation would
give. Its analysis compares it with an unknown
allocation: in every layer the requests of that allocation which
do not fit are counted against the requests and the players that
are in their way, and a failure would need more to be in the way
than the search itself can have put there.
Unequal values need a second index for the layers. Several sources
need an estimate of who they are, which failures of the search
correct. And the bundles of different searches are fitted together
because a kept bundle is light and a fresh one is hard to destroy.
The exponent \(\log n\) of the running time is the depth of the
recursion. Part~\ref{part:lower} shows that, under a hypothesis on
3-SAT, no constant ratio can be had with the exponent
\((\log n)^{1-\delta}\). Part~\ref{part:second} shows that for the
ratios \(n^\varepsilon\ge(\log n)^C\) the exponent
\(1/\varepsilon\) can be replaced by \(1/\sqrt\varepsilon\).

\clearpage
\part{Time lower bounds}\label{part:lower}

In this part we build layered graphs on which a tree of large
degree is hard to find. Each construction starts from an instance
of a problem that is assumed to be hard and produces a layered
graph \(G\) with one source, of some height \(H\) and with \(K^H\)
sinks, such that the following holds for a gap \(\alpha\ge2\).
\begin{itemize}
\item \emph{Yes.} If the instance has a solution, then \(G\) has an
arborescence in which every vertex outside \(V_H\) has exactly
\(K\) children. It passes through all sinks.
\item \emph{No.} Otherwise \(G\) has no arborescence of degree
\(K/\alpha\).
\end{itemize}
By \cref{sec:translate} such a graph says as much about
allocations and schedules, and in most of our constructions also
about Steiner trees (\cref{tab:translate}). The constructions
differ in the source problem and in the gap. Above all they differ
in the size of the graph, because a lower bound on the running
time is only as strong as the graph is small.

\Cref{sec:query} presents what the constructions have in common.
Section~\ref{sec:clique} is a first complete reduction, from
Clique; it gives \cref{thm:poly}. Sections~\ref{sec:atsinks}
to~\ref{sec:inner} start from 3-SAT and give
\cref{thm:lower}, together with the bounds for capacities only at
sinks and for directed Steiner tree. Section~\ref{sec:lists}
starts from \(k\) lists and gives \cref{thm:fixed}.

All bounds are stated for deterministic algorithms.
Appendix~\ref{app:variants} shows that they hold for randomized
algorithms as well, under the hypotheses for randomized algorithms
with one-sided error. The notation of this part is listed in
Appendix~\ref{sec:index-lower}.

\section{One query and its cost}\label{sec:query}

Section~\ref{sec:intro-lower} described how the reductions work. A
path writes down a candidate solution of the hard problem. A tree
keeps at most one of the paths that reach a vertex
(\cref{obs:ends}), and the paths that write something false are
made to end at few vertices. Since the graph has to be small, a
vertex cannot hold what a path has written, and the path itself
must be asked what it wrote.

This section makes these things precise: how a graph is given by
what a path writes at each step (\cref{sec:steps}), how it asks
for a bit of a table that it no longer holds
(\cref{sec:encoding}), and what a wrong answer costs, in
particular one that comes late (\cref{sec:cost}). Nothing in it
depends on the source problem. \Cref{sec:balance} then derives the
rough numbers of Section~\ref{sec:intro-lower}.

\subsection{Graphs given by steps}\label{sec:steps}

We describe a layered graph by saying what a path writes at each
step and how much of it the next vertex retains. A vertex is a
\emph{tuple}. For every layer but the last there is a \emph{step}:
a rule that takes a tuple of this layer and a collection of
choices and produces a tuple of the next layer, or rejects. The
graph has an edge between two tuples whenever some choices produce
this transition. We include all such edges, and then discard every
vertex that lies on no path from \(s\) to the last layer. When we
analyze a path we fix, for each of its edges, one collection of
choices that produces it, and call it the \emph{witness} of the
edge.

There are two kinds of choices.
\begin{itemize}
\item \emph{Counted choices.} Every step has a set of exactly
\(K\) of them. A counted choice may consist of auxiliary inputs,
which are defined below, of field elements chosen for a verifier,
or of an index. If a step needs only \(J<K\) such possibilities, a
\emph{copy index} with \(K/J\) values is added, and \(K\) is taken
divisible by every such \(J\). Copy indices are kept in all later
tuples.
\item \emph{Responses.} These are the contents of a table, a
message of a prover, or answers to queries. An answer is never
kept in a tuple. Tables and messages are kept only for a few
steps.
\end{itemize}

The two kinds play different roles in the two cases. In the yes
case we prescribe one response for every tuple and every counted
choice. The paths that follow the prescription have exactly \(K\)
extensions at every step, and once we show that different ones
end at different tuples they form the arborescence we want. In
the no case we cannot prescribe anything. Different responses to
the same counted choice may lead to different tuples, a vertex may
have more than \(K\) out-neighbours, and a tree may use any of
these edges.

The bounds we prove in the no case have the form ``at most a
fraction \(\mu\) of the counted choices leads to a certain
event''. This is a uniform count over the \(K\) choices of a step,
or over the \(K^\ell\) sequences of choices of \(\ell\) consecutive
steps. A tree has no reason to make its choices in these
proportions, and it could use just the few choices that suit it.
The passage from the count to the tree always goes through ends.
We show that the paths in question, below a fixed prefix, end at
no more than \(\mu K^\ell\) distinct vertices. Then
\eqref{eq:fraction} bounds their share in a tree of degree
\(K/\alpha\) by \(\mu\alpha^\ell\), and \cref{lem:charging} does
the same for a sum over prefixes.

\subsection{An encoding for one query}\label{sec:encoding}

Suppose that a path writes a table \(S\) and is asked later for one
of its bits, \(S(x)\). The table itself cannot be kept, so the path
is asked to supply the bit. We keep a short record of \(S\) that is
made with the help of a counted choice. The record need not reveal
the bit. It is enough that, as the counted choice varies, a wrong
answer leaves only half as many possible results as a correct one.

\begin{definition}[Encoding for one query]\label{def:encoding}
Let \(\lambda\ge2\) and \(\kappa\ge1\) be integers. An
\emph{encoding for one query} of tables of length \(\lambda\) with
inputs of length \(\kappa\) consists of a map
\((S,\omega)\mapsto\Enc_S(\omega)\), defined for
\(S\in\{0,1\}^\lambda\) and \(\omega\in\{0,1\}^\kappa\), and of
maps \(\Out_{x,c}\) with values in \(\{0,1\}^\kappa\), one for
every address \(x\) of a bit of \(S\) and every bit \(c\), such
that for all \(S\), \(x\) and \(c\) the map
\[
    \omega\;\longmapsto\;\Out_{x,c}\bigl(\Enc_S(\omega)\bigr)
\]
is a permutation of \(\{0,1\}^\kappa\) if \(c=S(x)\), and has an
image of size \(2^{\kappa-1}\) if \(c\ne S(x)\).
\end{definition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \foreach \x in {0,2.6,5.2,9.4,12.0} {\fill[navy] (\x,0) circle (1.8pt);}
  \draw[navy,line width=.6pt,->] (0,0) -- (2.5,0);
  \draw[navy,line width=.6pt,->] (2.6,0) -- (5.1,0);
  \draw[navy,line width=.6pt] (5.2,0) -- (6.3,0);
  \draw[navy,line width=.6pt,densely dotted] (6.3,0) -- (8.3,0);
  \draw[navy,line width=.6pt,->] (8.3,0) -- (9.3,0);
  \draw[navy,line width=.6pt,->] (9.4,0) -- (11.9,0);
  \node[above] at (1.3,0.05) {response \(S\)};
  \node[above] at (3.9,0.05) {counted \(\omega\)};
  \node[above] at (10.7,0.05) {response \(c\)};
  \node[below,align=center] at (2.6,-0.15) {keeps\\\(S\)};
  \node[below,align=center] at (5.2,-0.15) {keeps\\\(\Enc_S(\omega)\)};
  \node[below,align=center] at (9.4,-0.15) {is asked\\for \(S(x)\)};
  \node[below,align=center] at (12.0,-0.15)
        {keeps\\\(\Out_{x,c}(\Enc_S(\omega))\)};
  \draw[slate,line width=.4pt] (0,0.95) -- (0,1.1) -- (2.6,1.1) -- (2.6,0.95);
  \node[above,slate] at (1.3,1.1) {the prefix \(p\) fixes \(S\)};
  \draw[slate,line width=.4pt] (2.75,0.95) -- (2.75,1.1) -- (12.0,1.1) -- (12.0,0.95);
  \node[above,slate] at (7.4,1.1)
        {\(\ell\) steps: \(K^\ell\) sequences of counted choices};
\end{tikzpicture}
\caption{One query. The table is written before the auxiliary
input is chosen, and the answer comes later. As \(\omega\) varies,
a correct answer gives \(2^\kappa\) outputs and a wrong one
\(2^{\kappa-1}\).}\label{fig:query}
\end{figure}

We call \(\omega\) the \emph{auxiliary input}, \(\Enc_S(\omega)\)
the \emph{encoding}, and \(\Out_{x,c}(\Enc_S(\omega))\) the
\emph{output} for the query \(x\) and the answer \(c\). A path uses
an encoding as follows (\cref{fig:query}).
\begin{enumerate}
\item It writes \(S\) as a response. The next tuple contains
\(S\).
\item In the following step it chooses \(\omega\) as a counted
choice, and the tuple keeps \(\Enc_S(\omega)\) in place of \(S\).
\item When it is asked for \(S(x)\), it gives a bit \(c\) as a
response, and the tuple keeps the output in place of the encoding.
The bit \(c\) is not kept.
\end{enumerate}
So an encoding serves for one query, and a table that is asked
about several bits is encoded several times, with separate
inputs. All our encodings contain their auxiliary input. If a
construction decides not to ask after all, it \emph{releases} the
encoding by keeping only this input.

With correct answers the output determines the input, so paths
that differ in a counted choice still end at different tuples.
This is what the yes case needs. A wrong answer loses one bit. To
lose \(p_0\) bits we encode the table \(p_0\) times with separate
inputs and apply the same answer to all of the encodings.

\paragraph{An elementary encoding.}
Let \(\lambda=a^2\), and regard \(S\) as an \(a\times a\) matrix
over \(\FF_2\). For \(\omega\in\FF_2^a\) let
\(\Enc_S(\omega)=(\omega,S\omega)\). For the entry \(x=(u,j)\) and
the answer \(c\), the output \(y\in\FF_2^a\) is given by
\(y_i=\omega_i\) for \(i\ne j\) and
\begin{equation}\label{eq:matrix}
   y_j\;=\;(S\omega)_u+(1-c)\,\omega_j
      \;=\;\sum_{i\ne j}S_{ui}\,\omega_i+(S_{uj}+1-c)\,\omega_j .
\end{equation}

\begin{lemma}[Elementary encoding]\label{lem:elementary}
For \(\lambda=a^2\) these maps are an encoding for one query, with
inputs of length \(a\) and encodings of length \(2a\).
\end{lemma}
\begin{proof}
All coordinates of \(\omega\) except \(\omega_j\) are copied to the
output. In \eqref{eq:matrix} the coefficient of \(\omega_j\) is one
if \(c=S_{uj}\), and then \(\omega_j\) can be recovered as well. If
\(c\ne S_{uj}\) the coefficient is zero. The output is then a
function of the \(a-1\) copied coordinates, and determines them.
\end{proof}

The inputs of this encoding have length \(\sqrt\lambda\). That is
enough for the reduction from Clique in Section~\ref{sec:clique},
where the tables are small. The reductions from 3-SAT must keep
records of many tables at once, and Section~\ref{sec:atsinks}
brings in an encoding with much shorter inputs.

\paragraph{The table comes first.}
\Cref{def:encoding} speaks about a fixed table and a varying
input. So it can be used only if the path commits to the table
before the input is chosen. This is not a formality. Take a row
\((S_1,S_2)\) of a matrix as above and ask for its second entry.
For the row \((1,1)\) the correct answer gives the output
\((\omega_1,\omega_1+\omega_2)\) and the wrong answer gives
\((\omega_1,\omega_1)\), which takes two values instead of four.
Now let the row be chosen after \(\omega\), as
\((S_1,S_2)=(\omega_2,1)\). The answer zero is still wrong, but by
\eqref{eq:matrix} the output is \((\omega_1,\omega_1\omega_2)\),
which takes three values.

In every construction, therefore, a wrong answer is charged to a
prefix that fixes the table before its inputs are chosen. Mostly
the prefix contains the table. In Section~\ref{sec:inner} it need
not: there a table may still have to be written, and interpolation
fixes what it must be on the extensions that are charged to the
prefix (\cref{lem:kept}).

\subsection{The cost of a wrong answer}\label{sec:cost}

A path is usually asked for many bits at once, about several
tables, and what it gives is a \emph{report}: a string of answers.
The next lemma counts the results of all wrong reports together.
Note that the report may depend on the inputs in an arbitrary
way.

\begin{lemma}[Outputs of a report]\label{lem:report}
Let \(I\) be a finite set, and for \(i\in I\) let \(S_i\) be a
table and \(x_i\) an address; the same table may occur for several
\(i\). Take an encoding for one query, and encode each \(S_i\)
with \(p_0\) inputs
\(\omega_{i,1},\ldots,\omega_{i,p_0}\in\{0,1\}^\kappa\). For
\(c\in\{0,1\}^I\) and \(\omega=(\omega_{i,j})\) let
\[
   Y_c(\omega)=\Bigl(\Out_{x_i,c_i}\bigl(\Enc_{S_i}(\omega_{i,j})\bigr)
               \Bigr)_{i\in I,\ 1\le j\le p_0}
\]
be the joint output for the report \(c\). It is a string of
\(\kappa|I|p_0\) bits.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If \(c_i=S_i(x_i)\) for all \(i\), then \(Y_c\) is a
permutation of \(\{0,1\}^{\kappa|I|p_0}\).
\item If \(c_i\ne S_i(x_i)\) for exactly \(e\) indices \(i\), then
\(Y_c\) takes \(2^{-p_0e}\cdot2^{\kappa|I|p_0}\) values.
\item Let \(C\) be a set of at most \(2^b\) reports, each of them
wrong in at least \(e\) positions. Then the joint outputs
\(Y_c(\omega)\) with \(c\in C\) and arbitrary \(\omega\) are at
most \(2^{\,b-p_0e}\cdot2^{\kappa|I|p_0}\) different strings.
\end{enumerate}
\end{lemma}
\begin{proof}
\(Y_c\) acts on each input separately. By \cref{def:encoding} it
is a permutation on \(\omega_{i,j}\) if \(c_i\) is correct, and has
an image of half the size if \(c_i\) is wrong. This gives (a)
and~(b), and (c) is the union over \(C\).
\end{proof}

\paragraph{How the lemma is used.}
Let a prefix \(p\) fix the tables \(S_i\), and let the
inputs be among the counted choices of the next \(\ell\) steps, at
the end of which the report is given for fixed addresses. The
tuple reached then contains the joint output. In our
constructions its other components are determined by \(p\) and by
the remaining counted choices of these steps, or they are outputs
for tables written after \(p\), which take no more values than
their inputs have. An encoding of such a table must not be left
over at the end of the \(\ell\) steps: it is longer than its
input, and through its table it could record inputs that were
chosen before. It has to be turned into an output, or released.
Then the extensions of \(p\) with a report from \(C\) end in at
most
\begin{equation}\label{eq:report-ends}
       2^{\,b-p_0e}\,K^{\ell}
\end{equation}
distinct vertices. Each construction verifies this for its own
tuples.

\paragraph{The cost of a delay.}
By \eqref{eq:fraction} and \eqref{eq:report-ends}, in an
arborescence of degree \(K/\alpha\) at most a fraction
\(2^{\,b-p_0e}\alpha^\ell\) of the extensions of \(p\) by \(\ell\)
steps give a report from \(C\). For this to be small we need
\begin{equation}\label{eq:delay}
        p_0\,e\;>\;b+\ell\log\alpha .
\end{equation}
Consider a single queried bit, where \(e=1\) and \(b\) is small.
Then \(p_0\) must exceed \(\ell\log\alpha\): the number of inputs
for a bit grows with the number of steps between its inputs and
its answer. Waiting is expensive, and it is more expensive for a
larger gap. The inputs are counted choices, so the degree \(K\)
grows with them, and with \(K\) grows the graph.

There are two ways to keep \eqref{eq:delay} affordable, and the
constructions use both. One is to shorten the delay by asking
earlier. The other is to make every wrong report wrong in many
positions at once, so that \(e\) is large. For this the tables are
values of a polynomial of low degree, queried along a curve or
across a group of tables: a report that is wrong somewhere is then
wrong at many of the queried points.

\subsection{What a construction must balance}\label{sec:balance}

We end with the accounting that guides the reductions from 3-SAT.
Section~\ref{sec:intro-lower} gave its outcome; with
\eqref{eq:delay} we can say where the numbers come from. The
accounting is heuristic and omits factors \(v^{o(1)}\); the precise
statements are in the sections that follow.

Let the formula have \(v\) variables, and let the gap \(\alpha\) be
a constant. On a graph with \(\log n=v^{1/2+o(1)}\) a running time
of \(n^{O((\log n)^{1-\delta})}\) would decide 3-SAT in time
\(2^{O(v^{1-\delta/2+o(1)})}\), which fixed-power Weak ETH excludes.
So we aim at a graph whose vertices hold about \(\sqrt v\) bits.

A path of \(H\) steps can write the assignment in tables of
\(v/H\) bits. A vertex must hold the current table and, for each
earlier step, a record of its counted choice: the outputs made
from its inputs, and its copy index. That is about \(\log K\) bits
per step, so
\begin{equation}\label{eq:size}
      \log n\;\approx\;\frac vH+H\log K .
\end{equation}
A larger height allows smaller tables. But by \eqref{eq:delay} the
inputs of a step, and hence \(\log K\), grow with the time for
which tables wait to be queried.

\paragraph{Answers at the sinks.}
In Section~\ref{sec:atsinks} the path writes \(r\) rows of about
\(v/r\) bits, and all queries are answered in the last layer. The
first row waits about \(r\) steps, so \(\log K\) is about \(r\),
and \eqref{eq:size} gives \(v/r+r^2\) bits. With \(r=v^{1/3}\) this
is \(\log n\approx v^{2/3}\), and what is excluded is the running
time \(n^{O((\log n)^{1/2-\delta})}\). This is the exponent of the
relaxed problem (\cref{thm:sinks-intro}), as it must be: a proof
that counts only sinks holds with capacities only at sinks.

\paragraph{Answers at intermediate layers.}
Section~\ref{sec:inner} uses both ways of keeping
\eqref{eq:delay} affordable. The queries begin while the path is
still writing, and the ends are counted at the layer of the
answer; this uses what the relaxation gives up, that the vertices
of an intermediate layer are distinct. Some queries must still
wait for almost the whole height, and for these one wrong answer
is made to contradict many tables at once, so that \(e\) is large.
With \(h\) levels of this idea a vertex holds about
\(v/r^h+r^{h+1}\) bits. With \(r=v^{1/(2h+1)}\) this is
\(\log n\approx v^{(h+1)/(2h+1)}\), which excludes the running time
\(n^{O((\log n)^{h/(h+1)-\delta})}\). As \(h\) grows we obtain the
first row of \cref{thm:lower}.

In both constructions \(H\log n\) is about \(v\). So the running
time \(n^{O(H)}\) of the greedy search is, on these graphs, on the
scale of trying all assignments. What changes from one
construction to the other is how much a vertex must remember.

\paragraph{Larger gaps, and other sources.}
For ratios beyond a constant, Section~\ref{sec:larger} returns to
the first construction and lets the loss of sinks below a prefix
grow. A degree requirement turns a loss of \(2^A\) into a gap of
only about \(2^{A/H}\), whereas a Steiner tree gets the whole of it
(\cref{lem:charging,lem:steiner}). This is why the exponent
excluded for directed Steiner tree in \cref{thm:dst} is the square
of the one for Santa Claus in \cref{thm:lower}.

Two reductions do not start from 3-SAT. The one from Clique in
Section~\ref{sec:clique} comes first, because it is the shortest:
its tables are single edges, its height depends only on the size
of the clique, and the elementary encoding suffices. The other, in
Section~\ref{sec:lists}, is for a constant \(\varepsilon\). There
the running times in question are polynomials, fixed-power Weak
ETH says nothing about their degrees, and the reduction starts
from \(k\) lists.

\section{A first reduction: Clique}\label{sec:clique}

A clique of size \(k\) is a small object: \(k\) vertices of a graph
\(G_0\) on \(N\) vertices. A path can write it down in
\(\binom k2\) steps, one edge at a time, and the height of the
resulting graph depends on \(k\) alone. The number \(N\) affects only
how many vertices a layer has. This makes the reduction from Clique the
shortest instance of the method of \cref{sec:query}. It needs the
elementary encoding and nothing else.

Its consequence is \cref{thm:poly}: a polylogarithmic approximation
in polynomial time, for any of our problems, would make Clique
fixed-parameter tractable. The time lower bounds of the later
sections exclude such an approximation as well, under fixed-power
Weak ETH. Here the assumption is \(\FPT\ne\Wone\) instead, and
\cref{sec:clique-cons} says what each of the two assumptions
gives.

In this section \(N\) and \(k\) belong to the instance of Clique,
and \(n\) is the number of vertices of the layered graph we
construct. A large dependence on \(k\) is affordable. What matters
is that the power of \(N\) in the size of the graph does not depend
on \(k\).

\begin{theorem}[Reduction from Clique]\label{thm:clique}
Given a graph \(G_0\) on \(N\) vertices and \(3\le k\le N\), let
\(r=\binom k2\). In time \(2^{O(k^8\log^4(2k))}N^{O(1)}\) one can
construct a layered graph \(G\) with one source, of height
\(H=r+2\) and with exactly \(K^H\) sinks, and integers \(K\) and
\(g\) such that \(2^g\) divides \(K\) and the following holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If \(G_0\) has a clique of size \(k\), then \(G\) has an
arborescence in which every vertex outside \(V_H\) has exactly
\(K\) children. It contains every sink.
\item Otherwise the terminal paths of \(G\) can be assigned to
proper prefixes of positive length in such a way that the paths
assigned to a prefix of length \(i\) end in at most
\(2^{-8gH}K^{H-i}\) distinct sinks. In particular \(G\) has no
solution of degree \(K/2^g\), even with capacities only at sinks.
\end{enumerate}
If \(n\) is the number of vertices of \(G\), then
\(g\ge c\log n/(H^4\log^2(2H))\) for an absolute constant
\(c>0\). If \(k\le(\log N)^{1/9}\), the construction takes time
polynomial in \(N\).
\end{theorem}

\subsection{The idea}\label{sec:clique-idea}

Think of a clique as an assignment of vertices of \(G_0\) to \(k\)
\emph{positions}. Fix an order of the \(r\) pairs of positions. For
each pair the path chooses an oriented edge of \(G_0\), proposing
its tail for the first position of the pair and its head for the
second. Each position is then proposed \(k-1\) vertices. If they
agree at every position, the \(k\) vertices form a clique, and
every clique arises in this way. If \(G_0\) has no edge we give it
one, which changes nothing since \(k\ge3\).

A vertex of \(G\) cannot remember all the edges until the end.
That would take \(N^{\Theta(r)}\) vertices in one layer, and we
need an exponent that does not depend on \(k\). So every vertex of
\(G_0\) gets a binary codeword, and of an edge chosen earlier the
path keeps only encodings of the codewords of its two ends. In the
last step the same locations are queried in every codeword, and
one common string of answers is demanded for all occurrences of a
position.

If two different vertices were proposed for a position, their
codewords differ in a quarter of their bits. Then one of two
things happens. Either the queried locations hit many of these
differences. The common answers are then wrong many times for one
of the two occurrences, and \cref{lem:report} leaves few outputs
for that edge. Or the queried locations avoid almost all the
differences, and only few choices of locations do that. Either way
few sinks are reached below the prefix from which we count, and the
two cases count from different prefixes. Every sink can be reached
from the source, in both cases; what is bounded is what one prefix
leads to.

\subsection{The construction}\label{sec:clique-graph}

\paragraph{Parameters.}
A codeword is cut into \(t\) square matrices of side \(a\), and one
bit is queried in each matrix. Many matrices make it likely that
two different vertices are told apart many times. The side is
chosen so large that the encodings of all \(r\) edges together
take the space of a constant number of codewords. Let
\[
   L_k=\lceil\log(4k)\rceil,\qquad p_0=4096\,kL_k,\qquad a=rp_0,
   \qquad\lambda=a^2 ,
\]
so that \(\lambda\) is the number of bits of a matrix. Let \(t\) be
the least multiple of \(128H\) with
\(t\ge\max\{128HL_k^2,\ 8\lceil\log N\rceil/\lambda\}\), and let
\[
   g=\frac{t}{128H},\qquad\theta=\frac1{1024\,kL_k},\qquad
   R=2^{2tp_0a},\qquad Q=\lambda^{t},\qquad K=RQ .
\]
We will see that \(R\) counts the auxiliary inputs of one edge and
\(Q\) the choices of the queried locations. An edge will be called
bad if at least \(\theta t\) of its answers are wrong. Two
relations are used throughout:
\begin{equation}\label{eq:clique-relations}
    p_0\,\theta=4\qquad\text{and}\qquad gH=\frac t{128}.
\end{equation}
The first says that \(\theta t\) wrong answers cost \(4t\) bits of
output. The second is the total loss in bits that the gap \(2^g\)
may cause over the \(H\) layers.

\paragraph{Codewords.}
Give each vertex of \(G_0\) a binary codeword of length
\(\lambda t\) such that any two codewords differ in at least a
quarter of their bits. A greedy choice finds them in time
\(2^{O(\lambda t)}\): a Hamming ball of radius \(\lambda t/4\)
contains fewer than \(2^{7\lambda t/8}\) words, and
\(N\le2^{\lambda t/8}\) by the choice of \(t\).

\paragraph{Encodings.}
Write each codeword as \(t\) matrices of size \(a\times a\), and
use the elementary encoding of \cref{lem:elementary} with \(p_0\)
auxiliary inputs for every matrix. An edge has two codewords,
hence \(2t\) matrices. Its inputs are \(2tp_0\) vectors of
\(\FF_2^a\), which gives \(R\) possibilities, and its encodings
take \(4tp_0a\) bits. Since \(a=rp_0\), the encodings of all \(r\)
edges together take \(4\lambda t\) bits.

A \emph{query} chooses one entry in each of the \(t\) matrices.
There are \(Q\) queries. The same query is applied to every
codeword.

\paragraph{The steps.}
The graph has \(r+2\) steps, in the sense of \cref{sec:steps}.
\begin{enumerate}
\item From \(s\), the path chooses an oriented edge of \(G_0\) for
the first pair of positions, as a response. The counted choice is
a copy index with \(K\) values.
\item For \(i=1,\ldots,r\), the path chooses the auxiliary inputs
of the edge of the \(i\)-th pair, and the tuple keeps the
encodings in place of the edge. If \(i<r\), the path also chooses
an oriented edge for the next pair, as a response. The counted
choice consists of the inputs, with \(R\) possibilities, and a
copy index with \(Q\) values.
\item The path chooses a query. As a response it gives a string of
\(t\) answers for each of the \(k\) positions. The string of a
position is used for all \(k-1\) occurrences of the position. All
encodings are replaced by their outputs. The counted choice
consists of the query and a copy index with \(R\) values.
\end{enumerate}
A tuple of the last layer consists of the copy indices, the query,
and the outputs. There are \(K\cdot Q^r\cdot R\) tuples of copy
indices, \(Q\) queries, and \(R^r\) tuples of outputs. This makes
\(K^{r+2}=K^H\) tuples. Not all of them need be reachable when
\(G_0\) has no clique. To have the same sinks in both cases, we add
for each of these tuples a path of length \(H\) from \(s\) through
new vertices, and call these the \emph{additional paths}. Now
\(G\) has exactly \(K^H\) sinks.

\subsection{Cliques give trees}\label{sec:clique-yes}

Let \(G_0\) have a clique of size \(k\), and assign its vertices to
the positions. For every pair we prescribe the oriented edge
between the two assigned vertices, and in the last step the
correct answers. This is possible because all occurrences of a
position have the same codeword. Every path that follows the
prescription has \(K\) extensions at every step.

Different such paths end at different tuples. Before the last step
a tuple contains the copy indices and the encodings, and an
encoding contains its inputs. In the last step the answers are
correct, so for each query the outputs determine the inputs by
\cref{lem:report}(a). The paths therefore form an arborescence in
which every vertex outside \(V_H\) has exactly \(K\) children. It
has \(K^H\) leaves, which are all sinks.

\subsection{Without a clique: few sinks below a prefix}%
\label{sec:clique-no}

Suppose that \(G_0\) has no clique of size \(k\). Consider a
terminal path that is not an additional path, with its witnesses.
If every position were proposed the same vertex each time, these
\(k\) vertices would form a clique. So two different vertices were
proposed for some position. At each
location of the query where their codewords differ, the common
answer is wrong for at least one of the two occurrences.

For each edge on the path, compare its \(2t\) answers with the
queried entries of its two codewords. The edge is \emph{bad} if at
least \(\theta t\) of the answers are wrong. We assign terminal
paths to prefixes as follows.
\begin{itemize}
\item If the path has a bad edge, let the edge of the \(i\)-th
pair be the first one. The path is assigned to its prefix of
length \(i\). This prefix contains the bad edge but not yet its
auxiliary inputs.
\item If the path has no bad edge, it is assigned to its prefix of
length \(r+1\). This prefix contains all edges, and the query is
not yet chosen.
\item An additional path is assigned to its prefix of length one.
\end{itemize}

\paragraph{Errors on edges that are not bad.}
An edge that is not bad may still have wrong answers. Counting
them edge by edge would cost a factor for each of the \(r\) edges,
which is too much. We count one string for each of the \(k\)
positions instead. Take a set of positions and choose for each of
them one occurrence on an edge that is not bad. Once these edges
and the query are fixed, the string of answers of each of these
positions differs in fewer than \(\theta t\) places from a known
string. So the number of possibilities for the answers of all
these positions together is at most
\begin{equation}\label{eq:ball}
    \Bigl(\sum_{j\le\theta t}\binom tj\Bigr)^{k}
    \;\le\;\Bigl(\frac e\theta\Bigr)^{k\theta t}\;\le\;2^{t/32}.
\end{equation}
The last step uses \(k\theta=1/(1024L_k)\) and
\(\log(e/\theta)\le12+\log k+\log L_k\le32L_k\).

\begin{lemma}[A bad edge]\label{lem:bad-edge}
For \(1\le i\le r\), the terminal paths assigned to a prefix of
length \(i\) by the first rule end in at most \(2^{-t}K^{H-i}\)
distinct sinks.
\end{lemma}
\begin{proof}
The prefix fixes the edges of the first \(i\) pairs and the
encodings of the first \(i-1\). Fix a query. The positions that
occur before the \(i\)-th pair occur on edges that are not bad, so
by \eqref{eq:ball} there are at most \(2^{t/32}\) possibilities for
their answers. These determine the outputs of the first \(i-1\)
edges.

For the \(i\)-th edge we allow every report with at least
\(\theta t\) wrong answers. There are at most \(2^{2t}\) reports,
and the edge is fixed before its inputs are chosen. By
\cref{lem:report}(c) its outputs are limited to a fraction
\(2^{\,2t-p_0\theta t}=2^{-2t}\) of the \(R\) strings, where we
used \eqref{eq:clique-relations}. For each later edge we allow all
\(R\) output strings. This covers every way in which later choices
may depend on earlier inputs.

It remains to count the queries and the copy indices that the
prefix does not fix. The number of sinks is at most
\[
   \underbrace{Q^{\,r-i+1}R}_{\text{copy indices}}\cdot
   \underbrace{Q}_{\text{queries}}\cdot
   \underbrace{2^{t/32}\cdot2^{-2t}R\cdot R^{\,r-i}}_{\text{outputs}}
   \;\le\;K^{H-i}\,2^{-t}. \qedhere
\]
\end{proof}

\begin{lemma}[No bad edge]\label{lem:no-bad-edge}
The terminal paths assigned to a prefix of length \(r+1\) end in
at most \(2^{-3t/32}K\) distinct sinks.
\end{lemma}
\begin{proof}
The prefix fixes all edges and their encodings. Choose a position
for which two different vertices were proposed, and for
\(1\le j\le t\) let \(\beta_j\) be the fraction of the entries in
which their \(j\)-th matrices differ. The codewords differ in a
quarter of their bits, so \(\sum_j\beta_j\ge t/4\).

For a query let \(Z\) be the number of matrices in which the
queried entry tells the two vertices apart. Each of them forces a
wrong answer on one of the two edges, and neither edge is bad, so
\(Z\le2\theta t\). We count the queries with this property.
Choose the \(t\) entries independently and uniformly. By Markov's
inequality for \(2^{-Z}\), the fraction of the \(Q\) queries with
\(Z\le2\theta t\) is at most
\[
   2^{2\theta t}\,\E\,2^{-Z}
   =2^{2\theta t}\prod_{j=1}^{t}\Bigl(1-\frac{\beta_j}2\Bigr)
   \;\le\;2^{2\theta t}\Bigl(\frac78\Bigr)^{t}\;<\;2^{-t/8},
\]
by the inequality between the arithmetic and the geometric mean,
and because \(2\theta t\le t/6144\).

For each of these queries, every position occurs on an edge that
is not bad, so \eqref{eq:ball} leaves at most \(2^{t/32}\)
possibilities for all answers, and the answers determine the
outputs. With the \(R\) values of the last copy index this gives at
most \(RQ\,2^{-t/8+t/32}\) sinks.
\end{proof}

The uniform choice of the entries is only a way of counting
queries. Nothing is assumed about how often a tree uses a
particular query (\cref{sec:steps}).

\begin{proof}[Proof of \cref{thm:clique}]
Part~(a) was shown in \cref{sec:clique-yes}. For part~(b), by
\cref{lem:bad-edge,lem:no-bad-edge} the terminal paths assigned to
a prefix of length \(i\) end in at most \(2^{-t/16}K^{H-i}\)
distinct sinks. This also holds for the prefix of an additional
path, which leads to one sink. By \eqref{eq:clique-relations},
\(t/16=8gH\). If there were a solution of degree \(K/2^g\) with
capacities only at sinks, \cref{lem:charging} would give
\[
   1\;\le\;\sum_{i=1}^{H-1}2^{-t/16}\,2^{\,g(H-i)}
     \;\le\;H\,2^{-t/16+gH}\;=\;H\,2^{-7t/128}\;<\;1 .
\]

A vertex of \(G\) consists of the current edge, the encodings of
the earlier edges and the copy indices, and in the last layer of
the query and the outputs. This takes \(O(\lambda t)\) bits. We
list the tuples and test all pairs in consecutive layers, in the
last step with all strings of answers, in time
\(2^{O(\lambda t)}\). Now
\[
     \lambda=O(k^6L_k^2)\qquad\text{and}\qquad
     \lambda t=O(k^8L_k^4+\log N).
\]
So \(\log n=O(\lambda t)=O(H^4\log^2(2H)\cdot g)\), and
\(\lambda t=O(\log N)\) if \(k\le(\log N)^{1/9}\).
\end{proof}

The proof uses of \(t\) only that it is a multiple of \(128H\) and
at least \(\max\{128HL_k^2,8\lceil\log N\rceil/\lambda\}\). So
\cref{thm:clique} holds for every such \(t\), with a running time
of \(2^{O(\lambda t)}\).

\subsection{What a polynomial-time algorithm would give}%
\label{sec:clique-cons}

\begin{theorem}\label{thm:four}
If there is a deterministic polynomial-time algorithm of one of the
following kinds, then one can decide whether a graph on \(N\)
vertices has a clique of size \(k\) in time
\(2^{O(k^8\log^4(2k))}N^{O(1)}\).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item A polylogarithmic approximation for single-source layered
MMDA, with capacities at all vertices or only at sinks.
\item A polylogarithmic approximation for Santa Claus with values
in \(\{0,1,K\}\) whose pairs of value \(K\) form a matching.
\item A polylogarithmic approximation for directed Steiner tree,
even on layered graphs with unit costs and at most three incident
edges at each vertex.
\item A \((2-\eta)\)-approximation for makespan minimization on
unrelated machines, for some fixed \(\eta>0\), even with
processing times in \(\{1,K,\infty\}\).
\end{enumerate}
Here \(K\) is part of the input.
\end{theorem}

This contains \cref{thm:poly}. \Cref{sec:makespan} adds to
(4) that every job may be restricted to three machines and that a
solution of the configuration LP may be given with the input.

\begin{proof}
Apply \cref{thm:clique} to \((G_0,k)\). We have
\(\log n=O(\lambda t)\) with \(\lambda=O(k^6L_k^2)\) and
\(t=128Hg\), and \(g\ge L_k^2\). Hence
\(\log\log n=O(\log k+\log g)=o(g)\) as \(k\) or \(N\) grows. So
\(2^g\) exceeds any fixed power of \(\log n\) for all but finitely
many instances, and these are solved by enumeration. The
constructions below increase the size by at most a fixed
polynomial, so the same holds for the logarithm of the new size.

For MMDA, also with capacities only at sinks, an algorithm with a
ratio below \(2^g\) returns a degree above \(K/2^g\) in case~(a),
which is impossible in case~(b). For Santa Claus the same test
applies to the allocation instance of \((G,K)\), by
\cref{prop:alloc}. For makespan we use the schedule instance and
\cref{prop:sched}: the optimum is \(K\) in case~(a) and more than
\((2-2^{-g})K\) in case~(b), and \(2^{-g}<\eta\) for all but
finitely many instances.

For directed Steiner tree we take the sinks as terminals and apply
\cref{lem:steiner} with \(A=8gH\), and then \cref{prop:ports}. No
cost exceeds \(K^{H}\), which is the number of sinks. The optimum
is at most \(2c\,HK^H\) in case~(a) and at least
\(c\,2^{8gH}K^H\) in case~(b). The ratio \(2^{8gH}/(2H)\) of the
two bounds exceeds \(2^g\).

In each case the time is that of \cref{thm:clique} plus a
polynomial in \(n=2^{O(\lambda t)}\).
\end{proof}

\paragraph{The assumption on Clique.}
To exclude the algorithms of \cref{thm:four} it suffices to assume
that Clique has no polynomial-time algorithm on the instances with
\(k\le(\log N)^{1/9}\). Both \(\FPT\ne\Wone\) and fixed-power Weak
ETH imply this, for different reasons.

Outside this range \(N<2^{k^9}\), and exhaustive search takes a
time that is bounded in terms of \(k\). So a polynomial-time
algorithm in the range would make Clique fixed-parameter tractable.
Clique is complete for \(\Wone\)~\cite{df}, so this would give
\(\FPT=\Wone\).

For fixed-power Weak ETH we use a standard reduction. Divide the
\(v\) variables of a 3-CNF formula \(F\) into \(h\ge3\) groups of
at most \(\lceil v/h\rceil\) variables. For each pair of groups
make a \emph{part} of a graph, whose vertices are the assignments
to the two groups that satisfy all clauses contained in their
union. Join two vertices of different parts if the two assignments
agree where both are defined and together satisfy all clauses
contained in the union of their domains. A clique of size
\(k=\binom h2\) takes one assignment from every part. They agree,
so they define one assignment of all variables. A clause involves
at most three groups, hence lies in the union of two parts, and is
satisfied. Conversely a satisfying assignment gives such a clique.
Adding isolated vertices we may take
\(N=h^2\,2^{2\lceil v/h\rceil}\). For \(h=\lceil v^{1/19}\rceil\)
and large \(v\) this gives \(k\le v^{2/19}\le(\log N)^{1/9}\), and a
polynomial-time algorithm on these instances would decide \(F\) in
time \(2^{O(v^{18/19})}|F|^{O(1)}\).

On the instances with \(k\le(\log N)^{1/9}\) exhaustive search
takes time \(N^{O((\log N)^{1/9})}\). So one should not expect to
prove them NP-hard: a polynomial-time reduction that respects the
restriction would put NP in quasipolynomial time.

\paragraph{Ratios that are subpolynomial.}
For a fixed \(k\) the gap of \cref{thm:clique} is a fixed positive
power of \(n\), because \(H=\binom k2+2\). After each of the
polynomial transformations above we still have
\(2^g\ge(n')^{\delta_k}\), where \(n'\) is the new size and
\(\delta_k>0\) is a computable rational number.

Suppose now that a single polynomial-time algorithm has a ratio
\(\rho(n')=(n')^{o(1)}\), or \(2-1/\rho(n')\) for makespan, and
that for every rational \(\xi>0\) one can compute a bound beyond
which \(\rho(n')\le(n')^{\xi}\). Increase \(t\) by a multiple of
\(128H\) that depends only on \(k\), so that the additional paths
alone bring \(n'\) beyond this bound for \(\xi=\delta_k/2\). By the
remark after the proof of \cref{thm:clique} the construction still
has all its properties. The algorithm now distinguishes the two
cases, and it does so in time \(f(k)N^{O(1)}\) for a computable
function \(f\). So \cref{thm:four} extends from polylogarithmic
ratios to ratios \(n^{o(1)}\) of this kind, with the conclusion that
Clique is fixed-parameter tractable.

The height of these graphs depends on \(k\) alone, and their degree
is a power of the gap with an exponent that depends on \(k\) alone.
Appendix~\ref{app:variants} uses this to show that neither the
height nor the degree can be taken out of the exponent of the
running time: unless \(\FPT=\Wone\), a time \(f(H)\,n^{O(1)}\) gives
no ratio \(n^{o(1/H)}\), and a time \(f(K)\,n^{O(1)}\) no constant
ratio.

\section{3-SAT with all answers at the sinks}\label{sec:atsinks}

We now write a truth assignment along a path. Compared with a
clique, three things change. The assignment is long, so it is
written in \(r\) rows of about \(v/r\) bits, and a vertex keeps
records of all earlier rows; the inputs of an encoding must
therefore be short. A clause may need bits from three different
rows, and we cannot ask for all bits; an algebraic test reduces
all clauses together to three evaluations of a polynomial. And
the loss of sinks must be as large as we please while the space
for a row stays proportional to its logarithm; this is done by
asking along curves.

In this section all questions are asked in the last step. The
proof then counts sinks only, and its conclusion holds with
capacities only at sinks. We keep the loss \(2^A\) as a parameter,
so that the same graph serves for several ratios and for directed
Steiner tree in Section~\ref{sec:larger}.

\begin{theorem}[Answers at the sinks]\label{thm:atsinks}
Let \(1\le r\le v\) and \(1\le A\le v^{O(1)}\) be integers. From a
3-CNF formula with \(v\) variables one can construct a layered
graph with one source, of height \(H=r+O(\log v)\) and with exactly
\(K^H\) sinks, where \(K\) is an integer divisible by \(2^A\), such
that the following holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If the formula is satisfiable, the graph has an arborescence
in which every vertex outside \(V_H\) has exactly \(K\) children.
It contains every sink.
\item Otherwise the terminal paths can be assigned to proper
prefixes of positive length in such a way that the paths assigned
to a prefix of length \(i\) end in at most \(2^{-A}K^{H-i}\)
distinct sinks.
\end{enumerate}
The logarithms of the number of vertices and of the construction
time are at most
\[
     (v/r+rA)\cdot2^{O((\log\log v)^3)} .
\]
\end{theorem}

The two terms of the size are what a vertex remembers: one whole
row, of about \(v/r\) bits, and the records of the earlier rows.
For the second term to be \(rA\), the record of a row may take
only about \(A\) bits, up to the lower-order factor.

We assume throughout that every clause has exactly three literals,
repeating a literal if necessary, that no clause occurs twice, and
that there is no empty clause. Then the number \(c_F\) of clauses
of the formula \(F\) is at most \(8v^3\).

\subsection{A short encoding}\label{sec:short}

The elementary encoding has inputs of length \(\sqrt\lambda\) for
tables of length \(\lambda\). We now need inputs of length
\(\lambda^{o(1)}\). They come from a decoding identity of Ball,
Podolskii, and Prior~\cite{bpp}. The idea is to pair up the inputs
so that the last bit of the output tells the two members of a pair
apart exactly when the answer is correct.

\begin{lemma}[Short encoding]\label{lem:short}
For every \(\lambda\ge2\) there is an encoding for one query of
tables of length \(\lambda\) with inputs of length
\(\kappa=2^{O((\log\log\lambda)^3)}\) and encodings of length
\(O(\kappa)\). The encoding contains the input, and all maps can be
evaluated in time polynomial in \(\lambda\).
\end{lemma}
\begin{proof}
Pad the table \(S\) to a length that is a power of two.
By~\cite[Theorem~28]{bpp} there are an integer
\(\kappa_0=2^{O((\log\log\lambda)^3)}\), permutations \(\pi_x\) of
\(\{0,1\}^{\kappa_0}\), one for each address \(x\), a map \(m\)
from \(\{0,1\}^{\kappa_0}\) to binary vectors of length at most
\(\kappa_0\), and for every \(S\) functions \(A_S\) and \(B_S\) on
\(\{0,1\}^{\kappa_0}\) with one and with at most \(\kappa_0\)
output bits, such that over \(\FF_2\)
\begin{equation}\label{eq:identity}
   A_S\bigl(\pi_x(u)\bigr)
   +\bigl\langle B_S(u),\,m(\pi_x(u))\bigr\rangle=S(x)
   \qquad\text{for all }u\text{ and }x .
\end{equation}
The permutations and the map \(m\) do not depend on \(S\). In the
notation of~\cite{bpp} the permutation is \(\tau_2(x,\cdot)\), the
two functions are \(P_S\) and \(c_S\), and the vector \(m\) of
monomials is evaluated on the first \(\lceil\log\lambda\rceil\)
bits of \(\pi_x(u)\); we extend words by unused bits where the two
lengths in that theorem differ.

An input has \(\kappa=\kappa_0+1\) bits. The first bit says which
side of \eqref{eq:identity} it serves. The encoding of \((0,t)\)
consists of the input and \(A_S(t)\), and the encoding of \((1,u)\)
of the input and \(B_S(u)\). For the query \(x\) and the answer
\(c\) the outputs are
\begin{equation}\label{eq:pairmap}
\begin{aligned}
  (0,t)&\;\longmapsto\;\bigl(t,\ A_S(t)\bigr),\\
  (1,u)&\;\longmapsto\;\bigl(t,\ \langle B_S(u),m(t)\rangle+1-c\bigr)
       \quad\text{with }t=\pi_x(u).
\end{aligned}
\end{equation}
Each line uses only the encoding of its own input, \(x\) and
\(c\). Fix the first part \(t\) of an output. Exactly two inputs
produce it, \((0,t)\) and \((1,\pi_x^{-1}(t))\), and by
\eqref{eq:identity} the last bits of their outputs add up to
\(S(x)+1-c\). For the correct answer the two last bits differ, so
both outputs with first part \(t\) occur. For the wrong answer
they are equal, and only one occurs. This holds for every \(t\) and
gives the two image sizes of \cref{def:encoding}.
\end{proof}

The lemma is used only through the length of its inputs.
Appendix~\ref{app:encoding} proves a weaker bound,
\(\kappa=\lambda^{o(1)}\), from first principles, and shows that
it suffices for every exponent in this paper; what is lost is the
form of the lower-order factor \(2^{O((\log\log v)^3)}\).

\subsection{Counting violated clauses}\label{sec:count}

Even an assignment that violates a single clause must be caught,
so checking a few clauses at random would not do. We count the
violated clauses, in a field whose characteristic exceeds their
number.

\paragraph{The assignment as a polynomial.}
Write \([b]=\{0,1,\ldots,b-1\}\). Let \(\Lambda\) be a \emph{grid},
a product of sets \([b_1],[b_2],\ldots\) with at least \(v\)
points, and index the
variables of \(F\) by distinct points of \(\Lambda\). Let \(B_*\)
be the largest of the \(b_i\). We work over \(\FF=\FF_q\) for a
prime \(q>\max\{c_F,2B_*\}\). An assignment, with arbitrary bits
at the unused points of the grid, is the restriction of a unique
polynomial \(P\) whose degree in the \(i\)-th coordinate is less
than \(b_i\). We call \(P\) the \emph{assignment polynomial}. It
matters below that its values on the grid are bits.

For a clause \(\varphi\) of \(F\) with literals
\(\varphi_1,\varphi_2,\varphi_3\), write \(u(\varphi_j)\) for the
grid point of the variable of \(\varphi_j\), and let
\(U_{\varphi_j}(X)=1-X\) if \(\varphi_j\) is positive and
\(U_{\varphi_j}(X)=X\) if it is negative. Then
\(U_{\varphi_j}(P(u(\varphi_j)))\) is one if the literal is false
and zero if it is true. For a grid point \(u\) let \(\chi_u\) be
the polynomial with the same bounds on its degrees as \(P\) that
is one at \(u\) and zero at all other grid points. For three points
\(z^1,z^2,z^3\) with coordinates in \(\FF\) put
\[
    W(z^1,z^2,z^3)=\sum_{\varphi\in F}\ \prod_{j=1}^{3}
       \chi_{u(\varphi_j)}(z^j)\;U_{\varphi_j}\bigl(P(z^j)\bigr).
\]
On \(\Lambda^3\) a clause contributes only at the triple of the
grid points of its three literals, and there it contributes one if
it is violated and zero otherwise. Hence
\begin{equation}\label{eq:count}
   \sum_{z\in\Lambda^3}W(z)=\text{the number of violated clauses,
   as an element of }\FF .
\end{equation}
This is zero exactly for a satisfying assignment, because the
number is at most \(c_F<q\). The degree of \(W\) in each coordinate
is at most \(2(B_*-1)\). And at every point \(z\), on the grid or
not, the value \(W(z)\) is computed from the three values
\(P(z^1)\), \(P(z^2)\), \(P(z^3)\): all clauses together need
three evaluations.

\paragraph{Sum-check.}
The claim that the sum in \eqref{eq:count} is zero is verified by
the sum-check protocol~\cite{thaler}. Write
\(\Lambda^3=D_1\times\cdots\times D_{s_0}\), where \(s_0\) is three
times the number of coordinates of the grid. Each round removes one
summation: a prover gives a polynomial in the next coordinate, and
a verifier checks its sum and chooses a point at which to
continue. After the choices \(z_1,\ldots,z_{\nu-1}\in\FF\) the
\emph{honest message} of round \(\nu\) is the partial sum
\[
   g^*_\nu(X)=\sum_{y\in D_{\nu+1}\times\cdots\times D_{s_0}}
              W(z_1,\ldots,z_{\nu-1},X,y).
\]
The graph will allow as message of round \(\nu\) any polynomial
\(g_\nu\) in one variable of degree at most \(2(B_*-1)\) such that
\[
   \sum_{\tau\in D_\nu}g_\nu(\tau)=
   \begin{cases}
       0&\text{if }\nu=1,\\
       g_{\nu-1}(z_{\nu-1})&\text{if }\nu>1 .
   \end{cases}
\]
The verifier chooses \(z_\nu\in\FF\) after \(g_\nu\) is fixed. The
final check is \(g_{s_0}(z_{s_0})=W(z)\), where the \(s_0\) choices
form the three points \(z^1,z^2,z^3\).

\begin{lemma}[First agreement]\label{lem:agreement}
For a satisfying assignment the honest messages pass all checks.
For any other assignment with bits on the grid, suppose that the
final check passes with the true values of \(P\). Then
\(g_\nu(z_\nu)=g^*_\nu(z_\nu)\) for some round \(\nu\). Moreover,
if there was no such agreement before round \(\nu\), then once
\(g_\nu\) is fixed at most \(2(B_*-1)\) choices of \(z_\nu\) give
an agreement in round \(\nu\).
\end{lemma}
\begin{proof}
The honest partial sums satisfy the required identities when the
sum \eqref{eq:count} vanishes. Otherwise the last round has an
agreement, since the final check passed and
\(W(z)=g^*_{s_0}(z_{s_0})\). Consider a round \(\nu\) before which
there was none. The message \(g_\nu\) and the honest message
\(g^*_\nu\) have different sums over \(D_\nu\): for \(\nu=1\) the
sums are zero and the nonzero number of violated clauses, and for
\(\nu>1\) they are \(g_{\nu-1}(z_{\nu-1})\) and
\(g^*_{\nu-1}(z_{\nu-1})\), which differ. So \(g_\nu-g^*_\nu\) is a
nonzero polynomial of degree at most \(2(B_*-1)\), and \(z_\nu\)
gives an agreement only if it is one of its roots.
\end{proof}

The lemma bounds the number of \emph{next} choices after a fixed
prefix. It holds however the prover used the earlier choices in
writing the current message. This is the form a path needs.

\paragraph{The protocol in a graph.}
Sum-check takes \(s_0+1\) steps. The first takes \(g_1\) as a
response. Each of the following \(s_0\) steps has \(z_\nu\) as a
counted choice; except in the last one, it also takes the next
message as a response, checks its sum, and drops the previous
message. The last step takes as a response the answers from which
the three values of \(P\) are computed, checks the final equality,
and replaces all encodings by their outputs. A tuple of the last
layer keeps the choices of the verifier, but no message and no
answer. Field elements are written in a fixed binary
representation with \(w=\lceil\log q\rceil\) bits.

\subsection{Rows, repetitions, and curves}\label{sec:rows}

Let \(k=\max\{1,\lceil\log(v/r)\rceil\}\), and take the grid
\(\Lambda=[r]\times\{0,1\}^k\). A \emph{row} \(y\in[r]\) is a table
of bits on \(\{0,1\}^k\). Let \(P_y\) be its multilinear extension
to \(\FF^k\). The assignment polynomial is obtained by
interpolating in the row index,
\[
    P(\zeta,x)=\sum_{y\in[r]}\chi_y(\zeta)\,P_y(x),
\]
where \(\chi_y\) has degree less than \(r\), is one at \(y\) and
zero on the rest of \([r]\). Every choice of the rows gives an
assignment polynomial with bits on the grid. No test of
consistency between the rows is needed.

\paragraph{Why one run of sum-check is not enough.}
We want a loss of \(2^A\) at every prefix. In one run a false claim
passes for up to a fraction of about \(s_0B_*/q\) of the choices
of the verifier, which is far more than \(2^{-A}\) unless \(q\) is
of order \(2^A\). With such a field an element has \(A\) bits, and
a path could err in a single bit of a single answer. That bit
alone would have to pay for the loss, with \(A\) inputs, and so
would every other bit: about \(A^2\) inputs for a row. Running
\(A\) repetitions over a small field has the same defect, since
the path might answer wrongly in one repetition only.

The remedy is to make a single wrong answer impossible. The query
points of all repetitions are put on one curve, the row is asked
at further points of that curve, and its answers are required to
be the values of a polynomial of low degree. One wrong answer then
entails many, and the loss is shared among them.

\paragraph{Parameters.}
There are \(s_0\) rounds, and we want \(A\) repetitions to have
their first agreement in the same round. So we run \(J=s_0A\)
repetitions in parallel. Let
\[
  s_0=3(k+1),\qquad B_*=\max\{r,2\},\qquad J=s_0A,\qquad
  \Delta=k(J-1),\qquad t_0=2(\Delta+1).
\]
Take a prime \(q\) with \(q_{\min}<q<2q_{\min}\), where
\(q_{\min}=\max\{c_F,\,128s_0B_*,\,2t_0\}\). In every round the
\(J\) current messages are fixed before the verifier chooses its
\(J\) field elements, one for each repetition. Note that
\(J\le t_0<q/2\), so the elements of \([t_0]\) are distinct in
\(\FF\).

\paragraph{Curves.}
Every repetition needs three values of \(P\). Fix one of the three
positions, and let \((\zeta_i,x_i)\in\FF\times\FF^k\) be the point
of repetition \(i\in[J]\) at this position. For every row \(y\) we
need the values \(P_y(x_i)\). Let \(\Gamma\colon\FF\to\FF^k\) be the
curve of degree less than \(J\) in each component with
\(\Gamma(i)=x_i\) for all \(i\in[J]\). The choices of the verifier
determine the three curves.

For each of the three curves, every row \(y\) is asked for the
\(t_0\) values
\begin{equation}\label{eq:curve}
      P_y\bigl(\Gamma(\tau)\bigr),\qquad\tau\in[t_0] ,
\end{equation}
and its answers must be the values on \([t_0]\) of a polynomial in
\(\tau\) of degree at most \(\Delta\). This is the \emph{degree
test}. The first \(J\) answers stand for the values \(P_y(x_i)\).
The value \(P(\zeta_i,x_i)\) is computed from the \(i\)-th answers
of all rows by the interpolation in the row index
(\cref{fig:curve}). Only the first \(J\) answers enter the final
checks. The other \(t_0-J\) serve the degree test.

\begin{lemma}[Curves]\label{lem:curve}
If the answers of a row for a curve pass the degree test and one
of them is wrong, then more than \(t_0/2\) of them are wrong.
\end{lemma}
\begin{proof}
The correct answers are the values of \(P_y\circ\Gamma\). This is
a polynomial of degree at most \(k(J-1)=\Delta\), because \(P_y\)
is multilinear. Two different polynomials of degree at most
\(\Delta\) agree at no more than \(\Delta\) points, and
\(t_0-\Delta>t_0/2\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.62cm,y=.56cm,font=\small]
  \fill[hair!55] (0,0) rectangle (4,5);
  \draw[slate,line width=.3pt,xstep=1,ystep=1] (0,0) grid (12,5);
  \draw[navy,line width=.7pt] (0,0) rectangle (12,5);
  \draw[navy,line width=.7pt] (4,0) -- (4,5);
  \draw[rust,line width=.9pt] (0,2) rectangle (12,3);
  \node[anchor=east] at (-0.2,4.5) {row \(0\)};
  \node[anchor=east] at (-0.2,2.5) {row \(y\)};
  \node[anchor=east] at (-0.2,0.5) {row \(r-1\)};
  \node[below] at (0.5,-0.05) {\(0\)};
  \node[below] at (3.5,-0.05) {\(J{-}1\)};
  \node[below] at (11.5,-0.05) {\(t_0{-}1\)};
  \node[below] at (7.5,-0.05) {points \(\tau\) of the curve};
  \draw[slate,line width=.4pt] (0,5.25) -- (0,5.45) -- (4,5.45) -- (4,5.25);
  \node[above,slate] at (2,5.45) {\(\Gamma(i)=x_i\)};
  \node[anchor=west,rust] at (12.25,2.5)
      {degree at most \(\Delta\) in \(\tau\)};
  \node[anchor=west] at (12.25,4.55)
      {a column \(i<J\), interpolated in \(y\)};
  \node[anchor=west] at (12.25,3.8)
      {at \(\zeta_i\), gives \(P(\zeta_i,x_i)\)};
\end{tikzpicture}
\caption{The answers of the rows for one curve. The entry in row
\(y\) and column \(\tau\) is the value \(P_y(\Gamma(\tau))\). The
first \(J\) columns enter the final checks of the \(J\)
repetitions. Each row must pass the degree test, so a row with one
wrong entry has more than \(t_0/2\) wrong
entries.}\label{fig:curve}
\end{figure}

So an error about a row costs more than \(t_0/2\) wrong field
elements. This will allow us to use only \(16w\) inputs for each
queried bit, even after counting all possible reports, and it
makes the cost of a row linear in \(A\) up to lower-order factors.

\subsection{The graph}\label{sec:atsinks-graph}

For a row \(y\) the table to be encoded is the string \(S_y\) of
all values of \(P_y\) on \(\FF^k\). It has \(\lambda=wq^k\) bits.
Let \(\kappa\) be the length of the inputs in \cref{lem:short} for
this \(\lambda\). For the three curves a row is asked for \(3t_0\)
field elements, that is, for \(3t_0w\) bits. Each of these bits
gets \(p_0=16w\) auxiliary inputs of its own. Let
\[
     R=2^{3t_0wp_0\kappa}\qquad\text{and}\qquad K=R\,q^{J} .
\]
So \(R\) is the number of choices of all inputs of one row, and
\(q^J\) the number of choices of the verifier in one round. Since
\(t_0\ge A\), the power \(2^A\) divides \(K\). The steps are as
follows.
\begin{enumerate}
\item The path writes row \(0\), as a response. The counted choice
is a copy index with \(K\) values.
\item For \(y=0,\ldots,r-1\), the path chooses the auxiliary
inputs of row \(y\), and the tuple keeps the encodings in place of
the row. If \(y<r-1\), the path also writes row \(y+1\), as a
response. The counted choice consists of the inputs and a copy
index with \(q^J\) values. The encodings of all earlier rows are
kept.
\item The \(s_0+1\) steps of sum-check follow, for all \(J\)
repetitions together. A counted choice consists of the \(J\) field
elements of the verifier and a copy index with \(R\) values; in
the first of these steps it is a copy index with \(K\) values. In
the last step the response consists of the answers
\eqref{eq:curve} of all rows for the three curves. That step
requires all degree tests and the \(J\) final checks, and it
replaces all encodings by their outputs.
\end{enumerate}
Every row is written one step before its inputs are chosen, as
\cref{sec:encoding} demands. The height is \(H=r+s_0+2\). A tuple
of the last layer consists of the copy indices, the choices of the
verifier, and the outputs, and there are \(K^H\) such tuples. As
in \cref{sec:clique-graph} we add a path of length \(H\) from
\(s\) to each of them through new vertices, so that \(G\) has
exactly \(K^H\) sinks in both cases.

\paragraph{Satisfying assignments give trees.}
Prescribe the rows of a satisfying assignment, the honest messages,
and the correct answers. By \cref{lem:agreement} all checks are
passed, and the correct answers pass the degree tests. So every
path that follows the prescription has \(K\) extensions at every
step. Before the last layer a tuple contains all copy indices, the
inputs, and the choices of the verifier. In the last layer the
choices of the verifier fix the queries, and for fixed queries the
outputs of correct answers determine the inputs
(\cref{lem:report}(a)). So different paths end at different
tuples, and they form an arborescence with exactly \(K\) children
at every vertex outside \(V_H\), through all \(K^H\) sinks.

\subsection{Unsatisfiable formulas}\label{sec:atsinks-no}

Let the formula be unsatisfiable, and fix a witness for every
edge. A terminal path that is not additional has done one of two
things. Either it gave a wrong answer about one of its rows. Then
few outputs remain for that row, and we count from the prefix that
contains the row but not its inputs. Or all its answers were
correct. Then it passed sum-check for a false claim in all
repetitions, and we count from a prefix just before a choice of
the verifier.

An additional path is assigned to its prefix of length one. It
leads to one sink, and \(1\le2^{-A}K^{H-1}\).

\begin{lemma}[A wrong answer]\label{lem:wrong-row}
Assign each terminal path with a wrong answer to its prefix that
ends just before the inputs of the first row with a wrong answer
are chosen. The paths assigned to a prefix of length \(i\) end in
at most \(2^{-A}K^{H-i}\) distinct sinks.
\end{lemma}
\begin{proof}
Let the prefix have length \(i\), and let \(y\) be the row whose
inputs come next. The prefix fixes this row, all earlier rows, and
the encodings of the earlier rows. We count the sinks in three
parts.

Choose the remaining copy indices and the choices of the verifier.
This fixes the three curves and with them all queries. The answers
about the rows before \(y\) are correct, so the outputs of these
rows are now determined.

For row \(y\) there are at most \(2^{3t_0w}\) reports. A report
with a wrong answer is, by \cref{lem:curve}, wrong in more than
\(t_0/2\) field elements, hence in more than \(t_0/2\) bits. The
row was fixed before its inputs. By \cref{lem:report}(c) with
\(b=3t_0w\) and \(e=t_0/2\), the outputs of row \(y\) over all
these reports are at most a fraction
\(2^{\,3t_0w-p_0t_0/2}\) of the \(R\) strings.

For every later row we allow all \(R\) strings of outputs, although
we have not fixed these rows. Altogether the number of sinks is at
most
\[
   K^{H-i}\cdot2^{\,3t_0w-p_0t_0/2}
     =K^{H-i}\,2^{-5t_0w}\;\le\;K^{H-i}\,2^{-A},
\]
where \(K^{H-i}\) counts the copy indices, the choices of the
verifier, and one factor \(R\) for each row from \(y\) on.
\end{proof}

\begin{lemma}[Correct answers]\label{lem:correct-rows}
The terminal paths all of whose answers are correct can be assigned
to prefixes that end after the last row has been encoded, in such
a way that the paths assigned to a prefix of length \(i\) end in at
most \(2^{-A}K^{H-i}\) distinct sinks.
\end{lemma}
\begin{proof}
Consider such a path. Its rows determine \(P\), which has bits on
the grid and is not a satisfying assignment. All \(J\) repetitions
passed their final checks, and since the answers are correct these
checks used the true values of \(P\). By \cref{lem:agreement} every
repetition has a first round with an agreement. One of the \(s_0\)
rounds is the first for at least \(J/s_0=A\) repetitions. We
assign the path to its prefix just before the choice of the
verifier in the earliest such round.

Now fix a prefix to which paths are assigned in this way, and let
\(\nu\) be the round whose choice comes next. The prefix fixes
\(P\), the earlier choices, and the current messages, and so it
fixes which repetitions have had no agreement so far. For each of
these, by \cref{lem:agreement} the fraction of the \(q\) choices
of its field element that give an agreement in this round is at
most
\[
     \frac{2(B_*-1)}{q}\;\le\;\frac1{64s_0}.
\]
The \(J\) elements are chosen independently in the uniform count.
Taking the union over the sets of \(A\) repetitions that might
agree, the fraction of the counted choices of this step after
which at least \(A\) repetitions have their first agreement is at
most
\[
   \binom JA\Bigl(\frac1{64s_0}\Bigr)^{A}
   \;\le\;\Bigl(\frac{eJ}{64As_0}\Bigr)^{A}
   =\Bigl(\frac e{64}\Bigr)^{A}\;<\;2^{-A}.
\]

The prefix has fixed all encodings. Once the remaining copy
indices and choices of the verifier are given, the queries are
fixed, hence the correct answers, hence all outputs. Messages are
not part of a sink. So each of the remaining \(K^{H-i}\) sequences
of counted choices leads to at most one sink, and only a fraction
\(2^{-A}\) of them is used.
\end{proof}

\begin{proof}[Proof of \cref{thm:atsinks}]
Part~(a) was shown above. For part~(b), the three rules use
different prefixes: a prefix of an additional path lies on no
other path, the rule of \cref{lem:wrong-row} uses prefixes of
length at most \(r\), and the rule of \cref{lem:correct-rows}
longer ones. All of them are proper and of positive length.

For the size, a vertex holds at most one row, of
\(2^k\le2v/r\) bits, or \(J\) messages, of \(O(JB_*w)\) bits.
Everything else in a tuple takes \(O(\log K)\) bits for each of
the \(H\) steps. Now \(q=v^{O(1)}\), so \(\log\lambda=O(\log^2v)\)
and \(\kappa=2^{O((\log\log v)^3)}\). Further \(J=O(A\log v)\) and
\(t_0=O(A\log^2v)\), so
\(\log K\le A\cdot2^{O((\log\log v)^3)}\). Together a vertex is
described by \((v/r+rA)\cdot2^{O((\log\log v)^3)}\) bits.

To construct the graph we list the tuples and test all pairs in
consecutive layers, in the last step with at most \(2^{3rt_0w}\)
sets of answers. Evaluating an encoding takes time polynomial in
\(\lambda=v^{O(\log v)}\). Since \(v/r+rA\ge2\sqrt v\), the
logarithm of the construction time obeys the same bound.
\end{proof}

\subsection{A first lower bound}\label{sec:first-bound}

\begin{corollary}[Exponent one half]\label{cor:half}
Assume fixed-power Weak ETH. For every constant \(\alpha\ge1\) and
every \(\delta>0\), no deterministic \(\alpha\)-approximation for
single-source layered MMDA runs in time
\(n^{O((\log n)^{1/2-\delta})}\). This holds also when only the
sinks have capacities.
\end{corollary}
\begin{proof}
We may assume that \(\delta<1/2\) and that \(\alpha\ge2\) is an
integer. Apply \cref{thm:atsinks} with \(r=\lceil v^{1/3}\rceil\)
and \(A=\lceil H\log(2\alpha)\rceil+1\), which is \(O(v^{1/3})\).
Then \(\log n\le v^{2/3+o(1)}\). If the formula is satisfiable, the
optimum is at least \(K\), with or without capacities at the
intermediate vertices. If not, by \eqref{eq:gap-degree} there is
no solution of degree \(K/(2\alpha)\), even with capacities only
at sinks, because \(2(2\alpha)^H\le2^A\). So an
\(\alpha\)-approximation distinguishes the two cases. If it runs
in time \(n^{O((\log n)^{1/2-\delta})}\), the formula is decided in
time \(2^{v^{(2/3)(3/2-\delta)+o(1)}}\), and this exponent of \(v\)
is less than one.
\end{proof}

With capacities only at sinks this bound is matched by the
algorithm of Section~\ref{sec:sinks}, which finds a constant
factor in time \(n^{O(\sqrt{\log n})}\). With capacities at all
vertices the true exponent is larger, and the proof shows why this
construction cannot reach it. A wrong answer about the first row is counted at the sinks,
almost \(H\) steps after the inputs of that row. By
\eqref{eq:gap-degree} the loss \(2^A\) must then exceed
\(\alpha^H\), so \(A\) grows with \(H\), and the records of the
rows take \(rA\approx r^2\) bits. Section~\ref{sec:inner} uses the
capacities of the earlier layers to ask sooner. Before that,
Section~\ref{sec:larger} draws from \cref{thm:atsinks} what it
gives for ratios beyond a constant and for directed Steiner tree.

\section{Larger ratios}\label{sec:larger}

\Cref{thm:atsinks} has a free parameter, the loss \(2^A\) of sinks
below every prefix. A larger loss gives a larger gap, and it costs
space, because the record of each row grows with \(A\). This
section works out the exchange. The result is a lower bound on the
running time for every ratio \(n^{\varepsilon}\) in a wide range,
which is the second row of \cref{thm:lower}, and its counterpart
for directed Steiner tree, which is part~(i) of \cref{thm:dst}.

The two bounds have different powers of \(1/\varepsilon\), namely
\(1/2\) and \(1\), although they come from the same graphs. The
reason was seen in \cref{sec:translate}. A loss of \(2^A\) sinks
below every prefix raises the cost of a Steiner tree by the factor
\(2^A\), up to a factor \(2H\). It lowers the degree of a tree only
by about \(2^{A/H}\), because a tree of smaller degree needs fewer
sinks at each of its \(H\) layers.

\subsection{How much height a ratio allows}\label{sec:height}

We first do the calculation roughly. Suppose that a vertex has
room for \(L\) bits, so that \(\log n\approx L\). A row has at
most \(L\) bits, which with \(r\) rows gives
\(L\approx v/r\). The records of all rows take about \(rA\)
bits, which gives \(A\approx L/r\). The logarithm of the gap is
then about \(A\approx L/r\) for the cost of a Steiner tree, and
about \(A/H\approx L/r^2\) for the degree. A ratio of
\(n^\varepsilon=2^{\varepsilon L}\) is smaller than the gap as
long as
\[
    r\lesssim\frac1\varepsilon\quad\text{for directed Steiner
    tree,}\qquad
    r\lesssim\frac1{\sqrt\varepsilon}\quad\text{for trees with a
    degree requirement.}
\]
So this is the height that the ratio allows. And the height is the
exponent that the reduction excludes. Since \(rL\approx v\), a
running time of \(n^{r^{1-\delta}}=2^{L r^{1-\delta}}\) would
decide the formula in time \(2^{v/r^{\delta}}\), which contradicts
fixed-power Weak ETH when \(r\) is a fixed power of \(v\).

\paragraph{Parameters.}
To make this precise, let \(r\) be a power of two with
\(1\le r\le\sqrt v\), and let
\[
        A=\Bigl\lceil\frac v{r^2}\Bigr\rceil\,
          \lceil\log v\rceil^{2}.
\]
Let \(G\) be the graph of \cref{thm:atsinks} for these \(r\) and
\(A\). Its height is \(H=r+O(\log v)\), it has \(K^H\) sinks, and
\(H2^{-A/2}<1\) once \(v\) is large, which we assume.

\paragraph{The two gaps.}
Suppose first that the formula is satisfiable. Then \(G\) has an
arborescence of degree \(K\) through all sinks. Suppose next that
it is not. Then the terminal paths are assigned to prefixes of
positive length, with at most \(2^{-A}K^{H-i}\) sinks for a prefix
of length \(i\).
\begin{itemize}
\item \emph{Directed Steiner tree.} Take all sinks as terminals
and the costs of \cref{lem:steiner}. The optimum is at most
\(HK^H\) in the first case and at least \(2^AK^H\) in the second.
After the conversion of \cref{prop:ports} the instance has unit
costs and at most three incident edges at every vertex, and the
two optima still differ by a factor of at least \(2^A/(2H)\).
\item \emph{Trees with a degree requirement.} Let
\(g=\lfloor A/(2H)\rfloor\). As \(2^A\) divides \(K\), the number
\(K/2^g\) is an integer. In the second case a solution of degree
\(K/2^g\) with capacities only at sinks would give, by
\cref{lem:charging},
\[
   1\;\le\;\sum_{i=1}^{H-1}2^{-A}\,2^{\,g(H-i)}
     \;\le\;H\,2^{-A+gH}\;\le\;H\,2^{-A/2},
\]
which is false. So there is no such solution, with or without
capacities at the intermediate vertices.
By \cref{prop:alloc,prop:sched}, the allocation instance of
\((G,K)\) then has an optimum of at least \(K\) in the first case
and below \(K/2^g\) in the second, and the schedule instance has
optimal makespan \(K\) in the first case and more than
\((2-2^{-g})K\) in the second.
\end{itemize}

We write \(g_r\) for the number of bits of gap that an
approximation algorithm must stay below, and \(\beta\) for the
power that the rough calculation suggests:
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Problem & \(g_r\) & \(\beta\)\\
\midrule
Directed Steiner tree & \(A-\log(2H)\) & \(1\)\\
MMDA, Santa Claus, makespan & \(\lfloor A/(2H)\rfloor\) & \(1/2\)\\
\bottomrule
\end{tabular}
\end{center}
An algorithm with a ratio below \(2^{g_r}\) distinguishes the two
cases. For makespan this means a ratio below \(2-2^{-g_r}\).

\begin{lemma}[Sizes and gaps]\label{lem:sizegap}
For each of the problems above, let \(n_r\) be the size of the
instance obtained from \(G\), and let \(L_r=\log n_r\). Then,
uniformly over the powers of two \(1\le r\le\sqrt v\),
\begin{equation}\label{eq:sizegap}
    \frac vr\;\le\;L_r\;\le\;\frac vr\,v^{o(1)}
    \qquad\text{and}\qquad
    g_r+1\;\ge\;\frac{L_r}{r^{1/\beta}}\,v^{-o(1)} .
\end{equation}
The logarithm of the time needed to construct the instance, and
the logarithm of its number of resources in the case of Santa
Claus, are also at most \((v/r)\,v^{o(1)}\).
\end{lemma}

Here the size is the number of vertices for MMDA and for directed
Steiner tree, the number of players for Santa Claus, and the number
of jobs and machines for makespan.

\begin{proof}
By \cref{thm:atsinks} the logarithms of the number of vertices of
\(G\) and of the construction time are at most
\((v/r+rA)\,v^{o(1)}\), and
\(rA\le2(v/r)(\log v+1)^2\) because \(r\le v/r\). The allocation
instance, the schedule instance, and the Steiner instance with
unit costs are larger than \(G\) by at most a fixed polynomial,
because \(K\) and all edge costs are at most the number of sinks.
This gives the upper bound on \(L_r\) and the last statement.

For the lower bound, the additional paths of
\cref{sec:atsinks-graph} have \(K^H\) distinct vertices outside
\(V_H\), and each of them is a vertex, a player, and a machine.
So \(n_r\ge K^H\) and \(L_r\ge H\log K\ge HA\ge v/r\).

For the gap, \(H\le r\,v^{o(1)}\). Hence
\(A/(2H)\ge(v/r^3)\,v^{-o(1)}\), and
\(A-\log(2H)\ge v/r^2\). With the upper bound on \(L_r\) this
is the second part of \eqref{eq:sizegap}; the term \(+1\) allows
for the rounding of \(A/(2H)\).
\end{proof}

\subsection{The exponent for a prescribed ratio}\label{sec:prescribed}

So far we fixed the number of rows and read off the ratio. To
exclude a running time for a given ratio we must go the other way.
This is not immediate, because changing \(r\) changes the size of
the instance, and with it the ratio \(n^{\varepsilon(n)}\) that the
gap has to exceed.

\begin{theorem}[Larger ratios]\label{thm:larger}
Assume fixed-power Weak ETH, and fix \(\delta>0\) and \(\xi>0\).
Let \(\varepsilon(n)\) satisfy
\(1/\log n\le\varepsilon(n)\le(\log n)^{-\xi}\), and let
\(n^{\varepsilon(n)}\) be nondecreasing for large \(n\). Then no
deterministic algorithm with a ratio \(\alpha=n^{O(\varepsilon)}\)
runs within the following times.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \(m^{O(1)}n^{O((1/\varepsilon)^{1/2-\delta})}\) for Santa Claus
with values in \(\{0,1,K\}\) whose pairs of value \(K\) form a
matching.
\item \(n^{O((1/\varepsilon)^{1/2-\delta})}\) for single-source
layered MMDA, also with capacities only at sinks.
\item \(n^{O((1/\varepsilon)^{1/2-\delta})}\) for makespan with
processing times in \(\{1,K,\infty\}\), where the ratio is
\(2-1/\alpha\).
\item \(n^{O((1/\varepsilon)^{1-\delta})}\) for directed Steiner
tree, also on layered graphs with unit costs and at most three
incident edges at every vertex.
\end{enumerate}
The same holds without the assumption that \(n^{\varepsilon(n)}\) is
nondecreasing, if \(1/\varepsilon(n)=(\log n)^{a+o(1)}\) for a fixed
\(0<a\le1\).
\end{theorem}

\begin{proof}
Fix one of the problems, with its power \(\beta\), and an
algorithm with ratio \(\alpha=n^{O(\varepsilon)}\). We may assume
\(\delta<\beta\). Write \(x_r=1/\varepsilon(n_r)\). By the
hypotheses on \(\varepsilon\),
\begin{equation}\label{eq:xrange}
       L_r^{\,\xi}\;\le\;x_r\;\le\;L_r .
\end{equation}
The rough calculation asks for \(r\) between \(x_r^{\beta-\delta}\)
and \(x_r^{\beta}\): large enough to save time, and small enough
for the gap to exceed the ratio. We aim at the power in the
middle. Since \(rL_r=v^{1+o(1)}\) by \eqref{eq:sizegap}, this
means that we look for an \(r\) with
\begin{equation}\label{eq:select}
        L_r\,x_r^{\,\beta-\delta/2}=v^{1+o(1)} .
\end{equation}

\proofparagraph{Such an \(r\) exists.}
Start with the largest power of two that is at most \(\sqrt v\),
and halve \(r\) down to one. At the start
\(L_r=v^{1/2+o(1)}\), so by \eqref{eq:xrange} the left side of
\eqref{eq:select} is at most
\(L_r^{\,1+\beta-\delta/2}<v\). At the end \(L_1\ge v\) and
\(x_1\ge v^{\xi}\), so the left side exceeds \(v\).

Among the values of \(r\) passed, keep those at which \(L_r\)
is larger than at all earlier ones, together with the first. We
call them the \emph{new maxima}. By \eqref{eq:sizegap} one halving
of \(r\) changes \(v/r\) by a factor two, so two consecutive new
maxima have sizes \(L_r\) that differ by a factor of at most
\(v^{o(1)}\). The last of them is at least \(L_1\ge v\). From one
new maximum to the next \(n_r\) increases, so
\(\log\bigl(n_r^{\varepsilon(n_r)}\bigr)=L_r/x_r\) does not
decrease, and therefore \(x_r\) increases by no more than the
factor by which \(L_r\) does. In the case
\(x_r=L_r^{\,a+o(1)}\) monotonicity is not needed. Then
\(x_r=L_r^{\,a}\,v^{o(1)}\), because \(L_r\le v^{1+o(1)}\), so
\(x_r\) increases by a factor of at most \(v^{o(1)}\).
In both cases the left side of \eqref{eq:select} grows by a factor
of at most \(v^{o(1)}\) from one new maximum to the next, and at the
last one it exceeds \(v\). At the first new maximum where it is at least
\(v\), \eqref{eq:select} holds.

\proofparagraph{The gap and the time.}
For this \(r\) write \(L\) and \(x\) for \(L_r\) and \(x_r\).
By \eqref{eq:xrange}, \(x\ge v^{\xi/2}\), so a factor \(v^{o(1)}\)
is a factor \(x^{o(1)}\). From \eqref{eq:select} and
\(rL=v^{1+o(1)}\) we get \(r=x^{\beta-\delta/2+o(1)}\), and
\eqref{eq:sizegap} gives
\[
     g_r+1\;\ge\;\frac{L}{x}\;x^{\,\delta/(2\beta)-o(1)} .
\]
This exceeds \(\log\alpha=O(L/x)\) by a factor that grows with
\(v\). So the algorithm distinguishes the two cases. If it runs
within the time stated in the theorem, then the logarithm of the
total time, including the construction, is at most
\[
    L\,x^{\beta-\delta}\,v^{o(1)}
       =v\,x^{-\delta/2+o(1)}\;\le\;v^{1-\gamma}
\]
for a fixed rational \(\gamma>0\) and all large \(v\).

\proofparagraph{Deciding the formula.}
We need not know \(\varepsilon(n)\), nor which \(r\) is the right
one. For each of the \(O(\log v)\) values of \(r\) we construct
the instance and run the algorithm, with a budget of
\(2^{\lceil v^{1-\gamma}\rceil}\) steps. We accept if for some
\(r\) the algorithm returns a solution that we verify and that is
better than what the unsatisfiable case allows for this \(r\). If
the formula is unsatisfiable no trial accepts. If it is
satisfiable, the trial with the \(r\) found above does. This
decides 3-SAT in time \(2^{O(v^{1-\gamma})}\) after a polynomial
preprocessing, and contradicts the hypothesis.
\end{proof}

\subsection{Consequences}\label{sec:larger-cons}

\paragraph{The theorems of the introduction.}
Part~(i) of \cref{thm:larger} is the second row of
\cref{thm:lower}, and part~(ii) shows that it holds already for
trees. Part~(iv) is the first statement of \cref{thm:dst}(i).

For the polylogarithmic ratios take
\(\varepsilon(n)=\log\log n/\log n\). Then
\(n^{\varepsilon}=\log n\) is nondecreasing, the theorem applies
with \(\xi=1/2\), and \(n^{O(\varepsilon)}\) covers every
polylogarithmic ratio. Since
\((\log n)^{\beta-\delta}=o\bigl((1/\varepsilon)^{\beta-\delta/2}\bigr)\),
the theorem with \(\delta/2\) in place of \(\delta\) gives the
following.

\begin{corollary}[Polylogarithmic ratios]\label{cor:polylog}
Assume fixed-power Weak ETH and fix \(\delta>0\). No deterministic
polylogarithmic approximation runs in time
\(m^{O(1)}n^{O((\log n)^{1/2-\delta})}\) for Santa Claus, or in time
\(n^{O((\log n)^{1/2-\delta})}\) for single-source layered MMDA,
also with capacities only at sinks, or in time
\(n^{O((\log n)^{1-\delta})}\) for directed Steiner tree. The same
time as for Santa Claus is excluded for a ratio
\(2-1/(\log n)^{O(1)}\) for makespan.
\end{corollary}

For these ratios one can also read off the hard instances
directly. Take \(r\) within a factor two of \(v^{1/3}\) for trees
and of \(v^{1/2}\) for Steiner trees. The factor
\(\lceil\log v\rceil^2\) in \(A\) makes the gap exceed every fixed
power of \(\log n\). So a polynomial-time polylogarithmic
approximation would decide 3-SAT in time \(2^{v^{2/3+o(1)}}\) in
the first case and \(2^{v^{1/2+o(1)}}\) in the second.

\paragraph{One algorithm with \(\varepsilon\) as input.}
The second algorithm of this paper takes \(\varepsilon\) as an
input. To show that no such algorithm has a better power of
\(1/\varepsilon\) in the exponent, it is enough to find one
function \(\varepsilon(n)\) for which the better power is
excluded. Letting \(1/\varepsilon\) grow slowly even leaves room
for large factors in the ratio and in the time.

\begin{corollary}\label{cor:uniform}
Assume fixed-power Weak ETH. Let \(d\ge1\) and \(\delta>0\) be
fixed, and let \(c(\varepsilon)\ge1\) and \(g(\varepsilon)\ge1\) be
at most \(2^{O((1/\varepsilon)^d)}\). There is no deterministic
algorithm for Santa Claus that, given
\(1/\log n\le\varepsilon\le1\), achieves the ratio
\(c(\varepsilon)\,n^{\varepsilon}\) in time
\(g(\varepsilon)\,m^{O(1)}n^{O((1/\varepsilon)^{1/2-\delta})}\).
\end{corollary}
\begin{proof}
Choose a rational \(0<a<1/(d+1)\) and let
\(1/\varepsilon(n)=\lfloor(\log n)^a\rfloor\). Then
\((1/\varepsilon)^d=o(\varepsilon\log n)\). So the ratio is
\(n^{O(\varepsilon)}\), and \(g(\varepsilon)=n^{o(1)}\). This
contradicts the last statement of \cref{thm:larger}(i).
\end{proof}

For large \(n\) the function \(\varepsilon(n)\) of this proof lies
in the range \(n^\varepsilon\ge(\log n)^C\) of the second
algorithm. So the exponent \(1/\sqrt\varepsilon\) of that algorithm
cannot be replaced by \((1/\varepsilon)^{1/2-\delta}\), not even
with factors \(2^{(1/\varepsilon)^{O(1)}}\) in the ratio and in the
time.

In all of this \(\varepsilon\) tends to zero with \(n\). For a
constant \(\varepsilon\) the argument says nothing, as explained
in Section~\ref{sec:results}, and Section~\ref{sec:lists} takes its
place.

\paragraph{What the hard instances say about algorithms.}
For directed Steiner tree the hard instances have a height of
almost \(1/\varepsilon\), and the recursive greedy algorithm of
Charikar et al.~\cite{charikar} has the exponent
\(O(1/\varepsilon)\) (Appendix~\ref{app:steiner}). For trees with a
degree requirement the hard instances of this section have a
height of only about \(1/\sqrt\varepsilon\). An algorithm must
nevertheless deal with instances of height \(1/\varepsilon\). To
reach the exponent \(1/\sqrt\varepsilon\) it cannot choose among
all vertices at every step of a path, as the greedy search does.
Part~\ref{part:second} shows how to avoid this, first with
capacities only at sinks, which is the setting of the lower bound,
and then in general.

The next section goes in the other direction. It uses the
capacities of the intermediate vertices to improve the lower bound
for a constant ratio, from the power \(1/2\) of \cref{cor:half} to
every power below one. Its graphs grow with a power of the gap.
For ratios \((\log n)^\eta\) with \(\eta\ge1/8\) it gives nothing
beyond \cref{thm:larger}.

\section{Answers at intermediate layers}\label{sec:inner}

In \cref{sec:atsinks} even an answer about the first row was
counted at the sinks, almost \(H\) steps after the inputs of that
row. This forced the loss of sinks to exceed \(\alpha^H\). We now
ask while the path is still writing. If an answer comes \(\ell\)
steps after its inputs and we count the ends at that layer, the
loss need only exceed \(\alpha^\ell\), by \eqref{eq:fraction}. This
uses that the vertices of the intermediate layers are distinct, so
it says nothing for capacities only at sinks. It cannot, since for
that problem the bound of \cref{cor:half} is matched by an
algorithm.

Some answers must still wait for almost the whole height. In
\cref{sec:rows} the answers of one row along a curve had to be the
values of one polynomial, so that one wrong answer entailed many.
Here we tie \emph{different tables} together in the same way. The
longer a table may have to wait, the more tables a wrong answer
about it must contradict.

There are \(h\) levels of this. At each level a polynomial is
determined by its values at \(r\) points, so \(r^h\) tables of
about \(v/r^h\) entries determine an assignment. The path writes
further tables that serve as checks, and their number grows with
the gap.

\begin{theorem}[Answers at intermediate layers]\label{thm:inner}
Fix an integer \(h\ge1\). Let \(\alpha\ge2\) be a power of two with
\(\alpha\le v^{O(1)}\), let \(2\le r\le v\) be an integer, and let
\(a=\lceil v/r^h\rceil\). From a 3-CNF formula with \(v\) variables
one can construct a layered graph \(G\) with one source and an
integer \(K\) divisible by \(\alpha\) such that the following
holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If the formula is satisfiable, \(G\) has an arborescence in
which every vertex outside \(V_H\) has exactly \(K\) children.
\item Otherwise \(G\) has no arborescence of degree \(K/\alpha\).
\end{enumerate}
The height of \(G\) is \(O_h(\alpha^{h-1}r^h)\). The logarithms of
the number of vertices and of the construction time are at most
\begin{equation}\label{eq:inner-size}
     \bigl(a+\alpha^{2h-2}\,r^{h+1}\bigr)\,v^{o(1)} .
\end{equation}
\end{theorem}

For a constant \(\alpha\) and \(r=\lceil v^{1/(2h+1)}\rceil\) both
terms of \eqref{eq:inner-size} are \(v^{(h+1)/(2h+1)+o(1)}\). As
\(h\) grows this approaches \(\sqrt v\), the size at which a
running time of \(n^{O((\log n)^{1-\delta})}\) contradicts
fixed-power Weak ETH (\cref{sec:balance}). The consequences are
drawn in \cref{sec:inner-cons}.

The difficulty in proving \cref{thm:inner} is the order of choices
that \cref{sec:encoding} demands. To multiply the losses of many
wrong answers we need one prefix that fixes all the tables in
question before any of their inputs is chosen. But a path chooses
the inputs of its first table before it writes the second. The way
out is that interpolation lets a prefix determine tables that are
not yet written. This holds on the paths that write what the
earlier tables predict, and a path that does not is caught by a
separate test. Each path is followed only up to its first error of
either kind.

\subsection{Stopping at the first error}\label{sec:stop}

Suppose that \(G\) has an arborescence of degree \(d=K/\alpha\),
and trim it to this degree. We shall cut every branch as soon as
an error can be accounted for, and assign the end of the cut
branch to an earlier vertex on it. What is left is a tree in which
every node that is not a leaf has exactly \(d\) children. By
\cref{lem:stop} with \(b_i=d\), some node \(p\) of it satisfies
\begin{equation}\label{eq:stopped}
   \sum_{z}\Bigl(\frac2d\Bigr)^{\operatorname{dist}(p,z)}>1 ,
\end{equation}
where the sum is over the leaves \(z\) assigned to \(p\).

In \cref{sec:greedy} the lemma was applied to an unknown
arborescence of degree \(4d\), stopped where a search for degree
\(d\) had kept or blocked a vertex. Here the tree that is stopped
is the solution itself, and it stops at its errors. If the leaves
assigned to \(p\) all lie \(\ell\) steps below it, it suffices by
\eqref{eq:stopped} to show that their number is at most
\begin{equation}\label{eq:stop-target}
       \Bigl(\frac d2\Bigr)^{\ell}=K^{\ell}\,(2\alpha)^{-\ell} .
\end{equation}
If this holds at every node, the tree cannot exist. No further
factor for the height appears. And a bound on the number of
distinct ends is a bound on the number of leaves, because the
vertices of an arborescence are distinct in every layer.

\subsection{The construction}\label{sec:inner-graph}

\paragraph{What the blocks contain.}
Index the variables by points of the grid \([r]^h\times[a]\). In
the satisfiable case let \(P\) be the assignment polynomial of a
satisfying assignment, of degree less than \(r\) in each of the
first \(h\) coordinates and less than \(a\) in the last. The path
writes \(r\) \emph{blocks}, one for each restriction
\(P(y_1,\cdot)\) with \(y_1\in[r]\). We first say what a block is
meant to contain.

A \emph{table} consists of \(a\) field elements, the values on
\([a]\) of a polynomial of degree less than \(a\) in one variable.
A block of level zero is one table. A block of level \(t\ge1\)
stands for a polynomial \(\Pi\) of degree less than \(r\) in each
of its first \(t\) variables and less than \(a\) in the last. It is
written in \emph{groups}. A group consists of \(3r\) blocks of
level \(t-1\), its \emph{subblocks}, one for each restriction
\(\Pi(y,\cdot)\) with \(y\in[3r]\). The first \(r\) subblocks
determine \(\Pi\) by interpolation. The last \(2r\) are the ones
of which records are kept. Let
\[
       U=[3r]\setminus[r].
\]
A polynomial of degree less than \(r\) that differs from the right
one differs from it at \(r+1\) or more of the \(2r\) points of
\(U\). The tables of which a block of level \(t\) keeps records are
those for \(\Pi(y',\cdot)\) with \(y'\in U^t\). We call them the
\emph{kept tables} of the block. For \(t=0\) the kept table is the
table itself.

\paragraph{Groups and the field.}
A block of level \(t\ge1\) has \(m_0=4\alpha\) groups, which are
meant to be equal. So it has \(n_1=3m_0r\) subblocks. Which group
is kept is chosen only after all of them are written, together with
a point of the field, and the groups after the chosen one are
tested at this point. Suppose that the chosen group is
inconsistent. Either it is the last inconsistent group, which is
one choice out of \(4\alpha\): half of what \eqref{eq:stop-target}
allows for one step. Or a later inconsistent group is tested, and
with correct answers its test fails except at fewer than \(a\)
points; the field is large enough for these to be few.

For the grid \([r]^h\times[a]\) the test of \cref{sec:count} has
\(s_0=3(h+1)\) rounds, and \(B_*=\max\{a,r\}\). Take a prime \(q\)
with \(q_{\min}<q<2q_{\min}\), where
\[
     q_{\min}=\max\bigl\{c_F,\ 4B_*(2\alpha)^{s_0}\bigr\} ,
\]
and let \(\FF=\FF_q\) and \(w=\lceil\log q\rceil\). The second term
makes a lucky choice of the verifier rare enough for
\eqref{eq:stop-target} at a distance of up to \(s_0\) steps. Since
\(h\) is fixed, \(q\) is polynomial in \(v\).

\paragraph{Inputs.}
A table may be asked for its value anywhere in \(\FF\). So what is
encoded is the string of all values of its polynomial, of
\(\lambda=wq\) bits. We use \cref{lem:short}; let \(\kappa\) be the
length of an input. A table can be asked three times, and each of
the \(3w\) bits of its answers has \(p_0\) inputs of its own. To
choose \(p_0\) compare two numbers. A wrong answer about a block
of level \(u\) will be wrong about at least \(r^u\) tables. It is
given at the end of the enclosing block, which has \(n_1^{u+1}\)
tables, or, for one of the \(r\) blocks of level \(h-1\), at the
end of the path, which has \(rn_1^{h-1}\) tables. In both cases
there are at most \(r(3m_0)^{h-1}\) tables for each table that is
answered wrongly. We take
\begin{equation}\label{eq:reps}
   p_0=8r(3m_0)^{h-1}\bigl(w+\log(2\alpha)\bigr),\qquad
   R=2^{3wp_0\kappa},\qquad K=m_0Rq .
\end{equation}
Of the two terms in the bracket, the first pays for the answers
and the second for the delay; see \eqref{eq:markweight}. \(R\) is
the number of choices of the inputs of one table. Every step has
\(K\) counted choices, including a copy index where one is needed.

\paragraph{Blocks.}
A block of level zero takes two steps. In the first the path writes
a table, as a response. In the second it chooses the inputs of the
table as a counted choice, and the tuple keeps the encodings in
place of the table.

One restriction applies when a table is written. A table has an
index in \([3r]\) at each enclosing level, saying which subblock it
belongs to. If all these indices lie in \([r]\), every entry of
the table must be a bit. These are the tables that give the
assignment on the grid, whichever groups are chosen later. All
other tables may contain arbitrary field elements. For \(h=1\)
every table consists of bits.

A block of level \(1\le t\le h-1\) consists of \(m_0\) groups,
each with \(3r\) subblocks of level \(t-1\) indexed by \([3r]\),
followed by one \emph{selection} step:
\begin{itemize}
\item The counted choice is a group \(i\in\{1,\ldots,m_0\}\) and a
point \(x\in\FF\). Both are kept in all later tuples.
\item The kept tables of the last \(2r\) subblocks of group \(i\)
become the kept tables of the block. The table with index
\(y'\in U^{t-1}\) in subblock \(y\in U\) gets the index \((y,y')\).
\item The kept tables in the groups before \(i\) and in the first
\(r\) subblocks of group \(i\) are \emph{released}: their
encodings are replaced by their inputs.
\item In each group \(j>i\), all kept tables of all \(3r\)
subblocks are asked at \(x\), with the first of their three
queries. The response consists of the answers, one field element
for each point of \([3r]\times U^{t-1}\) and each such group. The
step requires that for each group the answers are the values of a
polynomial of degree less than \(r\) in each of its \(t\)
variables. The encodings for this query are replaced by their
outputs, and those for the two unused queries are released.
\end{itemize}

\paragraph{The final queries.}
After the \(r\) blocks of level \(h-1\) come the \(s_0+1\) steps of
sum-check (\cref{sec:count}). Consider one of the three points
\((\zeta,z',x)\in\FF\times\FF^{h-1}\times\FF\) at which \(P\) is
needed. The kept tables of every block are asked at \(x\). In each
block the answers on \(U^{h-1}\) must be the values of a
polynomial of degree less than \(r\) in each variable, which is
then evaluated at \(z'\). This gives \(r\) values, one for each
block. They are interpolated in the index of the block and
evaluated at \(\zeta\). The result is the value of \(P\) used in
the final check. The three points use the three queries of the
tables. All remaining encodings are replaced by their outputs. For
\(h=1\) the \(r\) blocks are single tables and there are no
selections.

\Cref{fig:timeline} shows the order of the steps for \(h=2\), and
\cref{tab:inner-steps} lists what each kind of step chooses and
what the new tuple keeps.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.14\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.2\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}@{}}
\toprule
Step & Counted choice & Response & The new tuple keeps\\
\midrule
Table & a copy index & a table & the table\\
Inputs & the inputs of the table & none
  & the encodings in place of the table\\
Selection & a group \(i\) and a point \(x\)
  & the answers of the groups after \(i\)
  & \(i\) and \(x\), the encodings of the kept tables, and inputs
    or outputs for all other tables of the block\\
First message & a copy index & \(g_1\) & the message\\
Sum-check & \(z_\nu\) & \(g_{\nu+1}\)
  & the choices of the verifier so far and the current message\\
Last step & \(z_{s_0}\) & the answers at the three points
  & outputs in place of all encodings, and no message\\
\bottomrule
\end{tabular}
\caption{The steps of the construction. Every counted choice is
filled up to \(K\) possibilities by a copy index, which is kept.
Answers are never kept.}\label{tab:inner-steps}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
  cell/.style={draw=slate,fill=hair!18,line width=.5pt},
  kept/.style={draw=navy,fill=navy!14,line width=.7pt},
  focus/.style={draw=slate,fill=hair!60,line width=.6pt}]
  \node[anchor=west] at (0,171) {the path};
  \draw[cell] (0,140) rectangle (64,162); \node at (32,151) {block \(1\)};
  \draw[focus] (64,140) rectangle (128,162); \node at (96,151) {block \(2\)};
  \draw[cell] (128,140) rectangle (176,162); \node at (152,151) {\(\cdots\)};
  \draw[cell] (176,140) rectangle (240,162); \node at (208,151) {block \(r\)};
  \draw[cell] (240,140) rectangle (336,162); \node at (288,151) {sum-check};
  \draw[cell] (336,140) rectangle (430,162); \node at (383,151) {final queries};
  \draw[slate,densely dashed] (64,140)--(0,112);
  \draw[slate,densely dashed] (128,140)--(430,112);
  \draw[cell] (0,90) rectangle (70,112); \node at (35,101) {group \(1\)};
  \draw[cell] (70,90) rectangle (110,112); \node at (90,101) {\(\cdots\)};
  \draw[focus] (110,90) rectangle (190,112); \node at (150,101) {group \(i\)};
  \draw[cell] (190,90) rectangle (230,112); \node at (210,101) {\(\cdots\)};
  \draw[cell] (230,90) rectangle (310,112); \node at (270,101) {group \(m_0\)};
  \draw[cell] (310,90) rectangle (430,112); \node at (370,101) {selection of \(i\) and \(x\)};
  \draw[slate,densely dashed] (110,90)--(40,62);
  \draw[slate,densely dashed] (190,90)--(390,62);
  \draw[cell] (40,40) rectangle (150,62); \node at (95,51) {first \(r\) tables};
  \draw[kept] (150,40) rectangle (390,62); \node at (270,51) {last \(2r\) tables};
  \node[anchor=west,font=\footnotesize] at (0,22)
     {The groups before \(i\) and the first \(r\) tables of group \(i\) are released; its last \(2r\) tables are kept.};
  \node[anchor=west,font=\footnotesize] at (0,9)
     {The tables of every group after \(i\) are asked at \(x\), and their answers are tested.};
\end{tikzpicture}
\caption{The order of the steps for \(h=2\). Each of the \(r\)
blocks consists of \(m_0\) groups of \(3r\) tables and one
selection. A table takes two steps, one for its entries and one
for its inputs. In the last step of sum-check the kept tables are
asked at the three points.}\label{fig:timeline}
\end{figure}

\paragraph{Why this order.}
Two properties of the order are used. First, the first \(r\)
subblocks of a group determine the tables kept from that group, if
the group is written consistently, and the inputs of those tables
are chosen only afterwards. This is the order that
\cref{sec:encoding} requires. Second, when a group \(j\) is tested,
the encodings that remain afterwards come from a group \(i<j\).
They were complete before the first step of group \(j\). If a
later group could be kept, its tables might carry information
about the very inputs whose outputs we want to count.

\paragraph{Lengths.}
Let \(H_t\) be the number of steps of a block of level \(t\). Then
\(H_0=2\) and \(H_t=n_1H_{t-1}+1\), so \(H_t\le3n_1^{\,t}\). The
height of the graph is
\[
   H=rH_{h-1}+s_0+1=O_h\bigl(\alpha^{h-1}r^h\bigr).
\]

\subsection{Satisfying assignments give trees}\label{sec:inner-yes}

Let \(P\) be the assignment polynomial of a satisfying assignment.
Prescribe that the blocks contain the restrictions of \(P\) as
described, with the same tables in every group of a block, that
all answers are correct, and that the messages of sum-check are
the honest ones. Tables with all indices in \([r]\) then hold
values of the assignment, which are bits. All tests are passed,
for each of the \(K\) counted choices of every step.

The path to a tuple reached in this way can be reconstructed from
the tuple. The tuple contains the copy indices, the chosen groups
and points, and the choices of the verifier. With \(P\) they
determine all tables, messages, queries, and answers on the path.
An encoding that is still present contains its inputs, a release
keeps the inputs, and after a query the outputs determine the
inputs because the answer is correct (\cref{lem:report}(a)). So
every counted choice is determined. Different paths therefore end
at different tuples, and they form an arborescence with exactly
\(K\) children at every vertex outside \(V_H\).

\subsection{The polynomials of a path}\label{sec:inner-poly}

From now on let the formula be unsatisfiable, and suppose that
\(G\) has an arborescence \(\Tr\) of degree \(d=K/\alpha\), trimmed
to this degree. Fix a witness for every edge. There is no
assignment polynomial to start from. We read one from each path,
through the groups that the path selects.
\begin{itemize}
\item The polynomial of a block of level zero is that of its
table.
\item For a group in a block of level \(t\ge1\), interpolate the
polynomials of its first \(r\) subblocks in a new first variable,
with degree less than \(r\). The group is \emph{consistent} if the
polynomial of each of its last \(2r\) subblocks is the restriction
of this interpolant to the index of the subblock.
\item The polynomial of a block of level \(t\ge1\) is the
interpolant of the group it selects.
\item After the last block, the polynomials of the \(r\) blocks
are interpolated in a new first variable. This gives a polynomial
\(P\).
\end{itemize}

The values of \(P\) on the grid \([r]^h\times[a]\) are bits. To
evaluate \(P\) at a grid point one takes, at each interpolation,
the indicated one of the first \(r\) subblocks, and the table
reached in this way had to consist of bits when it was written.
This holds also when selected groups are inconsistent. So \(P\) is
the assignment polynomial of an assignment, and it violates a
clause.

An answer about a table is \emph{correct} if it is the value of
the polynomial of the table at the point asked. A complete block
is \emph{sound} if every group selected in it, by the block itself
or by a block nested in it, is consistent. A block of level zero
is sound.

\begin{lemma}[Kept tables]\label{lem:kept}
Let \(Q\) be a sound block of level \(u\) on a path of \(\Tr\), and
let \(P_Q\) be its polynomial.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For every \(y\in U^u\), the kept table of \(Q\) with index
\(y\) is \(P_Q(y,\cdot)\).
\item Let \(u\ge1\), let \(\iota\) be a group of \(Q\), and let the
prefix \(p\) of the path end just after the first \(r\) subblocks
of \(\iota\). On all extensions of \(p\) in \(\Tr\) on which \(Q\)
selects \(\iota\) and is sound, the kept tables of \(Q\) are the
same, and their inputs are chosen after \(p\). For \(u=0\) the
same holds for the prefix \(p\) that ends just after the table is
written.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For \(u=0\) the kept table is the block. For \(u\ge1\) the kept
table with index \((y,y')\) comes from subblock \(y\) of the
selected group. This subblock is sound, so by induction the table
is the restriction to \(y'\) of the polynomial of the subblock.
The group is consistent, so that polynomial is \(P_Q(y,\cdot)\),
and the table is \(P_Q(y,y',\cdot)\).

(b) On such an extension \(P_Q\) is the interpolant of the first
\(r\) subblocks of \(\iota\), which \(p\) contains. By (a) it
determines the kept tables. These tables are written in the last
\(2r\) subblocks of \(\iota\), after \(p\), and their inputs are
chosen later still. For \(u=0\) the table is on \(p\), and its
inputs are chosen in the next step.
\end{proof}

So the prefix fixes what the kept tables of \(Q\) must be
\emph{if} the path goes on to select \(\iota\) without an error
inside \(Q\). The prefix need not determine that \(\iota\) will be
selected. We bound all extensions that select it.

\subsection{Wrong answers reach few vertices}\label{sec:inner-wrong}

A wrong answer about a sound block is wrong about many tables. Two
different polynomials of degree less than \(r\) in each of \(u\)
variables differ at \((r+1)^u\) or more points of \(U^u\). To see
this, write their difference as a polynomial in the last \(u-1\)
variables with coefficients that are polynomials in the first. One
coefficient is not zero, and it has at most \(r-1\) roots in
\(U\). For each of the other \(r+1\) or more values of the first
variable the difference is a nonzero polynomial in \(u-1\)
variables, and we use induction.

We count ends at the step in which a block \(Q\) of level \(u\) is
asked. Up to that step the path may have written many more tables.
Let \(N\) be the number of tables that have to be allowed for. Two
situations occur.
\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=2.2em]
\item \(Q\) is a subblock of a group \(j\) in a block of level
\(u+1\), and the selection of that block chooses a group \(i<j\).
Then \(N=n_1^{\,u+1}\), the number of tables of the enclosing
block.
\item \(u=h-1\), so \(Q\) is one of the \(r\) blocks, and its kept
tables are asked in the last step. Then \(N=rn_1^{\,h-1}\), the
number of all tables.
\end{enumerate}
Let \(p\) be the prefix of \cref{lem:kept}(b) for a group \(\iota\)
of \(Q\), or for the table if \(u=0\), and let \(\ell\) be the
number of steps after \(p\) up to and including the step in which
\(Q\) is asked. Then
\begin{equation}\label{eq:ell-N}
        \ell\le8N .
\end{equation}
In situation~(I) this holds because \(\ell\le H_{u+1}\le3N\), and
in situation~(II) because \(\ell\le H\le3N+s_0+1\) and
\(s_0+1=3h+4\le5N\).

\begin{lemma}[Wrong answers]\label{lem:wrong}
Fix \(Q\), \(\iota\) and \(p\) as above. Consider the paths of
\(\Desc^\Tr_\ell(p)\) on which \(Q\) selects \(\iota\), on which no
inconsistent group is selected before the step in which \(Q\) is
asked, and which give a wrong answer about a kept table of \(Q\)
in that step. In situation~(I) the enclosing block may select any
group \(i<j\). These paths end at no more than
\begin{equation}\label{eq:endcount}
       K^{\ell}\cdot2^{\,3wN-p_0r^u}
\end{equation}
distinct vertices.
\end{lemma}
\begin{proof}
There are \(K^\ell\) sequences of counted choices in the \(\ell\)
steps. We can afford to count all answers given on the way, which
costs \(2^{3wN}\). The saving \(2^{p_0r^u}\) comes from the kept
tables of \(Q\). So we first fix the counted choices other than
inputs, then the answers, and only then count the outputs that the
inputs can produce. Let \(J\) of the \(\ell\) steps choose inputs.

\proofparagraph{Counted choices other than inputs.}
Fix the copy indices, the selected groups and the points chosen in
the \(\ell\) steps, and in situation~(II) the choices of the
verifier. Every step has \(K\) counted choices, and in the \(J\)
steps that choose inputs we leave the \(R\) possibilities for the
inputs open. So there are at most \(K^\ell/R^{J}\) possibilities.
They determine which tables are asked in which step and at which
points.

\proofparagraph{Answers.}
A table is asked in at most one step, at most three times. All
queries in the \(\ell\) steps concern the \(N\) tables of the
enclosing block, or in situation~(II) the \(N\) tables of the
path. Allow all \(2^{3wN}\) choices of the answers. Then we know
what becomes of every encoding that is present at the end of
\(p\): it is unchanged, or released, or replaced by an output that
the query and the answer determine.

\proofparagraph{Tables whose inputs are chosen after \(p\).}
There are \(J\) of them. None still has an encoding in the last
tuple. In situation~(I) all encodings that remain in the enclosing
block after its selection come from group \(i\), which was
complete before group \(j\) began, hence before the end of \(p\).
In situation~(II) the last step turns all remaining encodings into
outputs. Neither step keeps a table or a message. So each of the
\(J\) tables contributes its inputs or its outputs to the last
tuple, with at most \(R\) possibilities in either case.

For kept tables of \(Q\) we can do better. All selections inside
\(Q\) were consistent, so by \cref{lem:kept} the prefix fixes the
kept tables of \(Q\), and their inputs are chosen after it. The
selected groups say which of the \(J\) tables they are.

Among the queries of the step in which \(Q\) is asked, take the
first with a wrong answer about \(Q\). The correct answers on \(U^u\) are the values of a
polynomial of degree less than \(r\) in each variable, by
\cref{lem:kept}(a). The answers given pass the same degree test:
in situation~(I) restrict the test on \([3r]\times U^u\) to the
index of \(Q\), and in situation~(II) the test is on \(U^{h-1}\)
itself. So the two differ at \(r^u\) or more points. What we have
fixed identifies that many kept tables of \(Q\), and in each of
them one bit that is answered wrongly. The table was fixed before
its inputs, so by \cref{lem:report}(b) it contributes at most
\(R\,2^{-p_0}\) strings of outputs.

Altogether the number of last tuples is at most
\[
   \frac{K^{\ell}}{R^{J}}\cdot2^{3wN}\cdot
   \bigl(R\,2^{-p_0}\bigr)^{r^u}R^{\,J-r^u}
   =K^{\ell}\cdot2^{\,3wN-p_0r^u}. \qedhere
\]
\end{proof}

No lower bound on the chance that \(\iota\) is selected is needed,
and later tables may depend on earlier inputs in any way.

\subsection{Proof of \texorpdfstring{\cref{thm:inner}}{the theorem}}%
\label{sec:inner-proof}

Part~(a) was shown in \cref{sec:inner-yes}. For part~(b) we
continue with the arborescence \(\Tr\) of \cref{sec:inner-poly}
and derive a contradiction.

Cut every branch of \(\Tr\) directly after the first selection at
which it gives a wrong answer or selects an inconsistent group. If
there is no such selection, the branch runs to its sink. In the
tree that remains every node that is not a leaf still has exactly
\(d\) children. We assign each leaf to a proper ancestor, and show
that the leaves assigned to a node, at distance \(\ell\), number at
most \eqref{eq:stop-target}. There are three kinds of leaves.

\proofparagraph{A wrong answer.}
The wrong answer is given at a selection, or in the last step. At
a selection let \(Q\) be the first of the tested subblocks with a
wrong answer. In the last step let \(Q\) be the first of the \(r\)
blocks with a wrong answer. Assign the leaf to the prefix \(p\) of
\cref{lem:kept}(b) for the group that \(Q\) selected, or for the
table if \(Q\) has level zero.

No inconsistent group was selected before this step. So
\cref{lem:wrong} applies. With \(N\), \(u\) and \(\ell\) as there,
\(p_0r^u\ge8N(w+\log(2\alpha))\) by \eqref{eq:reps}: in
situation~(I) because \(u+1\le h-1\), and in situation~(II) with
equality. With \eqref{eq:ell-N} this gives
\begin{equation}\label{eq:markweight}
      3wN+\ell\log(2\alpha)\;\le\;p_0r^u .
\end{equation}
By \eqref{eq:endcount} the leaves assigned to \(p\) end at no more
than \(K^\ell(2\alpha)^{-\ell}\) distinct vertices, and they are as
many as their ends. When \(Q\) is tested at a selection, this is
where the capacities of an intermediate layer are used. The lemma
does not ask that the selection made at the step itself be
consistent, so a step with both kinds of error is covered here.

\proofparagraph{An inconsistent selection with correct answers.}
Assign the leaf to its parent \(p\), the node just before the
selection. All \(m_0\) groups of the block are fixed by \(p\). Let
\(j\) be the last inconsistent one. A choice \(i>j\) would select
a consistent group. The choice \(i=j\) accounts for \(K/m_0\) of
the counted choices. It remains to consider \(i<j\), where group
\(j\) is tested.

Let \(t\) be the level of the block. In group \(j\), one of the
last \(2r\) subblocks has a polynomial that differs from the
restriction of the interpolant of the first \(r\). Both have
degree less than \(r\) in each of their first \(t-1\) variables,
and \(|U|=2r\). So for some \(y'\in U^{t-1}\) they differ as
polynomials in the last variable, and for this \(y'\) they agree
at no more than \(a-1\) points \(x\).

All subblocks are sound, since we cut at the first error. By
\cref{lem:kept}(a) the correct answers at \(y'\) are the values of
the polynomials of the subblocks. The test on
\([3r]\times U^{t-1}\), restricted to \(y'\), says that the
answers are the values of a polynomial of degree less than \(r\) in
the index of the subblock. With correct answers this polynomial is
the interpolant of the first \(r\) subblocks, so the test forces
the two polynomials above to agree at \(x\). A counted choice with
correct answers leads to one next vertex. So the number of leaves
assigned to \(p\) is at most
\[
    K\Bigl(\frac1{m_0}+\frac{a-1}{q}\Bigr)\;\le\;\frac K{2\alpha},
\]
which is \eqref{eq:stop-target} for \(\ell=1\).

\proofparagraph{A sink reached with correct answers.}
On such a path all blocks are sound. By \cref{lem:kept}(a) the
kept tables are the restrictions of the polynomials of the blocks,
so the degree tests of the last step return the true values at
\(z'\), and the interpolation in the index of the block the true
values of \(P\). The final check thus passed with the true values
of \(P\), which has bits on the grid and violates a clause. By
\cref{lem:agreement} there is a first round with an agreement.
Assign the leaf to the prefix \(p\) just before the choice of the
verifier in that round.

This prefix fixes \(P\) and the current message. At most a
fraction \(2(B_*-1)/q\) of the counted choices of the next step
give an agreement. Each sequence of the remaining counted choices
leads to at most one sink with correct answers: the choices of the
verifier determine the queries, the tables determine the answers,
and no message is kept. The distance is \(\ell\le s_0\), so the
number of leaves assigned to \(p\) is at most
\[
    K^{\ell}\,\frac{2(B_*-1)}{q}\;\le\;K^{\ell}(2\alpha)^{-s_0}
    \;\le\;K^{\ell}(2\alpha)^{-\ell} .
\]

\proofparagraph{One rule and one distance for each node.}
The step that follows \(p\) shows which of the three rules
assigned leaves to it. For the second rule it is a selection. For
the third it is a choice of the verifier. For the first it either
chooses the inputs of a table, or it begins the \((r+1)\)-st
subblock of a group. In the last case the position determines the
group and the block \(Q\): the step lies inside \(Q\), and for
every block nested in \(Q\) that begins there it is the first
step. A block is asked at one step only, the selection of the
block that contains it as a subblock, or the last step if it is
one of the \(r\) blocks. So all leaves assigned to \(p\) lie at
one distance \(\ell\).

Every node of the cut tree is thus assigned at most
\eqref{eq:stop-target} leaves, all at one distance. This
contradicts \cref{lem:stop}, and proves part~(b).

\proofparagraph{The size.}
We have \(q=v^{O(1)}\), \(w=O(\log v)\) and \(\kappa=v^{o(1)}\), so
\(\log K\le\alpha^{h-1}r\,v^{o(1)}\) by \eqref{eq:reps}. A tuple
keeps \(O(\log K)\) bits for each of the
\(H=O_h(\alpha^{h-1}r^h)\) steps. It also holds at most one table,
of \(wa\) bits, or one message, of \(O(wB_*)\) bits. The
polynomials of blocks of positive level exist only in the
analysis. So a vertex is described by
\((a+\alpha^{2h-2}r^{h+1})\,v^{o(1)}\) bits.

To construct the graph we list the tuples and test all pairs in
consecutive layers. A path writes \(rn_1^{\,h-1}\) tables, so a
step has at most \(2^{3wrn_1^{h-1}}\) sets of answers, and for each
of them the encodings, the interpolations and the tests are
computed within the same bound. If no path leads from the source
to the last layer, then by part~(a) the formula is unsatisfiable,
and we output a single path of length \(H\). This proves
\eqref{eq:inner-size}. \qed

\subsection{Consequences}\label{sec:inner-cons}

\begin{corollary}[Constant ratios]\label{cor:constant}
Assume fixed-power Weak ETH, and let \(\alpha\ge1\) and
\(\delta>0\) be constants. There is no deterministic
\(\alpha\)-approximation for Santa Claus in time
\(m^{O(1)}n^{O((\log n)^{1-\delta})}\), even with values in
\(\{0,1,K\}\) whose pairs of value \(K\) form a matching, and none
for single-source layered MMDA in time
\(n^{O((\log n)^{1-\delta})}\). There is no deterministic
\((2-1/\alpha)\)-approximation for makespan minimization on
unrelated machines in time \(n^{O((\log n)^{1-\delta})}\), even
with processing times in \(\{1,K,\infty\}\).
\end{corollary}
\begin{proof}
We may assume that \(\delta<1\). Let \(\alpha'\ge2\) be a power
of two larger than \(\alpha\). Choose \(h\) with
\(\delta(h+1)>1\), and apply \cref{thm:inner} with the gap
\(\alpha'\) and \(r=\lceil v^{1/(2h+1)}\rceil\). By
\eqref{eq:inner-size} the logarithms of the size of \(G\) and of
the construction time are \(v^{(h+1)/(2h+1)+o(1)}\). An
\(\alpha\)-approximation distinguishes the two cases of the
theorem. If it runs in time
\(n^{O((\log n)^{1-\delta})}\), the formula is decided in time
\[
     2^{\,v^{(2-\delta)(h+1)/(2h+1)+o(1)}} ,
\]
and \((2-\delta)(h+1)<2h+1\) by the choice of \(h\).

For Santa Claus and makespan we use \cref{prop:alloc,prop:sched}.
If \(G\) has fewer than \(K^H\) vertices it has no arborescence as
in part~(a), and the formula is unsatisfiable. Otherwise \(K\) is
at most the number of vertices, and the allocation instance and
the schedule instance of \((G,K)\) have a size polynomial in that
of \(G\). The optimum of the allocation instance is at least \(K\)
in the first case and below \(K/\alpha'\) in the second. The
optimal makespan is \(K\) in the first case and more than
\((2-1/\alpha')K\) in the second, which is more than
\((2-1/\alpha)K\).
\end{proof}

This is the first row of \cref{thm:lower} for a constant ratio,
and the lower bound of \cref{thm:makespan}.
\Cref{sec:makespan} adds that every job may be restricted
to three machines and that a solution of the configuration LP may
be given.

The construction also allows the ratio to grow slowly. In
\eqref{eq:inner-size} a larger gap multiplies the second term by
\(\alpha^{2(h-1)}\). One can make up for this by writing fewer
tables, each of them longer.

\begin{corollary}[Slowly growing ratios]\label{cor:smallpowers}
Assume fixed-power Weak ETH. Fix an integer \(h\ge2\) and a
constant \(0\le\eta<1/(2(h-1))\), and let
\begin{equation}\label{eq:smallpowers}
     p_h=\frac h{h+1}\,\bigl(1-2(h-1)\eta\bigr).
\end{equation}
For every fixed \(\delta>0\) there is no deterministic
\(O((\log n)^\eta)\)-approximation for single-source layered MMDA
in time \(n^{O((\log n)^{p_h-\delta})}\), and none for Santa Claus
in time \(m^{O(1)}n^{O((\log n)^{p_h-\delta})}\).
\end{corollary}
\begin{proof}
Note that \(p_h>0\). Choose a rational \(s\) with
\(\max\{0,\,p_h-\delta\}<s<p_h\), and let
\(L_0=v^{1/(1+s)}\). We construct an instance with
\(\log n\le L_0^{1+o(1)}\). The proposed running time is then
\(2^{L_0^{\,1+\max\{0,\,p_h-\delta\}+o(1)}}\), and the exponent of
\(L_0\) is below \(1+s\). So the formula would be decided in time
\(2^{v^{1-\gamma}}\) for a fixed \(\gamma>0\).

By \eqref{eq:smallpowers} there is a rational \(\eta'>\eta\) with
\(2(h-1)\eta'+\frac{h+1}hs<1\). Apply \cref{thm:inner} with
\[
   r=\bigl\lceil L_0^{\,s/h}\bigr\rceil
   \qquad\text{and}\qquad
   \alpha=2^{\lceil\eta'\log L_0\rceil}.
\]
Then \(v/r^h\le L_0\), and
\(\alpha^{2(h-1)}r^{h+1}=o(L_0)\) by the choice of \(\eta'\). By
\eqref{eq:inner-size} the logarithms of the size and of the
construction time are at most \(L_0^{1+o(1)}\). The gap \(\alpha\)
is at least \(L_0^{\eta'}\), which exceeds every fixed multiple of
\((\log n)^\eta\) once \(v\) is large. For Santa Claus we use
\cref{prop:alloc} as in the proof of \cref{cor:constant}; the
logarithm of the number of resources is also at most
\(L_0^{1+o(1)}\).
\end{proof}

\begin{proof}[Proof of the first row of \cref{thm:lower}]
Fix \(0<\delta<1\). We must exclude the time
\(m^{O(1)}n^{O((\log n)^{1-\delta})}\) for the ratio
\(O((\log n)^{\delta^2/8})\). Let
\[
     h=\lceil2/\delta\rceil\qquad\text{and}\qquad
     \eta=\delta^2/8 .
\]
Then \(2(h-1)\eta<\delta/2\), so \cref{cor:smallpowers} applies,
and
\[
   1-p_h=\frac1{h+1}+\frac{2h(h-1)}{h+1}\,\eta
        <\frac\delta2+\frac\delta2 .
\]
So \(p_h>1-\delta\), and the corollary with the saving
\(p_h-(1-\delta)\) in place of \(\delta\) gives the claim, for
Santa Claus and already for single-source layered MMDA.
\end{proof}

For \(\eta=1/10\) already \(h=2\) gives \(p_h=8/15\). To compare
with the power \(1/2\) of \cref{thm:larger}, write
\[
     p_h=\frac12+\frac{h-1}{2(h+1)}\,(1-4h\eta).
\]
So this construction gives more than \(1/2\) exactly when
\(\eta<1/(4h)\) for some \(h\ge2\), that is, for \(\eta<1/8\). For
larger \(\eta\) its dependence on the gap is too costly, and the
better bound is that of \cref{sec:larger}. Which power is the
right one for ratios \((\log n)^\eta\) with small \(\eta\) is not
known; we return to this in Part~\ref{part:cons}.

\section{A constant \texorpdfstring{\(\varepsilon\)}{epsilon}}\label{sec:lists}

Fix \(\varepsilon>0\) and let the instance grow. The second
algorithm then gives an \(O(n^\varepsilon)\)-approximation in
polynomial time, of degree \(O(1/\sqrt\varepsilon)\) in \(n+m\).
Is this degree necessary? A hypothesis about 3-SAT of the kind used
so far cannot tell (Section~\ref{sec:results}). We compare the degree with that of two
problems whose best known algorithms are polynomial of a degree
that grows with a parameter \(k\).

The two problems are those of \cref{sec:results}. We are given
\(k\) lists of at most \(M\) entries, and we must
choose one entry from each list so that the chosen entries add up
to zero. In \emph{\(k\)-SUM} the entries are integers of absolute
value at most \(M^{2k}\). In
\emph{\(k\)-XOR} they are vectors of \(2k\lceil\log M\rceil\) bits,
added modulo two in
every coordinate. Sorting the sums of half of the lists solves
both in time \(M^{\lceil k/2\rceil+o(1)}\). Let
\(\sigma_{\rm sum}(k)\) and \(\sigma_{\rm xor}(k)\) be the infima
of the exponents \(\sigma\) such that the respective problem is
decided by a deterministic algorithm in time \(O_k(M^{\sigma})\).
For every \(k\) a different algorithm is allowed.

On the other side let \(\deg(\varepsilon)\) be the infimum of the
degrees \(d\) such that Santa Claus has a deterministic
\(O_\varepsilon(n^\varepsilon)\)-approximation in time
\(O_\varepsilon((n+m)^d)\). The lower bounds below hold already
for instances with \(n\le m\le2n\) and values in \(\{0,1,K\}\)
whose pairs of value \(K\) form a matching that covers all players
but one.

\begin{proposition}[From lists to a constant \(\varepsilon\)]%
\label{prop:transfer}
There is a computable nondecreasing function
\(G(k)=2^{O((\log\log(4k))^3)}\) such that for all sufficiently
large \(k\)
\[
   \varepsilon\le\frac1{k^2G(k)}
   \quad\Longrightarrow\quad
   \max\bigl\{\sigma_{\rm sum}(k),\sigma_{\rm xor}(k)\bigr\}
   \;\le\;O\bigl(1+\deg(\varepsilon)\bigr),
\]
with an absolute implied constant.
\end{proposition}

\begin{proof}[Proof of \cref{thm:fixed,cor:fixed} from
\cref{prop:transfer}]
For a small \(\varepsilon\) let \(k\) be the largest even integer
with \(k^2G(k)\le1/\varepsilon\). Since \(G(k)=k^{o(1)}\), we have
\(1/\varepsilon=k^{2+o(1)}\) as \(\varepsilon\) tends to zero. If
\(\deg(\varepsilon)\le(1/\varepsilon)^{1/2-\delta}\), the
proposition gives both list problems an exponent of at most
\(O(1+k^{(2+o(1))(1/2-\delta)})=k^{1-2\delta+o(1)}\), which is less
than \(k^{1-\delta}\) for large \(k\). If this happens for
arbitrarily small \(\varepsilon\), it happens for arbitrarily
large even \(k\). This is \cref{thm:fixed}.

For \cref{cor:fixed} assume fixed-power Weak \(k\)-SUM: for every
fixed \(\eta>0\) and all large \(k\) no algorithm solves \(k\)-SUM
in time \(O(M^{k^{1-\eta}})\). Then
\(\sigma_{\rm sum}(k)\ge k^{1-o(1)}\), and the proposition gives
\(\deg(\varepsilon)\ge k^{1-o(1)}=(1/\varepsilon)^{1/2-o(1)}\) for
every small \(\varepsilon\). With the second algorithm,
\(\deg(\varepsilon)=(1/\varepsilon)^{1/2\pm o(1)}\). The same
follows from the corresponding hypothesis about \(k\)-XOR.
\end{proof}

The reduction uses the approximation algorithm for one
\(\varepsilon\) at a time, and the constant in its ratio may depend
on \(\varepsilon\) in any way.

\subsection{What the reduction must achieve}\label{sec:lists-plan}

A path will write a solution of the list problem, one chosen entry
at a time. Call the entry chosen from the \(i\)-th list the
\(i\)-th \emph{summand}. The graph has a height of about \(k\), and
it must do two things at once.

Its size must be \(M^{O(1)}\) with an exponent that does not depend
on \(k\). Otherwise a polynomial-time algorithm on the graph says
nothing about the degree in \(M\). So a vertex has room for the
index of one summand, of \(\log M\) bits, but not for \(k\) of
them. Of every earlier summand it can keep a record of only about
\((\log M)/k\) bits.

And the gap must exceed the ratio \(n^{\varepsilon}\). Suppose the
sinks below every prefix are fewer by a factor \(2^A\). The record
of a summand then takes about \(A\) bits, up to a factor
\(k^{o(1)}\). The records of \(k\) summands must fit into
\(O(\log M)\) bits, so \(A\) is about \((\log M)/k\). A tree with a degree requirement turns this
into a gap of \(2^{A/(2H)}\), which is \(M^{1/k^{2+o(1)}}\). This is
where \(\varepsilon\approx1/k^2\) comes from. A Steiner tree gets
the whole of \(2^A\), which is why its bound has
\(\varepsilon\approx1/k\).

\paragraph{Why we encode twice.}
In \cref{sec:clique} the queries at the sinks had to reveal a
disagreement between two names of the same vertex. Here the single
summands may be arbitrary, and the only error is in their sum. We
first encode every summand by the same linear map. The sum can
then be tested at a few common positions, because the samples of
the summands add up to a sample of the encoded sum.

This is not enough. A path can repair a wrong sum by changing a few
answers about \emph{each} summand, and to count ends below one
prefix we need many wrong bits about \emph{one} summand. So the
answers are encoded as well. Changing one answer about a summand
then changes many bits of its report, and the first summand with a
false report is where the count starts, as in
\cref{sec:atsinks-no}. The difficulty is that the report depends
on the sample, and the tables behind it must be written before the
sample is chosen. They must also be small, of a size that depends
on \(k\) only, since their records are all that is kept of a
summand.

\subsection{Both problems as one vector sum}\label{sec:lists-vector}

We bring both problems into the following form. There are \(t\)
lists of at most \(M\) vectors over \(\mathbb Z_{2^u}\), the
integers modulo \(2^u\), with \(k\le t=O(k)\), \(u=O(\log k)\), and
\(O(k\log M)\) coordinates. We ask for one vector \(x_i\) from each
list such that
\[
     x_1+\cdots+x_t=0 .
\]
Instances with \(M<k\) are solved by enumeration. For \(k\)-XOR
this is the problem itself, with \(u=1\) and \(t=k\).

For \(k\)-SUM the digits of a sum depend on each other only
through the carries, and we make the carries choices from further
lists. Add the same integer to all entries to make them
nonnegative, and let the target \(\tau\) be \(k\) times that
integer. Write numbers in base \(k\) with \(a=O(k\log M/\log k)\)
digits, enough for \(\tau\) and for every possible sum. Let
\(z_{ij}\) be digit \(j\) of the entry chosen from list \(i\),
with the units at \(j=0\). The sum is \(\tau\) if and only if
there are integers \(0\le y_j<k\) with \(y_0=y_a=0\) and
\begin{equation}\label{eq:carry}
     \sum_{i=1}^kz_{ij}+y_j=\tau_j+k\,y_{j+1}
     \qquad\text{for }0\le j<a .
\end{equation}
Ordinary addition supplies such carries \(y_j\) when the sum is
\(\tau\). Conversely, multiplying \eqref{eq:carry} by \(k^j\) and
adding over \(j\) cancels them. Both sides of \eqref{eq:carry} are
at most \(k^2-1\), so the equations may be tested modulo \(2^u\)
for \(u=\lceil2\log k\rceil\).

The first \(k\) lists consist of the vectors of digits, with the
digits of \(\tau\) subtracted in the first list. Divide the unknown
carries into groups of at most \(\lfloor\log_kM\rfloor\). For each
group there is one list, with an entry for every assignment to its
carries; a carry \(y_j\) contributes \(y_j\) in coordinate \(j\)
and \(-k\,y_j\) in coordinate \(j-1\). Such a list has at most
\(M\) entries, and there are \(O(k)\) groups.

\subsection{A code, used twice}\label{sec:lists-code}

Fix an integer \(A\ge4(t+2)\) with \(t^2A\ge\log M\). It is the
number of bits by which we reduce the sinks below a prefix. Let
\[
    \rho=16A .
\]
A sample will consist of one position in each of \(\rho\) rows.
What matters for the size of the tables is the number of columns,
which must be bounded in terms of \(t\) alone while the lists and
the sample grow.

\paragraph{The code.}
Let \(D=8\lceil\log(2t)\rceil\), let \(Q\) be a power of four with
\((32D)^2\le Q\le(64D)^2\), and let \(w=\log Q\). For every input
length \(a\) we use a linear map
\(\psi_a\colon\FF_Q^a\to V_a\) and linear codes
\(V_a,V_a^{+}\subseteq\FF_Q^{N_a}\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \(a\le N_a\le Qa\), and the first \(a\) symbols of
\(\psi_a(x)\) are \(x\).
\item The coordinatewise product of any \(D\) words of \(V_a\)
lies in \(V_a^{+}\).
\item Two different words of \(V_a^{+}\) differ in at least
\(3N_a/4\) positions.
\end{enumerate}
Property~(iii) holds for \(V_a\) as well, since the \(D\)-th power
of a word has the same nonzero positions as the word. Such codes
are the Garcia--Stichtenoth codes in the form given by Wang, Wang,
and Wu~\cite[Theorem~3.2]{www}. One takes the first length
\(N_a=(Q-\sqrt Q)\,Q^{j/2}\), \(j\ge0\), with
\(6N_a/\sqrt Q\ge a\). Then \(N_a\le Qa\) and the dimension of
\(V_a\) is at least \(a\). Moving \(a\) independent columns of a
generator matrix to the front, in both codes alike, gives~(i). For
a fixed \(Q\) the construction is deterministic and takes time
polynomial in \(N_a\).

\paragraph{First use: a nonzero sum is seen.}
Let \(a\) be the length of the vectors, padded with zeros to at
least \(\rho\) coordinates, so \(a=O(t^3A)\). We need a map that is
linear over \(\mathbb Z_{2^u}\), and \(\psi_a\) is linear over a
field of characteristic two. Restrict \(\psi_a\) to \(\FF_2^a\) and
write every symbol of the result in a fixed binary basis. This is
a matrix of zeros and ones with \(N_a\) blocks of \(w\) rows. Let
\[
    \Psi\colon\mathbb Z_{2^u}^{\,a}\longrightarrow
             \bigl(\mathbb Z_{2^u}^{\,w}\bigr)^{N_a}
\]
be the map given by the same matrix over \(\mathbb Z_{2^u}\).

\begin{lemma}\label{lem:ring-distance}
For \(x\ne0\) at least \(3N_a/4\) of the blocks of \(\Psi x\) are
nonzero.
\end{lemma}
\begin{proof}
Take integers that represent the coordinates of \(x\) and divide
them by the largest power \(2^j\) that divides all of them. Then
\(j<u\), and modulo two the quotient is a nonzero binary vector.
By~(iii) its image under the binary matrix, modulo two, has at
least \(3N_a/4\) nonzero blocks. In each of them some entry of the
integer image is odd, and \(2^j\) times an odd number is not zero
modulo \(2^u\).
\end{proof}

Arrange the blocks of \(\Psi x\) in \(\rho\) rows of length
\(2^d\), for the smallest \(d\ge0\) with \(\rho\,2^d\ge N_a\),
filling up with zero blocks. This at most doubles the length, and
\(2^d=O(Qt^3)\), so \(d+1\le D\) once \(t\) is large. An
\emph{address} chooses one column in every row. It has \(\rho d\)
bits and is the same for all summands. Since \(\Psi\) is linear,
the blocks of the summands at an address add up to the blocks of
\(\Psi(x_1+\cdots+x_t)\) at this address. If the sum is zero they
add up to zero at every address. If not, let \(\beta_j\) be the
fraction of nonzero blocks of \(\Psi(\sum_ix_i)\) in row \(j\).
The fraction of the addresses at which all \(\rho\) blocks are
zero is
\begin{equation}\label{eq:sample}
   \prod_{j=1}^{\rho}(1-\beta_j)
   \;\le\;\exp\Bigl(-\sum_j\beta_j\Bigr)
   \;\le\;\exp(-3\rho/8)\;<\;2^{-A},
\end{equation}
by \cref{lem:ring-distance}.

\paragraph{Second use: a report cannot be changed a little.}
When the address is chosen the path no longer has the summands.
For each summand it is asked for a \emph{report}, which contains
the \(\rho\) blocks at the address. A block has \(uw\) bits. For
the second use of the code we read them as \(u\) symbols of
\(\FF_Q\); the sum over \(\mathbb Z_{2^u}\) is checked after
reading them as bits again.

Take the codes for the input length \(\rho\), that is
\(\psi_\rho\), \(V_\rho\), \(V_\rho^{+}\), of length
\(N_\rho\le Q\rho\). We describe the report for one of the \(u\)
symbols of a block. It must be a word of \(V_\rho^{+}\) whose first
\(\rho\) symbols are the symbols at the address. And each of its
symbols must be readable from a table that is written
\emph{before} the address is chosen.

For every column \(z\in\{0,1\}^d\) let \(B_z\in V_\rho\) be the
image under \(\psi_\rho\) of the \(\rho\) symbols in that column,
one from each row. Let \(\iota=\psi_\rho(1,\ldots,1)\). An address
is a \(\rho\times d\) array of bits; let \(Z_1,\ldots,Z_d\in
V_\rho\) be the images under \(\psi_\rho\) of its \(d\) columns.
Consider the word
\begin{equation}\label{eq:report-word}
    \iota^{\,D-d-1}\sum_{z\in\{0,1\}^d}B_z
       \prod_{\nu:\,z_\nu=1}Z_\nu
       \prod_{\nu:\,z_\nu=0}(\iota-Z_\nu),
\end{equation}
with all operations coordinatewise. It has three properties.
\begin{itemize}
\item At each of the first \(\rho\) positions \(\iota\) is one and
\(Z_\nu\) is a bit of the address of that row. So only the term of
the chosen column remains, and the symbol is the one at the
address.
\item Every term is a product of \(D\) words of \(V_\rho\). So the
word lies in \(V_\rho^{+}\), by~(ii).
\item Its symbol at a position \(j\) depends on the address only
through \(\bigl(Z_1(j),\ldots,Z_d(j)\bigr)\in\FF_Q^{\,d}\).
\end{itemize}
By the third property the symbol at position \(j\) can be read
from a table with one entry for each of the \(Q^d\) values of this
tuple. So for a summand we prepare, at each of the \(N_\rho\)
positions, one table that holds the \(uw\) bits of the answer for
every tuple. A table has
\[
       \lambda=uw\,Q^d
\]
bits, a number that is bounded in terms of \(t\) alone, since
\(2^d=O(Qt^3)\).

The report of a summand consists of \(u\) words of
\(V_\rho^{+}\), that is, of \(uwN_\rho\) bits. The test in the last
step requires that each of these words lies in \(V_\rho^{+}\), and
that the blocks given by the first \(\rho\) positions of all
reports add up to zero. A report that passes the first test and is
not the true one differs from it in one of its \(u\) words, hence
by~(iii) in at least \(3N_\rho/4\) symbols of that word, hence in
at least \(3N_\rho/4\) bits. \Cref{fig:lists} shows the two
encodings of a summand side by side.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
  \draw[slate,fill=hair!25,line width=.5pt] (0,44) rectangle (52,62);
  \node at (26,53) {\(x_i\)};
  \draw[navy,line width=.6pt,->] (55,53) -- (88,53);
  \node[above] at (71,54) {\(\Psi\)};
  \draw[slate,fill=hair!25,line width=.5pt] (92,26) rectangle (212,80);
  \foreach \y in {35,44,53,62,71} {\draw[slate,line width=.3pt] (92,\y) -- (212,\y);}
  \foreach \x/\y in {122/26,176/35,104/44,150/53,194/62,134/71}
      {\fill[navy!55] (\x,\y) rectangle (\x+12,\y+9);}
  \node[below] at (152,24) {\(\rho\) rows of \(2^d\) blocks};
  \draw[navy,line width=.6pt,->] (216,53) -- (258,53);
  \node[above] at (237,54) {\(\psi_\rho\), \eqref{eq:report-word}};
  \draw[slate,fill=hair!25,line width=.5pt] (262,44) rectangle (430,62);
  \fill[navy!55] (262,44) rectangle (300,62);
  \draw[slate,line width=.5pt] (262,44) rectangle (430,62);
  \node at (365,53) {\(u\) words of \(V_\rho^{+}\)};
  \node[below] at (281,42) {first \(\rho\)};
  \node[below] at (365,42) {a report, \(uwN_\rho\) bits};
\end{tikzpicture}
\caption{The two encodings of a summand. The first makes a nonzero
sum visible at most addresses. The blocks at the address are the
first \(\rho\) symbols of the report, and the second encoding
makes every false report wrong in at least \(3N_\rho/4\) bits.
Every symbol of a report is read from a table of \(\lambda\) bits
that was written with the summand, before the address was
chosen.}\label{fig:lists}
\end{figure}

\subsection{The graph}\label{sec:lists-graph}

A bit of a report is one query to the table of its position, and
the address determines which. Each of these bits gets
\(p_0=8uw\) encodings of its table, all used with the same query
and the same answer. We use \cref{lem:short}. Since
\(\log\lambda=O(\log t\log\log(4t))\), the inputs have a length
\(\kappa=2^{O((\log\log(4t))^3)}\). Let
\[
   J=\max\bigl\{\rho d,\ uwN_\rho\cdot p_0\cdot\kappa\bigr\},
   \qquad K=2^{J},\qquad H=t+2 .
\]
Every step has a counted choice of \(J\) bits. Bits that a step
does not use are a copy index and are kept.
\begin{enumerate}
\item The path chooses an entry of the first list, as a response.
The tuple keeps its index and the counted string.
\item For \(i=1,\ldots,t\), the counted string gives the inputs of
the \(i\)-th summand, and the tuple keeps the encodings of its
tables in place of its index. If \(i<t\), the path also chooses an
entry of list \(i+1\), as a response.
\item In the last step the counted string gives the address. The
response consists of the reports of all summands. The step makes
the two tests of \cref{sec:lists-code} and replaces all encodings
by their outputs. The address and all copy indices are kept, the
reports are not.
\end{enumerate}
There are \(K^H\) tuples of the last layer. As before we add a
path of length \(H\) from \(s\) to each of them through new
vertices, so that \(G\) has exactly \(K^H\) sinks.

\begin{lemma}\label{lem:lists-graph}
If the vector sum has a solution, \(G\) has an arborescence in
which every vertex outside \(V_H\) has exactly \(K\) children,
through all sinks. If it has none, the terminal paths of \(G\) can
be assigned to proper prefixes of positive length such that the
paths assigned to a prefix of length \(i\) end in at most
\(2^{-A}K^{H-i}\) distinct sinks.
\end{lemma}
\begin{proof}
For the first statement prescribe the summands of a solution and
the true reports. All tests are passed for every address. Before
the last step every encoding contains its inputs. In the last step
the address determines the queries and the true reports, and the
outputs determine the inputs by \cref{lem:report}(a). So different
paths end at different tuples.

Now suppose there is no solution, and fix a witness for every
edge. An additional path is assigned to its prefix of length one;
it leads to one sink, and \(K\ge2^A\).

A path all of whose reports are true is assigned to its prefix of
length \(H-1\), before the last step. This prefix fixes the
summands, whose sum is not zero. By \eqref{eq:sample} fewer than
\(2^{-A}K\) of the counted strings of the last step pass the test,
and with true reports each leads to one sink.

For any other path let the \(i\)-th summand be the first with a
false report. The path is assigned to its prefix of length \(i\),
which contains this summand but not its inputs. Fix the counted
string of the last step. The outputs of the earlier summands are
then determined, because their reports are true. For the \(i\)-th
summand every false report that passes the test has at least
\(3N_\rho/4\) wrong bits. By \cref{lem:report}(c), applied to the
\(2^{uwN_\rho}\) possible reports with \(p_0=8uw\) inputs for each
bit, the outputs of this summand, the unused bits included, are at
most
\[
    K\cdot2^{\,uwN_\rho-(3N_\rho/4)\,8uw}=K\,2^{-5uwN_\rho}
    \;\le\;K\,2^{-A}
\]
strings. For each of the \(t-i\) later summands and for the last
step we allow all \(K\) strings. This gives at most
\(2^{-A}K^{H-i}\) sinks, however later choices depend on earlier
inputs.
\end{proof}

\paragraph{The two gaps.}
As in \cref{sec:height} let \(g=\lfloor A/(2H)\rfloor\). Since
\(A\ge4H\) we have \(H2^{-A+gH}\le H2^{-A/2}<1\). So in the second
case of \cref{lem:lists-graph} there is no solution of degree
\(K/2^g\), even with capacities only at sinks, by
\cref{lem:charging}. For directed Steiner tree with the costs of
\cref{lem:steiner} the two cases differ by a factor of at least
\(2^A/H\).

\subsection{The size, and the proof of
\texorpdfstring{\cref{prop:transfer}}{the proposition}}%
\label{sec:lists-size}

A vertex holds the index of one summand, of \(\lceil\log M\rceil\)
bits, and \(O(J)\) bits for each earlier summand. We have
\(N_\rho\le16QA\), \(u=O(\log t)\) and \(Q=O(\log^2(4t))\). So
there is a computable nondecreasing function
\(G_0(t)=2^{O((\log\log(4t))^3)}\) with \(J\le A\,G_0(t)\), and a
vertex is described by
\[
      O\bigl(\log M+t\,A\,G_0(t)\bigr)
\]
bits. To construct the graph we list the tuples and the
transitions, with at most \(2^{tuwN_\rho}\) sets of reports in the
last step. For a fixed \(t\) the codes are constructed in time
polynomial in \(A\), and the sizes of all tables are bounded in
terms of \(t\). So the construction takes time
\(f_0(t)\,2^{O(\log M+tAG_0(t))}\) for a computable function
\(f_0\).

This includes the allocation instance of \((G,K)\). Because of the
additional paths, \(G\) has at least as many vertices outside
\(V_H\) as sinks. So the allocation instance has \(n\) players and
\(m=n-1+K^H\) resources with \(n\le m\le2n\), and \(K\le m\).

\begin{proof}[Proof of \cref{prop:transfer}]
For large \(t\) we have \(G_0(t)\le t\). Let
\[
    A=\max\Bigl\{4H,\
       \Bigl\lceil\frac{\log M}{t\,G_0(t)}\Bigr\rceil\Bigr\}.
\]
Then \(t^2A\ge\log M\), as required, and
\(tAG_0(t)\le\log M+4HtG_0(t)\). Since \(t=O(k)\), the size of the
instance and the construction time are at most \(f(k)M^{C_0}\)
for a computable function \(f\) and an absolute constant
\(C_0\ge1\). On the other hand, since \(A\ge4H\),
\[
   g\;\ge\;\frac A{4H}\;\ge\;\frac{\log M}{4Ht\,G_0(t)}
    \;\ge\;\frac{2C_0\log M}{k^2G(k)}
\]
for a suitable function \(G\) of the stated form; here we use that
\(k\le t=O(k)\) and \(H=t+2\). One function \(G\) serves for both
problems.

Now fix \(\varepsilon\le1/(k^2G(k))\) and an algorithm with ratio
at most \(C_\varepsilon n^\varepsilon\) and running time
\(O_\varepsilon((n+m)^d)\). For all sufficiently large \(M\),
\[
    C_\varepsilon n^\varepsilon
    \;\le\;C_\varepsilon f(k)^{\varepsilon}M^{C_0\varepsilon}
    \;<\;M^{2C_0\varepsilon}\;\le\;2^{g}.
\]
So the algorithm returns an allocation of value more than
\(K/2^g\) exactly when the vector sum has a solution, by
\cref{lem:lists-graph,prop:alloc}. This decides the list problem
in time \(O_{k,\varepsilon}(M^{O(1+d)})\) with an absolute
constant in the exponent. The finitely many smaller values of
\(M\) are handled by enumeration. Taking the infimum over \(d\)
proves the proposition.
\end{proof}

The constant \(C_0\) is absolute because a vertex holds only one
index of a list. This is the point of keeping no more than
\((\log M)/(tG_0(t))\) bits of every other summand, and of tables
whose size does not grow with \(M\).

\subsection{Consequences}\label{sec:lists-cons}

\paragraph{Directed Steiner tree.}
A tree with a degree requirement loses \(g\) bits at each of its
\(H\) layers. A Steiner tree uses all \(A\) bits at once, and
\[
    \log\frac{2^A}{2H}\;\ge\;\frac A2
       \;\ge\;\frac{\log M}{2t\,G_0(t)} .
\]
So for directed Steiner tree \cref{prop:transfer} holds with
\(kG(k)\) in place of \(k^2G(k)\), after enlarging \(G\) by a
constant factor, where the degree is measured in the number of
vertices. By \cref{prop:ports} the instances may have unit costs
and at most three incident edges at every vertex; the largest cost
is at most the number of sinks, and the loss of a factor two in
the gap and the polynomial growth of the size change only the
constants.

\begin{proof}[Proof of \cref{thm:dst}(ii)]
Let \(k\) be the largest even integer with
\(kG(k)\le1/\varepsilon\), so that \(1/\varepsilon=k^{1+o(1)}\). An
\(O_\varepsilon(n^\varepsilon)\)-approximation in time
\(O_\varepsilon(n^{(1/\varepsilon)^{1-\delta}})\) then gives both
list problems the exponent \(O(1+k^{(1+o(1))(1-\delta)})\), which
is below \(k^{1-\delta/2}\) for large \(k\).
\end{proof}

\paragraph{Trees and schedules.}
For single-source layered MMDA the statement of
\cref{prop:transfer} holds as for Santa Claus, with the power
\(1/2\), also with capacities only at sinks. By \cref{prop:sched}
it holds for makespan with a ratio
\(2-\Omega_\varepsilon(n^{-\varepsilon})\), where \(n\) counts
jobs and machines.

\paragraph{What the premise would mean for Subset Sum.}
One can see how strong the conclusion of \cref{thm:fixed} is
without a hypothesis about \(k\)-SUM. Take Subset Sum with \(v\)
nonnegative integers and a target, each of at most \(a_0v\) bits
for a fixed \(a_0\ge1\). Divide the items into \(k\) groups as
evenly as possible, list all subset sums of each group, and
subtract the target in the first list. With
\(M=2^{\lceil(a_0+1)v/k\rceil}\) this is an instance of
\(k\)-SUM. An algorithm with exponent \(k^{1-\delta}\) solves it in
time \(2^{O(v/k^{\delta})}\), up to a factor that depends on \(k\)
and \(a_0\). So for every \(c>0\) Subset Sum would have an
algorithm with running time \(O(2^{cv})\).

This also shows why fixed-power Weak ETH is of no use here. A
running time of \(2^{cv}\) for every fixed \(c>0\) is not a saving
of a fixed power of \(v\) in the exponent.

\paragraph{One algorithm with \(\varepsilon\) as input.}
The reduction keeps its form when a single algorithm takes
\(\varepsilon\) as an input, with an arbitrary dependence on
\(\varepsilon\) outside the exponent. The source is then
\emph{Partitioned Subgraph Isomorphism}. The vertices of a host
graph are divided into classes, one for each vertex of a pattern
graph, and we must choose one vertex in each class such that the
two ends of every pattern edge are assigned adjacent vertices. Let
\(k\) be the number of pattern edges and \(M\) the number of
vertices of the host. We may assume that no class is empty and
that the pattern has no isolated vertex.

This is an instance of \(k\)-XOR. There is one list for each
pattern edge, with an entry for each host edge between the two
classes. At every pattern vertex put the incident edges in some
order. Consecutive edges in this order must name the same vertex
of the host, and for each such equality the vectors have a block
of \(\lceil\log M\rceil\) coordinates. An entry contributes the
binary name of its end to each block in which this end is
compared, and zero elsewhere. The sum vanishes exactly if all
equalities hold. There are at most \(2k\) blocks and at most
\(M^2\) entries in a list.

\begin{theorem}[One algorithm with \(\varepsilon\) as
input]\label{thm:psi}
Let \(c\), \(\gamma\) and \(\pi\) be functions on the positive
integers, with \(c\) computable. Suppose that a single
deterministic algorithm, given an instance of Santa Claus and a
number \(\varepsilon\) with \(1/\varepsilon\) a positive integer,
achieves the ratio \(c(1/\varepsilon)\,n^{\varepsilon}\) in time
\(\gamma(1/\varepsilon)\,m^{O(1)}n^{\pi(1/\varepsilon)}\). Then
Partitioned Subgraph Isomorphism is decided in time
\[
     f(k)\,M^{\,O(1+\pi(\lceil k^2G(k)\rceil))}
\]
for a function \(G\) as in \cref{prop:transfer}, with \(f\)
computable if \(\gamma\) and \(\pi\) are. The same holds for
single-source layered MMDA, and for makespan with the ratio
\(2-1/(c(1/\varepsilon)n^{\varepsilon})\). For directed Steiner
tree it holds with \(\lceil kG(k)\rceil\) in place of
\(\lceil k^2G(k)\rceil\).
\end{theorem}
\begin{proof}
Use the instance of \(k\)-XOR above with the list size \(M^2\),
the choice of \(A\) from the proof of \cref{prop:transfer}, and
\(1/\varepsilon=\lceil k^2G(k)\rceil\). The size of the instance
is at most \(f_1(k)M^{C_0}\) with a computable \(f_1\), after
doubling \(C_0\), and the gap is at least \(M^{2C_0\varepsilon}\).
So the algorithm distinguishes the two cases as soon as
\[
    M^{C_0\varepsilon}\;>\;c(1/\varepsilon)\,f_1(k)^{\varepsilon},
\]
which is a computable bound on \(M\). If the algorithm requires
\(1/\varepsilon\le\log n\), we also take \(A\ge1/\varepsilon\);
the additional paths alone then give \(n\ge2^{1/\varepsilon}\).
Smaller hosts are handled by enumeration. For the other problems
the same estimates apply with larger absolute constants, and for
directed Steiner tree with the gap of the cost.
\end{proof}

For Clique with \(h\) vertices take the complete graph as pattern,
so \(k=\binom h2\), with a copy of the vertex set in every class,
two vertices of different classes being adjacent if the original
ones are. An exponent \(\pi(x)=O(x^{1/4-\delta})\) for Santa Claus
would then give Clique the exponent \(h^{1-4\delta+o(1)}\). The
power is \(1/4\) here and \(1/2\) in \cref{thm:fixed} because of
the number of choices that a path has to write: a clique needs a
list for every pair of its vertices, a sum only one for every
summand.

\clearpage
\part{The second algorithm}\label{part:second}

This part proves the second row of \cref{thm:alg}: for
\((\log n)^C\le n^\varepsilon\le n\) there is a deterministic
\(O(n^\varepsilon)\)-approximation for Santa Claus that runs in
time \(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\).

The first algorithm decides, at each step of a chain of
displacements, which player is displaced next. A chain has up to
about \(1/\varepsilon\) steps, and there are up to \(n\) candidates
at each of them. This is the exponent \(O(1/\varepsilon)\). The
second algorithm decides instead where a chain will be several
steps later, and only then how to get there. If a chain is cut into
about \(1/\sqrt\varepsilon\) stretches of about
\(1/\sqrt\varepsilon\) steps each, the choices between the
stretches and the search inside one stretch both cost an exponent
of \(O(1/\sqrt\varepsilon)\).

\Cref{sec:sinks} carries this out where it is easy, for trees in a
layered graph in which only the sinks have capacities. There a
stretch between two chosen vertices is just a path, any path, and
the one thing to be repaired afterwards is the number of children
at the vertices that were skipped. In an allocation a resource
cannot be given to two players, so the stretches of different
chains have to be kept apart, and this is where the work lies.
\Cref{sec:allocation} reduces the theorem to a statement about the search
from one player, which returns a distribution over chains and not
a single one. \Cref{sec:prices} proves this statement by a slow search,
which already contains the method. \crefrange{sec:fast}{sec:short-search} make the
search fast, and \cref{sec:submodular-second} treats submodular valuations.
The notation of this part and its constants are listed in
Appendix~\ref{app:notation}.

\section{Capacities only at sinks}\label{sec:sinks}

Let \(G\) be a layered graph with layers
\(V_0=\{s\},\ldots,V_H\) and \(n\) vertices. Recall from
\cref{def:sinksonly} that a solution of degree \(d\) with
capacities only at sinks is a tree mapped to \(G\) in which every
node outside the last layer has \(d\) children and whose leaves
are mapped to distinct sinks. A vertex outside \(V_H\) may be the
image of many nodes. In this section the \emph{optimum} is the
largest degree of such a solution.

\begin{theorem}[Capacities only at sinks]\label{thm:sinks}
Let \(1\le b\le\log n\) be an integer. A solution with capacities
only at sinks whose degree is at least the optimum divided by
\(2^{b+6}\) can be computed deterministically in time
\(n^{O(\sqrt{\log n/b})}\).

In particular a constant factor is obtained in time
\(n^{O(\sqrt{\log n})}\), and for
\(1/\log n\le\varepsilon\le1\) a ratio \(O(n^\varepsilon)\) in time
\(n^{O(1/\sqrt\varepsilon)}\).
\end{theorem}

This is part~(i) of \cref{thm:sinks-intro}; part~(ii) is
\cref{cor:half} together with \cref{thm:larger}(ii). Compare
\cref{thm:first}, where \(b\) bits of loss gave the exponent
\(\log n/b\). For the present problem the lower bounds of
Sections~\ref{sec:atsinks}, \ref{sec:larger} and~\ref{sec:lists}
apply as well, since their proofs count sinks only. So here the two
sides meet:
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Ratio \(n^\varepsilon\) & Time & \\
\midrule
\(1/\log n\le\varepsilon\le1\)
  & \(n^{O(1/\sqrt\varepsilon)}\) suffices & \cref{thm:sinks}\\
\(1/\log n\le\varepsilon\le(\log n)^{-\xi}\)
  & \(n^{O((1/\varepsilon)^{1/2-\delta})}\) does not suffice
  & \cref{thm:larger}, under fixed-power Weak ETH\\
\(\varepsilon\) a small constant
  & \(O(n^{(1/\varepsilon)^{1/2-\delta}})\) does not suffice
  & \cref{sec:lists}, under fixed-power Weak \(k\)-SUM\\
\bottomrule
\end{tabular}
\end{center}
The second and third row are meant with the conditions of the
statements cited. For a constant ratio the second row is
\cref{cor:half}. Between the two ranges, where \(\varepsilon\)
tends to zero more slowly than every power of \(1/\log n\), the
algorithm applies, and all that is excluded is polynomial time, by
the third row, as for Santa Claus (\cref{sec:larger-ratios}).
Unlike for Santa Claus, no range of ratios is left without an
algorithm of this exponent.

\subsection{Skipping layers}\label{sec:skipping}

Suppose that a solution of degree \(K\) exists, and trim it to
this degree. A node then has \(K^g\) descendants \(g\) layers
further down. If the search looks for these directly, it saves
\(g-1\) levels of its recursion. It finds a tree in which an edge
stands for \(g\) edges of \(G\). When every such edge is replaced
by a path of \(G\), two things could go wrong. Several paths may
pass through one vertex. With capacities only at sinks this is
allowed, and each path gets a node of its own there. And a node
that is put back on a path has one child. This is repaired by
regrouping (\cref{lem:regroup}): it suffices that the tree reaches
more sinks than it costs, where a node \(x\) that is not a leaf
costs \(d^{\,\remh(x)}\).

The cost decides how many layers may be skipped. A node put back
at remaining height \(\rho_*\), on an edge that goes down to
remaining height \(\rho'\), has below it only the leaves of the
lower end of that edge. So there can be about \(K^{\rho'}\) times
fewer such nodes than leaves, where a solution of degree \(K\) has
\(K^{\rho_*}\) times fewer. If \(\rho'\ge\theta\rho_*\) throughout,
the cost is small for a degree of about \(K^{\theta}\). The loss
\(K^{1-\theta}\) is paid once, however many steps there are. Far
from the sinks a step may therefore be long, in proportion to the
remaining height, and next to the sinks nothing can be skipped: a
node put back just above a sink has one leaf below it
(\cref{fig:skip}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=.4cm,font=\small,
    kept/.style={slate,line width=.5pt},
    skip/.style={slate,line width=.3pt,densely dotted},
    nd/.style={circle,fill=navy,inner sep=0pt,minimum size=4.2pt},
    put/.style={circle,draw=rust,fill=white,line width=.6pt,
                inner sep=0pt,minimum size=4.6pt},
    lab/.style={font=\footnotesize,inner sep=1pt}]
  \foreach \y in {9,6,4,2,1,0} {\draw[kept] (0,\y) -- (7.2,\y);
       \node[lab,anchor=east] at (-.1,\y) {\(\y\)};}
  \foreach \y in {8,7,5,3} {\draw[skip] (0,\y) -- (7.2,\y);}
  \node[lab,rotate=90] at (-.8,4.5) {remaining height};
  \node[nd] (u) at (3.6,9) {};
  \foreach \x in {1.0,1.9,2.8,3.7,4.6,5.5,6.4}
     {\draw[navy,line width=.35pt] (u) -- (\x,6); \node[nd] at (\x,6) {};}
  \draw[rust,line width=.9pt] (u) -- (1.9,6);
  \node[put] at (3.033,8) {};
  \node[put] at (2.467,7) {};
  \node[nd] at (1.9,6) {};
  \node[nd] at (3.6,9) {};
  \foreach \x in {4.0,4.6,5.2}
     {\draw[navy,line width=.35pt] (4.6,6) -- (\x,4); \node[nd] at (\x,4) {};}
  \draw[rust,line width=.9pt] (4.6,6) -- (5.2,4);
  \node[put] at (4.9,5) {};
  \node[nd] at (4.6,6) {}; \node[nd] at (5.2,4) {};
  \node[lab,anchor=west] at (7.4,7.5) {a step of length \(g=3\):};
  \node[lab,anchor=west] at (7.4,6.5) {\(\lfloor K^3/4\rfloor\) children};
  \node[lab,anchor=west] at (7.4,5) {a step of length \(2\)};
  \node[lab,anchor=west] at (7.4,1.5) {near the sinks every};
  \node[lab,anchor=west] at (7.4,.5) {layer is kept};
\end{tikzpicture}
\caption{The kept layers for \(a=3\), at the remaining heights
\(9,6,4,2,1,0\). The search works in the reduced graph, where an
edge spans a step. When the skipped layers are put back, an edge
becomes a path, and the nodes on it (white) have one child each. A
white node has below it only the leaves of the lower end of its
edge, so there are few white nodes, and regrouping restores the
degree.}\label{fig:skip}
\end{figure}

\subsection{The search}\label{sec:skip-search}

Fix an integer \(K>2^{b+6}\) such that a solution of degree \(K\)
exists, and let \(\Tr\) be such a solution, trimmed to degree
\(K\). The algorithm will try all \(K\); the tree \(\Tr\) is used
only in the analysis. Let
\[
     a=\frac{\lceil\log K\rceil}{b}>1
     \qquad\text{and}\qquad\theta=1-\frac1a .
\]

\paragraph{The kept layers.}
The layer \(V_i\) has the remaining height \(H-i\). We keep the
layers of the remaining heights
\(\rho_0>\rho_1>\cdots>\rho_J\), where
\[
   \rho_0=H,\qquad
   \rho_{j}=\bigl\lceil\theta(\rho_{j-1}-1)\bigr\rceil ,
   \qquad\rho_J=0 .
\]
The \(j\)-th \emph{step} leads from the layer of \(\rho_{j-1}\) to
that of \(\rho_j\). Its length is
\begin{equation}\label{eq:step}
   g_j=\rho_{j-1}-\rho_j=1+\Bigl\lfloor\frac{\rho_{j-1}-1}a
   \Bigr\rfloor .
\end{equation}
In the \emph{reduced graph} a vertex of a kept layer is joined to
every vertex of the next kept layer that it reaches in \(G\). A
node of \(\Tr\) in the layer of \(\rho_{j-1}\) has \(K^{g_j}\)
descendants in the layer of \(\rho_j\); their images need not be
distinct. Over the \(j\)-th step the search asks for
\[
       D_j=\Bigl\lfloor\frac{K^{g_j}}4\Bigr\rfloor
\]
children, so that the factor four is lost once in \(g_j\) layers.

\paragraph{Copies.}
In the reduced graph the descendants of a node of \(\Tr\) may have
the same image, so \(\Tr\) is not an arborescence there. It becomes
one when the vertices of the intermediate kept layers are given
copies. The \emph{graph of copies} has the source, the sinks, and
\(|V_H|\) copies of every other vertex of a kept layer. Two of its
vertices are joined if the vertices of which they are copies are
joined in the reduced graph. It has at most \(n^2\) vertices, in
\(J+1\) layers.

The nodes of \(\Tr\) in one layer have disjoint sets of leaves
below them, so there are at most \(|V_H|\) of them. Give the nodes
of a kept layer that are mapped to the same vertex different
copies of it. The nodes of \(\Tr\) in the kept layers then form an
arborescence of the graph of copies, in which a vertex of the
layer of \(\rho_{j-1}\) has \(K^{g_j}\ge4D_j\) children.

\begin{lemma}[The search succeeds]\label{lem:skip}
Run \cref{alg:greedy} in the graph of copies, asking for \(D_j\)
children at a vertex of the layer of \(\rho_{j-1}\). It returns an
arborescence with these numbers of children. When the copies are
forgotten, this is a tree mapped to the reduced graph, with
\(D_1\cdots D_J\) leaves that are mapped to distinct sinks.
\end{lemma}
\begin{proof}
This is \cref{cor:greedy-layers} for the graph of copies and the
arborescence just described. The sinks have no copies, so the
leaves of the tree are distinct sinks.
\end{proof}

So with capacities only at sinks no new search is needed. The
copies let the greedy search use an intermediate vertex once for
every subtree that it finds there.

\subsection{Putting the layers back}\label{sec:skip-back}

\begin{lemma}\label{lem:skip-back}
From the tree of \cref{lem:skip} a solution with capacities only
at sinks of degree
\[
     d=\Bigl\lfloor\frac{(K/8)^{\theta}}4\Bigr\rfloor
     \;\ge\;\frac K{2^{b+6}}
\]
can be computed in polynomial time.
\end{lemma}
\begin{proof}
Let \(t=D_1\cdots D_J\) be the number of leaves of the tree.
Replace every edge by a path of \(G\) between the images of its
ends, with a new node for every inner vertex of the path. The
result is a tree mapped to \(G\) as in \cref{def:sinksonly}, with
its leaves at distinct sinks.

We count its nodes by remaining height. Since \(K\ge8\) we have
\(D_i\ge K^{g_i}/8\ge(K/8)^{g_i}\). So a node in the layer of
\(\rho_j\) has at least \((K/8)^{\rho_j}\) leaves below it, and
there are at most \(t\,(K/8)^{-\rho_j}\) such nodes. A layer of a
remaining height \(\rho_*\) with \(\rho_{j-1}>\rho_*>\rho_j\) has
one new node for every node in the layer of \(\rho_j\), and
\(\rho_j\ge\theta(\rho_{j-1}-1)\ge\theta\rho_*\). Hence at every
remaining height \(\rho_*\ge1\), kept or not, the tree has at most
\(t\,(K/8)^{-\theta\rho_*}\) nodes, and
\[
   \sum_xd^{\,\remh(x)}\;\le\;
   t\sum_{\rho_*\ge1}\Bigl(\frac{(K/8)^{\theta}}4\Bigr)^{\rho_*}
   \Bigl(\frac K8\Bigr)^{-\theta\rho_*}
   =t\sum_{\rho_*\ge1}4^{-\rho_*}<t ,
\]
where the sum on the left is over the nodes that are not leaves.
\Cref{lem:regroup} gives a solution of degree \(d\).

For the bound on \(d\) note that
\(K^{1/a}=K^{b/\lceil\log K\rceil}\le2^b\). So
\((K/8)^{\theta}\ge K^{\theta}/8\ge K/(8\cdot2^b)\), which is more
than \(8\), and \(d\ge\lfloor K/(32\cdot2^b)\rfloor\ge
K/(64\cdot2^b)\).
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:sinks}}{the theorem}}%
\label{sec:skip-proof}

A solution of degree \(K\) has \(K^H\) distinct sinks, so the
optimum is at most \(n^{1/H}\). For every integer \(K\) with
\(2^{b+6}<K\le n^{1/H}\) run the search of \cref{lem:skip} with the
layers and the numbers \(D_j\) that belong to \(K\). Whenever it
returns a tree, put the layers back and regroup with the largest
\(d\ge1\) that satisfies the hypothesis of \cref{lem:regroup}.
Return the best solution found, or a single path from \(s\) to a
sink if there is none. If the optimum is at most \(2^{b+6}\), a
path will do. Otherwise \cref{lem:skip,lem:skip-back} apply to
\(K\) equal to the optimum.

\paragraph{Running time.}
The graph of copies has at most \(n^2\) vertices and \(J\) steps.
So the search takes time \(n^{O(J)}\) by \cref{cor:greedy-layers},
and it remains to bound the number \(J\) of steps. By
\eqref{eq:step} a step from the remaining height \(\rho\) to
\(\rho'\) has \(\rho-\rho'\ge\max\{1,(\rho-1)/a\}\), which is at
least \(\sqrt{\rho/(2a)}\): for \(\rho\le2a\) because this root is
at most one, and for \(\rho>2a\) because
\((\rho-1)/a\ge\rho/(2a)>1\). Therefore
\[
   \sqrt\rho-\sqrt{\rho'}=\frac{\rho-\rho'}{\sqrt\rho+\sqrt{\rho'}}
   \;\ge\;\frac{\sqrt{\rho/(2a)}}{2\sqrt\rho}=\frac1{\sqrt{8a}} .
\]
So the square root of the remaining height falls at a uniform
rate, and \(J\le\sqrt{8aH}\). Finally
\(aH\le2H\log K/b\le2\log n/b\), because \(K^H\le n\). This gives
\(J\le4\sqrt{\log n/b}\).

\paragraph{The ratios.}
With \(b=1\) the ratio is \(2^7\). For
\(1/\log n\le\varepsilon\le1\) take
\(b=\lceil\varepsilon\lfloor\log n\rfloor\rceil\). Then
\(2^b\le2n^\varepsilon\) and \(\log n/b\le2/\varepsilon\). \qed

\paragraph{Where the square root comes from.}
The loss allowed, \(2^b\), fixes \(\theta\) by
\(K^{1-\theta}\le2^b\), that is, \(a=\log K/b\). A step from the
remaining height \(\rho\) skips about \(\rho/a\) layers, so about
\(a\ln(H/a)\) steps bring the remaining height down to \(a\), and
\(a\) more follow one layer at a time. Both \(a\) and \(H\) are
limited only through their product: \(aH\) is about
\(\log n/b\), since a tree of degree \(K\) and height \(H\) needs
\(K^H\) sinks. The worst case is \(a\approx H\approx
\sqrt{\log n/b}\), that is, \(\log K\approx\sqrt{b\log n}\). For a
larger degree the graph is already low, and for a smaller degree
the steps are long.

\paragraph{What was not needed.}
The search of this section had a fresh copy of an intermediate
vertex for every subtree that it found there, and
the skipped layers were put back without asking which vertices the
paths use. In an allocation each of these liberties would give one
resource to several players. So the second algorithm has to know,
before it decides which branches to keep, how often a resource
would be used, and to keep this number small. This is done by
prices, and it is the subject of the sections that follow. What
remains of the present section is its plan: choose far ahead,
connect afterwards, and pay the loss once.

\section{From a search to an allocation}\label{sec:allocation}

In \cref{sec:sinks} the paths that were put back could share
vertices. For Santa Claus a vertex stands for a resource, and a
resource can be given once. \Cref{lem:halving} says how much
freedom there is: if every resource is used at most
polylogarithmically often, the bundles can be made disjoint at a
polylogarithmic loss, and this loss is paid once, at the end. So
the task is to keep the number of uses of every resource small
while the paths are put together.

\begin{theorem}[The second algorithm]\label{thm:second}
There is an absolute constant \(C>1\) such that for every
\(0<\varepsilon\le1\) with \(n^\varepsilon\ge(\log n)^C\) Santa
Claus has a deterministic \(O(n^\varepsilon)\)-approximation that
runs in time \(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\), with absolute
implied constants.
\end{theorem}

This is the second row of \cref{thm:alg} for additive values;
\cref{sec:submodular-second} extends it to submodular valuations. At the smallest
\(\varepsilon\) that is allowed, \(C\log\log n/\log n\), the ratio
is polylogarithmic and the time is
\(m^{O(1)}n^{O(\sqrt{\log n/\log\log n})}\). We may assume that
\(n\) is large and that \(\log m\le L^2\), where
\(L=\lceil\log n\rceil\) throughout this part: otherwise the first
algorithm
runs in time \(m^{O(1)}\).

The present section proves the theorem from a statement about a
search for one player, \cref{thm:search}, which is proved in the
sections that follow. The search does not return a bundle. It
returns a probability distribution on paths, and a bundle is made
from it by taking many paths. This is where the number of uses of
a resource has to be controlled, and why the search is asked for a
bound that holds below every initial part of a path.

\subsection{Purchases}\label{sec:purchases}

Fix a matching \(M\) of a set \(A\) of players to large resources.
In the first algorithm the matching changed with every exchange.
Here it stays fixed, and the changes that a new bundle forces are
written down. The resource matched to a player is the \emph{home}
of the player, who is its \emph{owner}; a resource that is not
matched is \emph{free}. A player who is to get a bundle of small
resources is a \emph{buyer}.

A buyer takes a resource that is small for it. If this is the home
of another player, that player either becomes a buyer in turn or
moves to another of its large resources. In the second case the
owner of that resource, if there is one, has the same choice. We
call the whole sequence a \emph{purchase} (\cref{fig:purchase}).
Formally, draw an arc from every home to every other large
resource of its owner. A purchase starts at a resource that is
small for the buyer, its \emph{first resource}, and follows zero or
more arcs along a simple path. It ends at a home, whose owner is
then the next buyer, or at the first free resource that it
reaches. The resources on it are its \emph{gates}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    res/.style={draw=navy,fill=hair!60,minimum size=9pt,inner sep=0pt},
    fre/.style={draw=navy,fill=white,minimum size=9pt,inner sep=0pt},
    pl/.style={draw=navy,circle,fill=white,minimum size=15pt,inner sep=0pt,
               line width=.5pt},
    hm/.style={slate,line width=.4pt,densely dotted},
    sm/.style={-{Stealth[length=2mm]},teal,line width=.8pt},
    lg/.style={-{Stealth[length=2mm]},navy,line width=.8pt},
    lab/.style={font=\footnotesize,inner sep=1pt}]
  \node[pl] (i) at (0,1.05) {\(i\)};
  \node[res] (g1) at (1.9,0) {}; \node[below=4pt,inner sep=1pt] at (g1) {\(g\)};
  \node[res] (g2) at (3.9,0) {}; \node[below=4pt,inner sep=1pt] at (g2) {\(g'\)};
  \node[res] (g3) at (5.9,0) {}; \node[below=4pt,inner sep=1pt] at (g3) {\(g''\)};
  \node[res] (g4) at (8.6,0) {};
  \node[fre] (g5) at (10.6,0) {};
  \node[pl] (u1) at (1.9,1.05) {\(u_1\)};
  \node[pl] (u2) at (3.9,1.05) {\(u_2\)};
  \node[pl] (u3) at (5.9,1.05) {\(u_3\)};
  \node[pl] (u4) at (8.6,1.05) {\(u_4\)};
  \foreach \a/\b in {u1/g1,u2/g2,u3/g3,u4/g4} {\draw[hm] (\a) -- (\b);}
  \draw[sm] (i) -- (g1);
  \draw[lg] (g1) -- (g2);
  \draw[lg] (g2) -- (g3);
  \draw[sm] (u3) -- (g4);
  \draw[lg] (g4) -- (g5);
  \draw[slate,line width=.5pt] (1.6,-.78)--(1.6,-.9)--(6.2,-.9)--(6.2,-.78);
  \node[lab] at (3.9,-1.15) {purchase \(j\), with the gates \(g,g',g''\)};
  \draw[slate,line width=.5pt] (8.3,-.78)--(8.3,-.9)--(10.9,-.9)--(10.9,-.78);
  \node[lab] at (9.6,-1.15) {purchase \(j+1\)};
  \node[lab,anchor=west] at (10.85,0) {free};
\end{tikzpicture}
\caption{Two purchases. Squares are resources, circles are
players, and a player stands above its home. The buyer \(i\) takes
\(g\), which is small for \(i\) and is the home of \(u_1\). Then
\(u_1\) moves to another of its large resources, \(g'\), and
\(u_2\) moves on to \(g''\). The owner \(u_3\) of \(g''\) does not
move and is the next buyer. Its purchase ends at a free
resource.}\label{fig:purchase}
\end{figure}

A \emph{path} is a sequence of purchases, each made by the buyer
at which the one before it ends, and the last one ending at a free
resource. Its \emph{length} is the number of its purchases, and
the \(j\)-th purchase has the \emph{date} \(j\). A buyer \emph{at
time} \(i\) has \(i\) purchases behind it and makes the purchase
of date \(i+1\). So the alternating path that an exchange of
requests hid in \cref{sec:unit} is explicit here, and there are
two lengths to keep apart. The recursion is to pay for the number
of purchases. But two purchases compete at every gate, wherever on
their way it lies, and a single purchase may pass through many
gates.

\subsection{The bound below every prefix}\label{sec:comparison}

Consider an allocation in which every buyer has \(K\) small
resources of equal value, and the tree of all purchases that it
contains, starting from one buyer. Walk down this tree, choosing
one of the \(K\) purchases uniformly at each buyer. After any
initial part of the walk, the probability that a given gate is
visited \(j\) purchases later is at most \(K^{-j}\): of the \(K^j\)
continuations at most one visits the gate on its last purchase,
because the allocation uses a resource once. This is
\cref{lem:below} for purchases.

The search from one buyer is asked for a distribution on paths
with this property, up to a loss. The bound must hold below every
initial part and not only at the start. If only the first purchases
were spread out, all ways to go on from some buyer might use one
and the same resource, and the path could not be branched there
into the many purchases that a bundle needs.

For layered graphs the property is a familiar one. In the path LP
of degree \(K\) with one source~\cite{Li26}, let \(x_p\) be the
variable of a path \(p\); the source has the value one, and the
children of \(p\) have the total value \(Kx_p\). Then
\(P(p)=x_p/K^{|p|}\) is the probability of \(p\) in a walk that
moves from \(p\) to a child \(q\) with probability
\(x_q/(Kx_p)\). The conditional packing constraint of
\cref{sec:greedy}, divided by \(K^{|p|+j}\), says that below \(p\)
a vertex \(j\) steps further is reached with probability at most
\(K^{-j}\). So the search is asked for a solution of a path LP,
with losses, without the time to write down its variables. Such
constraints go back to~\cite{BCG09,BR23}.

\paragraph{Unequal values.}
In general the factor \(K\) depends on the resource that starts a
purchase: a resource of small value is a small part of a bundle.
Every possible first resource of a buyer comes with an integer
\(p\ge1\), its \emph{increment}, and the purchase is allowed the
probability \(2^{-p}\). In our use \(2^{-p}\) will be a fixed
multiple of the value of the resource. On a path with the
increments \(p_1,p_2,\ldots\) let
\[
   D_j=\sum_{a\le j}p_a,\qquad D(i,j)=D_j-D_i,\qquad
   K(i,j)=2^{D(i,j)} ,
\]
so that \(K(i,j)\) takes the place of \(K^{j-i}\). As in
\cref{sec:layers} we record the number of steps and the sum of the
exponents: \((j,D_j)\) is the \emph{cell} of the purchase of date
\(j\). A \emph{label} is a gate together with the cell of the
purchase on which it is visited. Prices and bounds will refer to
labels, so a resource may be cheap at one date and dear at
another. The cells of two labels determine \(K(i,j)\), whatever
lies between them.

\begin{definition}[Comparison]\label{def:comparison}
A \emph{comparison} is a tree of purchases from one buyer in which
every purchase has a probability, conditional on the path to its
buyer. The probabilities at a buyer may add up to less than one.
Let \(P(p)\) be the product of the probabilities along an initial
part \(p\). We require, for every initial part \(p\) of \(i\)
purchases and every label \(y\) of a date \(j>i\),
\begin{equation}\label{eq:honest}
     P(y\mid p)\;\le\;\frac1{K(i,j)} ,
\end{equation}
where \(P(y\mid p)\) is the sum of \(P(q)/P(p)\) over the
continuations \(q\) of \(p\) by \(j-i\) purchases that visit \(y\)
on the last of them.
\end{definition}

For example, \eqref{eq:honest} holds if every purchase has at most
the probability that its increment allows, \(2^{-p_j}\) at the
date \(j\), and the purchases of each date are pairwise disjoint.
Then at most one
continuation visits \(y\), and its probability is the product of
the bounds along it. All our comparisons will be of this kind. A
comparison is never computed. It is what the search is measured
against, as the comparison lists of an allocation were in
Part~\ref{part:alg}.

\subsection{The search}\label{sec:search-thm}

For the rest of this part let
\[
   u=\Bigl\lfloor\frac{\varepsilon\lfloor\log n\rfloor}{4096}
     \Bigr\rfloor,\qquad r=2^u,\qquad
   N=\Bigl\lceil\frac Lu\Bigr\rceil .
\]
Losses in probability will be powers of \(r\), which is a small
power of \(n^\varepsilon\), and the progress of a path is measured
in units of \(u=\log r\): a purchase of increment \(p\) is \(p/u\)
units. We choose \(C\) in \cref{thm:second} so large that
\(u\ge C_1\log(2L)\) for a large absolute constant \(C_1\). Then
every fixed power of \(2L\) that occurs is less than a small power
of \(r\). A path will have at most \(N\) purchases, and
\(N=O(1/\varepsilon)\).

\paragraph{The input.}
The search is given a buyer, the matching, the arcs, for every
player its possible first resources with their increments, and a
\emph{horizon} \(H\). It looks for paths of exactly \(H\)
purchases; they are called \emph{complete}. So the first \(H-1\)
purchases of a complete path end at homes and the last one at a
free resource. The input may also say up to which cells a purchase
may end at a home. We require
\[
   H\le N,\qquad p_j\ge1024u,\qquad D_{H-1}\le64L,\qquad
   p_H\le64L+\lceil\log m\rceil+4
\]
on every complete path. Only the last purchase may have a very
large increment: it may start at a free resource of very small
value. Since \(\log m\le L^2\), the number of cells is polynomial
in \(L\).

\paragraph{Prices.}
The search is also given a price \(w_y\ge0\) for every label
\(y\). The \emph{cost} of a purchase is the sum of the prices of
the labels that it visits. A purchase is \emph{blocked} if it
costs more than one, and a path is \emph{cheap} if none of its
purchases is blocked. Prices are how the search is told which
resources have been used much already.

\begin{definition}[Answer]\label{def:answer}
An \emph{answer} is a probability distribution on complete paths
from the given buyer, given by a finite acyclic diagram. A
\emph{state} of the diagram carries a buyer with a cell, and
several states may carry the same buyer and cell. A
transition is a purchase with its probability, which leads to a
state of the next buyer or ends at a free resource. For a state
\(h\) and a label \(y\) let \(P_h[y]\) be the probability that the
walk from \(h\) visits \(y\). We require:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item for every state \(h\) at a time \(i\) and every label \(y\)
of a date \(j>i\),
\[
     P_h[y]\;\le\;\frac1{k(i,j)},\qquad\text{where}\qquad
     k(i,j)=K(i,j)\,r^{-100(j-i)} ;
\]
\item every purchase on a path of positive probability costs at
most \((2H+4)(2L)^{80}\).
\end{enumerate}
\end{definition}

We call \(k(i,j)\) the \emph{rate}. Since the walk from a state
does not depend on how the state was reached, (i) is a bound below
every initial part, as \eqref{eq:honest} is. Against a comparison
an answer loses a factor \(r^{100}\) per purchase in probability,
and a polylogarithmic factor in cost. The proof of the search will
use answers that start at later times and obey several price
vectors at once; that definition is \cref{def:answer-later}.

\begin{theorem}[The search from one buyer]\label{thm:search}
There is a deterministic algorithm that, for an input as above,
either returns an answer or establishes the following: in every
comparison for this input, the cheap complete paths have total
probability less than \((2L)^{-10}\). It runs in time
\(m^{O(1)}n^{O(\sqrt N)}\).
\end{theorem}

The search does not know any comparison, and the answer may use
quite different paths. But the existence of one comparison with
enough cheap complete paths forces it to succeed. The theorem is
proved in \crefrange{sec:prices}{sec:short-search}. The rest of this section derives
\cref{thm:second} from it.

\paragraph{What replaces what.}
The following table sets the two algorithms side by side.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.2\linewidth}p{.35\linewidth}p{.36\linewidth}@{}}
\toprule
 & First algorithm & Second algorithm\\
\midrule
The matching & changes; exchanges of requests, in a copy for every
layer & fixed; a purchase is a route through gates\\
A position & a layer: scale and depth & a cell: sum of increments
and date\\
One step & an entry of value \(2^{-k}\), \(k\ge4+b\) & a purchase
of increment \(p\ge1024u\)\\
Measured against & the comparison lists of an allocation & a comparison\\
A call returns & a bundle & a distribution on paths\\
Repeated use of a resource & a copy for every layer, merged
afterwards & prices; polylogarithmic use, removed at the end\\
A failure shows & that requests of \(4/3\) its weight are present
& that the stopped tree of a comparison costs at least \(1/2\)\\
Exponent of \(n\) & the number of steps & the square root of the
number of purchases\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A trial}\label{sec:trial}

Let \(V\) be the largest number such that all players can be
matched to distinct resources of value at least \(V\). Then
\(V\le\OPT\le mV\), as in \cref{sec:target}. If \(V=0\) any
allocation will do. Otherwise we try the targets \(T=2^aV\),
\(0\le a\le\lceil\log m\rceil\), and keep the best allocation
found; one of them satisfies \(\OPT/2<T\le\OPT\). So fix a target
\(T\le\OPT\). Divide all values by \(T\), and replace values above
one by one. Let
\[
   C_{\rm vis}=64L^2,\qquad Q=(2L)^{12},\qquad\sigma=r^{1024}.
\]
A label will be visited at most \(C_{\rm vis}\) times in one tree,
and a resource will be used at most \(Q\) times in all. Small
bundles are measured by their value multiplied by \(\sigma\), their
\emph{weight}, and we aim at weight one. The factor \(\sigma\) is
the room for the losses of the search, which are powers of \(r\).
For large \(C\) we have \(64Q\sigma\le n^\varepsilon\), because
\(r\le n^{\varepsilon/4096}\).

A resource is \emph{large} for a player if its value is more than
\(1/(16Q\sigma)\). Values below \(1/(8m)\) are ignored, and the
other values that are not large are rounded down to powers of two.
So a small resource has a value \(v=2^{-e}\) and a weight
\(\sigma v\le1/(16Q)\). A list of small resources of one buyer is
a \emph{row}. A purchase whose first resource has the value
\(2^{-e}\) gets the increment
\[
    p=e-8,\qquad\text{so that}\qquad2^{-p}=256\,v .
\]
A purchase of date \(j\) may end at a home only if
\(D_j+8j\le16L\), that is, if the values of the first resources
on the path so far have a product of at least \(2^{-16L}\). These
conventions meet the requirements of \cref{sec:search-thm}: since
\(e\ge\log(16Q\sigma)\) we have \(p\ge1024u\); a path has at most
\(1+16L/(1024u)\le N\) purchases; and \(e\le\lceil\log m\rceil+4\).

A set \(S\) of players is \emph{feasible} if some allocation gives
every player outside \(S\) one large resource and every player of
\(S\) small resources of value at least one, in the values before
any are ignored or rounded. As \(T\le\OPT\), there is a feasible
set.

\subsection{What a failed search shows}\label{sec:failed}

Let \(S\) be feasible, and fix an allocation as in the definition.
Ignoring the values below \(1/(8m)\) costs a player of \(S\) at
most \(1/8\), and the rounding at most a factor of two. So the
small resources of every \(i\in S\) in this allocation are then
worth at least \(7/16\), and we let the row of \(i\) be a part of
them that is worth between \(7/16\) and one. The set \(S\) and the
rows do not depend on the matching \(M\).

\paragraph{The tree of a source.}
A player \(i\) is tried as a \emph{source} in the form of a new
copy without a home; the player itself keeps its place in \(M\).
Let \(i\in S\). Start with the row of \(i\) and follow each of its
resources. If the resource is a home, look at what its owner has
in the allocation. If the owner has a large resource there, the
purchase goes on to that resource. Otherwise the owner belongs to
\(S\), the purchase ends, and the owner is the next buyer, with
its row.

The allocation uses a resource once, and this tells how a resource
was reached: a large resource from the home of the player who
holds it, and a resource of a row from the buyer of that row. So
the purchases reached from the new copy of \(i\) form a tree, with
one exception: a purchase may end at the home of \(i\) itself.
Remove this purchase, which costs one row at most \(1/(16Q\sigma)\)
of its value. Every row then still has a value of at least
\(3/8\), and the purchases of the tree are pairwise disjoint.

The trees of different sources may share whole subtrees, at
different dates. At one and the same date a gate occurs for at
most one source, because going back from the gate by that number
of purchases leads to the source. This is why the date belongs to
the label.

\begin{lemma}[The cost of a failure]\label{lem:obstruction}
Let \(w\) be a price vector and \(i\in S\). Stop the tree of the
source \(i\) at every blocked purchase, and at every buyer that is
reached by a purchase which the rule of \cref{sec:trial} does not
allow to end at a home. If the search from
\(i\) fails for every horizon \(H\le N\), then
\begin{equation}\label{eq:badroot}
   \sum_{y}\frac{w_y}{K(0,j_y)}\;\ge\;\frac12 ,
\end{equation}
where the sum is over the labels \(y\) visited in the stopped
tree, the blocked purchases included, and \(j_y\) is the date of
\(y\).
\end{lemma}

The factor \(1/K(0,j)=2^{-D_j}\) depends on the label only. It is
\(256^{\,j}\) times the product of the values of the first
resources on the way.

\begin{proof}
Walk down the tree from the source: at every buyer choose one of
its purchases, with probabilities proportional to their values. A
row is worth at least \(3/8\), so a purchase of value \(v\) is
chosen with probability at most \(\frac83v\le2^{-p}\). As the
purchases of the tree are disjoint, \eqref{eq:honest} holds, and a
label of date \(j\) is visited with probability at most
\(1/K(0,j)\). So the tree with these probabilities is a comparison
for every horizon; the paths of other lengths count as missing
probability.

The walk can end in three ways. First, it may reach a free
resource without having met a blocked purchase. If it does so
after exactly \(H\) purchases, its path is a cheap complete path for
the horizon \(H\), and \(H\le N\) by the rule of \cref{sec:trial}.
The search with this horizon failed. So by \cref{thm:search} these
paths have a probability of less than \((2L)^{-10}\), and less than
\(N(2L)^{-10}\) for all horizons together. Second, the walk may
reach a buyer at which the tree was stopped. Such a buyer is
reached with probability at most
\(2^{-D_j}<2^{-16L+8j}\le2^{-8L}\), and there are at most \(n\) of
them. Otherwise the walk ends with a blocked purchase. This happens
with a probability of more than \(\frac12\), and a blocked purchase
costs more than one. The expected cost of the last purchase of the
walk is at most the sum in \eqref{eq:badroot}.
\end{proof}

The proof asks of the increments only that a purchase of value
\(v\) may have the probability \(\frac83v\). The factor \(256\) in
\(2^{-p}=256\,v\) leaves room for the rows of
\cref{sec:submodular-second}, which are worth less.

\subsection{What a successful search gives}\label{sec:rounding}

An answer is a distribution on paths, and one path gives the buyer
one small resource. For a row we take many of its first purchases,
and the same again at every buyer that they reach. The paths of an
answer may meet again after they have parted, so the visits of all
branches to a label have to be counted together.

\begin{lemma}[A tree from an answer]\label{lem:tree}
From an answer one can compute in polynomial time a tree of
purchases from the same buyer in which every row has a weight
between one and two, every label is visited at most
\(C_{\rm vis}\) times, and every path is a path of the answer.
\end{lemma}
\begin{proof}
For a transition \(e\) let \(p_e\) be its probability, \(v_e\) the
value of its first resource, and
\[
   k_e=\frac{2^{p}}{r^{100}}=\frac1{256\,r^{100}\,v_e}
\]
its rate for one purchase, where \(p\) is the increment. The
transition visits its first resource, so \(p_ek_e\le1\) by~(i). The
tree is built from the root, one row at a time. A state of the tree
is \emph{pending} if it has been reached and its row is not chosen
yet; a state that is reached several times is pending as often.

\proofparagraph{A potential for all labels.}
For a pending state \(h\) at time \(i\) and a label \(y\) of a date
\(j>i\) let
\[
     b_h(y)=k(i,j)\,P_h[y]\;\le\;1 ,
\]
let \(\nu_y\) be the number of visits to \(y\) chosen so far, and
\[
   \Phi=\sum_{y}\frac{2^{\nu_y}\prod_{h}(1+b_h(y))-1}
        {K(0,j_y)} ,
\]
with the product over the pending states. At the start only the
root is pending. A purchase has at most \(n+1\) gates, and
\(k(0,j)/K(0,j)=r^{-100j}\), so
\(\Phi\le(n+1)\sum_{j\ge1}r^{-100j}\le n\).

\proofparagraph{The weight of a row, exactly.}
Let \(h\) be pending, at time \(i\). Give every transition \(e\)
from \(h\) the number
\[
     x_e=\frac{512\,r^{100}}\sigma\,p_ek_e
        =\frac{2\,p_e}{\sigma v_e}\;\in\;[0,\tfrac12] .
\]
The division by \(v_e\) that this contains makes the weight of the
row come out the same whatever the values are:
\(\sum_ex_e\,\sigma v_e=2\). For a label \(y\) let \(B_e(y)\) be one
if \(e\) visits \(y\); let it be \(b_{h'}(y)\) if \(y\) has a later
date and \(e\) leads to the state \(h'\); and let it be zero
otherwise. The product of the rates along a path from \(h\) to
\(y\) is \(k(i,j)\) for every path, so
\(\sum_ep_ek_e\,B_e(y)=b_h(y)\). Hence
\[
   \prod_e\bigl(1+x_eB_e(y)\bigr)\;\le\;
   \exp\Bigl(\frac{512\,r^{100}}\sigma\,b_h(y)\Bigr)
   \;\le\;1+b_h(y) .
\]
So \(\Phi\) does not increase if in every term the factor
\(1+b_h(y)\) is replaced by the product on the left.

\proofparagraph{Two entries at a time.}
As long as two of the numbers \(x_e\) are not integers, move these
two in opposite directions, so that \(\sum_ex_e\,\sigma v_e\) stays
the same, until one of them reaches zero or one. There are two ways
to do this. Along the line of the move every product is a concave
function: two of its factors are affine with slopes of opposite
sign, and the others are constant and not negative. So \(\Phi\) is
concave along the line, and one of the two ways does not increase
it. When at most one number is not an integer, set it to zero. The
transitions with \(x_e=1\) are the row of \(h\) in the tree. An
entry weighs at most \(1/(16Q)\), so the row weighs between
\(2-1/(16Q)\) and two.

For the transitions of the row, the factor \(1+B_e(y)\) is what
the definition of \(\Phi\) asks for. It doubles \(2^{\nu_y}\) if
\(e\) visits \(y\), and it is the factor of the new pending state
\(h'\) otherwise. So after the choice, \(\Phi\) is the potential of
the tree built so far, and it has not increased.

\proofparagraph{The counts.}
All terms of \(\Phi\) are nonnegative and \(\Phi\le n\), so
\(2^{\nu_y}\le1+n\,K(0,j_y)\) for every label. Here
\(\log K(0,j)\le16L+\lceil\log m\rceil+6\), so
\(\nu_y\le L^2+17L+8\le C_{\rm vis}\). A new buyer comes from a
visit to a home on a purchase that was allowed to end there. There
are at most \(n(16L+1)(H+1)\) such labels, each visited at most
\(C_{\rm vis}\) times. So the tree has polynomially many rows, and
a row is chosen in polynomial time: a move compares two values of
\(\Phi\), which is a sum over the labels of products over the
pending states.
\end{proof}

The proof has no random choices. The weight of a row is fixed
before any transition is chosen, and the potential is needed only
to keep the visits apart.

\subsection{Sources and batches}\label{sec:batches}

Who the sources are is found as in \cref{sec:sources}. Keep an
estimate \(x\in[0,1]^{\Pl}\) of the indicator vector of a feasible
set, starting with \(x=0\). Separating vectors, the update
(\cref{lem:update}), the matching test (\cref{sec:matching-test})
and the groups (\cref{lem:groups}) are used as they stand, with
the present meaning of large and feasible; their proofs used only
that the players outside a feasible set have distinct large
resources. So either \(x\) is updated, or we have a matching \(M\)
of a set \(A\), which is the matching of all searches until the
next update, and groups \(\Gamma\) with
\(x(\Gamma)\ge\frac16-\frac1{256}>\frac18\). If there is no group,
\(M\) covers all players. Otherwise one player of every group, its
representative, is to get a row.

\paragraph{A batch.}
Give every label the price \(n^{-128}\). For every group that has
no representative yet, try its members as sources, each with all
horizons \(H\le N\), until a search returns an answer. Then keep
the tree of \cref{lem:tree}, and if it visits a label \(y\)
exactly \(\nu_y\) times, multiply the price of \(y\) by
\[
       1+\frac{\nu_y}{C_{\rm vis}} .
\]
The prices are rational numbers with polynomially many bits
(\cref{sec:exact}), and a search is given them as they are. So with
\(\beta=(2N+4)(2L)^{80}\), a purchase of a tree that is kept costs
at most \(\beta\) just before the prices are raised for it.

In \cref{sec:all-tasks} a third of the tasks was only the
beginning of an augmentation. Here a logarithmic number of batches
can be afforded, because uses are only counted: after a batch the
prices are set back, and the next batch may use the same resources
again.

\begin{lemma}[A batch]\label{lem:batch}
Suppose that a batch starts with \(k_0\) groups and finds
representatives for \(\gamma\) of them. Let \(f\) be the indicator
vector of the union of the other groups. Then for every feasible
set \(S\)
\begin{equation}\label{eq:batch}
   \frac12\,f\cdot\ind_S\;\le\;
   n^{-128}\,n(n+1)\sum_{j=1}^{N}256^{\,j}
   +\gamma\,\frac{\beta}{C_{\rm vis}}
     \sum_{j\ge1}\Bigl(\frac{512}\sigma\Bigr)^{j}
   \;\le\;\frac1{1000}+\frac\gamma{64}.
\end{equation}
\end{lemma}
\begin{proof}
For every \(i\in S\) in a group without a representative, all
searches from \(i\) have failed. Take the tree of the source
\(i\), stopped as in \cref{lem:obstruction} for the prices of
these searches, and keep this stopped tree as it is while prices
rise. The terms of \eqref{eq:badroot} are nonnegative, so the sum
is at least \(1/2\) at the final prices of the batch as well. Add
these inequalities, and split the final price of a label into
\(n^{-128}\) and the increases.

For the part \(n^{-128}\) there are at most \(n\) sources, and a
purchase has at most \(n+1\) gates. In one tree the purchases of
date \(j\) have \(\sum2^{-D_j}\le256^{\,j}\), because the rows have
value at most one. This gives the first term.

An increase of the price of a label is counted at most once,
since at one date a label occurs in the tree of at most one
source. When a tree is kept, the price \(w_y\) of a label that it
visits \(\nu_y\) times rises by \(w_y\nu_y/C_{\rm vis}\); charge
\(w_y/C_{\rm vis}\) to each of these visits. A purchase of the tree
cost at most \(\beta\) at these prices, so its visits are charged
at most \(\beta/C_{\rm vis}\) in total, and the
purchase has the coefficient \(1/K(0,j)=2^{-D_j}\). In a kept tree
the rows weigh at most two, so the products of the weights on the
ways to the purchases of date \(j\) add up to at most \(2^{\,j}\),
and \(\sum2^{-D_j}\le(512/\sigma)^{j}\) over these purchases. This
gives the second term. The last inequality holds because \(N\le L\)
and \(\beta\) is a fixed power of \(2L\), which is small against
\(\sigma\).
\end{proof}

\paragraph{The update.}
If \(\gamma<k_0/3\), then \(f\cdot x>(k_0-\gamma)/8\) and
\(f\cdot\ind_S\le\frac1{500}+\frac\gamma{32}\), so
\[
   f\cdot(x-\ind_S)\;>\;\frac{7k_0}{96}-\frac1{500}\;>\;\frac1{256}
\]
for every feasible \(S\). Thus \(-f\) is a separating vector, and
\(x\) is updated; the trees found for this estimate are discarded.
If \(\gamma\ge k_0/3\), keep the trees and start a new batch for
the remaining groups. After at most \(2L+2\) batches every group
has a representative.

\paragraph{The number of uses.}
A label that is visited has a price of at most \(2\beta\)
after its last increase. As \(\ln(1+a)\ge a/2\) for
\(0\le a\le1\), the visits to one label in a batch number at most
\(2C_{\rm vis}\ln(2\beta\,n^{128})\le2^{15}L^4\). A resource has
at most \((N+1)(L^2+16L+7)\) labels, and there are at most
\(2L+2\) batches. So every resource is used at most \(Q\) times.

\subsection{The allocation}\label{sec:final}

\begin{proof}[Proof of \cref{thm:second} for additive values, given
\cref{thm:search}]
Let \(R\) be the set of the representatives. Give every resource
\(Q\) copies, and give different visits different copies. On a
purchase the first resource goes to the buyer, and every further
resource to the owner of the home before it. Consider a home that
is visited \(a\) times, by \(a'\) purchases that end there. Its
owner keeps the \(Q-a\) copies that were not visited and receives
\(a-a'\) other large resources. If \(a'=0\), the owner has \(Q\)
large resources. Otherwise the owner was a buyer and has a row.
Every representative has a row. A player with several rows keeps
one, and a player with a row gives up what else it has.

Now every player of \(R\) has a row, every player of
\(A\setminus R\) has a row or \(Q\) large resources, and no
resource occurs more than \(Q\) times. A resource may occur several
times in one row; this is covered by the same bound. Apply
\cref{lem:halving} with \(d=Q\), the weights as assigned values,
\(V=1\) and \(\mu=1/(16Q)\). Every player receives a large
resource or small resources of weight at least
\[
     \frac{1-(2Q-1)/(16Q)}{2Q}\;>\;\frac1{16Q} ,
\]
hence a value of more than \(1/(16Q\sigma)\) of the target in
either case. With the target \(T>\OPT/2\) the ratio is at most
\(32Q\sigma\le n^\varepsilon\).

If \(x\) is updated more than \(256^2n^2\) times, there is no
feasible set by \cref{lem:update}, and the target is above the
optimum. So there are at most \(256^2n^2\) updates, at most \(2L+2\) batches between two of them, at most
\(nN\) searches in a batch, and \(\lceil\log m\rceil+1\) targets.
Each search takes time \(m^{O(1)}n^{O(\sqrt N)}\), and
\(N=O(1/\varepsilon)\).
\end{proof}

\paragraph{Where the condition on the ratio is used.}
The condition \(n^\varepsilon\ge(\log n)^C\) entered in two ways.
The number \(Q\) of uses of a resource is a power of \(\log n\)
and is lost in the ratio, so \(64Q\sigma\le n^\varepsilon\) needs
it. And a fixed power of \(2L\) had to be small against a power of
\(r\), for \(\beta/\sigma\) in \cref{lem:batch}; \cref{lem:tree}
needs only that \(\sigma\) is a large power of \(r\). Here there is
much room. What \(C_1\) has to be is decided by the search.

\paragraph{The rounding, compared with that of~\cite{Li26}.}
An answer is a fractional solution with conditional packing, as a
solution of the path LP is. In~\cite{Li26} such a solution is
rounded so that every vertex is used a constant number of times,
and this needs partial resampling. Here a polylogarithmic number
of uses is allowed. Then a potential suffices, with a rounding of
two entries at a time, and the rounding is deterministic.
The price is the factor \(Q\) in the ratio, and with it the lower
limit \((\log n)^C\) on the ratios for which the second algorithm
is stated.

\section{Prices, and a slow search}\label{sec:prices}

From here to \cref{sec:short-search} the matching is fixed, and we deal only
with paths, probabilities and prices. This section proves
\cref{thm:search} except for its running time: the search that it
gives takes time \(m^{O(1)}n^{O(N)}\). It is one step, applied
recursively. At a buyer the step collects continuations from the
buyers one purchase later, and after each one that it finds it
raises the prices of the labels which that continuation uses. A
random choice among the continuations collected is then an answer.

Two estimates on prices make this work, and the fast search will
use the same two. The first says that the continuations kept have
not made much of a comparison expensive, so that a failure of the
step can be traced to the calls that failed. The second says that
the continuations kept do not use any label too much, so that
their mixture satisfies the bound of an answer. Both come from one
rule: a price can rise much only where it is still low.

\subsection{Answers at later times}\label{sec:later}

A \emph{state} at time \(s\) is a buyer with a cell \((s,D)\). A
path \emph{from} a state \(h\) consists of purchases of the dates
\(s+1,\ldots,H\), the last of which ends at a free resource. A
label of a date \(j>s\) with the cell \((j,D')\) is \emph{in reach}
of \(h\) if \(D'\ge D+1024u(j-s)\); a path from \(h\) visits no
other labels. \Cref{def:comparison} applies to a state in place of
a buyer, with the dates counted from \(s\). A comparison has the
\emph{numerator} \(\kappa\ge1\) if it satisfies \eqref{eq:honest}
with \(\kappa/K(i,j)\) on the right; in this section
\(\kappa=1\).

The rate is \(k(i,j)=K(i,j)\,r^{-\nu(j-i)}\) with \(\nu=100\). We
keep the letter \(\nu\) in the two lemmas below, because \cref{sec:short-search}
uses them with smaller exponents. For a label in reach,
\(k(s,j)\ge1\). If a path passes through cells at the times
\(s<t<j\), then \(k(s,j)=k(s,t)\,k(t,j)\), whatever the cell at
\(t\) is.

A call of the search at a later time is given a list \(\mathcal W\)
of price vectors: the vector of the input, and one from every call
above it. A purchase is \emph{cheap} in \(\mathcal W\) if it costs
at most one in each vector of the list, and its \emph{inherited
cost} \(c_{\mathcal W}\) is its cost in the sum of the vectors.

\begin{definition}[Answer from a state]\label{def:answer-later}
Let \(h\) be a state at time \(s\) and \(\mathcal W\) a list of
price vectors. An \emph{answer} from \(h\) with respect to
\(\mathcal W\) is a probability distribution on the paths from
\(h\), given by a diagram as in \cref{def:answer}, such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item \(P_{h'}[y]\le1/k(i,j)\) for every state \(h'\) of the
diagram, at a time \(i\), and every label \(y\) of a date \(j>i\);
\item every purchase on a path of positive probability costs at
most \(\beta_s=(2H+4-s)(2L)^{80}\) in every vector of
\(\mathcal W\).
\end{enumerate}
\end{definition}

For \(s=0\) and one vector this is \cref{def:answer}. The bound
\(\beta_s\) decreases with \(s\), which the fast search needs; the
answers of this section cost much less. An answer has to be cheap
on every path, not only on average. The reason will appear in the
fast search, where two paths are joined inside a purchase.

\subsection{Raising prices}\label{sec:raising}

Suppose that answers from several states at one time \(t\) are
collected, one after the other. They may come from different
buyers and cells, and they will be used together. For an answer
\(P\) from a state at time \(t\) and a label \(y\) of a date
\(j>t\), the \emph{load} of \(P\) at \(y\) is
\[
       h_y(P)=k(t,j)\,P[y]\;\in[0,1] ,
\]
the fraction of its allowance \(1/k(t,j)\) at \(y\) that \(P\)
uses. Here \(P[y]\) is the probability that \(P\) visits \(y\),
and the load is zero if \(y\) is not in reach. Unequal values are
the reason for measuring in this way: probabilities at different
cells can be added only after each is divided by its allowance.

All labels of the dates after \(t\) get the same small price at
the start,
\[
       \omega_0=(2nm)^{-4} .
\]
When an answer \(P\) is kept, the prices change by
\begin{equation}\label{eq:price-update}
     w_y\;\gets\;w_y\bigl(1+h_y(P)\bigr) .
\end{equation}
So a price doubles at full load, and rises in proportion at
smaller loads.

\begin{lemma}[Prices]\label{lem:prices}
Let \(C_0\le(2L)^{100}\). Suppose that at most \((2nm)^{5000}\) answers
from states at time \(t\) are kept one after the other, with the
update \eqref{eq:price-update}, and that each answer \(P\), when it
is kept, has expected cost at most \(C_0\) at every date in the
prices of that moment:
\(\sum_{y}w_yP[y]\le C_0\) over the labels \(y\) of any one date
\(j>t\). Let \(h\) be a state at a time \(s<t\) that has the
states of these answers in reach. Then, at every moment,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item for every date \(j>t\), summing over the labels of date
\(j\) in reach of \(h\) and over the answers kept,
\[
   \sum_{y}\frac{w_y}{k(s,j)}\;\le\;1+C_0\sum_{P}\frac1{k(s,t)} ;
\]
\item for every label \(y\), the loads of the answers kept
satisfy \(\sum_Ph_y(P)\le E\), where \(E=(2L)^4\).
\end{enumerate}
In~\textup{(i)}, \(k(s,j)\) refers to the cell of \(y\) and
\(k(s,t)\) to the cell of the state of \(P\).
\end{lemma}
\begin{proof}
(i) At the start the left side is at most the number of labels of
one date times \(\omega_0\), which is less than one. When \(P\) is
kept, it grows by
\[
   \sum_y\frac{w_y\,h_y(P)}{k(s,j)}
   =\frac1{k(s,t)}\sum_yw_yP[y]\;\le\;\frac{C_0}{k(s,t)} ,
\]
because \(k(s,j)=k(s,t)\,k(t,j)\) for the labels that \(P\)
visits. The update is normalized so that this cancellation takes
place.

(ii) Fix \(y\), of date \(j\). Let \(P_1,P_2,\ldots\) be the answers
kept, in their order, and \(h_l=k_lP_l[y]\) their loads at \(y\),
where \(k_l\) is the rate \(k(t,j)\) from the cell of the state of
\(P_l\) to the cell of \(y\). The cost condition gives
\(w_yP_l[y]\le C_0\) at the moment when \(P_l\) is kept, so this
update raises the price by \(w_yh_l\le C_0k_l\). Hence the price
never exceeds \(\omega_0+(2nm)^{5000}C_0\,k_{\max}\), where
\(k_{\max}\) is the largest of the \(k_l\). On the other hand the
price is
\(\omega_0\prod_l(1+h_l)\ge\omega_0\exp\bigl(\frac12\sum_lh_l\bigr)\),
since \(1+a\ge e^{a/2}\) for \(0\le a\le1\). So
\[
   \sum_lh_l\;\le\;2\ln\Bigl(1+\frac{(2nm)^{5000}\,C_0\,k_{\max}}
        {\omega_0}\Bigr) .
\]
Here \(\log k_{\max}\le128L+\lceil\log m\rceil+4\), and
\(\log m\le L^2\), so this is \(O(L^2)\), and less than \(E\) for
large \(n\).
\end{proof}

The two parts are read in different directions. Part~(i) looks
from an earlier state \(h\) at a comparison: it bounds what the
prices cost a comparison from \(h\) at a later date, and every
answer kept enters with the factor \(1/k(s,t)\), the allowance for
reaching it. Part~(ii) looks at one label: however many answers
are kept, together they use at most \(E\) times the allowance
there.

The rule of this lemma has appeared twice already. In
\cref{lem:tree} a visit doubled the factor of a label in the
potential, and a pending state multiplied it by one plus its load.
In a batch a kept tree multiplied the price of a label by
\(1+\nu_y/C_{\rm vis}\). Each time, a quantity that is multiplied
by one plus a load cannot be multiplied often once it is kept
bounded: in \cref{lem:tree} by the choice of the rows, in a batch
and here by the condition that what is kept is cheap at the prices
of its moment.

\subsection{One purchase}\label{sec:one-purchase}

\Cref{alg:step} is the step. It extends a path by one purchase and
obtains what comes after from a subroutine \(\alg{Cont}\), which
is given a state and a list of price vectors and returns an answer
or fails. The step has three parameters: a limit \(b\) on the cost
of a purchase, the exponent \(\nu\) of the rate, and a threshold
\(\theta\ge16E\) for the amount that it collects, where
\(E=(2L)^4\). The threshold is \(16E\) except in one place, the
upper parts of \cref{sec:short-search}. For the
purchase itself there is a price vector of its own, the
\emph{toll} \(\pi\), on the labels of date \(t\). The toll is not
passed on. The vector \(w\) on the labels of the later dates is
passed to \(\alg{Cont}\), so that every continuation is cheap in
the prices raised by those kept before it. An \emph{end} is a home
or, if \(t=H\), a free resource, together with a cell of date
\(t\) in which a purchase may end there.

\begin{algorithm}[H]
\caption{\(\alg{Step}(h,\mathcal W)\), for a state \(h\) at time
\(s\) and a list \(\mathcal W\) of price vectors; \(t=s+1\)}%
\label{alg:step}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Give every label of date \(t\) the toll \(\pi_y=\omega_0\)
and every label of a later date the price \(w_y=\omega_0\). Let
\(\mathcal K\) be empty, and let the counter \(\Theta\) be zero.
\item For every end, in a fixed order:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item Among the purchases from the buyer of \(h\) to this end in
  this cell find one, \(e\), for which
  \(c_{\mathcal W}(e)+\pi(e)\) is smallest. If this is more than
  \(b\), go on to the next end.
  \item If \(t<H\), let \(h'\) be the state of the owner of the
  end with its cell, and call \(\alg{Cont}(h',\mathcal W+w)\). If
  it fails, go on to the next end. Otherwise let \(P\) be its
  answer and update \(w\) by \eqref{eq:price-update}.
  \item Add \(e\), together with \(P\) if \(t<H\), to
  \(\mathcal K\). Double \(\pi_y\) for the labels \(y\) of \(e\),
  and add \(1/k(s,t)\) to \(\Theta\). If now \(\Theta\ge\theta\), return the
  following answer: choose a member of \(\mathcal K\) with
  probability proportional to its \(1/k(s,t)\), make its purchase,
  and go on by its answer.
  \end{enumerate}
\item Fail.
\end{enumerate}
\end{algorithm}

In step~2(a), \(\pi(e)\) is the sum of the tolls on \(e\). The cell
of the end fixes the increment, hence the first resources that are
admitted, and a cheapest purchase is a shortest path along the
arcs. In step~2(c) the number \(1/k(s,t)\) refers to the cell of
the end. So a purchase that starts with a resource of larger value
counts for more, in \(\Theta\) and in the choice.

\begin{lemma}[One purchase]\label{lem:one-purchase}
Let \(1\le\nu\le100\), \(1\le b\le16J\) with \(J=H+1\),
\(16E\le\theta\le16E^2\), and
\(b+1\le C_0\le(2L)^{100}\). Suppose that every answer that
\(\alg{Cont}(h',\mathcal W+w)\) returns satisfies
\cref{def:answer-later}\textup{(i)}, and that at every date its
purchase has an expected cost of at most \(C_0\) in the vector
\(w\) of the call.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item If \(\alg{Step}(h,\mathcal W)\) returns, then
\(P_h[y]\le\frac E\theta\cdot\frac1{k(s,j)}\) for every label \(y\)
of a date \(j>s\), which is \(\frac1{16}\cdot\frac1{k(s,j)}\) for
\(\theta=16E\). Every first purchase has an inherited cost
of at most \(b\), and is made with a probability of at least
\(1/((\theta+1)\,k(s,t))\).
\item If it fails, let a comparison from \(h\) with the numerator
\(\kappa\) be given. Among its paths whose first purchase has an
inherited cost of at most \(b-1\), all but a probability of
\(4\,\kappa\,C_0\,\theta\,r^{-\nu}\) have the following property
(for \(\theta=16E\) this is \(64\,\kappa\,C_0E\,r^{-\nu}\)): the
first purchase ends at a state \(h'\) for which \(\alg{Cont}\) was
called and failed, and every later purchase costs at most one in
the vector \(w\) of that call.
\end{enumerate}
\end{lemma}
\begin{proof}
There are fewer than \((2nm)^2\) ends, and by the assumption on
\(\alg{Cont}\) the answers kept have loads of at most one and
expected costs of at most \(C_0\). So \cref{lem:prices} applies to
them.

\proofparagraph{(a)}
Let \(y\) be a label of a date \(j>t\). The answer returned visits
it with probability
\[
   \frac1\Theta\sum_{(e,P)\in\mathcal K}\frac{P[y]}{k(s,t)}
   =\frac1{\Theta\,k(s,j)}\sum_{P}h_y(P)\;\le\;\frac{E}{\Theta\,k(s,j)}
   \;\le\;\frac{E}{\theta\,k(s,j)}
\]
by \cref{lem:prices}(ii), since \(\Theta\ge\theta\) when the step
returns. Let \(y\) be a label of date \(t\). All
purchases through \(y\) end in its cell and count the same in
\(\Theta\). Each time one of them is kept, \(\pi_y\) doubles, and it
was at most \(b\) before. So at most
\(1+\log(b/\omega_0)\le E\) of them are kept, and \(y\) is visited
with probability at most \(E/(\Theta\,k(s,t))\). The bound on the cost
is the test in step~2(a). The last member raised \(\Theta\) by at
most one, so \(\Theta<\theta+1\), and a member is chosen with a
probability of at least \(1/((\theta+1)\,k(s,t))\).

\proofparagraph{(b)}
Now \(\Theta<\theta\) at the end, and every end was examined. We set aside
three kinds of paths of the comparison and bound each by an
expectation.

Paths whose first purchase ends at an end of \(\mathcal K\). The
label of such an end is visited with probability at most
\(\kappa/K(s,t)=\kappa\,r^{-\nu}/k(s,t)\). Summed over
\(\mathcal K\) this is \(\kappa\,r^{-\nu}\,\Theta\).

Paths whose first purchase costs more than one in the final toll.
Their probability is at most the expected final toll of the first
purchase, which is at most
\(\kappa\sum_y\pi_y/K(s,t)\) over the labels of date \(t\) in
reach. The initial tolls contribute at most \(\kappa\,r^{-\nu}\) to
this. When a purchase \(e\) is kept, the tolls on it rise by
\(\pi(e)\le b\) in all, in one cell. So the increases contribute at
most \(\kappa\,r^{-\nu}\,b\,\Theta\).

Paths on which a purchase of a date \(j>t\) costs more than one in
the final \(w\). For each \(j\) their probability is at most the
expected cost at that date,
\[
   \kappa\sum_y\frac{w_y}{K(s,j)}
   =\kappa\,r^{-\nu(j-s)}\sum_y\frac{w_y}{k(s,j)}
   \;\le\;\kappa\,r^{-\nu(j-s)}\bigl(1+C_0\Theta\bigr)
\]
by \cref{lem:prices}(i). A price that was raised for a label
\(a\) purchases away thus counts with the factor \(r^{-\nu a}\),
however often it was raised.

Since \(b+1\le C_0\) and \(\Theta<\theta\), the three bounds add up to at
most \(2\kappa\,r^{-\nu}(1+C_0\theta)\le4\,\kappa\,C_0\,\theta\,r^{-\nu}\).

Take a path that remains, with a first purchase of inherited cost
at most \(b-1\). Its final toll is at most one. Tolls only rise,
so when the end of this purchase was examined, a purchase to it
cost at most \(b\). If \(t=H\), the end was then kept, and the path
was set aside. If \(t<H\), \(\alg{Cont}\) was called for its state
\(h'\), and it failed, since the end is not in \(\mathcal K\). The
later purchases of the path cost at most one in the final \(w\),
and hence in the \(w\) of that call, which was not larger.
\end{proof}

\subsection{The slow search}\label{sec:slow}

Let \(\alg{Slow}\) be \cref{alg:step} with \(\nu=100\), the limit
\(b=2H+3\), the threshold \(\theta=16E\), and with \(\alg{Slow}\) itself as the subroutine
\(\alg{Cont}\). A call at time \(s\) has a list of \(s+1\) vectors.

\begin{proposition}[The slow search]\label{prop:slow}
Let \(h\) be a state at time \(s\) and \(\mathcal W\) a list of
\(s+1\) price vectors.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item If \(\alg{Slow}(h,\mathcal W)\) returns, the result is an
answer from \(h\) with respect to \(\mathcal W\), and each of its
purchases costs at most \(2H+3\) in every vector of \(\mathcal W\).
\item If it fails, then in every comparison from \(h\) the
complete paths that are cheap in \(\mathcal W\) have total
probability at most \(64(2H+4)\,E\,(H-s)\,r^{-100}\).
\item It runs in time \(m^{O(1)}n^{O(H-s)}\).
\end{enumerate}
In particular \(\alg{Slow}\), called for the buyer and the price
vector of the input, has the properties stated in
\cref{thm:search}, with the running time \(m^{O(1)}n^{O(N)}\).
\end{proposition}
\begin{proof}
By induction on \(H-s\), with \(C_0=2H+4\) in
\cref{lem:one-purchase}. Its assumption on the subroutine is~(a)
for the time \(s+1\).

(a) By \cref{lem:one-purchase}(a) the state \(h\) satisfies~(i)
of \cref{def:answer-later}, with a factor \(16\) to spare, and the
states of the answers kept satisfy it by induction. A first
purchase has an inherited cost of at most \(b\). A later purchase
costs at most \(b\) in every vector of \(\mathcal W+w\), by
induction.

(b) A path that is cheap in \(\mathcal W\) has a first purchase of
inherited cost at most \(s+1\le b-1\). By
\cref{lem:one-purchase}(b) with \(\kappa=1\), all such paths but a
probability of \(64(2H+4)E\,r^{-100}\) begin with a purchase to a
state \(h'\) for which \(\alg{Slow}(h',\mathcal W+w)\) failed, and
their remaining purchases are cheap in \(w\), and in
\(\mathcal W\). For \(s=H-1\) there are no such paths. Otherwise
fix one first purchase. The paths that begin with it, with their
conditional probabilities, form a comparison from \(h'\), because
\eqref{eq:honest} is a bound below every initial part. By
induction the complete paths of this comparison that are cheap in
\(\mathcal W+w\) have probability at most
\(64(2H+4)E\,(H-s-1)\,r^{-100}\). Averaging over the first
purchases gives~(b).

(c) A call for a purchase that is not the last examines the homes,
at most \(n\) of them, in each of polynomially many cells, and makes
at most one call of the next time for each. A call for the last
purchase examines at most \(m\) free resources and makes no call.
So there are \(n^{O(H-s)}\) calls in all, since the number of cells
is polynomial in \(L\), and \(m\) enters only through the work of a
call. Apart from its calls, a
call computes shortest paths and the loads of the answers it
keeps, which takes time polynomial in \(n\), \(m\) and the size of
these answers. All numbers are rational, and their bit length is
bounded by a polynomial times the number of calls.

For the last statement, \(H\le N\le L\) and \(r\ge(2L)^{C_1}\), so
the bound of~(b) at \(s=0\) is less than \((2L)^{-10}\).
\end{proof}

So \cref{thm:second} holds with the exponent \(O(1/\varepsilon)\)
in place of \(O(1/\sqrt\varepsilon)\). This is not a new bound,
the first algorithm has it without a condition on the ratio. But
the proof is complete, and it contains what the fast search
keeps: the bound of an answer below every state, prices that are
raised by loads, and a failure that is passed down to the calls
that failed, each with the prices of its moment.

\paragraph{The failure, once more.}
It is worth seeing what the induction in~(b) does with a
comparison. A cheap complete path is followed from the top. At
every call on its way, either one of its remaining purchases has
become expensive in the prices raised by that call, or its next
purchase ends where a continuation was kept, or it goes on into a
call that failed. The first two cases happen with probability
\(O(C_0E\,r^{-100})\) at each call, because whatever raised a price
was itself reached with a small probability. So all cheap
paths but a small probability would be followed down to a call of
the last date that failed. But such a call keeps every last
purchase that it can afford. This is the argument of
\cref{lem:failed}, with probabilities in place of weights and
prices in place of the requests that are in the way.

\subsection{What makes the search slow}\label{sec:why-slow}

The slow search asks at every purchase who the next buyer is, and
tries all. Its exponent is the number of purchases, as the
exponent of the first algorithm was the number of steps.
\Cref{sec:sinks} suggests what to do: decide where the path will
be some purchases later, collect continuations there first, and
connect afterwards. If the path is at a buyer again after \(g\)
purchases, the choice among all buyers is made \(H/g\) times along
a path, and the stretch in between is found by a search of length
\(g\). With \(g\) of the order of \(\sqrt H\) both cost an exponent
of \(O(\sqrt H)\).

Two things stand in the way. The first is that the continuations
collected far ahead must be usable together. A path reaches the
buyer of the \(l\)-th of them with some small probability
\(p_l\), and a label \(y\) is then visited with probability
\(\sum_lp_lP_l[y]\), which is at most the largest \(p_l\) times
\(\sum_lP_l[y]\). \Cref{lem:prices}(ii) keeps this sum small,
whatever the \(p_l\) turn out to be. The second is that there are too many buyers far
ahead. A tree needs few of the buyers that can be reached in
\(g\) purchases, and if continuations were collected at all of
them, the prices raised for those never used would shut out the
ones that are needed. So continuations are collected at one
proposed place at a time, and when this fails, the prices that
made it fail say where on a comparison path to try next. The
next section describes the search that results.

\section{The fast search as one procedure}\label{sec:fast}

The slow search chooses among all buyers at each of its \(H\)
purchases. The fast search puts this choice off in two ways. It
looks several purchases ahead before it chooses. And when this
does not give a place to continue from, it uses what the failed
tests have shown to make one call for a whole set of buyers.

This section describes the recursion and states what it
guarantees. It proves the guarantee for the simplest kinds of
call. The constructions inside a call, and the proofs for the
other kinds, are the subject of \crefrange{sec:moves}{sec:short-search}. So this section
is a map: every later section proves a property of the procedure
that is described here.

\subsection{Stopping inside a purchase}\label{sec:stops}

In the slow search a continuation starts at a buyer. In the fast
search it may start at a gate \(x\) in the middle of a purchase,
from where the purchase can be finished and the path continued;
the gates at which this is tried are those to which a failed test
points (\cref{sec:proposals}).
The part of a path up to \(x\) is its \emph{upper part}. Several
continuations may be on offer at gates of one purchase, and a path
may pass one of these gates and stop at a later one. So visiting a
gate and stopping there have to be told apart.

A possible stop is a \emph{tag} \(f\) at a gate. A path that stops
at \(f\) visits the gate and \(f\), and the continuation starts
strictly after the gate. A tag has a \emph{capacity}
\(0<s_f\le1\): where a gate may be visited with probability at
most \(1/k\), the path may stop at \(f\) with probability at most
\(s_f/k\). A buyer at the end of a purchase and a free end are
tags of capacity one. There will be polynomially many tags, with
capacities that are not smaller than an inverse polynomial in
\(n\) and \(m\).

A purchase that is continued at a gate consists of the route that
arrived there and of the route that finishes it. The two may meet
again, and a purchase is a simple path. So wherever routes are
joined, cycles are cut out. The purchase keeps its first resource
and its end, and all its gates are gates of the two routes.

\paragraph{Four lengths.}
With \(N\) as in \cref{sec:search-thm} let
\begin{equation}\label{eq:lengths}
   q=\lceil N^{1/4}\rceil,\qquad G=q^2,\qquad B=8q^3,\qquad
   W=8192\,B .
\end{equation}
Progress is counted in units of \(u\), so that the whole path makes
\(O(N)\) units before its last purchase. \(G\) is the stretch
after which a choice among all buyers can be afforded: the first
proposal of an attempt lies \(G\) purchases ahead. \(B\) is the
progress over which a sequence of failed tests is followed. \(W\)
bounds the number of purchases of an upper part. The lengths are
chosen so that
\[
   \frac NG,\qquad\frac{qN}B,\qquad\frac{WB}N
\]
are all of the order of \(\sqrt N\). The three terms pay for the
choices among all buyers, for following failed tests, and for the
search for the upper part.

\begin{lemma}[Short search]\label{lem:short-search}
Let \(\kappa=(2L)^{20}\) and
\(\tilde k(i,j)=K(i,j)\,r^{-16(j-i)}\). There is a deterministic
algorithm with running time \(m^{O(1)}n^{O(\sqrt N)}\) for the
following task. Given are a state \(h\), a date at most \(W\)
purchases later, at most \((2nm)^2\) tags on the purchases of that
date, with capacities of at least \((2nm)^{-10^4}\), and one price
vector. The algorithm returns a distribution
on paths from \(h\) that stop at the tags, or it fails.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item In a distribution that it returns, from every state at a
time \(i\) a gate of a date \(j>i\) is visited with probability at
most \(1/\tilde k(i,j)\), the path stops at a tag \(f\) of date
\(j\) with probability at most \(s_f/\tilde k(i,j)\), and every
purchase costs at most \(32(H+2)\). A purchase of increment \(p\)
of a date before that of the tags has, at its state, a probability
of at least \(2^{-p}\), and a purchase to a tag \(f\) has a
probability of at least \(s_f\,2^{-p}\).
\item It does not fail if some comparison from \(h\), with the
numerator \(\kappa\) at gates and \(\kappa s_f\) at tags, has a
probability of at least \(r^{-2}\) of paths that stop at the tags
and cost at most one on every purchase.
\end{enumerate}
\end{lemma}

The lemma is proved in \cref{sec:short-search}. Its distribution is better than
an answer has to be, by the factor \(r^{84}\) per purchase. This
is the room in which an upper part and a continuation are joined
(Section~18).

Stops will often be on offer at several dates, and where a path of
a comparison stops may depend on the whole path. Then the lemma is
tried for each date. If a comparison stops somewhere with
probability at least \(1/r\), it stops at some one date with
probability at least \(r^{-2}\), because there are at most
\(N\le r\) dates. The comparison for this date keeps the original
probabilities of all purchases before the last, so the bounds
below its initial parts are unchanged.

\subsection{Proposals, tests and moves}\label{sec:proposals}

Consider a call from one buyer at time \(v\). It \emph{proposes}
to join at the buyer that a path reaches by a certain later
purchase, and it tries every buyer that this could be. At each of
them it runs a \emph{test}: it asks for continuations, again and
again, and raises prices as it collects answers, in the manner of
\cref{sec:raising}. A test is \emph{full} when it has collected
as many answers as it needs. The mixture of these answers can then
serve as a continuation from this place. Otherwise the test ends
with a request that failed.

Tests are made at many more places than a path can reach, and
their mixtures are used together: a path that arrives at the place
\(i\), with probability \(p_i\), goes on by the mixture \(P_i\)
collected there. What a label \(y\) has to bear is
\(\sum_ip_iP_i[y]\). Suppose that \(p_i\le\xi\) for every \(i\) and
that \(\sum_ip_i\le1\). Then for every number \(\phi\ge0\)
\[
    \sum_ip_i\,P_i[y]\;\le\;\phi+\xi\sum_i\bigl(P_i[y]-\phi\bigr)_+ .
\]
A use of \(y\) that every mixture makes with the same small
probability \(\phi\) is thus paid once, however many places there
are, and only what exceeds \(\phi\) has to be added up over the
places. This is why every test has prices of its own, which keep
its mixture within a private allowance, while the tests of one
group share for each label a ceiling on these prices, which rises
only by the excess (\cref{sec:ceilings}). The inequality will be
used in two directions, \eqref{eq:two-readings} and
\eqref{eq:expensive-weight}.

What to do after a test that is not full is read off a path of a
comparison. If all remaining purchases of the path are cheap at
the prices of the request that failed, the failure of that request
accounts for the path, as in \cref{lem:one-purchase}. If not, take
the first purchase that is expensive, and on it a gate chosen with
probability proportional to its price. The price of this gate was
raised by continuations that use it. So the gate is a place where
a continuation may be found, and it becomes the new proposal. We
call this change a \emph{move}. At the new gate there is a test
for continuations that finish the purchase and go on from its end.
If this test is not full either, a further move follows, possibly
on the very same purchase (\cref{fig:moves}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    gt/.style={draw=navy,fill=white,minimum size=5.5pt,inner sep=0pt},
    mk/.style={draw=navy,fill=rust,minimum size=6.5pt,inner sep=0pt},
    nd/.style={draw=rust,circle,fill=white,line width=.7pt,
                 minimum size=13pt,inner sep=0pt,font=\footnotesize},
    mv/.style={-{Stealth[length=2mm]},rust,line width=.8pt},
    lab/.style={font=\footnotesize,inner sep=1pt}]
  \draw[slate,line width=.5pt,-{Stealth[length=2mm]}] (-.3,0) -- (13.2,0);
  \foreach \x in {.3,1.1,2.9,4.7,6.4,8.0,8.9,9.7,10.6,12.4}
     {\node[gt] at (\x,0) {};}
  \foreach \x/\n in {1.95/a,3.8/b,5.6/c,11.5/d}
     {\node[mk] (g\n) at (\x,0) {};}
  \node[mk,fill=navy] at (7.2,0) {};
  \foreach \xa/\xb/\t in {0/2.25/{t-1},2.6/7.5/{t},7.75/10.0/{t+1},10.3/12.7/{t+2}}{
     \draw[slate,line width=.5pt] (\xa,.3)--(\xa,.42)--(\xb,.42)--(\xb,.3);
     \node[lab] at ({(\xa+\xb)/2},.68) {purchase \(\t\)};}
  \foreach \x/\n/\l in {1.95/a/{e_0},3.8/b/{e_1},5.6/c/{e_2},11.5/d/{e_3}}
     {\node[nd] (n\n) at (\x,-1.25) {\(\l\)};
      \draw[slate,densely dotted,line width=.4pt] (g\n) -- (n\n);}
  \draw[mv] (na) -- (nb);
  \draw[mv] (nb) -- (nc);
  \draw[mv] (nc) -- (nd);
  \node[lab,anchor=north] at (7.2,-.18) {next buyer};
  \node[lab,anchor=east] at (1.5,-1.25) {nodes};
  \node[lab,anchor=east] at (-.4,0) {path};
\end{tikzpicture}
\caption{A path of a comparison, with its gates, and the walk that
it defines in the graph of moves. The first proposal \(e_0\) is at
the buyer reached by purchase \(t-1\). The tests at \(e_0\),
\(e_1\) and \(e_2\) are not full. On purchase \(t\) the path is
marked twice, before its end. No gate of purchase \(t+1\) is
marked, and up to that date the last node of the walk is
\(e_2\).}\label{fig:moves}
\end{figure}

\paragraph{The graph of moves.}
The algorithm does not know the path. In one \emph{attempt} it
builds a directed graph that provides for all the moves that
could occur. A \emph{node} is a proposal: a gate with its cell and
the data of its test. Several nodes may belong to one gate. The
edges are the possible moves. The proposals met along a fixed
path of a comparison form a walk in this graph, and each of them
\emph{marks} a gate of the path. One purchase may carry several
marks and another none. Every request for a continuation that is
made while the graph is built starts at least as far along as the
first proposal, so these requests can afford to try the buyers one
by one.

The walk is followed only up to a \emph{cutoff} on the progress
\(D(v,t)/u\) since the start. A path of a comparison is then
accounted for in one of three ways, apart from a small loss.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em,itemsep=1pt,topsep=2pt]
\item Its walk reaches a full test. The nodes of the full tests
are offered as tags to the short search of
\cref{lem:short-search}, which finds upper parts, and the
continuations are attached.
\item A test is not full, and no purchase after it is expensive.
The request that failed accounts for the path.
\item The walk reaches the cutoff. This is a \emph{crossing}. The
search is repeated from the start, but now it knows gates of the
path: the marks.
\end{enumerate}

Besides the tests just described, called \emph{normal}, there are
\emph{supplementary} tests. They deal with many moves on one
purchase. A full supplementary test stores its continuation for
later use, and the walk then \emph{returns} to a normal test at
the same gate (Section~18).

\paragraph{Searching with marks.}
A search that begins an attempt from one buyer is
\emph{unrestricted}. A \emph{marked} search is given the graph of
an earlier attempt and the last node of the walk up to its
starting date. From this node the graph lists the gates that can
be marked next. From such a gate all \(n\) buyers may be within
reach, and trying them one by one would give away what was gained.
So one call is made for the whole set of buyers that can be
reached, for each node that can be the last one of the walk
through that purchase. Such a call may return an answer from
\emph{any one} of its buyers, and if it fails, its guarantee has
to hold for \emph{each} of them. The number of possible last nodes
is what governs the running time.

A crossing ends the obligation to follow the graph. And whenever
at most \(W\) purchases remain, the search is a \emph{leaf}: it
uses \cref{lem:short-search} from each of its buyers, with tags of
capacity one at the free ends and with the sum of the inherited
prices divided by \(2J\) as its price vector, where \(J=H+1\) as in
\cref{lem:one-purchase}. The short search for
the upper parts in~(1) is a leaf as well. Along one branch of the
computation a leaf occurs once.

\subsection{The calls}\label{sec:calls}

A call of the fast search is given a time \(s\) with a cell, a set
of buyers, and a list of at most \(2J\) price vectors, where
\(J=H+1\). It returns an answer from one of the buyers or fails.
An answer from a state at time \(s\) is required to satisfy
\cref{def:answer-later} with the smaller bound
\[
      P_{h'}[y]\;\le\;\frac{\chi^{-s(j-i)}}{k(i,j)},
      \qquad\chi=1+J^{-2},
\]
in~(i). The factor lies between \(1/e\) and one. It is a reserve
for the case that an answer made at one time is used at an earlier
one after some of its transitions have been deleted
(\cref{sec:reuse}).

A call may also carry a \emph{requirement}. It concerns the paths
of a comparison that the call has to account for if it fails, and
never the answer, which need only satisfy the bounds on routes,
prices and probabilities. The requirement of a marked search is a
walk in a given graph that the path must continue up to its
crossing. An unrestricted call has none.

\paragraph{A search that hands over.}
The first mark of a walk will be reached by a search of the kind of
\cref{lem:short-search}. It does not stop at tags. It works on a
given set of cells, and where a path leaves this set it asks a
subroutine for the rest. A call of this search treats \(G\) dates
at a time, so a path may be handed over up to \(G\) dates after it
has left the set. This is why part~(ii) below asks that its cells
on these dates be permitted.

\begin{lemma}[Search with exits]\label{lem:exits}
Let a state \(h_0\) at a time \(v\) be given, with more than \(W\)
purchases left and with a list \(\mathcal W_0\) of at most \(v+1\)
price vectors. Among the cells of later dates that are in reach of
\(h_0\) let a set be given, the \emph{interior} cells, with the
following properties: a cell in reach from
which an interior cell is reached by one purchase is interior or is
the cell of \(h_0\); and every interior cell is reached from
\(h_0\) by fewer than \(2G\) purchases, with a progress of less
than \(B\) units. Let some of the other cells be \emph{permitted},
and let \(\alg{Cont}\) be a subroutine that is given a state in a
permitted cell and a list, and returns an answer from this state
with respect to the list, as required above, or fails.
For~\textup{(iii)} suppose that an answer of \(\alg{Cont}\) has
polynomial size and consists of numbers of polynomially many bits
(\cref{sec:size,sec:exact}). There is a
deterministic algorithm with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item If it returns, the result is an answer from \(h_0\) with
respect to \(\mathcal W_0\), as required above. At the states that
do not belong to an answer of \(\alg{Cont}\) the bound~\textup{(i)}
holds with the factor \(1/16\) in place of the reserve, and a
transition from such a state, at a time \(i\), has a probability of
at least \(1/((16E^2+1)\,k(i,i+1))\).
\item If it fails, let a comparison from \(h_0\) be given, and a
set \(\mathcal A\) of its complete paths that are cheap in
\(\mathcal W_0\), such that on every path of \(\mathcal A\) the
cells of the first \(G\) dates at which the path is not interior
are permitted. Let \(Z_{\rm int}\) be the sum of \(P(p)\) over the
initial parts \(p\) of paths of \(\mathcal A\) that end at \(h_0\)
or in an interior cell. Then all paths of \(\mathcal A\) but a
probability of at most \(r^{-4}Z_{\rm int}\) are \emph{assigned}:
each at an initial part \(p\) that ends in a permitted cell, to a
call of \(\alg{Cont}\) for the state at the end of \(p\) that
failed, with a list that contains \(\mathcal W_0\) and in which the
purchases of the path after \(p\) are cheap. The call depends on
\(p\) only. And for every initial part \(p'\) of a path of
\(\mathcal A\), among the paths of \(\mathcal A\) that continue
\(p'\) at most one assignment begins at \(p'\) or before.
\item It makes \(n^{O(q)}\) calls of \(\alg{Cont}\), and apart
from these calls it runs in time \(m^{O(1)}n^{O(G)}\).
\end{enumerate}
\end{lemma}

The lemma is proved in \cref{sec:exits}, by the procedures of the
short search. What makes it useful is~(iii). The search itself is
as long as a short search, but only its calls of \(\alg{Cont}\)
lead on into the recursion, and of these there are few.

\paragraph{What an unrestricted call tries.}
Consider an unrestricted call at a state at a time \(v\), with more
than \(W\) purchases left. For the requests that build a graph we
want the first proposal to be far ahead, because every request is
a choice among all buyers. We put it \(G\) purchases ahead. But
when the search is repeated for the walks that cross, it must also
get to that proposal, and \cref{alg:step} applied up to there
would cost \(G\) choices among all buyers, where \(O(q)\) can be
afforded. \Cref{lem:exits} does it within \(O(q)\). Let
\[
       h=v+G\qquad\text{and}\qquad d_1=v+2G .
\]
A purchase can make any amount of progress at once, and a search
with exits may carry a path up to \(G\) purchases past the place
where it could first hand over. So a path that reaches the cutoff
of the graph within \(2G\) purchases is not followed in the graph
at all. The call tries both of the following. Which of the two
accounts for a path is decided by the progress of the path at the
date \(d_1\), and only the proof makes this distinction.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2.2em,itemsep=2pt,topsep=2pt]
\item \emph{Without a graph}, for the paths with
\(D(v,d_1)\ge uB\). The search with exits is run from the state of
the call. The interior cells are those of the dates before \(d_1\)
with a progress of less than \(B\) units. The permitted cells are
those with a progress of at least \(B\) units, and
\(\alg{Cont}\) is an unrestricted call. Such a path leaves the
interior at its first date with a progress of at least \(B\), and
all its later cells are permitted.
\item \emph{An attempt}, for the paths with \(D(v,d_1)<uB\). A
graph of moves is built, with its first proposal at the buyer that
a path reaches by its purchase of date \(h\), and with the cutoff
\(D(v,t)\ge uB\). When the search is repeated for the walks of a
sparse subgraph that cross, the search with exits is run from the
state of the call. The interior cells are those of the dates
before \(h\) with a progress of less than \(B\) units, and the
permitted cells are those of the dates \(h\le t<d_1\) with a
progress of less than \(B\) units. Such a path leaves the interior
at the date \(h\), and its cells of the next \(G\) dates are
permitted. In a permitted cell the first mark of the walk has
occurred, and the walk has not crossed. There \(\alg{Cont}\) calls
the marked search from the buyer, once for every node of the
subgraph that can be the last node of the walk up to the time
\(t\): a node of a date from \(h\) to \(t\) whose cell can be
followed by the cell of the state. It returns the first answer
that it obtains.
\end{enumerate}
The nodes of a graph lie in cells that carry a counter
(\cref{sec:high}), and a cell of the search with exits does not
determine it: two orders of the same increments can lead to
different counters. So in the second case \(\alg{Cont}\) tries,
with every such node, every value of the counter at the date \(t\)
that can follow the counter of the node. A call for a node or a
counter that no path has does no harm: what it returns is an
answer from the state all the same (\cref{lem:marked-answer}).
For large \(N\) both cases occur. For small \(N\) the second one is
empty, because a purchase makes at least \(1024\) units
(\cref{sec:search-thm}) and \(2G\) purchases then make more than
\(B\); nothing depends on this.

A request for a continuation that is made while a graph is built
is an unrestricted call. So is a call that leaves a graph at a
crossing, and a call of \(\alg{Cont}\) in the first case. Hence at
most one requirement is outstanding at any time: a walk, from the
start of the attempt to its crossing.

\paragraph{One attempt.}
\Cref{alg:attempt} lists the calls of an attempt, and
\cref{fig:calls} shows how they lead to each other. The graph of
moves is constructed in Section~18, its sparse subgraphs in
\cref{sec:crossing,sec:sparse-proof}, and the probes of a marked
search in \cref{sec:marked}.

\begin{algorithm}[t]
\caption{An attempt from a state at time \(v\); the first proposal
is at the date \(h=v+G\), and the cutoff is
\(D(v,t)\ge uB\)}\label{alg:attempt}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item Build the graph of moves. In its tests, the requests for
continuations are unrestricted calls from single buyers at the
proposed dates, and each starts at the date \(h\) or later.
\item Offer the nodes of the full normal tests as tags. For every
date try \cref{lem:short-search}. If it returns a distribution,
join the upper parts and the continuations, and return.
\item For each sparse subgraph, require a walk in it up to a
crossing. Reach the first mark by the search with exits
(\cref{lem:exits}). Where it hands over, try every node that can
be the last node of the walk.
\item In a marked search use the last node of the walk to list
gates on later purchases, and \emph{probe} from each: before a
crossing, by a marked search on the set of buyers in reach, for
every node that can be the last one on that purchase; at a
crossing, by leaving the graph and trying the buyers one by one.
Then use \cref{lem:short-search} to reach the stops that the
probes have provided, and attach their continuations.
\end{enumerate}
The attempt stops with the first answer and fails if every option
has failed.
\end{algorithm}

Step~4 is what step~3 calls once a mark is known. The calls of
step~1 do not depend on the outcome of step~3. At one date the
only changes of search are the split of an unrestricted call into
its two cases and the entry into a search with exits.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   call/.style={draw=navy,fill=hair!35,line width=.5pt,align=center,
        minimum width=3.5cm,minimum height=.85cm,inner sep=3pt},
   leaf/.style={call,draw=rust,fill=rust!8},
   to/.style={-{Stealth[length=2mm]},slate,line width=.6pt},
   lab/.style={font=\footnotesize,inner sep=2pt,text=slate}]
  \node[call] (a) at (0,0) {1.\ build the graph};
  \node[call] (b) at (-5,0) {a single buyer\\at a later date};
  \node[leaf] (c) at (5,0) {2.\ short search\\to the full tests};
  \node[call] (d) at (0,-1.7) {3.\ search with exits\\to the first mark};
  \node[call] (e) at (0,-3.4) {4.\ marked search};
  \node[call] (f) at (-5,-3.4) {leave the graph:\\single buyers};
  \node[leaf] (g) at (5,-3.4) {short search\\to the stops};
  \draw[to] (a) -- node[lab,above] {request} (b);
  \draw[to] (a) -- node[lab,above] {join} (c);
  \draw[to] (a) -- node[lab,right] {for each subgraph} (d);
  \draw[to] (d) -- node[lab,right] {every possible last node} (e);
  \draw[to] (e) -- node[lab,above] {crossing} (f);
  \draw[to] (e) -- node[lab,above] {join} (g);
  \draw[to,rounded corners=3pt] ([xshift=1.1cm]e.south) -- (1.1,-4.3)
       -- (-1.1,-4.3) -- ([xshift=-1.1cm]e.south);
  \node[lab,below] at (0,-4.3) {a set of buyers, with a new last node};
\end{tikzpicture}
\caption{The calls of one attempt. The two short searches are
leaves. A request of a test, and a call that leaves the graph at a
crossing, are unrestricted calls from single buyers. An
unrestricted call makes an attempt, and besides it runs a search
with exits without a graph, for the paths that make \(B\) units of
progress within \(2G\) purchases.}\label{fig:calls}
\end{figure}

The slow search of \cref{sec:slow} is the special case in which
every call is a step of \cref{alg:step}. The fast search keeps
such steps only inside the searches of \cref{sec:short-search}: in
their fresh calls and in their upper parts.

\subsection{The account of a failure}\label{sec:account}

In \cref{prop:slow} a failure was passed down one path of calls,
and each call lost a small probability. Now two calls can be
responsible for different paths that begin in the same way. If
both were charged the whole probability of the common beginning, a
factor of two would be lost at every level. The remedy is to give
every initial part one weight, out of which all the calls that it
can lead to are paid.

Mostly the initial part determines the call. There is one
exception. A path through a test that is not full may stay cheap,
and then it is charged to a request that failed; or it may move on
and cross in the end. Before this is decided the same initial part
counts for both. So its contribution on the side of the crossing
is discounted until the crossing has happened. The two cases of an
unrestricted call need no discount. The case without a graph
charges an initial part only once its progress has reached \(B\),
and from then on the part belongs to that case alone.

Fix a comparison from one of the buyers of a call at time \(s\).
Let \(\mathcal A\) be a set of its complete paths that are cheap
and meet the requirement of the call, and let \(m_0\) be its
probability. If a walk is required, it is specified on the
paths of \(\mathcal A\), with its crossing date, and
consistently: two paths of \(\mathcal A\) that agree up to a time
\(i\) have the same marks up to \(i\), all moves on the purchase
of date \(i\) included. Whether a path belongs to \(\mathcal A\)
may depend on the whole path.

Let \(\mathcal A_i\) be the set of the initial parts up to time
\(i\) of the paths of \(\mathcal A\). For \(p\in\mathcal A_i\) let
\(a_i(p)=1\) if the call requires a walk and this walk has not
crossed by time \(i\), and \(a_i(p)=0\) otherwise. This number is
determined by \(p\). Let
\begin{equation}\label{eq:account}
   \delta=(2L)^{-20}\qquad\text{and}\qquad
   Z=\sum_{i=s}^{H}\;\sum_{p\in\mathcal A_i}P(p)\,\delta^{\,a_i(p)} .
\end{equation}
We call \(Z\) the \emph{account} of \(\mathcal A\). A
requirement that is still outstanding costs a factor \(\delta\).
Note that \(P(p)\) is the probability of \(p\) in the comparison,
also when few continuations of \(p\) lie in \(\mathcal A\).

Along a proof of failure let \(d\) count the changes from one
search to another, the split into cases and the changes at one
date included. There are at most three changes before the time
advances, so \(d<8J\). Let \(\Gamma_d=(1+1/J)^{12J-d}\).

\begin{proposition}[Failure]\label{prop:failure}
If a call fails, then for each of its buyers, every comparison
and every set \(\mathcal A\) as above,
\[
        m_0\;\le\;\delta\,\Gamma_d\,Z .
\]
\end{proposition}

At the first call \(\mathcal A\) consists of all cheap complete
paths, without marks. Then \(Z\le J\) and \(\Gamma_0\le e^{12}\),
so \(m_0\le e^{12}J(2L)^{-20}<(2L)^{-10}\). This is the statement
about failure in \cref{thm:search}. The proposition is proved by
induction from the leaves of the computation. Here we treat the
leaves and the unrestricted calls.
\Cref{sec:crossing,sec:marked} treat attempts and marked searches.

\paragraph{What one change may lose.}
If \(\mathcal A\) is not empty, the initial part at time \(s\)
alone gives \(Z\ge\delta\). Let
\begin{equation}\label{eq:allowance}
    \Delta=\frac{\delta^4}{100J}\;\le\;\frac{\delta Z}{100J}.
\end{equation}
Suppose that a call discards a probability of at most \(\Delta\)
and passes the rest to calls that failed, with accounts that add
up to at most \((1+\frac1{100J})Z\). Then by induction
\begin{equation}\label{eq:transfer}
   m_0\;\le\;\Delta+\delta\,\Gamma_{d+1}\Bigl(1+\frac1{100J}\Bigr)Z
   \;\le\;\delta\,\Gamma_dZ ,
\end{equation}
since \(\Gamma_d=(1+1/J)\Gamma_{d+1}\). A call that is several
changes further has a smaller factor \(\Gamma\), so the bound holds
for it as well. The same holds in expectation, when the paths are
assigned to calls by chance.

\paragraph{Adding accounts.}
Suppose that the paths are assigned to calls that failed, at
various dates. For an initial part \(p\) at which an assignment
begins, apply the induction hypothesis to the comparison below
\(p\) and multiply by \(P(p)\). A longer initial part \(p'\) then
appears with \(P(p)P(p'\mid p)=P(p')\), as in \(Z\). If among all
continuations of \(p'\) at most one assignment begins at or before
\(p'\), this term appears once. So, as long as the discounts do
not change, the accounts of the calls add up to at most \(Z\).

\paragraph{Leaves and unrestricted calls.}
At a leaf the short search has failed. A cheap path costs at most
one in the price vector of the leaf, so by
\cref{lem:short-search}(ii) with unit tags
\(m_0<r^{-2}<\Delta\).

Let an unrestricted call at a time \(v\) fail, with more than \(W\)
purchases left. It has no requirement, so \(Z\) is the sum of
\(P(p)\) over the initial parts of the paths of \(\mathcal A\).
Divide \(\mathcal A\) into the set \(\mathcal A'\) of the paths
with \(D(v,d_1)\ge uB\) and the set \(\mathcal A''\) of the others.
Let \(Z''\) be the account of \(\mathcal A''\), and let \(Z'\) be
the sum of \(P(p)\) over those initial parts of the paths of
\(\mathcal A'\) that have a progress of at least \(B\) units. Such
an initial part does not occur in \(Z''\): from the date \(d_1\) on
an initial part belongs to one of the two sets only, and before
that date a progress of at least \(B\) puts all its continuations
into \(\mathcal A'\). So
\begin{equation}\label{eq:split}
        Z'+Z''\;\le\;Z .
\end{equation}

The attempt has failed, and \(\mathcal A''\) is a set of paths for
it, with the account \(Z''\). Attempts are treated in
\cref{sec:crossing}.

For \(\mathcal A'\) the search with exits of the first case has
failed, and \cref{lem:exits}(ii) applies: a path of
\(\mathcal A'\) leaves the interior where its progress reaches
\(B\), and from there on its cells are permitted. So all paths of
\(\mathcal A'\) but a probability of \(r^{-4}Z_{\rm int}\) are
assigned to unrestricted calls that failed, at initial parts with a
progress of at least \(B\), and their remaining purchases are cheap
in the lists of these calls. The interior has fewer than \(2G\)
dates, so \(Z_{\rm int}\le2G\), and \(2G\,r^{-4}<\Delta\) by the
convention of \cref{sec:search-thm}. Such a call has no
requirement, and its account counts the initial parts from its exit
on. These have a progress of at least \(B\), and by the last
statement of \cref{lem:exits}(ii) each of them is counted for at
most one call. So the accounts of these calls add up to at most
\(Z'\). Nothing is charged for the initial parts in the interior:
what the search with exits loses there is the term
\(r^{-4}Z_{\rm int}\).

With \eqref{eq:split} this is the situation of
\eqref{eq:transfer}. The call discards less than \(\Delta\), and it
passes the rest to the attempt and to the calls just named, whose
accounts add up to at most \(Z\).

\subsection{What a walk may cost}\label{sec:cost-walk}

Work is measured by what it contributes to the exponent of \(n\).
Since \(r=2^u\) and \(N=\lceil L/u\rceil\), a choice among
\(r^a\) possibilities contributes \(O(a/N)\), and a choice among
all buyers contributes \(O(1)\). The lengths \eqref{eq:lengths}
come from the following count, which \cref{sec:counting} makes
exact.

The whole path makes \(O(N)\) units of progress. A choice among
all buyers after every \(G\) purchases, which make more than \(G\)
units, costs \(O(N/G)=O(\sqrt N)\) in
all. A walk that is followed to its crossing makes \(B\) units.
Along it one can afford \(O(q)\) choices among all buyers, or
\(O(q^2)\) choices from lists of length \(r^{O(B)}\), since
\(B/N=O(1/q)\). Both give
\[
     O\Bigl(\bigl(1+\frac NB\bigr)\,q\Bigr)=O(\sqrt N)
\]
over all walks of a path. The marks are what makes the lists
short: after a move the search is at a gate that it knows, and the
places where the next move can lead are listed by the graph. A
search with exits costs \(O(q)\) as well, by \cref{lem:exits}(iii),
and one is run for every \(B\) units: before the first mark of a
walk, or in the place of a walk where the progress is fast.

\paragraph{The mechanisms at a glance.}
\Cref{tab:mechanisms} lists what the fast search adds to the slow
search of \cref{sec:slow}, each with its reason and with the place
where it is treated.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}>{\raggedright\arraybackslash}p{.19\linewidth}@{}}
\toprule
Mechanism & What it is for & Where\\
\midrule
tags with capacities
 & a continuation may begin inside a purchase, at a gate to which
   a failed test points
 & \cref{sec:stops}\\
tests, full or not
 & continuations are collected at a proposed place, and prices
   are raised as in \cref{sec:raising}
 & \cref{sec:ceilings}\\
private prices and ceilings
 & private: few places to move to from a test that is not full;
   shared: the mixtures of the full tests can be used together
 & \cref{lem:ceilings}\\
moves and their graph
 & a failed test says where on a path of a comparison to try next
 & \cref{sec:moves-rule}\\
levels and scores
 & they bound the length of a walk and what arrives at a node
 & \cref{lem:scores}\\
cutoff, crossing, marks
 & failed tests are followed over \(B\) units only; then the
   search starts again and knows gates of the path
 & Sections~\ref{sec:crossing}, \ref{sec:marked}\\
sparse subgraphs
 & a marked search has few edges to provide for at every date
 & \cref{lem:sparse}\\
supplementary tests, returns
 & many moves on one purchase of a high date; their continuations
   are stored for later probes
 & Sections~\ref{sec:high}, \ref{sec:reuse}\\
the search with exits
 & the first mark of a walk is reached within the budget; where
   progress is fast, no graph is needed
 & Sections~\ref{sec:calls}, \ref{sec:exits}\\
the reserve \(\chi\)
 & a stored answer is used at an earlier time, after deletions
 & \cref{sec:reuse}\\
the account, the discount \(\delta\)
 & an initial part pays once for all the calls it can lead to
 & Sections~\ref{sec:account}, \ref{sec:attempt-fails}\\
the short search
 & upper parts to tags at most \(W\) purchases away
 & Section~\ref{sec:short-search}\\
\bottomrule
\end{tabular}
\caption{What the fast search adds to the slow search.}
\label{tab:mechanisms}
\end{table}

\paragraph{What the gates of a purchase add.}
In max--min degree arborescence every player has one large
resource, so a purchase has a single gate (\cref{sec:purchases}).
On such instances a walk has at most one node on a purchase, and a
part of \cref{tab:mechanisms} has nothing to act on. No
continuation begins inside a purchase. There are no supplementary
tests and no returns, hence no stored answers, and the reserve
\(\chi\) is never drawn on. A paid walk is a single gate, so
\cref{lem:stop-buyer} says nothing. And in the short search the
passes and the cover of \cref{sec:records} come down to one test at
every home. What remains is what the choice among many places
requires: private prices and ceilings, moves from one purchase to
a later one with their levels, the cutoff and the marks, the two
cases, the account, and the stops at later purchases. The
mechanisms that fall away have one purpose, to follow a path
through a purchase that passes many resources.

\section{The graph of moves}\label{sec:moves}

This section constructs the graph of step~1 of \cref{alg:attempt}.
At a proposed place the search tests for continuations. A full
test must supply continuations that can be used together with
those of other full tests. A test that is not full must leave
enough information to limit the places that are tried next. Both
are statements about the same prices, and they pull in opposite
directions. Prices that belong to one node limit the moves out of
that node. Prices that are shared limit how often the
continuations of different nodes use a label. We use both: every
node has prices of its own, under a ceiling that a group of nodes
shares.

\subsection{Nodes, levels and scores}\label{sec:nodes}

Fix an attempt that starts at a state at time \(v\) with more than
\(W\) purchases left. Its cutoff is \(D(v,t)\ge uB\), and its first
proposal is at the date \(h=v+G\) (\cref{sec:calls}). A
\emph{node} \(e\) consists of a gate on a purchase of a date
\(t>v\), the cell of that date, the kind of its test, a
\emph{capacity} \(0<s_e\le1\) with which it serves as a tag, and a
\emph{level}.

A walk can make several moves on one purchase, so the date does
not bound its length. The level does: it is an integer
\(\ell\ge-\ell_0\), where
\[
      \ell_0=\Bigl\lceil\frac{200L}u\Bigr\rceil ,
\]
and it rises with every move. The \emph{score} of a node is
\(s_e\,\omega_e\) with
\[
      \omega_e=\frac{r^{\ell}}{K(v,t)} .
\]
The first proposal gives one \emph{initial} node for every state
in which the proposed purchase can end: the end of that purchase
with its cell, with capacity one and level \(-\ell_0\). There are
fewer than \(n^{200}\) of them and \(r^{-\ell_0}\le n^{-200}\), so
the scores of the initial nodes add up to at most one.

A node of positive level is \emph{retired}. A node of level at most
zero with \(D(v,t)\ge uB\) is a \emph{crossing}. Neither is
tested. The score says how much of a comparison can arrive at a
node. A label of date \(t\) is visited with probability at most
\(1/K(v,t)\), and we shall see that a path which visits the gate
of \(e\) is brought to the node \(e\) with probability at most
\(s_e\). So a retired node is reached with probability at most its
score divided by \(r\), and it will suffice to bound the sum of all
scores (\cref{lem:scores}).

\subsection{High dates and the two tests}\label{sec:high}

A normal test on a purchase of date \(t\) has to provide for upper
parts that come from any earlier time \(i\). In the sparse graphs
of \cref{sec:crossing}, a move from this test for the index \(i\)
has about
\(K(i,j)\) possible destinations on a purchase \(j\ge t\), and it
raises the level by \(j-i\). This is so even for \(j=t\): a move
\emph{within} the purchase can have \(K(i,t)\) destinations, and
listing them costs \(D(i,t)/u\) in the exponent of \(r\).

If \(D(i,t)\le uq(t-i)\), this cost is at most \(q\) times the rise
of the level, and the levels can pay for it. If not, the path has
just made fast progress. There are few such dates, but the progress
pays only once, however often the walk moves on that purchase. For
repeated moves on such a purchase a different test is needed.

To tell the two cases apart, a cell on a graph carries a counter
\(b_t\ge0\), starting at the origin of the graph:
\begin{equation}\label{eq:counter}
   b_v=0,\qquad b_t=\max\{0,\;b_{t-1}+p_t-uq\}
      =\max_{v\le i\le t}\bigl\{D(i,t)-uq(t-i)\bigr\}.
\end{equation}
The date \(t\) is \emph{high} if \(b_t>0\) and \emph{low}
otherwise. A cell with its counter is a \emph{decorated cell}. As
\(b_t\le D(v,t)\le64L\), there are polynomially many of them in
\(L\). The counter gives what is needed:
\begin{itemize}
\item At a low date, \(D(i,t)\le uq(t-i)\) for every time
\(v\le i<t\), whichever path led to the decorated cell.
\item \(uq\,\ind[b_t>0]\le b_{t-1}+p_t-b_t\). Summing this gives
fewer than \(B/q\) high dates before the cutoff.
\end{itemize}

\paragraph{The two tests.}
The first test of a walk is normal, and so is the test after every
move to a later purchase. After a move on the \emph{same} purchase
the test is \emph{supplementary} if the date is high, and normal
otherwise. The nodes of one
kind of test, one level and one decorated cell form a \emph{bin};
let \(V=\sum s_e\) over the bin be its capacity. Nodes are treated
in the order of their levels, supplementary tests first.
\begin{itemize}
\item At a full normal test the walk stops. The mixture of the
continuations collected is used when an upper part delivers a path
to this node.
\item At a full supplementary test the continuations are stored,
and the walk \emph{returns}: it goes on to a new node with a normal
test at the same gate, with the same level and capacity. The stored
continuations are not used now. They are for a later probe of this
purchase, at prices that may have changed (\cref{sec:reuse}).
\end{itemize}
All other edges of the graph leave tests that are not full, and
they raise the level.

\subsection{Trials, private prices and ceilings}\label{sec:ceilings}

\paragraph{A trial.}
Let \(e\) be a node at a gate \(x\) of a purchase of date \(t\). A
\emph{continuation} from \(e\) finishes the purchase by zero or
more arcs and goes on by an answer from the state that it reaches.
For a continuation \(P\) and a label \(y\) of a date \(j\ge t\)
let
\[
      h_y=k(t,j)\,P[y]\;\in[0,1] ,
\]
with \(k(t,t)=1\); on the purchase of date \(t\) only the gates
after \(x\) count, and there \(h_y\) is one or zero according to
whether the continuation passes \(y\). Let
\[
     \beta=\beta_0=(2H+4)(2L)^{80}\qquad\text{and}\qquad
     C_0=4J(\beta+1)
\]
from now on; then \(C_0\le(2L)^{100}\).

A \emph{trial} at \(e\) is given prices \(w_y\ge0\) on these
labels. It considers every state that can be reached from \(x\) on
this purchase at an inherited cost of at most \(2J\) and a cost of
at most one in \(w\), not counting \(x\). Two bounds on one route
are not tested by a shortest path, so the trial computes a slightly
larger set. It rounds the prices \(w\) down to multiples of
\(1/(2n)\) and finds, for every gate and every multiple up to one,
the smallest inherited cost of a way from \(x\) to this gate with
this rounded cost. A purchase has at most \(2n\) gates. So the set
contains every state named above, and each of its states is reached
at an inherited cost of at most \(2J\) and a cost of at most two in
\(w\). From each of them the trial
requests an answer by an unrestricted call, with the vector
\((k(t,j)\,w_y)\) on the later labels added to the list. At an initial node only the state
of the node is considered. An answer costs at most \(\beta\) on
each of its purchases in the added vector. So every path of a
continuation that is found costs at most \(2+J\beta\le C_0\) in
these prices, and in particular \(\sum_yw_yh_y\le C_0\). A trial
\emph{fails} if all its requests fail. A \emph{test} is a sequence
of trials at one node, and it ends with its first trial that
fails. This trial is what \cref{sec:proposals} called the request
that failed.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    pb/.style={draw=navy,fill=hair!60,line width=.4pt},
    cl/.style={rust,line width=.9pt},
    nd/.style={draw=rust,circle,fill=white,line width=.7pt,
               minimum size=15pt,inner sep=0pt,font=\footnotesize},
    mv/.style={-{Stealth[length=2mm]},rust,line width=.7pt},
    lab/.style={font=\footnotesize,inner sep=1.5pt}]
  \draw[slate,line width=.5pt] (-.2,0) -- (7.9,0);
  \draw[pb] (0.3,0) rectangle (1.3,.80);
  \draw[pb] (2.2,0) rectangle (3.2,.55);
  \draw[pb] (4.1,0) rectangle (5.1,1.40);
  \draw[pb] (6.0,0) rectangle (7.0,1.05);
  \draw[cl] (0,.80) -- (1.75,.80) -- (1.75,1.40) -- (5.55,1.40)
            -- (5.55,2.05) -- (7.7,2.05);
  \foreach \x/\n/\k in {0.8/1/full,2.7/2/not full,4.6/3/full,6.5/4/not full}
     {\node[lab,anchor=north] at (\x,-.05) {\(e_\n\)};
      \node[lab,anchor=north,text=slate] at (\x,-.42) {\k};}
  \node[lab,anchor=south west,text=rust] at (0,.85) {ceiling};
  \node[nd] (f) at (10.3,1.05) {\(f\)};
  \draw[mv] (2.7,-.82) .. controls (3.2,-2.0) and (9.6,-2.0) .. (f.south);
  \draw[mv] (7.0,.75) -- (f.west);
  \draw[slate,densely dotted,line width=.6pt] (7.7,2.05) -- (10.3,2.05)
        -- (f.north);
  \node[lab,anchor=south] at (9.0,2.08) {capacity \(s_f\)};
  \node[lab,anchor=south] at (8.5,.97) {\(\theta_{e_4f}\)};
  \node[lab,anchor=north] at (6.3,-1.78) {\(\theta_{e_2f}\)};
\end{tikzpicture}
\caption{One label \(y\) and one index \(a\) in a bin of four nodes,
in the order in which they are tested. A bar is the private price
\(w_{ay}\) at the end of a test. The ceiling is fixed during a test
and rises only after a full one, by the use made of \(y\) above
half the ceiling. Moves to \(y\) from the tests that are not full
lead to a single node \(f\): its capacity comes from the final
ceiling, and the weights of the edges from the private
prices.}\label{fig:ceiling}
\end{figure}

\paragraph{Two updates.}
A full test consists of \(A\) successful trials. Its prices are
computed several times over, once for every \emph{index} \(a\) of
a list that depends on the kind of test; all indices share the
trials. If a price were raised by the full load at every trial, as
in \cref{sec:raising}, the mixture of the continuations would have
loads of at most \(E/A\), but the prices of a test that is not full
could add up to about \(A\), and there would be too many places to
move to. So the increases are slowed down: for a number
\(1\le A_{aj}\le A\) the load of the mixture will be about
\(E/A_{aj}\) and the prices about \(A_{aj}\). The ceilings are
slowed down separately, by a divisor \(d_a\ge1\).

Let \(\omega_1=(2nm)^{-10^4}\). At the start of a bin every ceiling
\(\bar w_{ay}\) is \(\omega_1\). The nodes of the bin are tested in
any order. At a node every private price \(w_{ay}\) starts at
\(\omega_1\), the ceilings stay fixed during the test, and a trial
is given \(w_y=\sum_aw_{ay}\). After a successful trial with the
loads \(h_y\),
\begin{equation}\label{eq:private}
   w_{ay}\;\gets\;
   \min\Bigl\{\bar w_{ay},\;
      w_{ay}\Bigl(1+\frac{A_{aj}}A\,h_y\Bigr)\Bigr\} .
\end{equation}
If a trial fails, the test ends; the node keeps its private prices
\(w^e_{ay}\), and the ceilings are not changed. After \(A\)
successes the test is full. Let \(\bar h_{ey}\) be the loads of the
uniform mixture of its continuations, and
\[
    g_{eay}=\frac1A\sum h_y ,
\]
where the sum is over the trials before which
\(w_{ay}\ge\bar w_{ay}/2\). Then the ceilings with \(g_{eay}>0\) are
raised:
\begin{equation}\label{eq:public}
   \bar w_{ay}\;\gets\;\omega_1^2\,\Bigl\lceil\,
      \frac{\bar w_{ay}}{\omega_1^2}
      \Bigl(1+\frac{s_e\,g_{eay}}{d_a}\Bigr)\Bigr\rceil .
\end{equation}
So the new value is rounded up to the next integer multiple of
\(\omega_1^2\).
While a private price is below half its ceiling, the node behaves
as if it were alone. Use of a label beyond that is charged to the
whole bin, and only this raises the ceiling for the nodes that
follow (\cref{fig:ceiling}). On some labels a test may be told to
use no ceiling; there \(g_{eay}=0\).

The rounding changes no estimate. It keeps the numbers of the
algorithm short (\cref{sec:exact}): the capacities of later nodes
are read off the ceilings \eqref{eq:edge} and enter
\eqref{eq:public} again, and a ceiling is now a multiple of
\(\omega_1^2\) whatever the tests before it did.

A bin has fewer than \(n^{201}\) nodes (\cref{sec:moves-rule}), so
the rounding adds less than \(\omega_1\) to a ceiling in the course
of a bin. The initial values, and with them the amounts added by
the rounding, are so small that every sum of them over labels and
indices that occurs below, also after multiplication by
\(r^{2000B}\), is less than \(n^{-100}\). We write \(\mathrm{err}\)
for a term with such a bound.

\begin{lemma}[Private prices and ceilings]\label{lem:ceilings}
Let \(A\le n^{5000}\). For every index \(a\), every date
\(j\ge t\) and every label \(y\) of date \(j\):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item at every moment of a test,
\(\sum_{y'}w_{ay'}\le C_0A_{aj}+\mathrm{err}\) over the labels
\(y'\) of date \(j\), and \(w_{ay}\le\bar w_{ay}\) where there is a
ceiling;
\item at the end of a bin, \(\sum_{y'}\bar w_{ay'}\le
2C_0V/d_a+\mathrm{err}\) over all labels \(y'\) with a ceiling;
\item at a full test,
\(\bar h_{ey}\le\dfrac{E}{A_{aj}}+g_{eay}\), and over the full
tests of a bin \(\sum_es_e\,g_{eay}\le E\,d_a\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) A trial that succeeds has \(\sum_{y'}w_{y'}h_{y'}\le C_0\), and
\(w_{ay'}\le w_{y'}\). So by \eqref{eq:private} it raises the
private prices of the labels of date \(j\) by at most
\(C_0A_{aj}/A\) in all, and there are at most \(A\) trials.

(ii) At a trial that is counted in \(g_{eay'}\) we have
\(\bar w_{ay'}\le2w_{ay'}\). Hence at a full test, with the
ceilings as they are during the test,
\[
   \sum_{y'}\bar w_{ay'}\,g_{eay'}\;\le\;
   \frac2A\sum_{\text{trials}}\;\sum_{y'}w_{ay'}h_{y'}\;\le\;2C_0 .
\]
By \eqref{eq:public} the test raises the ceilings by at most
\(2C_0s_e/d_a\) in all, apart from the rounding. Sum over the full
tests of the bin; the rounding is part of \(\mathrm{err}\).

(iii) Divide the trials of the test according to the price of
\(y\) just before the trial. If \(w_{ay}<\bar w_{ay}/2\), or if
\(y\) has no ceiling, the update \eqref{eq:private} multiplies the
price by \(1+x\) with \(x=\frac{A_{aj}}A\,h_y\le1\), and
\(1+x\ge2^x\). The price never decreases, it starts at
\(\omega_1\), and by~(i) it stays below \(C_0A+1\). Hence over
these trials
\[
     \sum x\;\le\;\log\frac{C_0A+1}{\omega_1}\;\le\;E
\]
for large \(n\), because \(\log(1/\omega_1)=O(L^2)\), as
\(\log m\le L^2\), and \(E=(2L)^4\). So these trials contribute at
most \(E/A_{aj}\) to \(\bar h_{ey}\). The other trials contribute
\(g_{eay}\).

In the same way, by \eqref{eq:public} a full test multiplies the
ceiling of \(y\) by at least \(1+x\) with
\(x=s_eg_{eay}/d_a\le1\). The ceiling starts at \(\omega_1\) and
by~(ii) it ends below a polynomial in \(n\) and \(m\). So these
numbers \(x\) add up to at most \(E\) over the bin.
\end{proof}

\paragraph{Two readings of part~(iii).}
Part~(iii) splits the load of a stored mixture into a private term,
which is small at every node by itself, and an excess, which is
small only when it is added up over the bin. Everything that is
done with stored mixtures later uses this form, in one of two
directions. Let \(h_{ey}\le\phi_y+g_{ey}\) with \(g_{ey}\ge0\), for
the nodes \(e\) of some set and all labels \(y\), and let
\(\sum_e\mu_e\,g_{ey}\le\bar g\) for every \(y\), with weights
\(\mu_e\ge0\). Then for all numbers \(\zeta_y\ge0\) and
\(0\le x_e\le\xi\mu_e\)
\begin{equation}\label{eq:two-readings}
   \sum_ex_e\sum_y\zeta_y\,h_{ey}\;\le\;
   \Bigl(\sum_ex_e\Bigr)\sum_y\zeta_y\,\phi_y
   \;+\;\xi\,\bar g\sum_y\zeta_y ,
\end{equation}
where the last sum is over the labels with an excess. The private
term needs only the total of the \(x_e\), and the excess needs
their single bounds.
\begin{itemize}
\item \emph{Forward.} Let \(x_e\) be the probability with which a
path arrives at \(e\), and let \(\zeta\) be one at a single label.
Then \eqref{eq:two-readings} bounds the load that the mixtures put
on this label together. In this way the full normal tests are
joined to an upper part (\cref{lem:join-normal}).
\item \emph{Backward.} Let the \(\zeta_y\) be prices that were
raised after the tests were made, and call a node \emph{expensive}
if its mixture costs more than \(\vartheta\) in them. Take
\(x_e=\mu_e\) at the expensive nodes, zero elsewhere, and
\(\xi=1\). If the private term costs less than \(\vartheta\), then
\begin{equation}\label{eq:expensive-weight}
   \sum_{e\text{ expensive}}\mu_e\;\le\;
   \frac{\bar g\sum_y\zeta_y}{\vartheta-\sum_y\zeta_y\phi_y} .
\end{equation}
Here too the sum in the numerator is over the labels with an
excess. So the mixtures that become expensive have a small weight.
This is used for the supplementary tests (\cref{lem:last-return})
and for
the records of the short search (\cref{sec:records}).
\end{itemize}

\subsection{How many answers a test collects}\label{sec:test-params}

A normal test must serve every earlier state from which an upper
part can come. A supplementary test must leave an answer that is
still usable when the purchase is probed later, at higher prices.
In both cases this says how small the first term \(E/A_{aj}\)
of \cref{lem:ceilings}(iii) has to be. Let
\[
   \Lambda=16J^2,\qquad
   M_t=r^{\,1000B+16(t-v)}\,k(v,t),\qquad A_t^*=r^4M_t .
\]
\(M_t\) will be the bound on the prices that are added later
(\cref{sec:new-prices}), and the factor \(\Lambda^{j-t}\) below
serves to
control every route of a stored answer. For a test at a date
\(t\) and a label of a date \(j\ge t\) the parameters are these.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llccc@{}}
\toprule
Test & Indices \(a\) & \(A\) & \(A_{aj}\) & \(d_a\)\\
\midrule
normal & the earlier cells, at times \(i\) & \(K(v,t)\)
   & \(r^8\,k(i,t)\) & \(r^{16(t-i)}\)\\
supplementary & one & \(A_t^*\,\Lambda^{H-t}\)
   & \(A_t^*\,\Lambda^{j-t}\) & \(r^{16B}\)\\
\bottomrule
\end{tabular}
\end{center}
The indices of a normal test are the cells of the times
\(v\le i<t\) that lie on some admissible sequence of cells from the
cell at \(v\) to the cell of the test which gives the counter of
the test. A supplementary test uses no ceiling on
the labels with \(j-t>32B\).

In both rows \(1\le A_{aj}\le A\), and \(A\le n^{5000}\). Indeed
\(N\ge4096\) by the choice of \(u\), so \(B=8q^3\le2N\), and
\(r^N\le2^{L+u}\le n^2\). A node that is tested has
\(K(v,t)<r^B\), and \(t-v<B/1024\) since every increment is at
least \(1024u\). So \(A_t^*\le r^{1003B}\). Finally
\(\Lambda\le r\), hence \(\Lambda^H\le r^N\).

\paragraph{Normal tests: the answers are valid.}
In step~2 of \cref{alg:attempt} the nodes of the full normal tests
are offered as tags with the capacities \(s_e\), and
\cref{lem:short-search} is tried for the tags of each date, with
the sum of the inherited prices divided by \(2J\) as its price
vector. The short search is run with decorated cells in place of
cells, so it delivers a path to a node only in the decorated cell
of the node. A label then stands for at most \(64L+1\) decorated
ones, and the bounds of a comparison hold for each of them.

\begin{lemma}[Joining at full normal tests]\label{lem:join-normal}
Suppose that step~2 obtains a distribution from the short search,
and attaches at each tag the mixture of the continuations of that
test. The result is an answer from the state of the attempt, as
\cref{sec:calls} requires. At the states of its upper part the
bound in \textup{(i)} holds with the factor \(1/16\) in place of
the reserve.
\end{lemma}
\begin{proof}
Take a state of the upper part at a time \(i\) and a bin of a date
\(t>i\), and let \(p_e\) be the probabilities with which the upper
part delivers to the full nodes of the bin from this state. Then
\(\sum p_e\le1\), and \(p_e\le s_e/\tilde k(i,t)\) by
\cref{lem:short-search}(i). The cell of the state is one of the
indices of the tests in the bin, because the upper part itself is
a sequence of cells that leads to the decorated cell. For a label
\(y\) of a date \(j\ge t\), \cref{lem:ceilings}(iii) with this
index and \eqref{eq:two-readings}, read forward with \(x_e=p_e\)
and \(\xi=1/\tilde k(i,t)\), give
\begin{equation}\label{eq:join}
  \sum_ep_e\,\bar h_{ey}\;\le\;\frac{E}{r^8k(i,t)}
     +\frac{E\,r^{16(t-i)}}{\tilde k(i,t)}
  \;=\;\frac{E\,\bigl(r^{-8}+r^{-68(t-i)}\bigr)}{k(i,t)} ,
\end{equation}
since \(\tilde k(i,t)=r^{84(t-i)}k(i,t)\). Through this bin the
label is visited with probability \(\sum_ep_e\bar h_{ey}/k(t,j)\),
which is at most \(2E\,r^{-8}/k(i,j)\). This includes the rest of
the purchase of date \(t\) itself. The upper part visits \(y\) with
probability at most \((64L+1)/\tilde k(i,j)\le(64L+1)\,r^{-84}/k(i,j)\).
The number of bins is at most a fixed power of \(2L\), and so is
\(E\), so by the convention of \cref{sec:search-thm} the sum is
below \(1/(16\,k(i,j))\), while the reserve is at least \(1/e\).
The states inside a continuation satisfy the bound for its time
\(t\), which is smaller than the bound for the time \(v\).

For the costs, a purchase of the upper part costs at most
\(32(H+2)\cdot2J\) in each inherited vector, the way from a node to
its state at most \(2J\), and a purchase of a continuation at most
\(\beta_t\). All this is within \(\beta_v\).
\end{proof}

In \eqref{eq:join} the private term is small even if all arrivals
from the state go to one node. The excess is shared, and it is paid
by the factor \(r^{84(t-i)}\) by which the short search is better
than required. This is the reason for
the choice of \(A_{aj}\), and for the room in \(d_a\) that the
scores need below.

If step~2 fails for every date, then by the remark after
\cref{lem:short-search} the paths of a comparison that are
assigned to these tags have probability less than \(1/r\),
provided that on every path a tag is assigned with probability at
most its capacity. \Cref{lem:scores}(ii) will give this.

\paragraph{Supplementary tests.}
Here the choice of \(A_{aj}\) cancels the factor \(\Lambda^{j-t}\)
with which later prices will be weighed, and the private term of
\cref{lem:ceilings}(iii) then costs at most
\(EM_t/A_t^*=E\,r^{-4}\) on the average of a stored mixture. The
stored mixtures that become expensive through the excess are
counted in \cref{sec:reuse}, by \eqref{eq:expensive-weight}. Beyond
\(32B\) purchases there is no ceiling, and the private bound alone
will show that a move so far can be ignored.

\subsection{Moves}\label{sec:moves-rule}

A test that is not full leaves the private prices at which none of
the states in reach gave an answer. We first say how a path of a
comparison uses these prices. This rule is part of the proof. The
graph is then made to contain every move that the rule can make,
apart from a small loss.

\paragraph{The rule.}
Let a path of a comparison be at the node \(e\), on the purchase
of date \(t\), and suppose that its purchases have inherited costs
of at most \(2J\). Price its remaining gates, the rest of this
purchase included, by \(k(t,j)\,w^e_{ay}\), summed over the indices
\(a\). If no remaining purchase costs more than one, then the
state at the end of the purchase of date \(t\) was considered by
the last trial, whose requests failed, and the rest of the path is
cheap in the vector of that trial. Otherwise take the \emph{first}
purchase that costs more than one, and on it draw a gate \(y\) and
an index \(a\) with probabilities proportional to the prices
\(k(t,j)w^e_{ay}\). The path moves to the node that belongs to
\(y\) and \(a\).

The following moves are in the graph, with their rises of the
level. A draw that violates the condition is discarded.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
From a test that is not full & Moves to a date \(j\ge t\) with &
The level rises by\\
\midrule
normal, index at time \(i\) & \(u\,(j-i)\le D(i,t)\) & \(j-i\)\\
supplementary & \(j-t\le32B\) & \(B+j-t\)\\
\bottomrule
\end{tabular}
\end{center}
A draw on the purchase of date \(t\) itself is never discarded,
since \(D(i,t)\ge1024u(t-i)\). From a bin there is a single
destination \(f\) for every index and every label of the target
with its decorated cell, however many nodes the bin has. Its
capacity, and the weight of the edge from a node \(e\) of the bin,
are
\begin{equation}\label{eq:edge}
   s_f=\min\{1,\;k(t,j)\,\bar w_{ay}\},\qquad
   \theta_{ef}=\min\{1,\;k(t,j)\,w^e_{ay}\}\;\le\;s_f ,
\end{equation}
with the final ceilings of the bin. The kind of test at \(f\) is
given by the rule of \cref{sec:high}. A normal move has
\(u(j-i)\le D(v,t)<uB\), hence \(j<v+2B\). A supplementary move has
\(j\le v+33B\). So
every move ends before \(H\).

\begin{lemma}[Scores]\label{lem:scores}
\textup{(i)} The scores of all nodes add up to at most \(5\).

\textup{(ii)} On every path of a comparison, the rule brings the
path to a given node \(e\) with probability at most \(s_e\).

\textup{(iii)} For a fixed index and a fixed decorated cell of the
target, the weights of the edges from one node add up to at most
\(K(i,j)\) for a normal test and to at most
\(2C_0A_t^*\Lambda^{j-t}k(t,j)\) for a supplementary one.
\end{lemma}
\begin{proof}
(ii) A walk has at most one node in a bin, since a move raises the
level and a return changes the kind of test. A draw of the gate
\(y\) and the index \(a\) has probability at most
\(k(t,j)w^e_{ay}\), because the purchase costs more than one, and
this is at most \(s_f\) by \eqref{eq:edge} and
\cref{lem:ceilings}(i). So the path is brought to \(f\) with
probability at most \(s_f\) times the probability that it is at a
node of the bin. A return keeps the capacity.

(iii) By \cref{lem:ceilings}(i) the weights add up to at most
\(k(t,j)(C_0A_{aj}+\mathrm{err})\). For a normal test
\(k(t,j)\,C_0r^8k(i,t)=C_0r^8k(i,j)\), which is less than
\(K(i,j)\).

(i) For a move from \(e\) to \(f\) that raises the level by
\(c\), we have \(\omega_f=\omega_e\,r^{c}/K(t,j)\). Fix a bin, of
capacity \(V\), an index, and a decorated cell of the target. By
\cref{lem:ceilings}(ii) the new nodes have scores that add up to
at most
\[
   \omega_e\,r^{c}\,\frac{k(t,j)}{K(t,j)}
     \Bigl(\frac{2C_0V}{d_a}+\mathrm{err}\Bigr)
   =V\omega_e\cdot\frac{2C_0\,r^{\,c-100(j-t)}}{d_a}+\mathrm{err} ,
\]
and \(V\omega_e\) is the score of the bin. The exponent of \(r\)
in the factor is
\[
   (j-i)-100(j-t)-16(t-i)=-99(j-t)-15(t-i)
\]
for a normal test and \(B+(j-t)-100(j-t)-16B=-15B-99(j-t)\) for a
supplementary one. So a supplementary test that is not full pays
for a rise of \(B\) levels even within its purchase. The number of
indices and of decorated cells is at most a fixed power of \(2L\).
Hence the nodes that arise by moves have a total score of at most
a quarter of the total, up to \(\mathrm{err}\). The initial nodes
have at most one, and a return copies a node once. So the total
\(S\) satisfies \(S\le2(1+S/4)+\mathrm{err}\).
\end{proof}

The levels lie between \(-\ell_0\) and \(33B\), so the number of
bins is at most a fixed power of \(2L\). All dates of the graph are
before \(H\), where every gate of a purchase is a home. So a bin
has at most \(n\) destinations for each index and each decorated
cell of a target, and the graph has fewer than \(n^{201}\) nodes,
the initial ones and the copies made by returns included. Because
a destination is shared by a whole bin, nothing in it grows with
the number of walks.

\paragraph{What is lost.}
Two kinds of paths of a comparison are not followed by the graph.

Paths that come to a retired node. By \cref{lem:scores} and the
remark in \cref{sec:nodes} their probability is at most \(5/r\).

Paths with a discarded draw. Condition on the path up to the end
of the purchase of date \(t\) and on its being at a node \(e\)
whose test is not full; this depends only on that part of the
path and on the draws so far. For a fixed index and a fixed cell
of a later date \(j\), the probability of a draw there is at most
the expected price,
\(r^{-100(j-t)}(C_0A_{aj}+\mathrm{err})\), by \eqref{eq:honest}
and \cref{lem:ceilings}(i). If the condition of a normal move is
violated, then \(A_{aj}=r^8k(i,t)<r^{\,8+(j-i)-100(t-i)}\), and the
bound is \(C_0\,r^{\,8-99(j-t)-99(t-i)}\). If that of a
supplementary move is violated, then \(j-t>32B\) and
\(A_{aj}\le r^{1003B+(j-t)}\), and the bound is at most
\(C_0\,r^{-2165B}\). A path is at no more than one node of each
kind at each level. Summing over levels, indices and cells, the
paths with a discarded draw have probability less than \(1/r\).

These are bounds for a whole comparison. They hold all the more
for the paths of a set \(\mathcal A\) as in \cref{sec:account}.

\paragraph{Summary.}
Consider a comparison from the state of an attempt and the walks
that the rule gives to its paths. Except with probability \(6/r\),
a path whose purchases have inherited costs of at most \(2J\) does
one of three things. Its walk ends at a full normal test; then it
is assigned to a tag of step~2. Or its walk ends at a test that is
not full, with nothing expensive ahead; then the trial that failed
there accounts for it. Or its walk reaches a crossing. The third
case is the subject of the next two sections.

\section{Walks that reach the cutoff}\label{sec:crossing}

After step~1 of an attempt, a path of a comparison is accounted for
unless its walk reaches a crossing (\cref{sec:moves-rule}). For
these paths the attempt searches again from its start, now with the
walk as a requirement. This is step~3 of \cref{alg:attempt}. Two
things have to be settled before that search is described.

The search that follows a walk does not know the path. At every
date it has to provide for each edge that leaves the last node of
the walk so far. So the graph must have few edges, and it is
replaced by a sparse subgraph.

And a path is now accounted for in one of two ways: by a request
that failed, if its walk stops, or by the new search, if its walk
crosses. An initial part of the path does not show which it will
be. If it were charged in full on both sides, it would count twice,
and the failure guarantee would lose a factor of two at every
attempt.

This section states the lemma on sparse subgraphs, which is proved
in \cref{sec:sparse-proof}, and proves \cref{prop:failure} for an
attempt. The
proof is where the discount \(\delta\) in the account of
\cref{sec:account} does its work.

\subsection{Crossing walks and sparse subgraphs}\label{sec:sparse-stated}

Fix an attempt and its graph of moves. Under the rule of
\cref{sec:moves-rule} a path of a comparison has a \emph{walk}: the
nodes at which it is, in their order, with the moves and returns
between them. The gates of these nodes are the \emph{marks} of the
path. A \emph{crossing walk} leads from an initial node to a
crossing. A crossing has a level of at most zero, the levels start
at \(-\ell_0\), and every move raises the level. So a crossing walk
has at most \(\ell_0\) moves, and with its returns fewer than
\(2\ell_0+2\) edges.

By \cref{lem:scores}(iii) the edges from a node have weights that
add up to at most \(K(i,j)\), for one index and one cell of the
target. This says little about their number, because many of them
may have very small weights. We want a subgraph in which the
\emph{number} of edges obeys the same bound, up to a power of
\(2L\).

Keeping the heaviest edges will not do: on some path every crossing
walk might need a light edge. So the edges are sampled, with
probabilities proportional to their weights. What must a sample
preserve? The probability that a path crosses is not enough. For
the account we need, for every initial part, the probability of
having crossed \emph{by the end of that part}. On the other hand,
no single subgraph has to be right for a whole comparison. The
attempt tries every subgraph of a list. So a proof may draw the
subgraph at random from the list, once for the whole comparison,
and only the average over this choice matters.

\begin{lemma}[Sparse subgraphs]\label{lem:sparse}
There is an absolute constant \(c\) with the following property.
From the graph of moves of an attempt one can compute, in time
polynomial in \(n\) and \(m\), a list of \(n^{O(1)}\) subgraphs,
not necessarily distinct. Each of them contains all initial nodes
and, with a node of a full supplementary test, its return.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item In each subgraph, for a fixed index and a fixed decorated
cell of the target, the number of edges from one node is at most
\((2L)^c\) times the bound of \cref{lem:scores}\textup{(iii)}.
\item In each subgraph, for every bin of supplementary tests and
every label \(y\),
\[
     \sum_fg_{fy}\;\le\;(2L)^c\,r^{16B}
\]
over the full tests of the bin at nodes \(f\) of the subgraph.
\item For each subgraph there is a rule by which a path of a
comparison moves along edges of the subgraph, or stops, such that
the moves up to a date \(i\) depend only on the initial part of the
path up to \(i\), on the subgraph and on the draws. For an initial
part \(p\) let \(P_{\rm old}(p)\) be the probability that the walk
of \cref{sec:moves-rule} has crossed by the end of \(p\), and
\(P_{\rm new}(p)\) the same probability for the rule on a subgraph
drawn uniformly from the list. Then
\[
      \bigl|P_{\rm new}(p)-P_{\rm old}(p)\bigr|\;\le\;\frac\Delta{40} ,
\]
for every initial part and every complete path.
\end{enumerate}
\end{lemma}

The lemma is proved in \cref{sec:sparse-proof}. The subgraphs
depend on the
graph only, not on a comparison, and their nodes keep all their
data. The rule of~(iii) occurs only in proofs. Part~(ii) is for
\cref{sec:reuse}. In the whole graph, \cref{lem:ceilings}(iii)
bounds the
sum of \(s_f\,g_{fy}\). In the construction a node is kept with a
probability proportional to its capacity, and this is how the
factor \(s_f\) disappears.

The choice of a subgraph is one more choice among \(n^{O(1)}\)
possibilities for every walk that is followed.
\Cref{sec:poly-calls} counts
it with the choices among all buyers.

\subsection{An attempt that fails}\label{sec:attempt-fails}

Suppose that an attempt fails. Then step~2 has failed for every
date. And for every subgraph of the list the search with exits of
step~3 has failed, with the marked searches that it called where it
handed over. Their requirement is a walk in this subgraph up to a
crossing.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   lab/.style={font=\footnotesize,inner sep=2pt},
   bx/.style={draw=navy,line width=.4pt}]
  \node[lab,anchor=east] at (-.2,1.55) {whole graph};
  \draw[bx,fill=rust!22] (0,1.25) rectangle (5.6,1.85);
  \draw[bx,fill=white] (5.6,1.25) rectangle (9.4,1.85);
  \node[lab] at (2.8,1.55) {a request that failed: weight \(1\)};
  \node[lab] at (7.5,1.55) {crossed: no charge};
  \node[lab,anchor=east] at (-.2,.3) {random subgraph};
  \draw[bx,fill=hair!50] (0,0) rectangle (5.9,.6);
  \draw[bx,fill=rust!22] (5.9,0) rectangle (9.4,.6);
  \node[lab] at (2.95,.3) {not crossed: weight \(\delta\)};
  \node[lab] at (7.65,.3) {crossed: weight \(1\)};
  \draw[slate,line width=.4pt] (0,2.0)--(0,2.1)--(5.6,2.1)--(5.6,2.0);
  \node[lab,anchor=south] at (2.8,2.1) {\(1-P_{\rm old}(p)\)};
  \draw[slate,line width=.4pt] (5.9,-.15)--(5.9,-.25)--(9.4,-.25)--(9.4,-.15);
  \node[lab,anchor=north] at (7.65,-.25) {\(P_{\rm new}(p)\)};
  \draw[slate,densely dotted,line width=.5pt] (5.6,1.25)--(5.6,.75);
  \draw[slate,densely dotted,line width=.5pt] (5.9,.6)--(5.9,1.1);
  \node[lab,anchor=west] at (5.95,.93) {\(\le\Delta/40\)};
\end{tikzpicture}
\caption{One initial part \(p\) in the two experiments, in units of
its term in \(Z\). In the whole graph a request that failed can
charge it only while the walk has not crossed. In a random
subgraph it counts in full only once the walk has crossed, and
with the factor \(\delta\) before. The two boundaries differ by at
most \(\Delta/40\), so the two charges add up to little more than
one term.}\label{fig:charged-once}
\end{figure}

\begin{lemma}[Attempts]\label{lem:attempt}
Suppose that \cref{prop:failure} holds for the requests of step~1
of an attempt and for the marked searches that step~3 calls. If
the attempt fails, then the bound of \cref{prop:failure} holds for
it, for every set of cheap complete paths with \(D(v,d_1)<uB\).
\end{lemma}
\begin{proof}
Let the attempt start at time \(v\). Fix a comparison from its
state and a nonempty set \(\mathcal A\) of cheap complete paths
with \(D(v,d_1)<uB\), with probability \(m_0\) and account \(Z\),
and let \(d\) be the number of changes so far. An attempt has no
requirement, so \(Z\) is the sum of \(P(p)\) over the initial parts
of the paths of \(\mathcal A\).

\proofparagraph{The first experiment.}
Give every path of \(\mathcal A\) its walk in the whole graph by
the rule of \cref{sec:moves-rule}. The draws are shared. The draw
at a node is made when the first expensive purchase after the node
is known, and all paths of \(\mathcal A\) that agree up to the end
of that purchase use the same draw; other draws are independent.
Then every path has the distribution of \cref{sec:moves-rule}, and
for each outcome of the draws two paths that agree up to a time
\(i\) have the same walk up to \(i\).

By \cref{sec:moves-rule}, except for an expected probability of
\(6/r\), the walk of a path ends in one of three ways.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item At a full normal test. The path is assigned to the tag of
this node. By \cref{lem:scores}(ii) the assignment respects the
capacities, and step~2 failed for every date. So by the remark
after \cref{lem:short-search} these paths have an expected
probability of less than \(1/r\).
\item At a test that is not full, with no expensive purchase
ahead. Let \(t\) be the date of the node. The last trial of the
test made a request from the state of the path at time \(t\), and
it failed. Pass the path to this request. It is an unrestricted
call, so it has no requirement, and the later purchases of the path
are cheap in its list.
\item At a crossing.
\end{enumerate}
For each outcome of the draws apply \cref{prop:failure} to the
requests of~(b), as in the paragraph on adding accounts in
\cref{sec:account}. Let \(Z_{\rm old}\) be the expectation of the
sum of their accounts, each multiplied by the probability of the
initial part at which it begins.

\proofparagraph{The second experiment.}
For the paths of kind~(c) the first experiment is of no use,
because the search of step~3 follows a subgraph. Draw a subgraph
uniformly from the list, and give every path of \(\mathcal A\) a
walk in it by the rule of \cref{lem:sparse}(iii), with new draws.
Let \(\mathcal A'\) be the set of the paths of \(\mathcal A\) whose
new walk crosses. By~(iii) the walks are specified consistently on
\(\mathcal A'\).

For this subgraph the search with exits of step~3 has failed, and
\cref{lem:exits}(ii) applies to \(\mathcal A'\): a path of
\(\mathcal A'\) leaves the interior at the date \(h\), and its
cells of the dates \(h\le t<d_1\) have a progress of less than
\(B\), so they are permitted. Hence all paths of \(\mathcal A'\)
but a probability of \(r^{-4}Z_{\rm int}\le2G\,r^{-4}<1/r\) are
assigned, each at an initial part \(p\) that ends at such a date
\(t\), to a call of \(\alg{Cont}\) that failed. That call tried the
marked search for every node that can be the last node of a walk
up to the time \(t\), with every counter that can follow the
counter of the node (\cref{sec:calls}). The new walk of \(p\) has
begun, at the date \(h\), and it has neither stopped nor crossed by
the time \(t\). So one of these calls was made for its last node,
with the counter of \(p\), and it is the same call for all paths of
\(\mathcal A'\) through \(p\). \Cref{prop:failure} applies to this
marked search and to the paths that are assigned at \(p\); they
meet its requirement.

Let \(Z_{\rm new}\) be the expectation of the account of
\(\mathcal A'\) in which an initial part has the factor \(\delta\)
as long as its new walk has not crossed. A marked search counts its
initial parts in the same way, and by the last statement of
\cref{lem:exits}(ii) an initial part is counted for at most one of
them. So their accounts add up to at most the account of
\(\mathcal A'\). By~(iii) for complete paths, the expected
probability of \(\mathcal A'\) is at least that of the paths of
kind~(c) minus \(\Delta/40\). The requests and the marked searches
are at least one change further than the attempt. Hence
\begin{equation}\label{eq:attempt-sum}
   m_0\;\le\;\frac8r+\frac\Delta{40}
       +\delta\,\Gamma_{d+1}\bigl(Z_{\rm old}+Z_{\rm new}\bigr).
\end{equation}

\proofparagraph{An initial part is charged once.}
We claim that
\begin{equation}\label{eq:overlap}
   Z_{\rm old}+Z_{\rm new}\;\le\;\Bigl(1+\frac1{100J}\Bigr)Z .
\end{equation}
Fix \(p\in\mathcal A_i\), with its term \(P(p)\) in \(Z\)
(\cref{fig:charged-once}).

In the first experiment all paths of \(\mathcal A\) through \(p\)
have the same walk up to time \(i\). A request of~(b) that begins
at or before the end of \(p\) begins at the last node of this
walk, and only if that node is not a crossing. So, for each outcome
of the draws, \(p\) occurs in at most one of the accounts, and in
none if the walk has crossed. A request has no requirement, so
\(p\) occurs there without a factor, as in \(Z\). Hence its term in
\(Z_{\rm old}\) is at most \(1-P_{\rm old}(p)\) times its term in
\(Z\).

In the second experiment \(p\) has the factor one if the new walk
has crossed by time \(i\), and the factor \(\delta\) otherwise. So
its term in \(Z_{\rm new}\) is at most \(P_{\rm new}(p)+\delta\)
times its term in \(Z\).

By \cref{lem:sparse}(iii) for \(p\),
\[
   1-P_{\rm old}(p)+P_{\rm new}(p)+\delta
   \;\le\;1+\frac\Delta{40}+\delta\;\le\;1+\frac1{100J} .
\]
Summing over all \(p\) gives \eqref{eq:overlap}.

\proofparagraph{Conclusion.}
We have \(8/r+\Delta/40\le\Delta\), since \(r>821\,J\,(2L)^{80}\) by
the convention of \cref{sec:search-thm}. With
\eqref{eq:attempt-sum} and \eqref{eq:overlap} this is the situation
of \eqref{eq:transfer}, which gives
\(m_0\le\delta\,\Gamma_dZ\).
\end{proof}

Two different experiments were run on the same paths. One pays for
the requests that failed in the whole graph, the other for the
crossings in a random subgraph. Each alone gives a bound of the
form \(\delta\,\Gamma_{d+1}Z\), and adding two such bounds would
lose a factor of two at an attempt. Attempts are nested, so this
could not be afforded. The discount is what prevents it: until its
walk has crossed, an initial part counts for the crossing only
with the factor \(\delta\), and after that no request that failed
can charge it. For this the two experiments must agree, up to
\(\Delta/40\), on \emph{when} a walk crosses. Agreement on complete
paths would give the probabilities in \eqref{eq:attempt-sum}, but
not the accounts in \eqref{eq:overlap}.

With \cref{lem:attempt}, and with the cases treated in
\cref{sec:account}, what remains of \cref{prop:failure} is the
search of step~4, which follows a walk from a mark. It is the
subject of the next section.

\section{Continuing from a marked position}\label{sec:marked}

Step~3 of \cref{alg:attempt} requires a walk in a sparse subgraph up
to its crossing. Once the first mark is reached, the search knows a
node of this walk, and the subgraph lists the gates that can be
marked next. This section describes the search that uses these
lists, step~4 of \cref{alg:attempt}, and proves \cref{prop:failure}
for it. That completes the proof of \cref{prop:failure}, given the
lemmas on the short search and on sparse subgraphs.

Three questions have to be answered.
\begin{itemize}
\item How far should the graph be followed before the next call? A
call is made for a set of buyers and is expensive. Following the
graph costs a choice from a list at every move. The rule will be
stated by the level alone (\cref{sec:hit}).
\item What is a continuation found at a marked gate good for? A
path of a comparison through that gate can use it. So can a path
that has become expensive because of the continuations found. Such
paths are given places to stop (\cref{sec:probes}).
\item A purchase can carry many marks. The search looks for a
continuation at the first of them, and it must go on from the last
(\cref{sec:reuse}).
\end{itemize}

\subsection{The call and the hit}\label{sec:hit}

A \emph{marked search} is called at a time \(s\), for a set of
buyers in one cell, with a list \(\mathcal W\). It is given a
sparse subgraph of an attempt that started at a time \(v\le s\),
with its cutoff \(uB\), and a node \(e\) of the subgraph: the last
node up to time \(s\) of the walk that is required. The date
\(t_e\) of \(e\) may be earlier than \(s\), namely if the purchases
since then carry no marks; in \cref{fig:moves} the last node at
time \(t+1\) is still \(e_2\). In every such call
\(D(v,s)<uB\): either \(s\) is the date of a node that is not a
crossing, or the call is made where a search with exits hands
over, in a permitted cell (\cref{sec:calls}). The list of the
possible hits is made from the origin \(v\) of the graph, and this
bound is what keeps it comparable with what the buyers of the call
can reach; it enters \eqref{eq:supply-low} and \eqref{eq:tail}. It
is the reason why a path that makes \(B\) units within \(2G\)
purchases is not followed in a graph, the first case of
\cref{sec:calls}. The call has to account only for
paths whose walk goes on from \(e\) to a crossing, with all further
marks after time \(s\). If at most \(W\) purchases are left, the
call is a leaf (\cref{sec:proposals}).

\paragraph{The hit.}
The search follows the walk from \(e\) to a node that we call the
\emph{hit}, and it looks for continuations at the gate of the hit.
If \(t_e\) is a high date, the hit is the next node of the walk. If
\(t_e\) is low, the hit is the first later node \(f\) of the walk,
at a date \(j\), with
\begin{equation}\label{eq:hit}
   \ell(f)-\ell(e)\ge G,\qquad\text{or}\qquad b_j>0,
   \qquad\text{or}\qquad D(v,j)\ge uB .
\end{equation}
So the walk is followed, without a call, until its level has risen
by \(G\), or it comes to a high date, or it crosses. The walk
crosses, and every
move ends by \(v+33B\) (\cref{sec:moves-rule}). So there is a hit,
and its date is less than \(s+W\).

The purchase of the hit may carry further marks. The gate of the
hit is where a continuation is looked for. But a call that goes on
from the end of that purchase needs the \emph{last} node on the
purchase. The two need not be the same.

\paragraph{Why the level.}
Following a walk means listing its possible moves. Let a normal
move lead from a node of a low date \(a\) to a date \(j\), with the
index at time \(i\). By \cref{lem:sparse}(i) the number of such
moves, for one index and one decorated cell, is at most
\((2L)^cK(i,j)\), and
\begin{equation}\label{eq:listing}
   \frac{D(i,j)}u=\frac{D(a,j)}u+\frac{D(i,a)}u
     \;\le\;\frac{D(a,j)}u+q\,(j-i) ,
\end{equation}
because \(a\) is low. The first term is the progress of the move,
in units. In the second, \(j-i\) is the rise of the level, also for
a move on the same purchase. So the lists are paid for by progress
and by levels, and nothing else has to be counted.

\begin{lemma}[Listing moves from low dates]\label{lem:listing}
In a sparse subgraph consider the walks from a fixed node that use
only moves from low dates, advance by at most \(U\) units from the
date of that node, and raise the level by at most \(h\). Their
number is at most \(2\,r^{\,2(U+qh)}\).
\end{lemma}
\begin{proof}
Give the fixed node the mass one. From a node of a low date send
the fraction \(r^{-2D(i,j)/u}\) of its mass along each move, where
\(i\) is the time of the index and \(j\) the date of the target.
For one index and one decorated cell of the target there are at
most \((2L)^c\,r^{D(i,j)/u}\) moves, and \(D(i,j)\ge1024u\). The
number of indices and cells is at most a fixed power of \(2L\). So
a node sends on at most half of its mass, and the walks of all
lengths receive a mass of at most two. Along a walk the first terms
of \eqref{eq:listing} add up to the units by which it advances,
and the rises of the level add. So a walk as in the lemma receives
a mass of at least \(r^{-2(U+qh)}\).
\end{proof}

Before the move that reaches the hit from a low date, the walk has
advanced by fewer than \(B\) units and its level has risen by less
than \(G\). As \(qG=B/8\), there are at most \(2r^{2(B+B/8)}\le
r^{3B}\) walks up to that move. The move itself is counted
separately, because it may lead far beyond the cutoff
(\cref{sec:new-prices}).

\paragraph{The possible hits.}
The search does not know the path. It lists the nodes that can be
the hit: those that the subgraph reaches from \(e\) under the rule
above, by moves to dates after \(s\), through cells that can follow
the cell of the call, and from which the subgraph reaches a
crossing. Cells are taken with their counters. For a gate \(z\) in
a cell of a date \(t\), all listed nodes at \(z\) are treated
together, whatever their counters, levels and indices are: there is
one \emph{probe} at \(z\) in this cell. Whether the date is high
depends on the counter (\cref{sec:high}). So the listed nodes at
one gate may be of both kinds, and where the probe distinguishes
high from low it does so node by node.

\subsection{Probes and stops}\label{sec:probes}

A probe at a listed gate \(z\), in its cell of a date \(t\), looks
for a way to finish the purchase from \(z\) and to go on from its
end. The ends cannot be tried one by one here. So a probe makes one
call for a whole \emph{set} of ends, for each node that can be the
last one of the walk on this purchase.

As in \cref{alg:step} there is a toll \(\pi\) on the labels of the
cell, and for each date \(t\) one vector \(w^t\) on the labels of
the later dates, shared by all probes of that date. Both start at
\(\omega_0\). The probe at \(z\) takes the set \(Y\) of the ends
that a route from \(z\) reaches at a cost of at most \(2J+1\) in the
inherited prices and the toll together, \(z\) and the end
included. It calls the marked search at time \(t\) for the set
\(Y\), with the list \(\mathcal W+w^t\). If a call returns an
answer \(P\), from an end \(y\), the probe has \emph{succeeded}. A
cheapest route from \(z\) to \(y\) is then kept as a \emph{paid
walk}, the toll is doubled on its gates, and \(w^t\) is raised by
\eqref{eq:price-update}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    gt/.style={draw=navy,fill=white,minimum size=5.5pt,inner sep=0pt},
    hm/.style={draw=navy,fill=navy,minimum size=5.5pt,inner sep=0pt},
    by/.style={draw=navy,circle,fill=white,minimum size=6.5pt,inner sep=0pt},
    cp/.style={slate,line width=.5pt,-{Stealth[length=1.8mm]}},
    pw/.style={rust,line width=1pt,-{Stealth[length=2mm]}},
    lab/.style={font=\footnotesize,inner sep=2pt}]
  \node[by] (b1) at (0,1.5) {};
  \node[gt] (a1) at (1.6,1.5) {};
  \node[gt] (z)  at (3.2,1.5) {};
  \node[gt] (a3) at (4.8,1.5) {};
  \node[gt] (a4) at (6.4,1.5) {};
  \node[hm] (e1) at (8.0,1.5) {};
  \draw[cp] (b1)--(a1); \draw[cp] (a1)--(z); \draw[cp] (z)--(a3);
  \draw[cp] (a3)--(a4); \draw[cp] (a4)--(e1);
  \node[by] (b2) at (0,0) {};
  \node[gt] (c1) at (1.6,0) {};
  \node[gt] (c2) at (3.2,0) {};
  \node[gt] (y)  at (4.8,0) {};
  \node[gt] (c4) at (6.4,0) {};
  \node[hm] (e2) at (8.0,0) {};
  \draw[cp] (b2)--(c1); \draw[cp] (c1)--(c2); \draw[cp] (c2)--(y);
  \draw[cp] (y)--(c4); \draw[cp] (c4)--(e2);
  \node[gt] (p1) at (4.0,.75) {};
  \node[gt] (p2) at (6.0,-.85) {};
  \node[hm] (e3) at (8.0,-.85) {};
  \draw[pw] (z)--(p1); \draw[pw] (p1)--(y); \draw[pw] (y)--(p2);
  \draw[pw] (p2)--(e3);
  \node[lab,anchor=south] at (3.2,1.6) {\(z\)};
  \node[lab,anchor=north east] at (4.75,-.05) {\(y\)};
  \node[lab,anchor=east] at (-.15,1.5) {a purchase through \(z\)};
  \node[lab,anchor=east] at (-.15,0) {a purchase that meets the walk};
  \node[lab,anchor=west,text=rust] at (8.2,-.85) {end of the paid walk};
  \node[lab,anchor=west] at (8.2,1.5) {its own end};
  \node[lab,anchor=west] at (8.2,0) {its own end};
\end{tikzpicture}
\caption{A paid walk from the gate \(z\), and two purchases of a
comparison. The upper one passes \(z\) and can follow the paid walk
from there. The lower one meets the walk at the gate \(y\); if the
tolls have made it expensive, it can change to the walk
there.}\label{fig:paid-walk}
\end{figure}

What does this do for a path of a comparison? Suppose that the
path is cheap, and consider its purchase of date \(t\), which
passes its hit \(z\) (\cref{fig:paid-walk}).
\begin{itemize}
\item If the probe at \(z\) has succeeded, the purchase can leave
its route at \(z\), follow the paid walk, and stop at its end,
where the answer \(P\) is a continuation. The same holds if a paid
walk starts at any other gate of the purchase.
\item If the tolls have made the purchase expensive, it has met
paid walks, and it can change to one of them at a common gate. One
paid walk may meet many purchases of a comparison, and its end
must not receive them all. \Cref{lem:stop-buyer} divides them in
proportion to the increases of the toll.
\item Otherwise the purchase cost at most \(2J+1\) from \(z\) on
when the probe at \(z\) was made. So its own end was in \(Y\), and
the probe failed. If the later purchases of the path are cheap in
\(w^t\), this failure will account for the path
(\cref{sec:marked-fails}).
If not, the price of some later gate \(x\) was raised by answers
that pass \(x\). The path can stop at \(x\) and go on as one of
them does (\cref{lem:stop-gate}).
\end{itemize}
In each case but one the path is offered a stop: a tag in the
sense of \cref{sec:stops}, with a continuation. The search then
looks for upper parts to these stops by \cref{lem:short-search}.

\paragraph{Stopping at a buyer.}
The first lemma is stated for paid walks with weights, and for a
threshold \(\tau\). In this section every weight is one and
\(\tau=1\); \cref{sec:short-search} uses the general form.

\begin{lemma}[Stopping at a buyer]\label{lem:stop-buyer}
In one cell of a date \(t\) let paid walks with weights \(0<a\le1\)
be paid one after another, or several at once if their weights add
up to at most one: at a payment, the toll of a gate is multiplied
by one plus the weight of the walks through this gate that are
paid. Suppose that every paid walk, just before it is paid, costs
at most \(C_2\) in the inherited prices and the toll together. Let
\(\tau>0\), and let a comparison with the numerator \(\kappa\) be
given, from a state at an earlier time. Call a purchase of this
comparison in the cell \emph{stoppable} if its inherited cost is
at most \(2J\) and
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item its toll at the end is more than one, or
\item paid walks of total weight at least \(\tau\) start at gates
of it.
\end{enumerate}
Then any set of stoppable purchases can be rerouted, each by a
random choice, such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item a new route follows its purchase up to a gate and then a
paid walk to the end of that walk, and it has an inherited cost of
at most \(2J+C_2\);
\item with the probabilities of the comparison, every label of the
cell, the ends included, is visited below an initial part of
\(i<t\) purchases with probability at most
\[
     \frac{\kappa\,\bigl(1+(2C_2+1/\tau)E\bigr)}{K(i,t)} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
A gate is passed by paid walks of a total weight of at most \(E\).
Indeed, a payment of weight \(a'\le1\) through the gate multiplies
its toll by \(1+a'\ge2^{a'}\); the toll starts at \(\omega_0\), and
it is at most \(C_2\) before a payment.

\proofparagraph{The choice.}
An increase of the toll at a gate \(y\) is due to a payment, and we
divide it among the walks paid there in proportion to their
weights: a walk of weight \(a\) gets \(a\,\pi_y\), where \(\pi_y\) is
the toll of \(y\) just before the walk is paid. On a purchase
with~(1) the tolls started at less than \(1/2\) in all, so these
amounts add up to more than \(1/2\). Choose a walk and a gate with
probabilities proportional to their amounts; a given pair is
chosen with probability at most \(2a\,\pi_y\). On a purchase
with~(2) choose a walk that starts on it with probability
proportional to its weight, hence at most \(a/\tau\), and let \(y\)
be its start. The new route follows the purchase up to \(y\) and
then the walk. Loops are removed, which raises no cost. This
is~(i).

\proofparagraph{The bound.}
Fix a paid walk, of weight \(a\), and an initial part of \(i\)
purchases. Below it the comparison visits a gate \(y\) of the walk
with probability at most \(\kappa/K(i,t)\). So a purchase is
rerouted to this walk with probability at most
\[
   \frac{\kappa}{K(i,t)}\Bigl(\sum_{y}2a\,\pi_y+\frac a\tau\Bigr)
   \;\le\;\frac{a\,(2C_2+1/\tau)\,\kappa}{K(i,t)} ,
\]
the sum being over the gates of the walk, because the walk cost at
most \(C_2\) in the toll before it was paid. A label is visited by
new routes only through paid walks that pass it, and their weights
add up to at most \(E\). The purchases themselves, changed or not,
contribute at most \(\kappa/K(i,t)\).
\end{proof}

\paragraph{Stopping at a later gate.}
A path may meet none of the paid walks and still be expensive,
because of a price \(w^t_x\) at a later date. That price was raised
by answers that pass \(x\). So the path may stop at \(x\) and use
what such an answer does after \(x\).

\begin{lemma}[Stopping at a later gate]\label{lem:stop-gate}
Let answers from states at a time \(t\) be kept one after another
as in \cref{lem:prices}, with the prices \(w\) raised by
\eqref{eq:price-update}. Suppose that every purchase of an answer
costs at most \(C_0\) in the prices of the moment at which the
answer is kept. Then for every cell of a date \(j>t\) there are
tags at gates \(x\) of the cell, with capacities
\(n^{-3}\le s_x\le1\), and for each tag a continuation \(P_x\) that
starts strictly after \(x\), such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item every route in the cell that costs more than one in the
final prices passes tags of a total capacity of at least one;
\item for every label \(y\) of a date \(l\ge j\),
\[
     \sum_xs_x\,P_x[y]\;\le\;\frac{4\,C_0E}{k(j,l)} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
When an answer \(P\) is kept, the price of a label \(x\) of the
cell rises by \(w_x\,k(t,j)\,P[x]\), and \(P[x]\) is the sum, over
the transitions of \(P\) that pass \(x\), of the probability
\(\varrho\) that \(P\) makes this transition. So the total increase
\(a_x\) of the price of \(x\) is the sum of the amounts
\begin{equation}\label{eq:credit}
        w_x\,k(t,j)\,\varrho
\end{equation}
over the answers kept and their transitions through \(x\), with
\(w_x\) the price just before the answer is kept. Put a tag of
capacity \(s_x=\min\{1,4a_x\}\) at every \(x\) with
\(a_x\ge n^{-3}\). A route has at most \(n+1\) gates. If it costs
more than one in the end, its increases \(a_x\) add up to more than
\(1/2\), and those below \(n^{-3}\) to less than \(1/4\). So its
tags have a total capacity of at least one. This is~(i).

At the tag of \(x\) choose one of the transitions through \(x\)
with probability proportional to its amount \eqref{eq:credit}. The
continuation \(P_x\) follows this transition after \(x\) and then
goes on as its answer does. Hence \(s_x\,P_x[y]\) is at most four
times the sum of the amounts \eqref{eq:credit}, each multiplied by
the probability that its answer visits \(y\) once the transition is
made. Now sum over \(x\). A transition occurs once for each of its
gates, and the prices \(w_x\) of its gates add up to at most
\(C_0\), since they lie on one purchase. Therefore
\[
   \sum_xs_x\,P_x[y]\;\le\;4\,C_0\sum_{P}k(t,j)\,P[y]
   \;=\;\frac{4\,C_0}{k(j,l)}\sum_Ph_y(P)\;\le\;\frac{4\,C_0E}{k(j,l)}
\]
by \cref{lem:prices}(ii), where \(P\) runs over the answers kept.
\end{proof}

\paragraph{Why every purchase of an answer must be cheap.}
In \cref{lem:prices} it was enough that an answer is cheap on
average. Here that would not do. Let \(k(t,t+1)=R\), and keep,
again and again, the answer that chooses uniformly among \(2R\)
disjoint routes of date \(t+1\): one long route of \(R\) gates,
which ends at a gate \(y\), and \(2R-1\) routes of one gate. Every
load is \(1/2\), so all prices grow together by the factor \(3/2\).
Stop when they reach \(1/2\). Each answer had an expected cost of
less than one when it was kept, and the loads at a gate add up to
\(O(\log(1/\omega_0))\). But now every gate \(x\) of the long route
has \(s_x=1\), and the continuation from \(x\) leads to \(y\). So
the left side of~(ii) is \(R-1\) for \(l=j\), which can be far above
\(4C_0E\). The long route cost at least \(R/3\) when the last answer
was kept, and this is what the lemma forbids. This is the reason why
\cref{def:answer-later} bounds the cost of every purchase of an
answer.

\paragraph{Joining.}
Both kinds of stop are joined to an upper part by
\eqref{eq:two-readings}, read forward, here without a private term.
We record this case.

\begin{lemma}[Joining at a stop]\label{lem:join}
Let \(\nu>0\). Suppose that an upper part, from one of its states
at a time \(i\), stops at each tag \(f\) of a set of tags in one
cell of a date \(j>i\) with probability at most
\(s_f\,r^{-\nu(j-i)}/k(i,j)\). Let \(P_f\) be the continuation used
at \(f\), and let
\(\sum_fs_f\,P_f[y]\le A/k(j,l)\) for a label \(y\) of a date
\(l\ge j\). Then from that state the continuations at these tags
visit \(y\) with probability at most
\(A\,r^{-\nu(j-i)}/k(i,l)\).
\end{lemma}
\begin{proof}
With \(p_f\) the probability of stopping at \(f\),
\(\sum_fp_fP_f[y]\le\frac{r^{-\nu(j-i)}}{k(i,j)}\sum_fs_fP_f[y]\).
\end{proof}

The upper parts of this section come from \cref{lem:short-search},
so \(\nu=84\).

\paragraph{The search.}
\Cref{alg:marked} puts the pieces together.

\begin{algorithm}[t]
\caption{A marked search at time \(s\), for a set \(X\) of buyers
with a list \(\mathcal W\), a sparse subgraph and the last node
\(e\)}\label{alg:marked}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item List the possible hits. Start all tolls and all vectors
\(w^t\) at \(\omega_0\).
\item For every listed gate \(z\), in its cell of a date \(t\),
make a probe:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item If the date is high for a listed node at \(z\) and the hit
  is not a crossing, first try the continuations that were stored
  (\cref{sec:reuse}).
  \item Let \(Y\) be the set of the ends within \(2J+1\) of \(z\).
  If the hit is not a crossing, call the marked search at time
  \(t\) for \(Y\), with \(\mathcal W+w^t\), for each node that can
  be the last one on this purchase. If it is a crossing, leave the
  graph: make an unrestricted call for each end of \(Y\) singly.
  \item At the first answer \(P\), from an end \(y\), keep a
  cheapest route from \(z\) to \(y\) as a paid walk and double the
  toll on its gates; keep \(P\) and raise \(w^t\) by
  \eqref{eq:price-update}.
  \end{enumerate}
\item Offer stops: a tag of capacity one at the end of every paid
walk, with the answer that was kept with this walk as its
continuation; and,
for every date \(t\) and every cell of a date \(j\) with
\(t<j\le s+W\), the tags of \cref{lem:stop-gate} with their
continuations.
\item For every buyer of \(X\) and every date try
\cref{lem:short-search} from its state to the stops of that date,
with the sum of the inherited prices divided by \(6J+2\) as its
price vector. At the first distribution obtained attach the
continuations and return.
\end{enumerate}
The search fails if step~4 fails throughout.
\end{algorithm}

The probes, with their tolls, prices and continuations, are shared
by all buyers of \(X\). This is what makes a call for a set of
buyers no more expensive than a call for one. In step~2(b) the
nodes that can be the last one on the purchase are, for a listed
node at \(z\) whose date is low, all nodes that the subgraph
reaches from it by moves on the same purchase. For a listed node
whose date is high there may be far too many, and \cref{sec:reuse}
shortens the list. The probe uses the two lists together. A paid walk of step~2(c) costs at most \(2J+1\)
when it is paid. Those of step~2(a) will cost up to
\[
        C_2=4J+2 ,
\]
and this is the bound with which \cref{lem:stop-buyer} is used. A
rerouted purchase then has an inherited cost of at most \(6J+2\),
which explains the divisor in step~4.

\subsection{A purchase with many marks}\label{sec:reuse}

At a low date the nodes that can be the
last one on the purchase of a hit are few enough to be tried;
\cref{sec:following} counts them. At a high date they are
not. After the hit the walk may move on the same purchase again
and again, and each such move leads to a supplementary test
(\cref{sec:high}). If that test is not full, the level rises by at
least \(B\), so this cannot happen often. But if it is full, the
walk returns at the same level, and there may be very many full
tests.

The way out is that a full supplementary test has stored its
continuations. If one of them can still be used, the probe succeeds
at once, without a call. A stored continuation can be used unless
the prices have risen much on it since the graph was built. We show
that this is the case for few of the full tests only, and that the
last node on the purchase can be listed from them.

\paragraph{New prices.}
Consider a probe at a gate \(z\), in a cell of a date \(t\) of a
graph that was built at time \(v\), such that the date is high for
some listed node at \(z\) and the hit is not a crossing. For a label \(y\) of a date \(j\ge t\) let \(F_y\) be the
sum of its prices in the vectors that have been added to the list
since the graph was built, the current \(w^t\) included; for
\(j=t\) the current toll of the cell is added. A full supplementary
test at a node \(f\) of the subgraph in this cell is
\emph{expensive} for the probe if
\begin{equation}\label{eq:expensive}
   \sum_{j\ge t}\;\sum_{y}\Lambda^{j-t}\,
       \frac{F_y\,\bar h_{fy}}{k(t,j)}\;>\;\frac14 ,
\end{equation}
where \(y\) runs over the labels of date \(j\). Now \(\bar h_{fy}\)
is the average of the loads of the continuations stored at \(f\).
So if the test is not expensive, one of these continuations, with
its answer \(P\) from a state \(h_0\), has
\begin{equation}\label{eq:cheap-stored}
   F(\rho)+\sum_{j>t}\;\sum_y\Lambda^{j-t}F_y\,P[y]\;\le\;\frac14 ,
\end{equation}
where \(F(\rho)\) is the cost in \(F\) of its route \(\rho\) from
the gate of \(f\) to \(h_0\).

\paragraph{From an average to every purchase.}
An answer that a probe keeps has to be cheap in the new prices on
every purchase: \cref{lem:stop-gate} needs this. But
\eqref{eq:cheap-stored} bounds an expectation. The weights
\(\Lambda^{j-t}\) are there to close this gap. Call a transition of
\(P\) \emph{bad} if it costs more than one in \(F\). Going
backwards from the end, delete the bad transitions and the
transitions into failed states, where a state \emph{fails} if more
than \(1/\Lambda\) of its probability is deleted. For a state
\(h'\) let \(\Phi(h')\) be the expected cost in \(F\) of the walk
from \(h'\), with its \(a\)-th purchase weighted by \(\Lambda^a\).
Then \(\Phi(h')>1\) at a failed state. Indeed, a deleted transition
of probability \(\varrho\) contributes at least \(\varrho\Lambda\)
to \(\Phi(h')\), whether it is bad or leads to a failed state,
because one step back multiplies all weights by \(\Lambda\). By
\eqref{eq:cheap-stored}, \(\Phi(h_0)\le1/4\). So \(h_0\) does not
fail. Divide the probabilities that remain at each state by their
sum. This gives an answer \(P'\) from \(h_0\) in which every
purchase costs at most one in \(F\), and its probabilities exceed
those of \(P\) by at most the factor \((1-1/\Lambda)^{-1}\) per
purchase.

\paragraph{What the reserve is for.}
This is the use of the factor \(\chi\) of \cref{sec:calls}. The
answer \(P\) was made at time \(t\), so its states satisfy
\(P_{h'}[y]\le\chi^{-t(j-i)}/k(i,j)\). Since
\[
    \chi\,\Bigl(1-\frac1\Lambda\Bigr)
      =\Bigl(1+\frac1{J^2}\Bigr)\Bigl(1-\frac1{16J^2}\Bigr)>1 ,
\]
the states of \(P'\) satisfy the bound with
\(\chi^{-(t-1)(j-i)}\). This is what an answer from a time
\(s\le t-1\) may contain, and a probe at the date \(t\) is made by
a call at such a time. If the answer of that call is itself stored
and reduced later, the same step applies again, one unit of time
earlier. What a join does to keep its answer small
(\cref{sec:size}) does not draw on the reserve: it changes only the
rows of the last date of an upper part, and this affects the visits
from the states of the upper part alone, where the bound holds with
the factor \(1/16\).

\paragraph{Step~2(a).}
The probe at \(z\) goes through the full supplementary tests of
the subgraph in its cell that are not expensive and whose gate
\(x\) is within \(2J+1\) of \(z\). If there is one, it takes a
stored continuation with \eqref{eq:cheap-stored} and reduces its
answer to \(P'\). The probe has then succeeded. Its paid walk goes
from \(z\) to \(x\) and on to \(h_0\) by the route \(\rho\). This
route cost at most \(2J\) in the vectors of time \(v\), by the
rule for a trial (\cref{sec:ceilings}), and it costs at most
\(1/4\) in the new ones. So the paid walk costs at most
\(4J+2=C_2\). The answer \(P'\) costs at most \(\beta_t\) on a
purchase in every vector of time \(v\) and at most one in every
later vector, \(w^t\) included, and it is kept as in step~2(c).

\begin{lemma}[The last return]\label{lem:last-return}
Consider a probe at a gate \(z\) as above.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item At most \(r^{1100B}\) full supplementary tests in the cell
are expensive.
\item Let a cheap path of a comparison have its hit at \(z\), at a
node of a high date, with a toll of at most one on this purchase,
and suppose that the probe does not succeed in
step~\textup{2(a)}. Then the last node of its
walk on this purchase is reached from the hit, or from the return
of an expensive test, by at most one normal move on this purchase
and then moves on this purchase from supplementary tests that are
not full.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) This is the backward reading \eqref{eq:expensive-weight}, in
each bin of supplementary tests of the cell, for the nodes of the
subgraph with the weights \(\mu_f=1\). The prices are
\(\zeta_y=\Lambda^{j-t}F_y/k(t,j)\), and \eqref{eq:expensive} says
that the mixture at \(f\) costs more than \(\vartheta=\frac14\) in
them. By \cref{lem:ceilings}(iii) with
\(A_{aj}=A_t^*\Lambda^{j-t}\) the private term is
\(\phi_y=E/(A_t^*\Lambda^{j-t})\). The powers of \(\Lambda\) cancel,
and
\[
   \sum_y\zeta_y\phi_y
   =\frac{E}{A_t^*}\sum_{j\ge t}\sum_y\frac{F_y}{k(t,j)}
   \;\le\;\frac{EM_t}{A_t^*}=E\,r^{-4}<\frac18
\]
by \cref{lem:new-prices} below. The excess is \(g_{fy}\), with
\(\bar g=(2L)^cr^{16B}\) in each bin by \cref{lem:sparse}(ii). It is
zero for \(j-t>32B\), where the test has no ceiling, so the prices
of the labels with an excess add up to at most
\(\Lambda^{32B}M_t\), by \cref{lem:new-prices} once more. The cell
has at most \((\ell_0+1)(64L+1)\) bins of supplementary tests.
Hence the number of expensive tests is at most
\[
   8\,(\ell_0+1)(64L+1)\,(2L)^c\,r^{16B}\,\Lambda^{32B}\,M_t
   \;\le\;r^{1100B} ,
\]
as \(\Lambda\le r\) and \(M_t\le r^{1002B}\).

(ii) The marks of the path on this purchase lie after \(z\), in
their order, and the purchase costs at most \(2J+1\) in the
inherited prices and the toll. So the gate of every node of the
walk on this purchase is within \(2J+1\) of \(z\). If one of these
nodes had a full supplementary test that is not expensive,
step~2(a) would have succeeded. Hence all full supplementary tests
of the walk on this purchase are expensive. Start at the return of
the last of them, or at the hit if there is none. From there the
walk has no return, and its tests are not full, since it goes on to
a crossing. The start has a normal test: at a high date the hit is
the first node on its purchase. A move from it on this purchase
leads to a supplementary test, and so does every further move on
the purchase.
\end{proof}

So for the listed nodes of a high date the list of step~2(b)
consists of the nodes that the subgraph reaches in this way from
these nodes, and from those returns of expensive tests within
\(2J+1\) of \(z\) that the subgraph reaches from one of them
(\cref{fig:last-return}). After the start there
is one list for a normal move, and every later move raises the
level by at least \(B\). \Cref{lem:advance-cost} shows that this,
with
part~(i), keeps the lists within \(r^{O(B)}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    nd/.style={draw=rust,circle,fill=white,line width=.7pt,
               minimum size=9pt,inner sep=0pt},
    ex/.style={nd,fill=rust},
    mv/.style={-{Stealth[length=2mm]},slate,line width=.7pt},
    up/.style={-{Stealth[length=2mm]},teal,line width=.7pt},
    lab/.style={font=\footnotesize,inner sep=2pt}]
  \node[nd] (a) at (0,0) {};
  \node[nd] (b) at (2.2,0) {};
  \node[ex] (c) at (5.3,0) {};
  \node[nd] (d) at (7.7,0) {};
  \node[nd] (e) at (10.1,0) {};
  \node[nd] (f) at (12.5,0) {};
  \draw[mv] (a)--(b);
  \draw[mv,dashed] (b)--(c);
  \draw[mv] (c)-- node[lab,above] {normal} (d);
  \draw[up] (d)-- node[lab,above,text=teal] {\(+B\)} (e);
  \draw[up] (e)-- node[lab,above,text=teal] {\(+B\)} (f);
  \node[lab,below] at (0,-.2) {hit};
  \node[lab,below] at (2.2,-.2) {a return};
  \node[lab,below] at (5.3,-.2) {last return};
  \node[lab,below] at (8.9,-.2) {supplementary tests, not full};
  \node[lab,below] at (12.5,-.2) {last node};
  \draw[slate,line width=.4pt] (-.15,.72)--(-.15,.85)--(5.45,.85)--(5.45,.72);
  \node[lab,above,text=slate] at (2.65,.85)
       {full supplementary tests here are expensive};
  \draw[teal,line width=.4pt] (5.6,.72)--(5.6,.85)--(12.65,.85)--(12.65,.72);
  \node[lab,above,text=teal] at (9.1,.85) {listed};
\end{tikzpicture}
\caption{A walk on one purchase of a high date.
The probe is made at the gate of the hit. If it does not succeed,
every full supplementary test of the walk on this purchase is
expensive, and few tests are. The nodes that can be the last one
are listed from the returns of such tests: a normal move, and then
moves from supplementary tests that are not full, each of which
raises the level by at least \(B\).}\label{fig:last-return}
\end{figure}

\subsection{New prices}\label{sec:new-prices}

The lemma that was just used says that the prices added since a
graph was built stay within the amount \(M_t\) for which its
supplementary tests were prepared (\cref{sec:test-params}).

\begin{lemma}[New prices]\label{lem:new-prices}
At every probe as in \cref{sec:reuse},
\[
   \sum_{j\ge t}\;\sum_y\frac{F_y}{k(t,j)}\;\le\;M_t
       =r^{\,1000B+16(t-v)}\,k(v,t) ,
\]
where \(y\) runs over the labels of date \(j\) in reach of the
cell of the probe.
\end{lemma}

A price rises only when a search keeps an answer. So the proof
counts the places where answers can be kept, each divided by its
rate. This is where the bound on the level before a hit is used.

\begin{proof}
\proofparagraph{Counting probes.}
Consider a marked search at a time \(s\), on a subgraph with the
origin \(v\), and let \(S_c\) be the number of its probes in a
cell \(c\). If the date \(t_e\) of its last node is low, then
\begin{equation}\label{eq:supply-low}
     \sum_c\frac{S_c}{k(s,c)}\;\le\;r^{500B} ,
\end{equation}
where \(k(s,c)\) is the rate from the cell of the call to \(c\).
Indeed, up to the move that reaches the hit there are at most
\(r^{3B}\) walks (\cref{sec:hit}). That move, from an index at a
time \(i\ge v\) to a cell of a date \(t\), reaches at most
\((2L)^cK(i,t)\) gates by \cref{lem:sparse}(i), and
\[
    \frac{K(i,t)}{k(s,t)}\;\le\;K(v,s)\,r^{100(t-s)}\;\le\;r^{201B} ,
\]
because \(D(v,s)<uB\) and \(t<v+2B\) (\cref{sec:moves-rule}). The
number of indices, dates and decorated cells is at most a fixed
power of \(2L\).

If \(t_e\) is high, the hit is one move from \(e\), and the test
at \(e\) is not full. Then, for the cells \(c\) of one date \(t\),
\begin{equation}\label{eq:supply-high}
   \sum_c\frac{S_c}{k(v,c)}\;\le\;(2L)^{c'}\Bigl(r^{500B}
      +\frac{A_{t_e}^*}{k(v,t_e)}\,\Lambda^{t-t_e}\Bigr)
\end{equation}
for a constant \(c'\). For a normal test at \(e\) this is as
before, with \(K(i,t)/k(v,t)\le r^{100(t-v)}\le r^{200B}\). For a
supplementary test, \cref{lem:scores}(iii) and
\cref{lem:sparse}(i) allow
\((2L)^c\,2C_0A_{t_e}^*\Lambda^{t-t_e}k(t_e,t)\) gates in a cell,
and dividing by \(k(v,t)=k(v,t_e)\,k(t_e,t)\) cancels the last
factor. Only the first node on the purchase of date \(t\) is
counted here. So the bound does not depend on how many moves follow
on that purchase.

\proofparagraph{One vector.}
Let \(w^{t'}\) be the vector of a date \(t'\) in such a search.
One answer is kept for each probe that succeeds. So by
\cref{lem:prices}(i), applied from the state of the attempt at
time \(v\), for every date \(j>t'\)
\[
   \sum_y\frac{w^{t'}_y}{k(v,j)}\;\le\;1+C_0\sum_c\frac{S_c}{k(v,c)} ,
\]
over the cells \(c\) of date \(t'\). The tolls of these cells
satisfy the same bound on the labels of date \(t'\), with \(C_2\)
in place of \(C_0\), because a paid walk costs at most \(C_2\) when
it is paid. Now use \eqref{eq:supply-low}, where
\(k(v,c)\ge k(s,c)\), or \eqref{eq:supply-high}. In the second
case, for a search whose last node has a date \(t_e<t'\le t\),
\[
   \frac{A_{t_e}^*}{k(v,t_e)}\,\Lambda^{t'-t_e}
    \;\le\;r^{\,4+1000B+16(t_e-v)+(t'-t_e)}
    \;\le\;r^{\,1000B+16(t-v)-11} ,
\]
since \(\Lambda\le r\) and \(15+(t'-t_e)\le16\,(t-t_e)\).

\proofparagraph{All vectors.}
The vectors that make up \(F\) were added by calls since the graph
was built, on the way to the present probe. They are of two
kinds.
\begin{itemize}
\item Vectors and tolls of marked searches on this graph, the
present one included. They were just bounded.
\item Vectors of the search with exits that led to the first mark.
They are of the kinds~(a), (b) and~(c) in the proof of
\cref{lem:budget}: of a step, of a trial, and of a covered call.
By that proof each of them adds up to at most \(r^{4G+2}\) on a
later date, seen from the start of its band, and hence in the
units of \(v\).
\end{itemize}
A list has at most \(2J\) vectors, and there are at most \(H\)
dates. So
\[
   \sum_{j\ge t}\sum_y\frac{F_y}{k(v,j)}
   \;\le\;3JH\Bigl(1+2\,C_0(2L)^{c'}r^{\,1000B+16(t-v)-11}\Bigr)
   \;\le\;r^{\,1000B+16(t-v)} ,
\]
by the convention of \cref{sec:search-thm}. Multiplying by
\(k(v,t)\) gives the lemma, as \(k(v,j)=k(v,t)\,k(t,j)\).
\end{proof}

Indices and cells were counted here without regard to the
requirement of a call, and the bounds hold for any part of the
list of probes. So the lemma holds at every moment of a search.

\paragraph{Prices beyond the window.}
Stops at later gates are offered only up to the date \(s+W\). For
later dates a cruder bound suffices. In the units of \(s\), the
vectors \(w^t\) of one marked search add up to at most
\(r^{2000B}\) on every later date; this follows from
\eqref{eq:supply-low} and \eqref{eq:supply-high} as above, with
\(k(v,s)\le r^B\) and \(t-t_e\le32B\). A purchase of a comparison
\(a\) dates after \(s\) costs more than one in such a vector with
probability at most its expected cost, which is at most
\(r^{2000B}\,r^{-100a}\). Hence the paths of a comparison that have
such a purchase after the date \(s+W\) have a probability of at
most
\begin{equation}\label{eq:tail}
   r^{2000B}\sum_{a>W}r^{-100a}\;<\;\frac1r .
\end{equation}

\subsection{The search is correct}\label{sec:marked-fails}

\begin{lemma}[The answer of a marked search]\label{lem:marked-answer}
If step~4 of \cref{alg:marked} obtains a distribution from the
short search and attaches the continuations, the result is an
answer from the state of that buyer, as \cref{sec:calls} requires.
At the states of its upper part the bound in \textup{(i)} holds
with the factor \(1/16\) in place of the reserve.
\end{lemma}
\begin{proof}
Take a state of the upper part at a time \(i\), and a label \(y\)
of a date \(l\).

The tags at the ends of the paid walks in one cell of a date \(t\)
have capacity one, and they use different answers kept at the date
\(t\). So for these tags
\(\sum_fs_fP_f[y]\le\sum_PP[y]=\sum_Ph_y(P)/k(t,l)\le E/k(t,l)\),
by \cref{lem:prices}(ii). For the tags of \cref{lem:stop-gate}, for
a date \(t\) and a cell of a date \(j\), the same sum is at most
\(4C_0E/k(j,l)\). By \cref{lem:short-search}(i) the upper part
stops at a tag \(f\) of a date \(j\) with probability at most
\(s_f\,r^{-84(j-i)}/k(i,j)\). So by \cref{lem:join} each of these
sets of tags contributes at most \(4C_0E\,r^{-84}/k(i,l)\). The
number of sets is at most a fixed power of \(2L\), and the upper
part itself visits \(y\) with probability at most
\(r^{-84}/k(i,l)\). By the convention of \cref{sec:search-thm} the
sum is below \(1/(16\,k(i,l))\), which is within the reserve. A
continuation is an answer from a time \(t>s\), or an answer \(P'\)
of \cref{sec:reuse}. Its states satisfy the bound for the time
\(t-1\ge s\).

For the costs, a purchase of the upper part costs at most
\(32(H+2)(6J+2)\) in each vector of \(\mathcal W\). At the end of
a paid walk nothing is added to it. At a later gate it is completed
by the rest of a transition of an answer that was kept, which costs
at most \(\beta_t\). As \(\beta_s-\beta_t\ge(2L)^{80}\), the whole
purchase costs at most \(\beta_s\). This is why the bound
\(\beta_s\) of \cref{def:answer-later} decreases with \(s\). The
purchases of a continuation cost at most \(\beta_t\).
\end{proof}

\begin{lemma}[Marked searches]\label{lem:marked}
Suppose that \cref{prop:failure} holds for the calls of
step~\textup{2(b)} of a marked search. If the marked search fails,
then the bound of \cref{prop:failure} holds for it.
\end{lemma}
\begin{proof}
Let the search be called at time \(s\). Fix one of its buyers, a
comparison from its state, and a nonempty set \(\mathcal A\) as in
\cref{sec:account}, with probability \(m_0\) and account \(Z\).
Every path of \(\mathcal A\) has a hit, at a gate \(z\) of its
purchase of some date \(t\), and a probe was made at \(z\) in the
cell of that purchase.

\proofparagraph{Paths that can stop.}
Consider the paths of \(\mathcal A\) whose purchase of the date
\(t\) of the hit is stoppable in the sense of
\cref{lem:stop-buyer}, with \(\tau=1\), and those which at a later
date up to \(s+W\) have a purchase that costs more than one in the
final \(w^t\). Give each of them its first stop: reroute it by
\cref{lem:stop-buyer}, or let it stop at a tag of
\cref{lem:stop-gate}, chosen on its purchase with probability
proportional to the capacities. The result is a comparison that
stops at the tags of step~3. Its numerator is at most
\(1+(2C_2+1)E\le\kappa\) at gates and ends, by
\cref{lem:stop-buyer}(ii). At a later gate a path stops at a tag
with probability at most the capacity of the tag, by
\cref{lem:stop-gate}(i). A purchase that was rerouted has an
inherited cost of at most \(6J+2\), so every purchase costs at
most one in the vector of step~4. But step~4 failed for this buyer
and every date. By \cref{lem:short-search}(ii) and the remark
after it, these paths have a probability of less than \(1/r\).

\proofparagraph{Paths beyond the window.}
By \eqref{eq:tail} the paths with a purchase after the date
\(s+W\) that costs more than one in a vector \(w^t\) have a
probability of less than \(1/r\).

\proofparagraph{The other paths.}
Let a path of \(\mathcal A\) be of neither kind, with its hit at
\(z\) and the date \(t\). Its purchase of date \(t\) is not
stoppable. So no paid walk starts at \(z\), which means that the
probe at \(z\) did not succeed, and the toll of the purchase was
never more than one. Hence the end of the purchase was in the set
\(Y\) of the probe. The last node of the walk on this purchase was
on the list of step~2(b): at a low date by
the definition of the list, and at a high date by
\cref{lem:last-return}. At a crossing the end was tried singly. So
a call of step~2(b) was made for this end and this last node, with
the list \(\mathcal W+w^t\), and it failed. The later purchases of
the path are cheap in \(\mathcal W\). They are cheap in \(w^t\),
which only rose afterwards: up to the date \(s+W\) because the path
cannot stop, and later because it is not of the second kind. Pass
the path to this call.

\proofparagraph{The accounts.}
Let \(p\in\mathcal A_i\) lie on paths that were passed to calls at
dates \(t\le i\). The marks of \(p\) determine the hit and the last
node on its purchase, because the walks are specified consistently
on \(\mathcal A\) (\cref{sec:account}). So all these paths were
passed to one call. Before a crossing this call has the
requirement of the present search. At a crossing
the call has no walk to follow; but then the walk has crossed by
the date \(t\), and its discount is absent from the term of \(p\)
in \(Z\) as well. So \(p\) has the same discount in the
account of the call as in \(Z\), and by the paragraph on adding
accounts the accounts of the calls add up to at most \(Z\).

The calls are one change further. Hence
\(m_0\le2/r+\delta\,\Gamma_{d+1}Z\), and \(2/r<\Delta\). By
\eqref{eq:transfer}, \(m_0\le\delta\,\Gamma_dZ\).
\end{proof}

\paragraph{The proposition on failure.}
\Cref{prop:failure} is now proved, by induction from the leaves of
the computation: for leaves and unrestricted calls in
\cref{sec:account}, for attempts in
\cref{lem:attempt}, and for marked searches in \cref{lem:marked}.
The answers that are returned are answers in the sense of
\cref{sec:calls}, by \cref{lem:short-search,lem:exits} and
\cref{lem:join-normal,lem:marked-answer}. Three statements were used
and are still to be proved: the two lemmas on short searches
(\cref{lem:short-search,lem:exits}, proved in \cref{sec:short-search}) and the lemma on sparse
subgraphs (\cref{lem:sparse}, \cref{sec:sparse-proof}). What
remains of
\cref{thm:search} besides is its running time, which is the
subject of the next section.

\section{Counting the calls}\label{sec:counting}

The level of a node has served twice. In \cref{sec:moves} it
bounded the length of a walk, and in \cref{sec:marked} it decided
where the search stops following a walk and makes a probe. Here it
pays for the calls that are made at the probes. This gives the
running time of \cref{thm:search}.

\subsection{How the work is counted}\label{sec:work}

The fast search is a tree of calls: the children of a call are the
calls that it makes, and the short searches are leaves. A search
with exits counts as one call, and its children are the calls of
\(\alg{Cont}\) that it makes. Along a
branch the time of the calls does not decrease, and at most three
calls follow each other at one time (\cref{sec:account}). So a
branch has fewer than \(8J\) calls. A call passes its list on
unchanged, or with one new vector to a call at a later time; this
holds inside a search with exits as well. So a list at a time \(s\)
has at most \(s+1\) vectors, and never more than \(H+1\le2J\), as
was said in \cref{sec:calls}.

\begin{lemma}[Branches]\label{lem:branches}
Give every call except the first a number \(b\ge1\), in such a way
that the reciprocals of the numbers of the children of any one
call add up to at most one. Then the number of leaves is at most
the largest product of these numbers along a branch.
\end{lemma}
\begin{proof}
Give the first call the mass one, and let every call pass to each
child its own mass divided by the number of the child. A call
passes on at most its mass. So the leaves receive at most one in
all, and a leaf receives the reciprocal of the product along its
branch.
\end{proof}

For a call with \(b\) children one may take \(b\) for each child.
If the children are divided into \(g\) groups, one may take, for a
child, \(g\) times the size of its group. We measure a product by
its logarithm to the base \(n\), and call this the \emph{exponent}
of the branch. Recall that \(r^N\le n^2\) (\cref{sec:test-params}).
\begin{itemize}
\item A factor \(n^{O(1)}\) adds \(O(1)\) to the exponent.
\item A factor \(r^a\) adds at most \(2a/N\).
\item A factor \((2L)^{O(1)}\), for the choice of a group, adds
\(O(\log(2L)/L)\). Over the fewer than \(8J\) calls of a branch
this is \(O(1)\), because \(J\le N+1\) and \(u\ge C_1\log(2L)\).
\end{itemize}

Every call of the fast search starts from a state before the
horizon. Up to the date \(H-1\) every gate of a purchase is a home
(\cref{sec:purchases}). So there are at most \(n\) gates, and the
numbers of states, of labels, of nodes of a graph and of probes
are polynomial in \(n\). The number \(m\) of resources enters only
through the work inside a call: the last purchase, where the free
resources are scanned, the search for cheapest routes, and the
arithmetic. This work is polynomial in \(n\) and \(m\), provided
that the answers have polynomial size and the numbers polynomial
length (\cref{sec:size,sec:exact}).

So it suffices to show that the exponent of every branch is
\(O(\sqrt N)\).

\subsection{Calls with polynomially many children}\label{sec:poly-calls}

The following calls have \(n^{O(1)}\) children, and each of them
adds \(O(1)\) to the exponent: an unrestricted call, which tries
its two cases; an attempt, with the requests of its tests, its
short searches and one search with exits for each sparse subgraph;
a call of \(\alg{Cont}\) that enters a graph, with every node that
can be the last one and every counter; and a probe at a crossing,
which tries the ends singly. A search with exits has \(n^{O(q)}\)
children, by \cref{lem:exits}(iii), and adds \(O(q)\). We count how
many of these calls a branch can have. A path makes at most \(64N\)
units of progress before its last purchase, since
\(D_{H-1}\le64L\).
\begin{itemize}
\item \emph{Attempts that are continued by a request.} The request
starts at the first proposal or later, at least \(G\) purchases
after the attempt, and a purchase makes more than one unit. So a
branch has at most \(1+64N/G\) of them.
\item \emph{Walks that are followed.} An attempt that is continued
by a search with exits of step~3 commits the branch to a walk: if
the branch leaves that search, it enters the graph, and it leaves
the graph only at a crossing, at least \(B\) units after the start
of the attempt. Until then no unrestricted call is made. So a
branch follows at most \(1+64N/B\) walks. The choice of the
subgraph, the search with exits, the entry into the graph and the
exit at the crossing cost \(O(q)\) for each.
\item \emph{Searches with exits without a graph.} A branch leaves
such a search only in a cell with a progress of at least \(B\)
units since its start. So a branch has at most \(1+64N/B\) of
them, and each costs \(O(q)\).
\end{itemize}
Where a search with exits hands over, where a marked search may be
called, and where a walk crosses are all conditions on cells. So
these counts hold on every branch, also on a branch that leads
nowhere. Together these calls add
\begin{equation}\label{eq:poly-count}
   O\Bigl(1+\frac NG+\Bigl(1+\frac NB\Bigr)\,q\Bigr)=O(\sqrt N)
\end{equation}
to the exponent, since \(N/G\le q^2\) and \(N/B\le q\).
\subsection{Following a walk}\label{sec:following}

There remain the marked searches before a crossing. Fix a subgraph
that the branch follows, with its cutoff \(uB\). An \emph{advance}
is a marked search on the branch whose child on the branch is again
a marked search on this subgraph. It leads from the last node
\(e\) of the search, through a hit, to the last node \(f\) on the
purchase of the hit. Its \emph{rise} is \(h=\ell(f)-\ell(e)\).

\begin{lemma}[The advances in one graph]\label{lem:advances}
On a branch, the rises of the advances in one subgraph add up to
at most \(\ell_0\), and the number of these advances is at most
\(\ell_0/G+2B/q\).
\end{lemma}
\begin{proof}
The node \(f\) of an advance is the node \(e\) of the next one,
and the nodes of a walk before its crossing have levels between
\(-\ell_0\) and zero. So the rises add up to at most \(\ell_0\).

If the dates of \(e\) and of the hit are both low, the hit
satisfies the first condition in \eqref{eq:hit}, so the rise is at
least \(G\). There are at most \(\ell_0/G\) such advances. Every
other advance starts or ends at a high date. The dates increase
along the branch, so a date is the end of at most one advance and
the start of at most one. Their cells belong to one admissible
sequence from the origin of the graph, because decorated cells are
checked at every move. So fewer than \(B/q\) of them are high
(\cref{sec:high}).
\end{proof}

\begin{lemma}[The cost of an advance]\label{lem:advance-cost}
Consider a marked search on a sparse subgraph. Divide its
calls of step~\textup{2(b)} at hits before the crossing into
groups, by the date, the decorated cell and the level of the last
node \(f\). Then a group with the rise \(h\) has at most
\(r^{\,c_2(B+qh)}\) calls, for an absolute constant \(c_2\).
\end{lemma}
\begin{proof}
A call is given by a probe and a last node.

\proofparagraph{Probes.}
The hit is before the crossing, so the rate from the origin to the
cell of the hit is less than \(r^B\). By \eqref{eq:supply-low} and
\eqref{eq:supply-high} a cell has at most \(r^{1100B}\) probes.

\proofparagraph{Last nodes at a low date.}
They are reached from a listed node at the gate of the probe by
moves on the same purchase. These moves leave from a low date and
advance by nothing, and together they raise the level by at most
\(h\), since a listed node has at least the level of \(e\). By
\cref{lem:listing} at most \(2\,r^{2qh}\) nodes are reached from one
listed node, and a gate has at most a fixed power of \(2L\) listed
nodes.

\proofparagraph{Last nodes at a high date.}
By \cref{lem:last-return} they are reached from a start, which is a
listed node or the return of an expensive test, by one normal move
and then moves from supplementary tests that are not full. Only
starts that the subgraph reaches from a listed node are needed,
and these have at least the level of \(e\). There are at most
\(r^{1100B}\) returns of expensive tests. The normal move has at
most \((2L)^cK(i,t)\le r^{2B}\) targets for an index, and a
supplementary move on the purchase has at most
\((2L)^c\,2C_0A_t^*\le r^{1004B}\), by \cref{lem:sparse}(i) and
\cref{lem:scores}(iii). A supplementary move raises the level by
at least \(B\), so there are at most \(h/B\) of them. This gives
at most \(r^{O(B)}\,r^{1004h}\) last nodes.
\end{proof}

The second case shows why the list starts at the last return and
still keeps the level that the walk gained before it. Listing
every return would cost a factor \(r^{O(B)}\) for each of them.
Starting afresh at a high date would lose the levels. As it is,
every supplementary move in a list is paid by \(B\) levels of the
rise.

\paragraph{One graph.}
By \cref{lem:branches}, with the groups of
\cref{lem:advance-cost}, an advance with the rise \(h\) adds
\(O((B+qh)/N)\) to the exponent. By \cref{lem:advances} the
advances in one graph add
\[
   O\Bigl(\frac BN\Bigl(\frac{\ell_0}G+\frac{2B}q\Bigr)
        +\frac{q\,\ell_0}N\Bigr)=O(q) ,
\]
because \(\ell_0\le200N+1\), \(G=q^2\), \(B=8q^3\) and
\((q-1)^4<N\le q^4\).
\subsection{The running time}\label{sec:time}

\begin{proposition}[Running time]\label{prop:time}
Suppose that the short search of \cref{lem:short-search} runs in
time \(m^{O(1)}n^{O(\sqrt N)}\), that the search with exits has the
bounds of \cref{lem:exits}\textup{(iii)}, that the subgraphs of
\cref{lem:sparse} are computed in polynomial time, and that all
answers have polynomial size. Then the fast search runs in time
\(m^{O(1)}n^{O(\sqrt N)}\).
\end{proposition}
\begin{proof}
By \eqref{eq:poly-count} and the paragraph before this
subsection, the exponent of a branch is
\[
   O\Bigl(1+\frac NG+\Bigl(1+\frac NB\Bigr)q\Bigr)=O(\sqrt N) .
\]
By \cref{lem:branches} the tree of calls has \(n^{O(\sqrt N)}\)
leaves, and fewer than \(8J\) times as many calls. The work of a
call outside its children is polynomial in \(n\) and \(m\) for each
child. This includes the one join that an attempt or a marked
search makes, with the choice of its last rows
(\cref{sec:size}). A leaf costs \(m^{O(1)}n^{O(\sqrt N)}\), and a
search with exits costs \(m^{O(1)}n^{O(G)}\) apart from its
children.
\end{proof}

With \cref{prop:failure} and the statements listed at the end of
\cref{sec:marked}, this proves \cref{thm:search}, apart from the
hypotheses of the proposition. The two short searches are the
subject of \cref{sec:short-search}. The subgraphs and the size of an answer are
the subject of \cref{sec:sparse}.

\paragraph{The lengths once more.}
The count shows where each of the lengths \eqref{eq:lengths} is
used.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lp{.47\linewidth}p{.33\linewidth}@{}}
\toprule
Length & What it is & What it costs\\
\midrule
\(G=q^2\) & the number of purchases after which a request may
choose among all buyers; the stretch of a search with exits; the
rise of the level before a probe &
\(N/G\) requests; \(GB/N\) for a search with exits; \(\ell_0/G\)
advances\\
\(B=8q^3\) & the cutoff of a walk; lists have the size
\(r^{O(B)}\) & \(N/B\) walks; \(B/N\) for an advance\\
\(q\) & the slope that defines a high date &
\(B/q\) high dates; \(q\,\ell_0/N\) for the levels\\
\(W=8192B\) & the window of the short search and of the stops &
one leaf on a branch\\
\bottomrule
\end{tabular}
\end{center}
With \(G=q^2\) and \(B=8q^3\) each row costs \(O(q^2)\) in the
exponent over a whole branch, and \(q^2=O(\sqrt N)\).

\section{Sparse subgraphs and small answers}\label{sec:sparse}

Three statements about size were used and are still to be proved:
the lemma on sparse subgraphs (\cref{lem:sparse}); that the answers
of the fast search can be kept at polynomial size, as
\cref{prop:time} assumes; and that all numbers stay polynomially
long. The first two come down to the same task: many sums have to
stay within their bounds at once. As in \cref{sec:prices}, every
bound gets a price, and the choices are made so that the sum of
the prices does not rise. One lemma says what such a price is.

\subsection{Controlling a sum}\label{sec:sum}

\begin{lemma}[Controlling a sum]\label{lem:sum}
Let \(X_i\) and \(\mu_i\) be numbers in \([0,1]\), for finitely many
indices \(i\), with \(\sum_i\mu_i\le D\) for a number \(D>0\). For
\(0<a\le1\) let
\[
    Z_{\pm}=2^{-\lfloor a^2D/16\rfloor}
      \prod_i\Bigl(1\pm\frac a4\,(X_i-\mu_i)\Bigr) .
\]
Then \(Z_+\ge1\) if \(\sum_i(X_i-\mu_i)\ge aD\), and \(Z_-\ge1\) if
\(\sum_i(\mu_i-X_i)\ge aD\).
\end{lemma}
\begin{proof}
Let \(\vartheta=a/4\), and let \(d\ge aD\) be the sum in question.
A factor is \(1+x_i\) with \(|x_i|\le\vartheta\le\frac14\), and
\(\ln(1+x)\ge x-x^2\) for such \(x\). The \(x_i\) add up to
\(\vartheta d\). Their squares add up to at most
\(\vartheta^2\sum_i(X_i+\mu_i)\le\vartheta^2(d+2D)\), since
\((X_i-\mu_i)^2\le X_i+\mu_i\) and \(\sum_i\mu_i\le D\). So the
logarithm of the product is at least
\[
   \vartheta d-\vartheta^2(d+2D)\;\ge\;
   \Bigl(\frac{a^2}4-\frac{a^3}{16}-\frac{a^2}8\Bigr)D
   \;\ge\;\frac{a^2D}{16} ,
\]
the left side being smallest for \(d=aD\). And \(\ln2<1\).
\end{proof}

\paragraph{How it is used.}
We call \(\mu_i\) the \emph{allowance} of the term \(X_i\), and
\(Z_\pm\) an estimator: it is at least one when its sum has left
its bound. Suppose that finitely many sums are to stay within their
bounds, and that their estimators start with values that add up to
less than one. If every term can be chosen so that the sum of the
estimators does not rise, then in the end every estimator is below
one, and no bound is violated. In the words of \cref{sec:prices},
an estimator is a price on its bound: \(Z_+\) rises when a term
exceeds its allowance, and \(Z_-\) when it falls short of it. There
are two ways to make the choices.
\begin{itemize}
\item The terms of each sum are independent random variables, and
the allowances are their means. Then every factor has the mean
one, and so has every product of factors that are still random. So
the random choices can be fixed one after the other in such a way
that the sum of the conditional expectations of the estimators
never increases. These conditional expectations must be computed;
in our use they are products of rational factors. This is how the
sparse subgraphs are obtained (\cref{sec:sparse-proof}).
\item One choice fixes a term \(X_\alpha\) and an allowance
\(\mu_\alpha\) in several sums \(\alpha\) at once. All of them have
upper bounds, with estimators \(Z_+\) and the same \(a\). If
\(w_\alpha\) are the current values of the
estimators, the choice changes their sum by
\(\frac a4\sum_\alpha w_\alpha(X_\alpha-\mu_\alpha)\). So it
suffices that there is always a choice for which this is not
positive. This is how a join keeps its answer small
(\cref{sec:size}). Here an allowance is not a mean. It is a share
of a budget, and it may depend on the choice.
\end{itemize}

\subsection{Proof of the lemma on sparse subgraphs}\label{sec:sparse-proof}

We prove \cref{lem:sparse}. An edge \(ef\) should be kept with a
probability proportional to its weight \(\theta_{ef}\); this bounds
the number of edges from \(e\) by the sum of their weights. Part~(ii)
of the lemma asks for more: among the nodes that are kept, the loads
\(g_{fy}\) of the full supplementary tests are to add up as if the
factor \(s_f\) of \cref{lem:ceilings}(iii) were not there. Many
edges may lead to one node \(f\). If they were sampled
independently, \(f\) might be kept almost surely although \(s_f\)
is tiny. So all edges into \(f\) use the same random number. Since
\(\theta_{ef}\le s_f\) by \eqref{eq:edge}, this bounds the
probability that \(f\) is kept, and the edges that leave one node
are still sampled independently, as they have different targets.

\paragraph{The ideal experiment.}
Let
\[
   \eta=\frac{\Delta}{10^5(\ell_0+1)}\qquad\text{and}\qquad
   R_1=\lceil100\,\eta^{-6}\rceil .
\]
Both \(1/\eta\) and \(R_1\) are bounded by fixed powers of \(2L\).
Give every node \(f\) that is the target of a move an independent
random number \(\xi_f\), uniform in \([0,1]\). Keep the edge \(ef\)
if \(\xi_f\le p_{ef}=\min\{1,R_1\theta_{ef}\}\), and keep the node
\(f\) if \(\xi_f\le\min\{1,R_1s_f\}\). So the head of an edge that
is kept is kept, since \(\theta_{ef}\le s_f\). Initial nodes are
kept, and so is the return of a node that is kept. Whether an edge
\(ef\) is kept depends on \(\xi_f\) alone, and not on whether its
tail \(e\) is kept.

\paragraph{A table of rows.}
The random numbers are replaced by a table with \(T\) rows, where
\(T\) is the smallest power of two above a large fixed power of
\(n\). A row
gives a value to every \(\xi_f\). The table can be computed so
that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item in every row, for a fixed index and a fixed decorated cell of
the target, the number of edges kept from one node is at most
\(4R_1\) times the bound of \cref{lem:scores}(iii), and in every
bin of supplementary tests \(\sum_fg_{fy}\le4R_1E\,r^{16B}\) over
the full tests at nodes that are kept, for every label \(y\);
\item for a row chosen uniformly, the probability that an edge is
kept, and the probability that two given edges from one node are
both kept, differ from those of the ideal experiment by at most
\(n^{-c_3}\), for a constant \(c_3\) as large as we need.
\end{enumerate}
For~(a), the expectations in the ideal experiment are at most
\(R_1\) times the bound of \cref{lem:scores}(iii), and
\(R_1E\,r^{16B}\) by \cref{lem:ceilings}(iii). Each is a sum of
independent terms in \([0,1]\). Use \cref{lem:sum} with the means
as allowances, with \(a=1\) and
with \(D\) a quarter of the limit, so that \(D\ge R_1\). For~(b),
the indicators of the rows are independent; use both estimators
with \(D=T\) and \(a=n^{-c_3}\). There are \(\exp(O(L^2))\) tests
in all. So for large \(T\) the expectations of the estimators add
up to less than one, and the numbers \(\xi_f\) of the rows can be
fixed one at a time, in the first of the two ways of
\cref{sec:sum}. Only the finitely many
intervals between the thresholds matter for a \(\xi_f\). A factor
of a test for~(a) depends on one target of one row, and a factor
of a test for~(b) on one row and at most two targets. So every
conditional expectation is a product that can be computed.

\paragraph{Two sums at a node.}
Fix a path of a comparison, or an initial part, and a node \(e\)
whose test is not full. Let \(\pi_{ef}\le\theta_{ef}\) be the
probabilities with which the rule of \cref{sec:moves-rule} moves
the path from \(e\) to \(f\). For numbers \(0\le a_f\le1\) consider
the estimate
\[
      \sum_{f:\;ef\text{ is kept}}\frac{\pi_{ef}\,a_f}{p_{ef}} .
\]
In the ideal experiment its mean is \(\sum_f\pi_{ef}a_f\). Its
variance is at most \(1/R_1\), because a term that is random is at
most \(1/R_1\) and the \(\pi_{ef}\) add up to at most one. For a
uniform row of the table the mean square deviation from
\(\sum_f\pi_{ef}a_f\) is then at most \(2/R_1\), by~(b); there are
polynomially many terms, with coefficients of at most one. We use
two such estimates: with \(a_f=1\), and with \(a_f\) the
probability that the walk crosses from \(f\) under the rule of
\cref{sec:moves-rule}, on this path or initial part. Call a row
\emph{bad} for the path and the node if one of the two estimates
is off by more than \(\eta\). By Chebyshev's inequality fewer than
an \(\eta\) fraction of the rows are bad.

\paragraph{From rows to subgraphs.}
At different nodes different rows may be bad. The union of all
rows would not be sparse. So a subgraph is the union of a short
sample of rows, chosen so that for every path most of them are
good at every node. This is what an averaging sampler provides:
a map from seeds to samples of \(t\) rows such that, for every
function from the rows to \([0,1]\), the average over the sample
is within \(\eta\) of the mean for all but a \(\delta'\) fraction
of the seeds. By~\cite[Theorem~1]{XZ25} there is one, computable
in polynomial time, with \(T\cdot(1/\delta')^{O(1)}\) seeds and
\(t=O((\eta^{-2}\log(1/\delta'))^2)\) for \(\delta'<\eta\); the
older samplers quoted there, such as that
of~\cite{RVW00}, would do as well. Take \(\delta'=n^{-c_4}\)
for a large constant \(c_4\). The list of \cref{lem:sparse} has
one subgraph for every seed. Take the edges and the nodes that are
kept in at least one of the \(t\) rows of the sample, and of these
the part that can be reached from the initial nodes along kept
edges and returns. This is the subgraph. So a walk may reach a node by an edge of one row and
leave it by an edge of another, and every edge of the subgraph
starts at a node of the subgraph. Parts~(i) and~(ii) follow
from~(a), with \((2L)^c\ge4R_1Et\).

\paragraph{The rule.}
Let a path be at a node \(e\) of the subgraph of a seed. For each
row of the sample consider the numbers \(\pi_{ef}/p_{ef}\) of the
edges kept in this row; if they add up to more than \(1+\eta\),
replace them all by zero. The path moves along \(ef\) with the
average of these numbers over the sample, divided by \(1+\eta\).
These probabilities add up to at most one, and the path stops with
the rest. Returns are made as before.

All moves from a node on a path lead to the first expensive
purchase after it, and the numbers \(\pi_{ef}\), the rows of the
sample and the test against \(1+\eta\) are known when that
purchase is. So the moves up to a date depend only on the initial
part up to that date, on the seed and on the draws, as
\cref{lem:sparse}(iii) requires.

\paragraph{Crossing.}
Fix an initial part \(p\), possibly a complete path. Apply the
sampler to the indicator of the rows that are bad for \(p\) and a
node. A graph has polynomially many nodes in \(n\). So for all
seeds but a fraction \(n^{-10}\), every node has at most a
\(2\eta\) fraction of bad rows in the sample. Consider such a
seed, and a node \(e\). In a row that is not bad the first
estimate is at most \(1+\eta\), so nothing is replaced by zero,
and the second estimate is within \(\eta\) of
\(\sum_f\pi_{ef}a_f\). A bad row contributes between zero and
\(1+\eta\). Hence the probability of crossing after one move by
the new rule, followed by the old rule, differs from the
probability of crossing by the old rule from \(e\) by at most
\(8\eta\). The new rule moves with a total probability of at most
one, so the deviations at later nodes add at most their maximum. A
walk has fewer than \(2\ell_0+2\) edges, and returns change
nothing. By induction from the end of the walk, the probability of
having crossed by the end of \(p\) changes by at most
\(8(2\ell_0+2)\eta\) for such a seed, and by at most one for the
others. So for a uniform seed
\[
   \bigl|P_{\rm new}(p)-P_{\rm old}(p)\bigr|
   \;\le\;8\,(2\ell_0+2)\,\eta+n^{-10}\;<\;\frac\Delta{40} .
\]
The average is taken for each initial part by itself. No seed has
to be good for all of them. This proves \cref{lem:sparse}. \qed

\subsection{The size of an answer}\label{sec:size}

An answer is stored, used by many calls, and changed by the
reduction of \cref{sec:reuse}. So it has to be small, however long
the search for it has taken. What keeps it small is a lower bound
on the probability of every transition. A \emph{tree} is a diagram
in which every state but the first is reached by one transition;
its nodes are the states. A diagram is \emph{written out} as a tree by giving a
state one copy for each way of reaching it. Every answer that a
call of the main recursion returns is kept in the following form:
\begin{equation}\label{eq:tree-form}
   \text{a tree in which every transition of increment }p
   \text{ has, at its node, a probability of at least }2^{-p} .
\end{equation}
Such a tree has polynomial size. Let its root be at a time \(s\).
The bounds multiply along a path, so a node at a time \(j\) is
reached with probability at least \(1/K(s,j)\), where \(K(s,j)\)
refers to the cell of the node. The nodes of one time are reached
with probabilities that add up to at most one. Hence a cell of a
time \(j\) contains at most \(K(s,j)\) nodes, and in the same way
at most \(K(s,H)\) transitions of the last date end in one cell. By
\cref{sec:search-thm} these numbers are at most \(2^{64L}\) before
the last date and at most \(2^{128L+\lceil\log m\rceil+4}\) at it,
and the number of cells is polynomial in \(L\).

\paragraph{A step keeps the form.}
By \cref{lem:one-purchase}(a) a step of \cref{alg:step} gives a
member of its row, of increment \(p\), a probability of at least
\[
    \frac1{(\theta+1)\,k(s,t)}
    \;=\;\frac{r^{\nu}}{\theta+1}\,2^{-p}\;\ge\;2^{-p} ,
\]
because \(\theta\le16E^2\), and \(r\ge16E^2+1\) by the convention of
\cref{sec:search-thm}. So the slow search returns small trees
already, although it runs in time \(m^{O(1)}n^{O(N)}\): the time
goes into the calls that are tried, and a tree keeps the answers of
few of them. In the fast search the same bound gives the form
\eqref{eq:tree-form} in three cases.
\begin{itemize}
\item \emph{A leaf.} Its tags are free ends of capacity one, so by
\cref{lem:short-search}(i) every purchase of its distribution has
the bound. The distribution is written out as a tree.
\item \emph{A search with exits.} By \cref{lem:exits}(i) a
transition from a state that the search has made, at a time \(i\),
has a probability of at least \(1/((16E^2+1)\,k(i,i+1))\). Where
the search hands over, it copies a tree that a call of the main
recursion has returned. The result is written out as a tree.
\item \emph{The reduction of \cref{sec:reuse}.} It deletes
transitions and divides the probabilities of the others by their
sum. This does not lower a probability. Every use of a stored tree
works on a copy.
\end{itemize}

\paragraph{A join needs a change.}
There remain the joins of \cref{lem:join-normal,lem:marked-answer}.
An upper part, found by the short search, leads to tags of one date
\(t\), and at the tags continuations are attached. By
\cref{lem:short-search}(i) the purchases of the upper part before
the date \(t\) have the bound of \eqref{eq:tree-form}. A purchase to
a tag \(f\) need not have it: it is kept in the amount \(s_f\)
(\cref{sec:upper}), which may be as small as \(\omega_1\). And its
probability is then divided among the continuations that are on
offer at the tag, of which a full normal test has \(K(v,t)\). So the
rows of the date \(t\) have to be made anew, and only these.

Write the upper part out as a tree \(U\) up to the time \(t-1\),
and let \(z\) be a node of \(U\) at that time. An \emph{entry} of
the row of \(z\) is a purchase to a tag, with its probability. A
\emph{completion} of the entry is one of the continuations at the
tag. It finishes the purchase, with cycles cut out
(\cref{sec:stops}), and it determines the tree that follows: a
tree that the call has kept, or the part of such a tree below one
of its transitions. In the joined answer the completions are the
transitions from \(z\), and the probability of a completion is
that of its entry times the weight of the continuation at the tag.
A tag at the end of a paid walk has one continuation. A full
normal test has its \(K(v,t)\) continuations, with equal weights,
and a tag of \cref{lem:stop-gate} has the transitions that are
credited there. So a row has polynomially many completions. All
completions of an entry begin with its first resource and lie in
its cell, so they have its increment.

What a choice in one row does to the visits from an earlier node
can be computed exactly: the probability of reaching the row is
fixed, and so is the tree that follows each completion. But rows
below a common node send their paths to the same later labels, and
a choice that looks harmless in every row by itself can overload
such a label for the common node. So the rows are not chosen
against bounds of their own. They share one price for every pair of
an earlier node and a later label.

\begin{lemma}[The last purchase of a join]\label{lem:size}
Let \(U\) be a tree from a state at a time \(s\) up to a time
\(t-1\), with the bound of \eqref{eq:tree-form}. For every node
\(z\) of \(U\) at the time \(t-1\) let a row of transitions of the
date \(t\) be given, with probabilities that add up to one, each
followed by a tree or ending at a free resource. Let the row be
divided into entries, such that the transitions of an entry have
the same increment. Suppose that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item the transitions of an entry of increment \(p\) have
probabilities that add up to at most \(r^{16}\,2^{-p}\);
\item a node \(z\) at the time \(t-1\) is reached from a node
\(o\) of \(U\) at a time \(i<t-1\) with probability at most
\(1/k(i,t-1)\);
\item the tree that follows a transition visits a label \(y\) of
a date \(l>t\) with probability at most \(1/k(t,l)\);
\item \(P_o[y]\le1/(16\,k(i,l))\) for every node \(o\) of \(U\), at
a time \(i<t\), and every label \(y\) of a date \(l\ge t\).
\end{enumerate}
Then one can choose, in time polynomial in \(n\), in \(m\) and in
the size of the rows and of the trees, some entries of every row
and one transition of each of them, such that the following holds
when the chosen transitions of a row get probabilities proportional
to their numbers \(2^{-p}\) and all other transitions are dropped:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item a chosen transition of increment \(p\) has a probability of at
least \(2^{-p}\);
\item \(P_o[y]\le1/(8\,k(i,l))\) for all \(o\) and \(y\) as
in~\textup{(d)}.
\end{enumerate}
The same holds if at every choice a test that takes polynomial
time excludes some entries of the row, provided that the transitions
of the excluded entries have given probabilities of at most
\(\frac14\) in all.
\end{lemma}
\begin{proof}
For a transition \(\tau\) of increment \(p\) let
\[
   k_\tau=2^{p}\,r^{-100},\qquad R=r^{50},\qquad
   h_\tau=R\,2^{-p}=\frac1{R\,k_\tau} .
\]
So \(k_\tau\) is the rate of the purchase of \(\tau\), and
\(k_\tau\ge1\), \(h_\tau\le r^{-974}\), because \(p\ge1024u\). A
transition that is chosen gets the \emph{mass} \(h_\tau\), and in
the end the masses of a row are divided by their sum. The mass lies
between two bounds. By~(a) it is at least \(r^{34}\) times the
probability that the whole entry had, so few entries will be
chosen. And it is \(1/R\) of the allowance \(1/k_\tau\) of the
purchase, so no single choice matters much.

\proofparagraph{Loads.}
A \emph{pair} \(\alpha=(o,y)\) consists of a node \(o\) of \(U\), at
a time \(i<t\), and a label \(y\) of a date \(l\ge t\). For a
transition \(\tau\) in the row of a node \(z\) let
\[
     b_{\alpha\tau}=k(i,l)\,P(z\mid o)\,P_\tau[y] .
\]
Here \(P(z\mid o)\) is the probability that the walk from \(o\)
comes to \(z\); it is one if \(z=o\) and zero if \(z\) is not below
\(o\). And \(P_\tau[y]\) is the probability that \(y\) is visited
once \(\tau\) is made: on the purchase of \(\tau\) if \(l=t\), in
the tree that follows if \(l>t\). So a unit of probability on
\(\tau\) adds \(b_{\alpha\tau}\) to the load \(k(i,l)\,P_o[y]\) of
the pair. We use two bounds. The first is
\[
     b_{\alpha\tau}\;\le\;k_\tau .
\]
Indeed, if \(b_{\alpha\tau}\ne0\), the cells of \(o\), of \(z\), of
\(\tau\) and of \(y\) lie on one path, so
\(k(i,l)=k(i,t-1)\,k_\tau\,k(t,l)\). And
\(P(z\mid o)\le1/k(i,t-1)\) by~(b), \(P_\tau[y]\le1/k(t,l)\)
by~(c), where the rate of an empty interval is one. For the second
bound let \(x_\tau\) be the given probabilities, and let
\(\bar b_{\alpha z}=\sum_\tau x_\tau b_{\alpha\tau}\) over the row
of \(z\). Then by~(d)
\[
    \sum_z\bar b_{\alpha z}\;=\;k(i,l)\,P_o[y]\;\le\;\frac1{16} .
\]

\proofparagraph{The choice.}
Every pair gets a price \(w_\alpha\), which starts at
\(2^{-\lfloor R/8192\rfloor}\). The rows are filled one after the
other. Let \(S_z\) be the mass chosen so far in the row of \(z\).
While \(S_z<1\), consider the transitions of this row whose entry
has not been used and is not excluded. Among them take a
transition \(\tau\) for which
\[
       \sum_\alpha w_\alpha\,b_{\alpha\tau}
\]
is smallest. It is chosen, and its entry is used. The prices change
by
\[
   w_\alpha\;\gets\;w_\alpha\Bigl(1+\frac{X_\alpha-\mu_\alpha}{32}\Bigr),
   \qquad\text{where}\qquad
   X_\alpha=\frac{b_{\alpha\tau}}{k_\tau},\qquad
   \mu_\alpha=\frac{3\,\bar b_{\alpha z}}{2\,k_\tau} .
\]
Both numbers lie in \([0,1]\), by the two bounds. In units of
\(1/R\), the term \(X_\alpha\) is what the mass \(h_\tau\) adds to
the load of \(\alpha\). The allowance \(\mu_\alpha\) is \(\frac32\)
times what the same mass would add if it were spread over the row
in proportion to the given probabilities.

Why is there always a choice that does not raise the sum of the
prices? The entries used so far have masses that add up to
\(S_z<1\). By~(a) their transitions have probabilities of at most
\(r^{-34}S_z\) in all, and the transitions of the excluded entries
have at most \(\frac14\). So the transitions that can still be
taken have probabilities of at least \(\frac23\) in all. The
smallest value of the sum above is at most its average over these
transitions with the weights \(x_\tau\), and this average is at
most \(\frac32\sum_\alpha w_\alpha\bar b_{\alpha z}\). Hence
\(\sum_\alpha w_\alpha(X_\alpha-\mu_\alpha)\le0\) for the
transition that is chosen, and the sum of the prices does not
rise.

\proofparagraph{The outcome.}
A row that is full has \(1\le S_z\le1+r^{-974}\). Fix a pair
\(\alpha\). The chosen transitions of a row have numbers
\(1/k_\tau=R\,h_\tau\) that add up to \(R\,S_z\), so the allowances
of \(\alpha\) add up to
\[
   \frac32\,R\sum_zS_z\,\bar b_{\alpha z}
   \;\le\;\frac3{32}\,R\,\bigl(1+r^{-974}\bigr)\;<\;\frac R{10} .
\]
The price of \(\alpha\) is the estimator \(Z_+\) of \cref{lem:sum}
for the terms and allowances of \(\alpha\), with \(D=R/8\) and
\(a=\frac18\). The number of pairs is polynomial in \(n\) and \(m\),
because \(U\) has polynomial size, while \(R\ge(2L)^{50C_1}\) and
\(\log m\le L^2\). So at the start the prices add up to less than
one, and in the end every price is below one. By \cref{lem:sum}
the terms of \(\alpha\) then add up to less than
\(R/10+R/64<R/8\).

Give a chosen transition the probability \(h_\tau/S_z\). Then the
load of \(\alpha\) is at most \(1/R\) times the sum of its terms,
which is less than \(\frac18\). This is~(ii). And the probability
is at least \(h_\tau/2\ge2^{-p}\), which is~(i). The numbers
\(b_{\alpha\tau}\) are computed once, from \(U\), the rows and the
trees.
\end{proof}

\paragraph{The form of all answers.}
In the joins of \cref{lem:join-normal,lem:marked-answer} the lemma
applies to the entries and completions described above. An entry
is a purchase to a tag \(f\), and by \cref{lem:short-search}(i) its
probability is at most \(s_f/\tilde k(t-1,t)\le r^{16}\,2^{-p}\).
This is~(a). A node \(z\) is entered through a label of the date
\(t-1\), which the upper part visits from \(o\) with probability at
most \(1/\tilde k(i,t-1)\le1/k(i,t-1)\). This is~(b). A tree that
follows is an answer that the call has kept, or a part of one, and
all its states have the bound of an answer from a later time, or
that of an answer \(P'\) of \cref{sec:reuse}; both are at
most \(1/k\), which gives~(c). And~(d) is the factor \(\frac1{16}\) in
the two lemmas.

So a join returns a tree of the form \eqref{eq:tree-form}. In \(U\)
and in the trees that follow nothing has changed, and for the rows
of the date \(t\) the bound is~(i). Every path of the new answer is
a path of the old one, so the bounds on the costs are kept. At the
nodes of \(U\) the bound on the visits holds with the factor
\(\frac18\) for the labels from the date \(t\) on, by~(ii), and as
before for the earlier labels. This is within the reserve of
\cref{sec:calls}, which is at least \(1/e\). So the reserve of an
answer is spent by the reduction of \cref{sec:reuse} alone. The
join uses the room that the upper parts have.

The choice is made once, when the short search has returned and
before the answer is handed on or enters a price. The short search
asked its answers to obey its internal vectors on average only
(\cref{sec:short-setting}), and the choice can change such an
average. This does no harm: those vectors have served their purpose
when the short search returns, and the vectors of the caller are
obeyed on every path.

The work of a join is polynomial in \(n\) and \(m\). The
distribution of the short search may be given by a diagram of size
\(m^{O(1)}n^{O(\sqrt N)}\), but \(U\) has polynomial size, and
writing it out reads only the rows of its own nodes. A call makes
at most one join, so this multiplies no number of calls and does
not change the count of \cref{sec:counting}.

\subsection{The length of the numbers}\label{sec:exact}

The algorithms of this part compute with rational numbers. A
number that is stored is rounded in one place only, when a ceiling
is raised by \eqref{eq:public}; and a join gives the rows of its
last date new probabilities (\cref{lem:size}). (A trial also rounds
prices for its search of routes, in \cref{sec:ceilings}, and does
not keep the rounded values.) A sum or a product of \(j\) rational
numbers of at most \(b\) bits each has \(O(jb)\) bits. So lengths
add, and what has to be excluded is a long chain in which every
number is computed from many numbers of the kind before it.

\emph{Probabilities.} In every answer that a call of the main
recursion returns, the probabilities of a row are proportional to
the numbers \(2^{-p}\) of its transitions. A step of
\cref{alg:step} makes such a row, since \(1/k(s,t)=r^{\nu}2^{-p}\).
A join makes such rows at its last date (\cref{lem:size}). And
deleting members of a row and dividing by the sum of the others
keeps the row so. Hence a row consists of quotients of integers
with \(O(L^2)\) bits. As the trees have polynomial size, the
probability with which an answer visits a label has polynomially
many bits.

\emph{Capacities.} A capacity is one, or it is read off a ceiling
by \eqref{eq:edge}, or it is four times the increase of a price in
\cref{lem:stop-gate}. The weights of the passes in
\cref{sec:records} are read off ceilings as well. A ceiling is an
integer multiple of \(\omega_1^2\) below a polynomial bound, so
the capacities and weights of the first two kinds have \(O(L^2)\)
bits, whatever the tests before them did. This is what the rounding
in \eqref{eq:public} is for. A ceiling is a product with one factor
for every full test of its bin, and the factor contains the
capacity of that test, which is read off a ceiling of a lower
level. Without the rounding the length of a ceiling could therefore
grow by a factor of up to the number of nodes of a bin at every
level, and there are more than \(N\) levels.

\emph{Prices.} A price, a toll or a ceiling starts at \(\omega_0\)
or \(\omega_1\) and is multiplied polynomially often, by a factor
\(1+x\). Here \(x\) is a load of an answer, a multiple of it as in
\eqref{eq:private}, an average of at most \(A\) loads times a
capacity as in \eqref{eq:public}, the weight of a paid walk or of a
purchase to a tag, or one. The number of factors is at most the
number of ends for a step of \cref{alg:step}, the number
\(A\le n^{5000}\) of trials for a test, the number of nodes of a
bin for a ceiling, and the number of probes for a marked search or
for a cell of a covered call. The weights of the walks in
\cref{sec:short-probes} are sums and differences of polynomially
many prices of other vectors, which are complete when the walks are
paid. So the length of a price, a toll or a ceiling is polynomial
in \(n\), in \(m\) and in the lengths of the loads that enter. The
answers of the fast search are trees of the form
\eqref{eq:tree-form}, whose loads have polynomially many bits.
Hence so have its prices, tolls and ceilings, and the capacities of
\cref{lem:stop-gate}. The prices of \cref{sec:batches} are products
of polynomially many factors \(1+\nu_y/C_{\rm vis}\) in the same
way, and a search is given them as they are.

\emph{The prices of a join.} The prices in the proof of
\cref{lem:size} start at a power of two with fewer than
\(r^{50}\le n\) bits. Each is multiplied polynomially often by a
factor \(1+(X_\alpha-\mu_\alpha)/32\), in which the two numbers are
computed from rates and from the probabilities of \(U\), of the
rows and of the trees. So these prices have polynomially many
bits. They decide which transitions are chosen, and nothing else of
them is kept.

\emph{Inside a short search} the answers are diagrams, in which
states are shared and which need not be small, and a purchase to a
tag is chosen with a probability proportional to the capacity of
the tag (\cref{sec:upper}). No price enters the probabilities of
such a diagram: its rows are proportional to numbers
\(1/\tilde k\) and \(s_f/\tilde k\). A path uses a row at most once, so the product
of common denominators of the rows is one for the probabilities of
all paths. So the same count gives numbers whose length is
polynomial in \(n\), in \(m\) and in the size of the diagrams, and
this is how \cref{sec:short-time} counts the work of a call.

\emph{Logarithms.} The estimates on loads
(\cref{lem:prices,lem:ceilings}) used that the logarithm of the
ratio of the last to the first value of a price is \(O(L^2)\).
This holds because the prices themselves are bounded, in the proof
of \cref{lem:prices}(ii) and by the first parts of
\cref{lem:ceilings}, and the rates are at most
\(2^{O(L)}\,m\).

\section{The short search}\label{sec:short-search}

It remains to prove \cref{lem:short-search}: to reach tags on a
given purchase at most \(W\) purchases away. The step of
\cref{alg:step} would do this, but it chooses among all buyers at
every date, and such a choice can be afforded on \(O(G)\) dates
only, while \(W\) is of the order of \(G^{3/2}\). What can be
afforded at every date is a choice among \(r^{O(B)}\) possibilities:
over \(W\) dates this adds \(O(WB/N)=O(\sqrt N)\) to the exponent.

The short search rests on three ideas.
\begin{itemize}
\item \emph{Prepare once, use at many prices.} The cells are
divided into bands of \(G\) units of progress. When the search
first enters a band, it tries all buyers of the later cells of
the band one by one and keeps the outcome. A branch enters
\(O(1+N/G)\) bands, so a factor \(n^{O(1)}\) at each entry can
be afforded.
\item \emph{A trial that failed is kept with all its buyers.} A
trial tries a set of buyers at the same prices. If all of them
fail, later calls can treat them as one: a call for the whole set
may return an answer from any of them, and its failure counts for
each. A few such sets will be shown to cover all buyers within
reach.
\item \emph{The prices of a failure show where to look.} A path of
a comparison from one of these buyers was either cheap at the old
prices, and then the old failure accounts for it; or it has a
purchase that is expensive in them. Then the old prices point to
gates of that purchase, and the search can probe there, although
the new answer need not obey the old prices.
\end{itemize}
The tools are those of the main recursion at a smaller scale: the
tests with private prices and ceilings of \cref{sec:ceilings}
prepare the records, and the probes and paid walks of
\cref{sec:probes} follow the old prices. This section sets up the
search and proves the lemma on the records
(\cref{sec:short-setting,sec:records,sec:fresh-covered}). The
probes, the bound on the prices that
are added, the failure and the running time follow in
\crefrange{sec:short-probes}{sec:short-time}. The last subsection
proves \cref{lem:exits}, in which the same search does not stop at
tags but hands a path over where it leaves a given set of cells.

\subsection{The setting}\label{sec:short-setting}

Fix the input of \cref{lem:short-search}: a state at a time
\(s_0\), a date \(H'\le s_0+W\), tags \(f\) with capacities \(s_f\)
on the purchases of date \(H'\), and a price vector \(c\). All
paths of this section stop at the tags. For a label \(y\) let
\(\operatorname{cap}(y)=1\) if \(y\) is a gate label and
\(\operatorname{cap}(y)=s_f\) if \(y\) is the tag \(f\). The rate is
\(\tilde k(i,j)=K(i,j)\,r^{-16(j-i)}\) throughout, also in the
loads: for a distribution \(P\) on paths from a state at time \(t\),
\[
     h_y(P)=\frac{\tilde k(t,j)\,P[y]}{\operatorname{cap}(y)}
\]
for a label \(y\) of a date \(j>t\), where \(P[y]\) is the
probability of visiting the gate or of stopping at the tag.

\paragraph{Two kinds of prices.}
The vector \(c\) of the input is the \emph{external} one. The
search itself adds price vectors, as every search of this part
does; they are \emph{internal}. The two are treated differently. A
path found must be cheap in \(c\) on every purchase, because the
caller joins paths inside purchases (\cref{sec:probes}). The
internal vectors need only be obeyed on average. The short search
attaches continuations at buyers only, and a bound on an expected
cost survives when it is averaged over the buyer at which a
continuation begins.

\begin{definition}[Short answer]\label{def:short-answer}
A \emph{short answer} from a state \(h\) at a time \(s\), with
respect to a list \(\mathcal V\) of internal vectors, is a
distribution on the paths from \(h\) that stop at the tags, given
by a diagram, such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=0pt,topsep=2pt]
\item \(h_y\le1\) for the loads from every state of the diagram,
that is, a gate label of a date \(j\) is visited from a state at
time \(i\) with probability at most \(1/\tilde k(i,j)\), and the
path stops at a tag \(f\) with probability at most
\(s_f/\tilde k(i,H')\);
\item every purchase of a path costs at most \(32(H+2)\) in \(c\);
\item for every vector of \(\mathcal V\) and every date \(j>s\),
the purchase of date \(j\) has an expected cost of at most
\(32(H+2)\).
\end{enumerate}
\end{definition}

For an empty list these are the bounds on visits and on costs of
\cref{lem:short-search}(i). Its lower bound on the probability of a
purchase comes from the way in which the answers are built
(\cref{sec:upper}).

\paragraph{Short stretches, and bands.}
A part of a path of at most \(G\) purchases can be found by steps
of \cref{alg:step} alone, at a cost of \(O(G)=O(\sqrt N)\) in the
exponent. This will be work inside one call of the search, which
makes no further calls, so its cost is not multiplied along a
branch. The cells are
divided into \emph{bands}: the cell \((t,D)\) lies in the band
with the number \(\lfloor D/(uG)\rfloor\). So \(D(v,t)<uG\) and
\(K(v,t)<r^G\) between two cells of one band.

\subsection{The records of a band}\label{sec:records}

Suppose that a call at a state at time \(v\) is the first on its
branch in the band of its cell. The price list of this call,
the vector \(c\) and its internal vectors, are the \emph{fixed
prices} of the band. Before it does anything else, the call
\emph{prepares} the band: for every later cell of the band
that is in reach of its own cell and in which a purchase can end at
a home, in the order of decreasing \(D\), it makes the records
described now. A cell that is prepared
later can use the records of the cells prepared before, which are
the cells that can follow it.

Fix such a cell, of a date \(t\), and let
\[
     A_t=r^{2(t-v)}\,\tilde k(v,t)\;\le\;r^{G}
     \qquad\text{and}\qquad D_{\rm c}=r^{16B} .
\]
The gates of a purchase in this cell are homes, and we identify a
home with its owner.

\paragraph{Tests at the homes.}
A \emph{test} at a home \(x\) of the cell is a test in the sense of
\cref{sec:ceilings}, with one index, with \(A=A_{aj}=A_t\)
successes for a full test, with the divisor \(D_{\rm c}\), and with
a \emph{weight} \(0\le a_x\le1\) in the place of the capacity in
\eqref{eq:public}. Its private prices \(w_y\) are on the other
homes of the cell and on the labels and tags of all later dates. A
trial takes the ends that a route from \(x\) reaches with a cost of
at most \(2J+1\) in the fixed prices and of at most one in the
private prices, not counting \(x\). The set is computed as in
\cref{sec:ceilings}, so the route to an end that is taken may cost
up to two in the private prices. From each of these ends the trial
makes a call of the short search for this one buyer (a \emph{fresh}
call, \cref{sec:fresh-covered}), with the fixed prices and one more
internal vector, the vector
\((\tilde k(t,j)\,w_y/\operatorname{cap}(y))\) on the later labels.
The first call that returns gives a continuation: the route and the
short answer. Its loads are one on the homes of the route after
\(x\), and \(h_y\) of the answer on the later labels. By~(iii) of
\cref{def:short-answer} the continuation has
\(\sum_yw_yh_y\le2+32(H+2)J\le C_0\). So \cref{lem:ceilings} holds
for these tests, the tests of one pass, defined below, being a bin
whose capacity is the sum of the weights. If all calls of a trial
fail, the test ends, and it keeps the \emph{group} of the trial:
the set of the ends that were tried, with the private prices at
that moment.

\paragraph{Passes.}
The tests of the cell are made in \(q\) \emph{passes}. In the first
pass every home has the weight one. Every pass starts all private
prices and ceilings afresh. The weights of the next pass are read
off the ceilings at the end of the pass:
\(a'_y=\min\{1,\bar w_y\}\) for the homes \(y\) of the cell. If
\(V\) is the sum of the weights of a pass, \cref{lem:ceilings}(ii)
gives
\[
      \sum_ya'_y\;\le\;\frac{2\,C_0V}{D_{\rm c}}+\mathrm{err} .
\]
At first \(V\le n\). Since \(2C_0\le r\), and since
\(D_{\rm c}^{\,q}=r^{16Bq}\) with \(Bq=8q^4\ge8N\) and
\(r^N\ge n\),
\begin{equation}\label{eq:last-pass}
   \text{the ceilings at the end of the last pass add up to less
   than }\tfrac14\text{ on the homes of the cell.}
\end{equation}
One pass would not do this: \(D_{\rm c}\) may be much smaller than
\(n\).

Besides the passes there is, at every home, one test without any
ceiling; we call these tests pass zero. And for the buyer of every
home there is one more test without ceilings in which every trial
makes a single call, from this buyer, with prices on the later
labels only. Its outcome is the \emph{record of that buyer}.

The preparation of a band makes \(n^{O(1)}\) fresh calls. The
number of cells is polynomial in \(L\), a cell has at most \(n\)
homes, a home \(q+2\) tests, a test at most \(r^G+1\) trials, and a
trial makes at most \(n\) calls; and \(r^G\le r^{4N}=n^{O(1)}\).

\paragraph{When a record is used.}
A record is made at the fixed prices and used later, by a call
whose list is longer. Consider such a use, at a home \(z\) of the
cell. Let \(c^0_x\) be the sum of the fixed prices of a home \(x\)
of the cell. Let \(c^+_x\) be the sum of the prices that have been
added on \(x\) since, the toll of the present call included, and
\(F_y\) the sum of the prices added on a later label \(y\), the
vector that the present call would pass on included. We shall prove
in \cref{sec:budget} that at every use
\begin{equation}\label{eq:budget}
   \sum_xc^+_x+\sum_{j>t}\sum_y
     \frac{\operatorname{cap}(y)\,F_y}{\tilde k(t,j)}
   \;\le\;\frac{A_t}{100\,E} ,
\end{equation}
the sums being over the homes \(x\) of the cell and the labels
\(y\) of the date \(j\) that are in reach of the cell. The first
sum is the new price of the cell. In the second, \(\operatorname{cap}(y)/\tilde k(t,j)\) is the
largest probability with which a continuation may visit \(y\). So
each term is the most that \(y\) can add to an expected cost, which
is why the terms can be added.
Let \(R_z\) be the set of the ends that a route from \(z\) reaches
at a cost of at most \(2J+1\) in \(c^0+c^+\), \(z\) and the end
included.

\begin{lemma}[Using the records]\label{lem:records}
Suppose that \eqref{eq:budget} holds. Then the records of the cell
give, without any call, one of the following.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item A route from \(z\) to an end that costs at most \(4J+3\) in
\(c^0+c^+\), and a short answer from that end with respect to the
present list.
\item At most \(r^{20B}\) sets of ends that cover \(R_z\). Each of
them is part of the group of a trial that failed: fresh calls were
made from all its members, with the fixed prices and one common
further vector, and all of them failed.
\end{enumerate}
For a single end named in advance, its record gives a short answer
from it with respect to the present list, or a fresh call from it
that failed.
\end{lemma}

The proof takes the rest of this subsection.

\paragraph{Using a continuation again.}
A continuation stored at a home \(x\), with its route and its
answer \(P\), is \emph{usable} if the route costs at most one in
\(c^+\) together with the expected cost of \(P\) in \(F\); in other
words, if
\(\sum c^+_yh_y+\sum F_y\operatorname{cap}(y)h_y/\tilde k(t,j)\le1\)
for its loads. Then \(P\) is a short answer with respect to the
present list: it was one for the fixed prices, each added vector
costs it at most one on average, and its probabilities are what
they were. If \(x\in R_z\), a route from \(z\) to \(x\) followed by
the stored route costs at most \((2J+1)+(2J+1)+1\) in
\(c^0+c^+\). This is outcome~(1).

Consider a full test at \(x\). The average of the left side over
its \(A_t\) continuations is the same expression with the loads
\(\bar h_{xy}\) of the mixture, and
\(\bar h_{xy}\le E/A_t+g_{xy}\) by \cref{lem:ceilings}(iii). By
\eqref{eq:budget} the first term contributes at most \(1/100\).
This is the situation of \eqref{eq:two-readings}: the prices
\(\zeta\) are the terms of \eqref{eq:budget}, the private term is
\(\phi_y=E/A_t\), and a full test whose mixture costs at most one
has a usable continuation. So:
\begin{itemize}
\item A full test without ceilings has a usable continuation, since
there \(g=0\). This also proves the last statement of the lemma.
\item In one pass, the homes of \(R_z\) whose test is full and has
no usable continuation have a total weight of at most
\(D_{\rm c}A_t\). This is the backward reading
\eqref{eq:expensive-weight} with the weights \(a_x\) of the pass,
\(\vartheta=1\), and \(\bar g=E\,D_{\rm c}\) from
\cref{lem:ceilings}(iii): by \eqref{eq:budget} the weight is at
most \(E\,D_{\rm c}\cdot\frac{A_t}{100E}\cdot\frac{100}{99}
=D_{\rm c}A_t/99\).
\end{itemize}

\paragraph{Covering the ends.}
Suppose that no continuation stored at a home of \(R_z\) is
usable. Then the tests of pass zero have failed at all homes of
\(R_z\). Take the groups of all tests that failed at homes of
\(R_z\), in all passes, intersect them with \(R_z\), and choose
among these sets greedily: always one that contains the largest
number of ends not yet covered. We show that this takes at most
\(r^{20B}\) sets.

Let \(U\) be the set of the ends not yet covered at some moment,
and let \(M\) be the largest number of them in one of the sets. It
suffices to show that
\begin{equation}\label{eq:cover}
        |U|\;\le\;r^{18B}\,M ,
\end{equation}
because then every choice removes at least the fraction
\(r^{-18B}\) of what is left, and \(r^{18B}\ln(2n)<r^{20B}\).

For each \(p\in U\) fix a route from \(z\) to \(p\) that costs at
most \(2J+1\) in \(c^0+c^+\); its homes lie in \(R_z\). If the test
of pass zero at \(z\) did not try \(p\), then the private prices of
that test are high on the route. We want to go on counting at the
homes where they are high, with the tests of the next pass. The
obstacle is that some of those tests are full. The following
quantity shows on which part of a route the full tests do little
harm. For a home \(x\in R_z\) let \(e_x\) be the sum of its weights
over the passes in which its test was full. By the second item
above,
\[
       \sum_{x}e_x\;\le\;q\,D_{\rm c}A_t .
\]
Let \(N_x\) be the number of the chosen routes through \(x\) on
which the homes \emph{strictly after} \(x\) have \(e\)-weights that
add up to less than \(\frac12\). We say that these routes are
counted at \(x\). A route that is counted at \(x\) is counted at
every later home of it. And
\begin{equation}\label{eq:cover-split}
       |U|\;\le\;N_z+2\sum_xe_xN_x .
\end{equation}
Indeed a route that is not counted at \(z\) has a shortest final
part of \(e\)-weight at least \(\frac12\), and it is counted at
every home of that part.

Now consider a home \(x\) whose test failed in a pass
\(0\le i\le q\). Let \(\pi_{xy}\) be the private price of a home
\(y\) of the cell at the end of that test, or one if that is
smaller, and \(\pi_{xx}=0\). Then
\(\sum_y\pi_{xy}\le C_0A_t+1\) by \cref{lem:ceilings}(i), and for
\(i<q\) the number \(\pi_{xy}\) is at most the weight of \(y\) in
the pass \(i+1\). Take a route that is counted at \(x\). Its part
after \(x\) costs at most \(2J+1\) in the fixed prices. So either
its end is in the group of the test, or its homes after \(x\) have
\(\pi\)-prices that add up to at least one.
\begin{itemize}
\item For \(i=q\) the second case does not occur, by
\eqref{eq:last-pass}. So all routes counted at \(x\) end in one
group, and \(N_x\le M\).
\item For \(i<q\), the homes after \(x\) whose test is full in the
pass \(i+1\) carry less than \(\frac12\) of this price, because
the route is counted at \(x\). So at least \(\frac12\) lies on
homes whose test failed in the pass \(i+1\), and the route is
counted at each of them. Hence
\[
     N_x\;\le\;M+2\sum_y\pi_{xy}N_y ,
\]
the sum being over the homes \(y\) whose test failed in the pass
\(i+1\).
\end{itemize}
Going back from the last pass, \(N_x\le(3+2C_0A_t)^{q}M\) for every
home whose test failed in pass zero, that is, for every home of
\(R_z\). With \eqref{eq:cover-split},
\[
   |U|\;\le\;(1+2q\,D_{\rm c}A_t)\,(3+2C_0A_t)^{q}\,M
   \;\le\;r^{18B}M ,
\]
since \(A_t\le r^G\), \(qG=B/8\) and \(D_{\rm c}=r^{16B}\). This is
\eqref{eq:cover}, and \cref{lem:records} is proved. \qed

In outcome~(2) the search makes one call for each of the sets, a
\emph{covered} call, and stops at the first that returns. An answer
that is returned starts at an end of \(R_z\), and a failure counts
for every member of the set.

\subsection{Fresh and covered calls}\label{sec:fresh-covered}

The short search has two kinds of call. Both are made for a list
of price vectors that contains \(c\), and both first look at the
number of purchases up to \(H'\): if it is at most \(G\), the
call is answered by steps of \cref{alg:step} alone (\cref{sec:upper}).

\paragraph{A fresh call} is made for one buyer, at a state \(h\).
If it is the first call on its branch in the band of its cell,
it prepares the band. Then it makes one step of
\cref{alg:step}, with the rate \(\tilde k\), that is, with
\(\nu=16\), and with the limit \(b=2J+1\). The step needs a
continuation from the buyer of every end that it scans.
\begin{itemize}
\item If the cell of the end lies in the same band, the record
of that buyer is used: by \cref{lem:records} it gives a short
answer, or a fresh call from this buyer that failed, and then a
covered call is made for this buyer alone.
\item If the cell lies in a later band, a fresh call is made.
\end{itemize}
The trials of a preparation make fresh calls of this kind. Such a
call starts in the cell that is being prepared, and the ends that
its step scans lie in cells that were prepared before. So the
records that it needs exist. A fresh call chooses among all ends.
This can be afforded because fresh calls occur only at the start,
in a preparation, and where a branch enters a new band.

\paragraph{A covered call} is made for a set of buyers in one
cell, all of which were tried by one trial that failed, with the
fixed prices of the band and one further vector \(w^0\). The
fixed prices are still in the list. The vector \(w^0\) is not, and
its part has changed. A path of a comparison from one of the
buyers that is cheap in \(w^0\) as well is accounted for by the
call that failed before. Every other path has a purchase that
costs more than one in \(w^0\). So \(w^0\) is used as a
\emph{supply}: it shows gates at which such a path may be met,
and the search probes there. The answer that is found in this way
is not asked to be cheap in \(w^0\).

A probe that fails leaves a vector of the same kind. So the dates
are treated in their order. A covered call at a time \(s\) treats
the dates \(t=s+1,\ldots,s+G\). For each of them it keeps one
vector \(w^t\) on the later labels, raised by
\eqref{eq:price-update} with the rate \(\tilde k\) whenever a probe
of that date succeeds. The supply of a home \(z\) in a cell of the
date \(t\) is
\[
     \lambda_z\;=\;w^0_z+\sum_{s<a<t}w^a_z ,
\]
with the final values of the vectors of the earlier dates. A
purchase is \emph{supplied} if its homes have supplies that add up
to at least one. The aim is to account for every supplied purchase
of a comparison without probing at every home that has a positive
supply. How the probes are chosen, and what they cost, is the
subject of the next subsection.

\subsection{The probes of a covered call}\label{sec:short-probes}

From here on the list \(\mathcal W\) of a call consists of \(c\)
and of internal vectors. Every call hands exactly one new vector to
a call that it makes, and the times of the calls on a branch
increase. So a list has at most \(J=H+1\) vectors here. In the
second form of the search (\cref{sec:exits}) the list of the first
call has up to \(v+1\) vectors already, and a list at a time \(s\)
has at most \(s+1\) (\cref{sec:work}). We use only the bound
\(2J\): a purchase that is cheap in \(\mathcal W\) has an inherited
cost of at most \(2J\). A short answer with respect to \(\mathcal W\) is one with
respect to the internal vectors of \(\mathcal W\).

\paragraph{Mass.}
\Cref{sec:prices} dealt with paths that end at free resources. Here
a path stops at a tag, and a tag \(f\) has the allowance
\(s_f/\tilde k\) where a gate has \(1/\tilde k\). For prices \(F\)
on the labels of a date \(j\), and a cell of an earlier date
\(i\), let
\begin{equation}\label{eq:mass}
   \|F\|_i=\sum_y\frac{\operatorname{cap}(y)\,F_y}{\tilde k(i,j)}
\end{equation}
over the labels of date \(j\) in reach of the cell. We call this
the \emph{mass} of \(F\) at the date \(j\), seen from the cell.
Seen from a cell of a time \(t\) on the way it is at most
\(\tilde k(i,t)\,\|F\|_i\). Mass is the right measure for two
reasons. A comparison from a state in the cell, with the numerator
\(\kappa\) at gates and \(\kappa s_f\) at tags, visits \(y\) with
probability at most \(\kappa\operatorname{cap}(y)/K(i,j)\), so
\begin{equation}\label{eq:mass-cost}
   \text{its purchase of date }j\text{ has an expected cost of at
   most }\kappa\,r^{-16(j-i)}\,\|F\|_i\text{ in }F .
\end{equation}
And \cref{lem:prices} holds for the loads of
\cref{sec:short-setting} with the mass on the left of~(i): when an
answer \(P\) from a state at a time \(t\) is kept, the mass of
\(w\) at a later date, seen from a cell of an earlier time \(s\),
grows by \(\sum_yw_yP[y]/\tilde k(s,t)\le C_0/\tilde k(s,t)\).
Part~(ii) holds as it stands. In its proof the rate \(k_{\max}\) is
divided by \(\operatorname{cap}(y)\), and the capacities are at
least \((2nm)^{-10^4}\) by the assumption of
\cref{lem:short-search}, so the logarithm of the bound on the price
is still \(O(L^2)\).

\paragraph{The rounds.}
Consider a covered call at a time \(s\), for a set \(X\) of buyers
with a list \(\mathcal W\) and a supply \(w^0\), and suppose that
more than \(G\) purchases are left. The dates
\(t=s+1,\ldots,s+G\) are its \emph{window}. The call treats the
cells of the window that are in reach of its own cell, date by
date. Take such a cell, of the date \(t\),
and let \(S=\sum_z\lambda_z\) over its homes. If \(S<1\), no
purchase in the cell is supplied, and the cell is skipped.
Otherwise the call keeps a toll \(\pi\) on the labels of the cell,
which starts at \(\omega_0\), and for every home a \emph{residual
supply}, which starts at \(\lambda_z\). The \emph{distance} from a
home \(x\) to a home \(y\) is the smallest cost of a route from
\(x\) to \(y\), both included, in the inherited prices and the toll
together. The work in the cell is done in rounds. In a round:
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2.2em,itemsep=1pt,topsep=2pt]
\item A home \(x\) is \emph{available} if the homes at a distance
of at most \(2J+1\) \emph{to} \(x\) have residual supplies that add
up to at least \(\frac14\).
\item For every end \(p\) let \(A_p\) be the set of the available
homes at a distance of at most \(2J+1\) to \(p\). The set is
\emph{kept} if the supplies \(\lambda_x\) of its homes add up to at
least \(\frac12\).
\item Homes are chosen greedily until every set that is kept
contains one of them: always a home that lies in the largest
number of sets not yet hit.
\item At the chosen homes \emph{probes} are made, one after the
other, until one succeeds.
\end{enumerate}
The weights \(2\lambda_x\) give every set that is kept at least
one, and they add up to \(2S\). So some home lies in at least the
fraction \(1/(2S)\) of the sets not yet hit, and at most
\(2S\ln n+1\) homes are chosen.

A probe at a home \(x\) looks for a route from \(x\) to an end
\(p\) and for a short answer from \(p\) with respect to
\(\mathcal W+w^t\).
\begin{itemize}
\item If the cell lies in the band of the call, the probe applies
\cref{lem:records} at \(x\). In outcome~(1) it has succeeded. In
outcome~(2) it makes a covered call at the time \(t\) for each of
the sets, with the list \(\mathcal W+w^t\), and with the further
vector of the trial that failed as the supply. It succeeds with
the first of these calls that returns.
\item Otherwise the probe makes a fresh call, with the list
\(\mathcal W+w^t\), from every end at a distance of at most
\(2J+1\) from \(x\), and it succeeds with the first that returns.
\end{itemize}
Neither the toll nor the supply is handed on. In each case the
route from \(x\) to \(p\) costs at most \(4J+3\) in the inherited
prices and the toll.

After a success at \(x\), with the end \(p\) and the answer \(P\),
a residual supply of \(\frac14\) in all is debited at homes at a
distance of at most \(2J+1\) to \(x\); this is possible because
\(x\) is available. For each of these homes \(z\), with the amount
\(a'\) debited there, a cheapest route from \(z\) to \(x\) followed
by the route from \(x\) to \(p\) is paid as a walk of the weight
\(a'\): the toll of every gate is multiplied by one plus the weight
of the new walks through it. A walk costs at most
\((2J+1)+(4J+3)\le10J\) when it is paid. The pair \((p,P)\) is
kept as a \emph{stop}, the vector \(w^t\) is raised by
\eqref{eq:price-update}, and a new round begins. The work in the
cell ends with a round in which no probe succeeds. Every success
debits a quarter, so a cell has at most \(4S\) successes and at
most \((4S+1)(2S\ln n+1)\) probes.

The supply pays for the successes: a probe is made only where a
quarter of unspent supply is within reach, and a success spends
it. This keeps the number of probes small. On the other hand, a
purchase whose supply is mostly unspent has available homes, and
then the set of its end has been hit by a probe that failed. The
next lemma says this precisely. \Cref{alg:covered} shows the whole
call; its last step is the subject of \cref{sec:upper}.

\begin{algorithm}[t]
\caption{A covered call at time \(s\), for a set \(X\) of buyers
with a list \(\mathcal W\) and a supply \(w^0\); more than \(G\)
purchases are left}\label{alg:covered}
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=2pt]
\item For \(t=s+1,\ldots,s+G\), start \(w^t\) at \(\omega_0\).
For every cell of the date \(t\) with a supply of \(S\ge1\), start
the toll at \(\omega_0\) and the residual supplies at
\(\lambda_z\), and repeat:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=0pt,topsep=0pt]
  \item Find the available homes and the sets \(A_p\) that are
  kept, and choose homes that hit all of them.
  \item Probe at the chosen homes: by \cref{lem:records} and
  covered calls in the band of the call, by fresh calls beyond it.
  If no probe succeeds, the cell is finished.
  \item At the first success, at a home \(x\) with an end \(p\) and
  an answer \(P\): debit \(\frac14\) around \(x\), pay the walks,
  keep the stop \((p,P)\), and raise \(w^t\).
  \end{enumerate}
\item For every buyer of \(X\) and every date \(t\) of the window,
compute an upper part to the stops of the date \(t\)
(\cref{sec:upper}). At the first that is found, attach at every
stop an answer that was kept there, and return.
\end{enumerate}
The call fails if step~2 fails throughout.
\end{algorithm}

\begin{lemma}[Supplied purchases]\label{lem:supplied}
Let the probes of a covered call be finished, and let \(e\) be a
purchase of a comparison in a cell of a date \(t\) of the window.
Suppose that \(e\) is cheap in \(\mathcal W\) and supplied. Then
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item \(e\) is stoppable in the sense of \cref{lem:stop-buyer},
for the walks paid in the cell and \(\tau=\frac14\): its toll is
more than one at the end, or walks of a total weight of at least
\(\frac14\) start at its homes; or
\item the end of \(e\) belongs to a set for which a call of a
probe at the date \(t\) failed: a covered call for a set that
contains the end, or a fresh call from the end, with the list
\(\mathcal W+w^t\) of that moment.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose that~(1) fails (\cref{fig:supplied}). Then the toll of
\(e\) is at most one at the end, hence at every moment, and \(e\)
costs at most \(2J+1\) in the inherited prices and the toll
together. The walks that start at homes of \(e\) weigh less than
\(\frac14\) in all, and their weight is the supply that was
debited at the homes of \(e\).

Take the shortest final part of \(e\) whose homes have supplies
\(\lambda\) that add up to at least \(\frac12\); there is one,
because \(e\) is supplied. Let \(x\) be a home of this part. The
homes of \(e\) after \(x\) have supplies of less than \(\frac12\)
in all. So those up to \(x\) have more than \(\frac12\), of which
less than \(\frac14\) was debited, and along \(e\) they are at a
distance of at most \(2J+1\) to \(x\). Hence \(x\) is available, in
every round. Along \(e\) it is at a distance of at most \(2J+1\) to
the end \(p\) of \(e\). So the whole final part lies in \(A_p\),
and \(A_p\) was kept in every round.

In the last round a home \(x'\) of \(A_p\) was chosen, and the
probe at \(x'\) failed. The end \(p\) is at a distance of at most
\(2J+1\) from \(x'\). In a cell of the band this says that
\(p\in R_{x'}\). So \(p\) belongs to one of the sets of
\cref{lem:records}(2), and the covered call for this set failed.
In a cell beyond the band a fresh call was made from \(p\), and it
failed.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    gt/.style={draw=navy,fill=white,minimum size=5.5pt,inner sep=0pt},
    hm/.style={draw=navy,fill=navy,minimum size=5.5pt,inner sep=0pt},
    pr/.style={draw=rust,fill=white,line width=.8pt,minimum size=7pt,inner sep=0pt},
    sup/.style={draw=navy,fill=hair!60,line width=.4pt},
    deb/.style={draw=navy,fill=rust!55,line width=.4pt},
    cp/.style={slate,line width=.5pt,-{Stealth[length=1.8mm]}},
    rr/.style={rust,line width=.8pt,-{Stealth[length=2mm]}},
    lab/.style={font=\footnotesize,inner sep=2pt}]
  \foreach \x/\n in {0/a,1.5/b,3/c,4.5/d,6/e,7.5/f}
     {\node[gt] (\n) at (\x,0) {};}
  \node[hm] (p) at (9,0) {};
  \draw[cp] (a)--(b); \draw[cp] (b)--(c); \draw[cp] (c)--(d);
  \draw[cp] (d)--(e); \draw[cp] (e)--(f); \draw[cp] (f)--(p);
  \foreach \x/\h in {0/.45,1.5/.25,3/.6,4.5/.2,6/.35,7.5/.3,9/.15}
     {\draw[sup] (\x-.18,.3) rectangle (\x+.18,.3+\h);}
  \draw[deb] (-.18,.3) rectangle (.18,.44);
  \draw[deb] (2.82,.3) rectangle (3.18,.39);
  \draw[slate,line width=.5pt] (5.7,-.3)--(5.7,-.42)--(9.3,-.42)--(9.3,-.3);
  \node[lab,anchor=north east] at (9.35,-.45)
      {shortest final part with a supply of at least \(\frac12\)};
  \node[pr] (xp) at (10.5,-1.15) {};
  \draw[rr] (xp) .. controls (10.3,-.45) and (9.8,-.1) .. (p);
  \node[lab,anchor=north] at (10.5,-1.3) {a chosen home \(x'\) of \(A_p\)};
  \node[lab,anchor=west] at (10.5,-.5) {at most \(2J+1\)};
  \node[lab,anchor=south] at (9,.5) {\(p\)};
  \node[lab,anchor=east] at (-.45,0) {the purchase \(e\)};
  \node[lab,anchor=east] at (-.45,.5) {supplies};
\end{tikzpicture}
\caption{A supplied purchase that cannot stop. The bars are the
supplies of its homes, and the dark parts were debited: less than
a quarter in all. Every home of the shortest final part with a
supply of at least \(\frac12\) is available and close to the end
\(p\), so the set \(A_p\) was kept in every round. In the last
round it was hit by a chosen home \(x'\), which need not lie on the
purchase, and the probe at \(x'\) failed for a set of ends that
contains \(p\).}\label{fig:supplied}
\end{figure}

\paragraph{Stops for the purchases that can stop.}
The walks of a cell are paid as \cref{lem:stop-buyer} requires:
those of one success weigh \(\frac14\) together, and each costs at
most \(C_2=10J\) when it is paid. So in a comparison with the
numerator \(\kappa\) the purchases with~(1) can be rerouted, each
along a paid walk to the end of the walk, which is a stop. A new
route has an inherited cost of at most \(2J+10J=12J\). And below
every initial part of \(i<t\) purchases every label of the cell,
the ends included, is visited with probability at most
\begin{equation}\label{eq:kappa-prime}
     \frac{\kappa'}{K(i,t)},\qquad\text{where}\qquad
     \kappa'=\kappa\,\bigl(1+(20J+4)E\bigr) .
\end{equation}

\subsection{Reaching the stops}\label{sec:upper}

The stops of a covered call are at most \(G\) purchases away. So
they can be reached by steps of \cref{alg:step}, one for every
purchase, which costs \(O(G)\) in the exponent. The same
computation is the base case of both kinds of call, with the tags
of the input in the place of the stops.

\paragraph{Steps towards tags.}
At the date \(H'\) a step scans the tags in the place of the ends,
each tag once. A purchase to a tag \(f\) is a route to the gate of
\(f\), and its cost includes the price of \(f\). If it is kept, it
is kept in the \emph{amount} \(s_f\): it adds \(s_f/k(s,H')\) to
the counter \(\Theta\), it is chosen with the corresponding
probability, and the
tolls on its gates are multiplied by \(1+s_f\) and not by two.
Then \cref{lem:one-purchase} holds with the factor
\(\operatorname{cap}(y)\) on the right of the bound in~(a), with
the factor \(s_f\) in the probability of a purchase to a tag, and
for comparisons with the numerator \(\kappa\) at gates and
\(\kappa s_f\) at tags in~(b). Its proof needs two remarks. A gate
lies on kept purchases of a total amount of at most \(E\), because
its toll is multiplied by \(1+a\ge2^a\) for a purchase of the
amount \(a\). And such a purchase raises \(\Theta\) by \(a/k(s,t)\) and
the tolls by at most \(a\,b\) in all, so the three bounds in the
proof of part~(b) are as before.

\paragraph{The upper part.}
Let \(\alg{Up}\) be \cref{alg:step} with the rate \(\tilde k\), that
is, with \(\nu=16\), with the limit \(b=16J\), with the threshold
\[
     \theta=16\,E^2 ,
\]
and with \(\alg{Up}\) itself as the subroutine \(\alg{Cont}\). This
is the one place where the threshold of a step is not \(16E\). An
upper part will be joined to answers that overlap by a factor of
up to \(E\), so it has to reach each of them with a probability
that is smaller by this factor; a step that collects \(E\) times as
much before it stops gives that. \(\alg{Up}\) is given a state
\(h\) at a time
\(s\), a list \(\mathcal W\) and a date \(t^*\le s+G\). At the
date \(t^*\) it scans the stops of that date, each as an end that
needs no continuation; if \(t^*=H'\) it scans the tags. It makes
no call of any other kind.

\begin{lemma}[The upper part]\label{lem:upper}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item If \(\alg{Up}\) returns, then from every state of its
diagram, at a time \(i\), a label \(y\) of a date \(j\le t^*\) is
visited with probability at most
\(\operatorname{cap}(y)/(16E\,\tilde k(i,j))\), and every purchase
has an inherited cost of at most \(16J\).
\item If \(\alg{Up}\) fails, then in every comparison from \(h\)
with the numerator \(\kappa'\) at gates and stops, and
\(\kappa's_f\) at tags, the paths to the stops or tags of the date
\(t^*\) on which every purchase has an inherited cost of at most
\(12J\) have a probability of less than \(r^{-8}\).
\end{enumerate}
\end{lemma}
\begin{proof}
Use \cref{lem:one-purchase} with \(\nu=16\), \(\theta=16E^2\) and
\(b=16J\). Its assumption on the subroutine is~(a) for the next
time, and its part~(a), where \(E/\theta=1/(16E)\), is~(a) for this
time.

For~(b) consider a call of \(\alg{Up}\) at a time \(i\). Its list
consists of \(\mathcal W\) and of \(i-s\) further vectors, one from
each call above it. We show by induction on \(t^*-i\): if the call
fails, then in every comparison from its state, with the numerators
of~(b), the paths to the stops whose purchases cost at most \(12J\)
in \(\mathcal W\) and at most one in each further vector have a
probability of at most \(64\,\kappa'C_0E^2\,(t^*-i)\,r^{-16}\). Such a
path begins with a purchase of an inherited cost of at most
\(12J+H\le b-1\). By \cref{lem:one-purchase}(b), all these paths
but a probability of \(4\kappa'C_0\theta\,r^{-16}=64\,\kappa'C_0E^2\,r^{-16}\) begin with a
purchase to a state for which \(\alg{Up}\) failed, with one more
vector, in which their later purchases cost at most one. At the
last date there are no such paths, because a stop or tag that can
be afforded is kept. For an earlier date average over the first
purchases, as in the proof of \cref{prop:slow}. At \(i=s\) the
bound is less than \(r^{-8}\), since \(t^*-s\le H\le L\).
\end{proof}

\paragraph{What a call returns.}
A call in the base case returns what \(\alg{Up}\) returns for
\(t^*=H'\). A covered call returns an upper part to the stops of
some date, with an answer attached at every stop. A fresh call
returns the answer of its step.

So every row of what a call returns is the row of a step, of
\(\alg{Up}\) or of a fresh call, with \(\nu=16\) and
\(\theta\le16E^2\). No row is a mixture: one answer is attached at
a stop, and a record supplies one continuation
(\cref{lem:records}). By \cref{lem:one-purchase}(a), with the
amount as a factor, a purchase of increment \(p\) that is kept in
the amount \(a\) at a time \(i\) has, at its state, a probability of
at least
\[
   \frac{a}{(16E^2+1)\,\tilde k(i,i+1)}
   \;=\;\frac{a\,r^{16}}{16E^2+1}\,2^{-p}\;\ge\;a\,2^{-p} .
\]
The amount is one before the date \(H'\). At the date \(H'\), where
the tags are scanned, it is \(s_f\) for a purchase to the tag
\(f\). This is the last statement of \cref{lem:short-search}(i),
which \cref{sec:size} uses.

\begin{lemma}[Answers of the short search]\label{lem:short-answers}
Suppose that \eqref{eq:budget} has held at every use of a record
so far. Then what a call returns is a short answer from one of its
buyers with respect to its list.
\end{lemma}
\begin{proof}
By induction from the calls that make no further call.

\proofparagraph{The base case.}
This is \cref{lem:upper}(a), since \(16J\le32(H+2)\): a purchase
with an inherited cost of at most
\(16J\) costs at most that in every vector of the list.

\proofparagraph{A fresh call.}
The continuations that its step keeps are short answers with
respect to \(\mathcal W+w\): those taken from a record by
\cref{lem:records}, the others by induction. So they have loads of
at most one and expected costs of at most \(32(H+2)\le C_0\) in
\(w\) at every date, and \cref{lem:one-purchase}(a) gives~(i) of
\cref{def:short-answer} at the state of the call. A first purchase
costs at most \(2J+1\) in all vectors together. A later purchase is
a purchase of a continuation. For~(ii) this is enough. For~(iii),
the expected cost at a date is the average over the continuations
of their expected costs, each of which is at most \(32(H+2)\).

\proofparagraph{A covered call.}
Let the upper part lead to the stops of the date \(t^*\). The
answers attached there were kept under the one vector \(w^{t^*}\),
and each was, when it was kept, a short answer with respect to a
list that contains \(w^{t^*}\). So \cref{lem:prices}(ii) applies to
them: for a label \(y\) of a date \(l>t^*\),
\[
    \sum_f\tilde k(t^*,l)\,P_f[y]\;\le\;E\operatorname{cap}(y) ,
\]
where \(f\) runs over the stops, \(P_f\) is the answer attached at
\(f\), and \(\tilde k(t^*,l)\) refers to the cell of \(f\). From a
state of the upper part at a time \(i\) the stop \(f\) is reached
with probability at most \(1/(16E\,\tilde k(i,t^*))\), by
\cref{lem:upper}(a). Hence \(y\) is visited with probability at
most
\[
   \frac1{16E\,\tilde k(i,l)}\sum_f\tilde k(t^*,l)\,P_f[y]
   \;\le\;\frac{\operatorname{cap}(y)}{16\,\tilde k(i,l)} .
\]
This is the calculation of \cref{lem:join}. The larger threshold
of the upper part pays for the factor \(E\) by which the answers
at the stops overlap. For the labels up to the date \(t^*\) use
\cref{lem:upper}(a) again. The costs are as for a fresh call, with
\(16J\) in the place of \(2J+1\).
\end{proof}

\subsection{The price budget}\label{sec:budget}

We now prove \eqref{eq:budget}. Fix a band that was prepared by a
call at a time \(v\). All masses in this subsection are seen from
the cell of that call. Seen from there, the right side of
\eqref{eq:budget} for a cell of a date \(t\) is
\(r^{2(t-v)}/(100E)\): the budget grows by the factor \(r^2\) per
date. The claim is that whatever is added to the prices before the
date \(t\) grows more slowly. Let
\[
       C_3=8\,C_0 .
\]
Like \(E\) and \(J\), it is at most a fixed power of \(2L\). So by
the convention of \cref{sec:search-thm},
\(300\,E\,J^2C_3^2\le r^2\).

\begin{lemma}[The budget]\label{lem:budget}
Consider a covered call at a time \(s\) in the band, and for
\(1\le a\le G\) let \(m_a\) be the mass, at the date \(s+a\), of
the supply \(w^0+\sum_{s<i<s+a}w^i\). Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item \(m_a\le C_3^{\,a}\,r^{2(s-v)}\);
\item a cell of the date \(s+a\) has a supply of
\(S\le C_3\,r^{3G}\) if it lies in the band, and of
\(S\le(2n)^{200}\) in any case;
\item in a comparison with the numerator \(\kappa\) from a state of
the call, the paths with a purchase after the date \(s+G\) that
costs more than one in \(w^0\) or in one of the vectors \(w^t\)
have a probability of less than \(r^{-6}\).
\end{enumerate}
Moreover \eqref{eq:budget} holds at every use of a record of the
band.
\end{lemma}
\begin{proof}
All statements are proved together with \cref{lem:short-answers},
by induction along the computation: at any moment they are assumed
for what was done before. In particular the answers kept so far are
short answers, and by~(ii) there are at most \((2nm)^{5000}\) of
them at one date. So \cref{lem:prices} applies to them, in the form
given in \cref{sec:short-probes}.

\proofparagraph{Four kinds of prices.}
We list what a call can add, with its mass at any later date.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item \emph{The vector \(w\) of the step of a fresh call.} Its
mass is at most \(1+C_0(16E+1)\le C_3^2\), by \cref{lem:prices}(i),
because \(\Theta<16E+1\) throughout.
\item \emph{The vector of a trial at a cell of a date \(t'\) of
the band.} By \cref{lem:ceilings}(i) the private prices of one date
add up to at most \(C_0A_{t'}+\mathrm{err}\). The vector that is
handed on is \((\tilde k(t',j)\,w_y/\operatorname{cap}(y))\), so
its mass is
\(\sum_yw_y/\tilde k(v,t')\le C_0\,r^{2(t'-v)}+1\). The supply
\(w^0\) of a covered call at the time \(t'\) is such a vector.
\item \emph{The vector \(w^t\) of a covered call at \(s\), with
\(t=s+a\).} A cell with the supply \(S\) has at most \(4S\)
successes. So the answers kept at the date \(t\) have
\(\sum_P1/\tilde k(v,t)\le4m_a\), and by \cref{lem:prices}(i) the
mass of \(w^t\) is at most \(1+4C_0m_a\).
\item \emph{The toll of a covered call in a cell of the date
\(t=s+a\).} A success raises the tolls of the cell by at most
\(\frac14\cdot10J\) in all, since its walks weigh \(\frac14\) and
cost at most \(10J\). With at most \(4S\) successes the tolls of
the cell add up to at most \(1+10J\,S\), and their mass is at most
\(1+10J\,m_a\).
\end{enumerate}

\proofparagraph{(i)}
By~(b) and~(c),
\[
   m_a\;\le\;C_0\,r^{2(s-v)}+1+\sum_{i<a}\bigl(1+4C_0m_i\bigr) .
\]
Suppose that \(m_i\le C_3^{\,i}r^{2(s-v)}\) for \(i<a\). Since
\(\sum_{i<a}C_3^{\,i}\le\frac87C_3^{\,a-1}\) and \(4C_0=C_3/2\), the
right side is at most
\(\bigl(\frac{C_3}4+(a-1)+\frac47C_3^{\,a}\bigr)r^{2(s-v)}\le
C_3^{\,a}r^{2(s-v)}\).

\proofparagraph{(ii)}
A cell of the date \(t=s+a\) has \(S\le\tilde k(v,t)\,m_a\). In the
band \(\tilde k(v,t)<r^G\) and \(t-v\le G\), and since
\(C_3\le r^2\),
\begin{equation}\label{eq:growth}
    C_3^{\,a}\,r^{2(s-v)}\;\le\;C_3\,r^{2(a-1)}\,r^{2(s-v)}
    \;=\;C_3\,r^{2(t-1-v)} .
\end{equation}
So \(S\le C_3\,r^{3G}\). In general \(\tilde k(v,t)\le2^{64L}\)
before the last purchase, \(C_3^{\,a}\le r^{2G}\), and
\(G\le N\) with \(r^N\le n^2\) (\cref{sec:test-params}).
So \(S\le(2n)^{200}\).

\proofparagraph{The budget.}
Consider a use of a record at a cell of a date \(t\) of the band.
The prices added since the preparation are one vector from each
call on the branch, at most \(2J\) vectors, and the toll of the
present call. A vector of kind~(b) comes from a trial at a date
\(t'\le t-1\), because the calls of a trial use records of later
dates only. A vector of kind~(c), and the toll, belong to a date
\(s+a\le t\) of the band; by~(i) and \eqref{eq:growth} their mass
is at most \(C_3^{\,a+1}r^{2(s-v)}\le C_3^2r^{2(t-1-v)}\) at every
date. This bounds the kinds~(a) and~(b) as well. Summing over the
vectors and over at most \(J\) dates, the left side of
\eqref{eq:budget}, seen from \(v\), is at most
\((2J^2+1)\,C_3^2r^{2(t-1-v)}\). Seen from the cell of the date \(t\)
it is larger by the factor \(\tilde k(v,t)\) at most. So it is at
most
\[
   (2J^2+1)\,C_3^2\,r^{-2}A_t\;\le\;\frac{A_t}{100E} .
\]

\proofparagraph{(iii)}
As in~(i), the vectors \(w^0\) and \(w^t\), \(s<t\le s+G\), have
together a mass of at most \(C_3^{\,G+1}r^{2(s-v)}\) at every date
after the window. Seen from the cell of the call this is at most
\(r^G\cdot r^{2(G+1)}\cdot r^{2G}\). By \eqref{eq:mass-cost} the
probability in question is at most
\[
   \sum_{j>s+G}\kappa\,r^{-16(j-s)}\,r^{3G+2(G+1)}
   \;\le\;2\kappa\,r^{3G-14(G+1)}\;<\;r^{-6} ,
\]
because \(2\kappa\le r\).
\end{proof}

The lemma shows what the two factors in \(A_t=r^{2(t-v)}\tilde
k(v,t)\) are for. The rate \(\tilde k(v,t)\) converts a mass seen
from the start of the band into prices at the cell. The factor
\(r^{2(t-v)}\) is the room in which the prices of the calls along
the way may grow: each date multiplies them by a polynomial in
\(L\) at most, and \(r^2\) is more than that. The window is \(G\)
dates long because of~(iii): beyond it, the discount
\(r^{-16}\) per date has overtaken both the growth and the factor
\(r^{3G}\) of the conversion.

\subsection{Failure}\label{sec:short-fails}

The failure of a call of the short search is accounted for as in
\cref{sec:account}. There are no requirements here, and hence no
discounts. Throughout, a comparison has the numerator \(\kappa\) at
gates and \(\kappa s_f\) at tags.

\begin{proposition}[Failure in the short search]\label{prop:short-fails}
Let a fresh or a covered call at a time \(s\) fail. Fix one of its
buyers, a comparison from its state, and a set \(\mathcal A\) of
paths of the comparison that stop at the tags and are cheap in the
list of the call. Let \(m_0\) be the probability of \(\mathcal A\),
let \(\mathcal A_i\) be the set of the initial parts up to the time
\(i\) of its paths, and
\[
    Z=\sum_{i=s}^{H'}\;\sum_{p\in\mathcal A_i}P(p) .
\]
Then
\[
    m_0\;\le\;2\,r^{-6}\,(2H+4-d)\,Z ,
\]
where \(d=2s\) for a covered call and \(d=2s+1\) for a fresh call.
\end{proposition}
\begin{proof}
By induction on \(d\), from the largest values down. Let
\(\mathcal A\) be nonempty; then \(Z\ge1\). It suffices to discard
a probability of at most \(2r^{-6}\) and to pass every other path
of \(\mathcal A\) to a call that failed and has a larger number
\(d\). The remaining purchases of the path must be cheap in the
list of that call, and for every initial part at most one
assignment may begin at or before it. Then the accounts of these
calls add up to at most \(Z\), by the paragraph on adding accounts
in \cref{sec:account}, and
\[
   m_0\;\le\;2r^{-6}+2\,r^{-6}\,(2H+3-d)\,Z
   \;\le\;2\,r^{-6}\,(2H+4-d)\,Z ,
\]
since \(Z\ge1\). So every call on the way loses \(2r^{-6}\) of the
account once, and the factor counts the calls that can follow.

\proofparagraph{The base case.}
If at most \(G\) purchases are left, \(\alg{Up}\) has failed for
the buyer and the date \(H'\). The purchases of the paths of
\(\mathcal A\) have an inherited cost of at most \(2J\). By
\cref{lem:upper}(b), \(m_0<r^{-8}\).

\proofparagraph{A fresh call.}
Its step has \(\nu=16\) and \(b=2J+1\). By
\cref{lem:one-purchase}(b), all paths of \(\mathcal A\) but a
probability of \(64\,\kappa\,C_0E\,r^{-16}<r^{-6}\) begin with a
purchase to a state for which the step found no continuation, and
their later purchases cost at most one in the vector \(w\) of that
moment. For a state in the band, no continuation means that a
covered call for the buyer of the state failed, with the list
\(\mathcal W+w\); its number is \(2(s+1)\). For a state in a later
band a fresh call failed, with the number \(2(s+1)+1\). The first
purchase determines the call, and every longer initial part
continues one assignment.

\proofparagraph{A covered call: three kinds of paths.}
Discard the paths of \(\mathcal A\) that have a stoppable purchase
in the window, in the sense of \cref{lem:supplied}(1). We show
below that their probability is less than \(r^{-6}\). Discard also
the paths of \cref{lem:budget}(iii).

Let a path remain that has no supplied purchase in the window.
Then each of its purchases costs less than one in \(w^0\) inside
the window, and at most one after it. The path is cheap in the
fixed prices, which are part of \(\mathcal W\). So it is a cheap
path for the fresh call from its buyer that the trial of the
preparation made, with the fixed prices and \(w^0\). That call
failed. It was made at the same time \(s\), but its number is
\(2s+1\), so the induction applies to it. Pass the path to that
call.

Let a path remain that has a supplied purchase in the window, and
let \(e\) be the \emph{last} of these, at a date \(t\). It is not
stoppable, and it ends at a home, because the window ends before
\(H'\). By \cref{lem:supplied} a call of a probe failed for a set
that contains its end, with the list \(\mathcal W+w^t\) of that
moment. The purchases of the path after \(e\) are cheap in
\(\mathcal W\). They cost at most one in \(w^t\): inside the
window because they are not supplied, and the supply at a later
date contains \(w^t\); after the window because the path was not
discarded. Pass the path to that call, and if there are several,
to the first in a fixed order, so that the call depends only on
the initial part up to \(e\). Its number is \(2t\) or \(2t+1\).

\proofparagraph{The accounts.}
Take an initial part \(p\) up to a time \(i\). If \(p\) has no
supplied purchase in the window, the only assignment that can
begin at or before \(p\) is the one at the time \(s\). If it has
one, no continuation of \(p\) is of the first kind, and an
assignment that begins at or before \(p\) begins at the last
supplied purchase of \(p\) in the window; all continuations for
which it does were passed to one call.

\proofparagraph{The paths that can stop.}
Suppose that they have a probability of at least \(r^{-6}\). Give
each of them its first stoppable purchase in the window. There are
at most \(N\le r\) dates, so for some date \(t^*\) the paths with
this purchase at \(t^*\) have a probability of at least \(r^{-7}\).
Keep their purchases before \(t^*\) with the probabilities that
they have, and reroute their purchases of the date \(t^*\) as
described after \cref{lem:supplied}. The result is a comparison
from the buyer whose paths lead to the stops of the date \(t^*\).
Its numerator is \(\kappa\) before \(t^*\) and at most \(\kappa'\)
at \(t^*\), by \eqref{eq:kappa-prime}. Its purchases have an
inherited cost of at most \(2J\) before \(t^*\) and of at most
\(12J\) at \(t^*\). But \(\alg{Up}\) failed for this buyer and the
date \(t^*\), which contradicts \cref{lem:upper}(b).
\end{proof}

Three steps of this proof deserve a word. A covered call uses the
failure of a fresh call from the same buyer at the same time; this
is not circular, because that call is a different one, made
earlier, and \(d\) orders the two. The purchase that carries the
charge is the last supplied one, not the first, because only then
is the rest of the path cheap in \(w^t\) without further
argument. And the stops are found for the first stoppable
purchase, so that everything before it keeps its probabilities.

\begin{proof}[Proof of \cref{lem:short-search}]
The short search is a fresh call from the state of the input, at
its time \(s_0\), with the list that consists of \(c\) alone. If
it returns, the result is a short answer with respect to the empty
list, by \cref{lem:short-answers,lem:budget}; with the bound on
the probability of a purchase from \cref{sec:upper}, this is~(i). If it
fails, let \(\mathcal A\) be the set of the paths of a comparison
that stop at the tags and cost at most one in \(c\) on every
purchase. Then \(Z\le H'-s_0+1\le J\), and by
\cref{prop:short-fails}
\[
    m_0\;\le\;2\,r^{-6}\,(2H+3)\,J\;<\;r^{-2} .
\]
This is~(ii). The running time is counted next.
\end{proof}

\subsection{The running time, and the search
theorem}\label{sec:short-time}

\paragraph{Counting the calls.}
The calls of a short search form a tree. The times of the calls on
a branch increase, so a branch has at most \(W+1\) calls. We use
\cref{lem:branches} and count by exponents, as in \cref{sec:work}.
\begin{itemize}
\item \emph{Bands.} A cell in which a purchase ends at a home has
\(D\le64L\). So there are at most \(64N/G+2\) bands, and a branch
passes through each of them once.
\item \emph{Fresh calls.} A fresh call is made at the start, by a
trial, by a step for an end in a later band, or by a probe beyond
the band. In the last two cases it is the first call of its branch
in its band, and it prepares that band. So a branch has at most
two fresh calls in one band: the call that prepares it, and a call
of one of its trials. A fresh call has \(n^{O(1)}\) children, the
calls of its trials and one call for each end that its step scans.
\item \emph{Covered calls.} Divide the children of a covered call
into those in its band and the others. In the band it treats at
most \(G\,(2L)^{O(1)}\) cells, with at most
\((4S+1)(2S\ln n+1)\) probes in each, and a probe makes at most
\(r^{20B}\) calls. By \cref{lem:budget}(ii) these are \(r^{O(B)}\)
children, and such a child adds \(O(B/N)\) to the exponent. Beyond
the band there are \(n^{O(1)}\) children, again by
\cref{lem:budget}(ii), and each of them enters a new band.
\end{itemize}
So the exponent of a branch is
\[
   O\Bigl(1+\frac NG\Bigr)+O\Bigl(\frac{WB}N\Bigr)=O(\sqrt N) ,
\]
and the tree has \(n^{O(\sqrt N)}\) calls.

\paragraph{Why the short search is short.}
The count also shows why the short search is not used for the whole
path. For a window of \(W\) purchases its exponent is
\(O(1+N/G+G+WB/N)\), the term \(G\) being the cost of an upper part.
The passes of a preparation need \(qB\ge N\), so that the weights
fall from \(n\) to a constant, and the cover of \cref{lem:records}
needs \(qG=O(B)\). So \(B\) is at least of the order of
\(\sqrt{NG}\), and the exponent at least of the order of
\[
       \frac NG+G+W\sqrt{\frac GN} .
\]
For \(G\) of the order of \(\sqrt N\) this is \(O(\sqrt N)\) as long
as \(W=O(N^{3/4})\), and the lengths \eqref{eq:lengths} are the
choice that this suggests. For \(W=N\) the sum is smallest for
\(G\) of the order of \(N^{1/3}\), and then it is of the order of
\(N^{2/3}\). So with this count the short search alone would stay
above the exponent \(\sqrt N\). The graph of moves and the marks of
\crefrange{sec:moves}{sec:counting} bring the search to within
\(W\) purchases of its end, and across every stretch of that
length before it, at a cost of \(O(\sqrt N)\) in all.

\paragraph{The work of a call.}
Apart from its children and from upper parts, a call does work
that is polynomial in \(n\), in \(m\) and in the size of the
answers that it handles: shortest routes, the sets of a round, the
tests of a preparation, and prices. The number \(m\) enters only
where tags or free resources are scanned, and no call is made
there. The computation \(\alg{Up}\) for one buyer and one date
makes \(n^{O(G)}\) calls of itself, because a step makes one call
for each of polynomially many ends in \(n\), and no call at the last
date. So a
call costs \(m^{O(1)}n^{O(G)}\), and \(G=O(\sqrt N)\).
An answer that is used several times is shared, not copied, and
the diagram that is returned is not larger than the time spent.
Hence the short search runs in time \(m^{O(1)}n^{O(\sqrt N)}\), and
\cref{lem:short-search} is proved.

\paragraph{The three uses of the short search.}
\Cref{lem:short-search} was used in three places. In each of them
the price vector is the sum of the inherited prices, divided by a
number.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.38\linewidth}cc@{}}
\toprule
Call & Tags & Divisor & Numerator\\
\midrule
a leaf (\cref{sec:account}) & the free ends, with capacity one &
\(2J\) & \(1\)\\
step~2 of an attempt (\cref{lem:join-normal}) & the nodes of the
full normal tests, with the capacities \(s_e\) & \(2J\) & \(1\)\\
step~4 of a marked search (\cref{lem:marked}) & the ends of the
paid walks, with capacity one, and the tags of
\cref{lem:stop-gate} & \(6J+2\) & \(1+(8J+5)E\)\\
\bottomrule
\end{tabular}
\end{center}
In each row the tags lie at most \(W\) purchases ahead, and the
numerator is at most \(\kappa=(2L)^{20}\). The capacities are at
least \(\omega_1=(2nm)^{-10^4}\), as the lemma assumes: in the
second row by \eqref{eq:edge}, because a ceiling starts at
\(\omega_1\) and never falls, and in the third row by
\cref{lem:stop-gate}. And one date has at most
\((n+m)(2L)^{O(1)}\) tags, which is less than \((2nm)^2\) for
large \(n\). In the first row these are the free ends with their
cells. In the second row a bin has one destination for every
index and every label of the target with its decorated cell, and a
return copies a node once (\cref{sec:moves-rule}). In the third
row there is one paid walk for every probe, a probe for every
listed gate in its cell, and a tag of \cref{lem:stop-gate} for
every gate, every cell and every earlier date. The numbers of
dates, cells, bins and indices are at most fixed powers of \(2L\).
The bound on the number of tags is used where prices start: the
initial tolls and prices \(\omega_0\) of the labels and tags of one
date must add up to less than one (\cref{lem:prices,lem:one-purchase}). The divisor makes every
purchase of the comparison cost at most one: a list of the fast
search has at most \(2J\) vectors, and a purchase that was rerouted
by \cref{lem:stop-buyer} has an inherited cost of at most \(6J+2\).
In the second row the short search runs on decorated cells. Nothing
in this section depends on what a cell is, beyond the rates between
cells and their number, which stays polynomial in \(L\).

\subsection{A search with exits}\label{sec:exits}

\Cref{lem:exits} asks for the same search in another setting.
There are no tags. The search works on a given set of cells, and
where a path leaves this set a subroutine supplies the rest. We go
through what changes. Everything that is not mentioned stays as it
is.

\paragraph{The routine.}
Fix the input of \cref{lem:exits}: the state \(h_0\) at the time
\(v\) with its list \(\mathcal W_0\), the interior cells, the
permitted cells, and \(\alg{Cont}\). The vectors of
\(\mathcal W_0\) take the place of \(c\): they are the external
vectors, and every vector that is added is internal. The rate is
that of the main recursion,
\(k(i,j)=K(i,j)\,r^{-100(j-i)}\), in the place of \(\tilde k\)
everywhere: in the steps, in the loads, in the records, and in the
upper parts, which keep the threshold \(16E^2\). All capacities are
one. The search is a fresh call at \(h_0\) with the list
\(\mathcal W_0\). There is no base case: every date that a call
treats is before \(v+3G\), and more than \(W\) purchases are left.
A fresh call is made
at \(h_0\) or at a state in an interior cell, and a covered call
for buyers of an interior cell. Bands and records are those of
\cref{sec:records}, for the interior cells only: a cell that is not
interior has no record, also when it lies in the band of the call.
What is new is the kind of cell at which a continuation is wanted.
The two rules that follow hold for every call of the search, the
calls of the trials of a preparation included.
\begin{itemize}
\item \emph{The step of a fresh call} scans the ends of the next
date. At an interior cell it proceeds as in
\cref{sec:fresh-covered}. At a permitted cell it calls
\(\alg{Cont}\) for the state of the end, with its list and its
vector \(w\). At any other cell it goes on to the next end.
\item \emph{A covered call} at a time \(s\) treats the cells of the
dates \(s+1,\ldots,s+G\), interior or not. In an interior cell a
probe is made as before. In a permitted cell a probe at a home
\(x\) calls \(\alg{Cont}\), with the list \(\mathcal W+w^t\), for
the state of every end at a distance of at most \(2J+1\) from
\(x\), and it succeeds with the first call that returns. Cells that
are neither interior nor permitted are skipped. The upper parts
lead to the stops as before. They may pass through any cells, and
they make no calls.
\end{itemize}

\paragraph{What an answer has to obey.}
\(\alg{Cont}\) returns answers of the main recursion, in which a
purchase may cost up to \(\beta\) in a vector of the list, and not
\(32(H+2)\). So \cref{def:short-answer} is replaced by this: an
answer from a state at a time \(s\) has loads of at most one for
the rate \(k\); every purchase of it costs at most \(\beta_s\) in
every external vector; and for every internal vector of the list,
the purchase of every later date costs at most \(\beta_s\) in
expectation. An answer of \(\alg{Cont}\) has these properties,
because it obeys its whole list on every purchase. Recall that
\(C_0=4J(\beta+1)\) (\cref{sec:ceilings}). So a continuation of a
trial still has \(\sum_yw_yh_y\le2+H\beta\le C_0\), which is what
the tests of \cref{sec:records} need, and a continuation that a
step keeps costs at most \(C_0\) in expectation at every date,
which is what \cref{lem:one-purchase} needs. A stored answer is now
complete. So the sums in \eqref{eq:budget} run over all later
dates up to \(H\), and the bounds of \cref{lem:budget} hold at
every later date.

\begin{proof}[Proof of \cref{lem:exits}]
\proofparagraph{The answer.}
The proof of \cref{lem:short-answers} applies. For a fresh call it
uses \cref{lem:one-purchase}(a) with \(\nu=100\), \(b=2J+1\) and
\(\theta=16E\). For a covered call the upper part reaches a stop
from a state at a time \(i\) with probability at most
\(1/(16E\,k(i,t^*))\), and the answers attached at the stops add up
to \(E\) allowances at a later label, so this label is visited with
probability at most \(1/(16\,k(i,l))\). Hence the bound~(i) of
\cref{def:answer-later} holds with the factor \(1/16\) at every
state that the search has made. A purchase that the search itself
adds has an inherited cost of at most \(16J\le\beta_v\), and a
purchase of an answer of \(\alg{Cont}\) at a time \(t\) costs at
most \(\beta_t\le\beta_v\) in every vector of its list. At \(h_0\)
the list has no internal vector. So the result is an answer from
\(h_0\) with respect to \(\mathcal W_0\). Every row at a state
that the search has made is the row of one step, at a time \(i\),
and by \cref{lem:one-purchase}(a) a member of it has a probability
of at least \(1/((16E^2+1)\,k(i,i+1))\).

\proofparagraph{Failure.}
Let the search fail, and let a comparison and a set \(\mathcal A\)
be given as in~(ii). Number the calls as in
\cref{prop:short-fails}: \(2s\) for a covered call at a time \(s\)
and \(2s+1\) for a fresh call. We show, from the largest numbers
down: if a call with the number \(d\) fails, then for each of its
buyers, every comparison from its state and every set of paths as
in~(ii) that are cheap in the list of the call, all paths but a
probability of \(2\,r^{-6}\,(2H+4-d)\,Z_{\rm int}\) are assigned as
in~(ii), where \(Z_{\rm int}\) counts the interior initial parts
from that state. The proof is that of \cref{prop:short-fails}, with
three remarks.

Where that proof passes a path to a call for a state outside the
interior, this is now a call of \(\alg{Cont}\), and the path is
assigned to it. The cell of that state is permitted: it is reached
at most \(G\) dates after a time at which the path was still
interior.

An account counts the interior initial parts only, because nothing
is lost at the calls of \(\alg{Cont}\). For a nonempty set it is at
least one, as before, so the losses \(2r^{-6}\) of the calls add up
as before.

A covered call refers to a fresh call that a preparation made
earlier. The list of that call consists of the fixed prices of the
band and the vector \(w^0\) of its trial. The list of the covered
call has the fixed prices too, with the vectors added since, and it
does not have \(w^0\); so in general neither list contains the
other. What the reference needs is this. That call belongs to the same search, with
the same interior cells, the same permitted cells and the same
\(\alg{Cont}\), and the claim for it speaks of every comparison
from its buyer and of every set of paths as in~(ii) that are cheap
in its list. The paths that are passed to it are cheap in the fixed
prices, and they are cheap in \(w^0\): inside the window because
they have no supplied purchase there, and after it because the
others were discarded. The calls to which that call passes them in
turn have lists that contain the fixed prices of the band, and not
the vectors added since; this is why~(ii) asks only that the list
contain \(\mathcal W_0\).

The first call has the number \(2v+1\), and
\(2\,(2H+4)\,r^{-6}\le r^{-4}\). At every level a call depends only
on the initial part at which a path is passed to it, and an initial
part is counted for at most one call. This gives the last two
statements of~(ii).

\proofparagraph{The count.}
A branch of the calls passes through at most \(1+B/G\) bands,
because the interior has less than \(B\) units of progress, and it
has fewer than \(2G\) covered calls. So the count of
\cref{sec:short-time} gives the exponent
\[
   O\Bigl(1+\frac BG\Bigr)+O\Bigl(\frac{GB}N\Bigr)=O(q) .
\]
A branch reaches \(\alg{Cont}\) once, from a step or from a covered
call, each of which makes \(n^{O(1)}\) such calls by
\cref{lem:budget}(ii). The upper parts are work inside a call,
\(m^{O(1)}n^{O(G)}\) for each.
\end{proof}

The two forms of the search differ in what stands at the end of a
short stretch. For \cref{lem:short-search} it is a tag, where the
path stops and its continuation is known already. For
\cref{lem:exits} it is a buyer, and the continuation is asked for
when the search arrives. Because the calls of \(\alg{Cont}\) are
counted and the work between them is not, the second form can be
used wherever \(O(q)\) is affordable, although it runs as long as
the first.

\begin{proof}[Proof of \cref{thm:search}]
The algorithm is the fast search of \cref{sec:fast}, called for
the buyer and the price vector of the input. What it returns is an
answer, and if it fails, \cref{prop:failure} for the first call
bounds the cheap complete paths of every comparison by
\((2L)^{-10}\). Both were shown at the end of \cref{sec:marked},
given \cref{lem:short-search,lem:exits,lem:sparse}, which are now proved. The
running time is \(m^{O(1)}n^{O(\sqrt N)}\) by \cref{prop:time}.
Its hypotheses are the running times of the two short searches,
\cref{lem:sparse}, and the form \eqref{eq:tree-form} in which all
answers are kept.
\end{proof}

With this the proof of \cref{thm:second} for additive values, in
\cref{sec:allocation}, is complete. \Cref{sec:submodular-second}
extends it to submodular values.

\section{Submodular values in the second algorithm}\label{sec:submodular-second}

\Cref{thm:second} has been proved for additive values. This section
proves it for monotone submodular valuations, which completes the
second row of \cref{thm:alg}.

\begin{theorem}\label{thm:second-submodular}
\Cref{thm:second} holds for monotone submodular valuations that
are given by value oracles. The running time depends polynomially
on the bit length of the values.
\end{theorem}

The values of the resources entered the proof in three places: in
the rows of the unknown allocation, from which a comparison is made
(\cref{sec:failed}); in the tree that is cut out of an answer, where
several transitions of one buyer are kept and the values of their
first resources are added (\cref{lem:tree}); and in the last step
(\cref{lem:halving}). For submodular valuations such a sum means
something only if the resources of a row are worth, as a set, what
they were taken for. In the first algorithm the value test of
\cref{sec:valuetest} saw to this, and it was applied whenever an
entry was added to a bundle. Here an entry is a transition of an
answer, and the test is applied when a step keeps a purchase. One
thing is new. A step that leads to tags may keep a purchase in an
amount below one, and it then counts only this fraction of the
value. When a join decides which of these purchases stay in the
answer (\cref{sec:size}), each of them stays as a whole. So at a
join the test is made a second time, for the purchases that are
kept. The first test has bounded the probability of what the
second would refuse, and this leaves the join enough to choose
from.

\subsection{Assigned values and rows}\label{sec:rows-submodular}

Fix a target \(T\le\OPT\) as in \cref{sec:trial}, and let
\[
     F_i(A)=\min\{1,\;f_i(A)/T\} .
\]
This is again monotone and submodular, with \(F_i(\emptyset)=0\).
We keep \(C_{\rm vis}\), \(Q\) and \(\sigma\). A resource \(g\) is
large for \(i\) if \(F_i(\{g\})>1/(16Q\sigma)\), and it is ignored
if \(F_i(\{g\})=0\). Any other resource is small, and it can start
a purchase of \(i\) with every \emph{assigned value} \(v=2^{-e}\)
such that
\[
     \frac1{64m}\;\le\;v\;\le\;\frac{F_i(\{g\})}4 .
\]
The pair \((g,v)\) is the \emph{first pair} of the purchase. Its
weight is \(\sigma v\le1/(64Q)\), and its increment is \(p=e-8\) as
before. A resource has \(O(\log m)\) first pairs, and the
requirements of \cref{sec:search-thm} are met: \(p\ge1024u\) and
\(e\le\lceil\log m\rceil+6\). A row is now a list of first pairs of
one buyer. For \(\gamma>0\) a row is \emph{\(\gamma\)-feasible} if
\begin{equation}\label{eq:feasible}
   \gamma\sum_{a\in J}v_a\;\le\;F\bigl(\{g_a:a\in J\}\bigr)
   \qquad\text{for every sublist }J .
\end{equation}
The left side counts entries and the right side distinct
resources. For \(\gamma=1\) this is \eqref{eq:sublist}, and it is
what \cref{lem:halving} asks of a list.

A set \(S\) of players is feasible if some allocation gives every
player outside \(S\) one large resource and every \(i\in S\) a set
\(A_i\) of small resources with \(F_i(A_i)=1\). There is such a
set, since \(T\le\OPT\) (\cref{sec:valuetest}).

\paragraph{The rows of the allocation.}
Let \(i\in S\). Order \(A_i\) as \(g_1,g_2,\ldots\), and let
\(a_l=F(g_l\mid\{g_1,\ldots,g_{l-1}\})\); these numbers add up to
one. Drop the resources with \(a_l<1/(8m)\), which loses less than
\(1/8\), and give each of the others the assigned value \(v_l\)
with
\[
      \frac{a_l}8\;<\;v_l\;\le\;\frac{a_l}4 .
\]
This is an assigned value as defined above, because
\(a_l\le F(\{g_l\})\). The row has a value between \(7/64\) and
\(1/4\). Adding its resources in their order raises the value by at
least \(a_l\ge4v_l\) at each step, also after the others have been
dropped. So \cref{lem:loss} applies to the row with \(\gamma=4\),
and in particular the row is \(4\)-feasible.

With these rows \cref{sec:failed} applies as it stands. After the
purchase to the home of the source has been removed, a row is still
worth at least \(1/16\). In the proof of \cref{lem:obstruction} a
buyer chooses among the purchases of its row with probabilities
proportional to their values, hence at most \(16\,v\le2^{-p}\).

\paragraph{What the test may cost a comparison.}
The search will refuse first pairs, and a comparison must not lose
much by this. We ask the following of a comparison, at each of its
buyers, where \(p_a\) are the probabilities of the purchases from
this buyer and \((g_a,v_a)\) their first pairs: for every
probability distribution \(\lambda\) on sets of resources,
\begin{equation}\label{eq:refusals}
   \sum_{a\,:\,F(g_a\mid\lambda)<2v_a}p_a\;\le\;128\,F(\lambda) .
\end{equation}
The comparison of \cref{lem:obstruction} has this property. Indeed
by \cref{lem:loss}(b), with the row of the buyer as the list,
\(\gamma=4\), \(d=2\) and \(\nu=\lambda\), the purchases in the sum
have values that add up to at most \(F(\lambda)/2\), and
\(p_a\le256\,v_a\). The property is kept when a comparison is
restricted to some of its paths, when it is taken below an initial
part, and when a purchase is rerouted or cut off after its first
resource. These are the only changes that
\crefrange{sec:prices}{sec:short-search} make to a comparison. The
numerator of a comparison does not enter \eqref{eq:refusals}.

\subsection{The test in a step}\label{sec:step-test}

In the search the valuations matter only where a first resource is
chosen. This happens in the steps of \cref{alg:step}: in the slow
search and in the two searches of \cref{sec:short-search}. Tests, moves and probes deal with the rest of a purchase
and with what follows it.

A step at a state keeps a distribution \(\mu\) on sets of
resources, as in \cref{sec:valuetest}; at the start its mass is on
the empty set. A first pair \((g,v)\) is \emph{admissible} if
\[
       F(g\mid\mu)\;\ge\;2v .
\]
In step~2(a) only purchases with an admissible first pair are
considered. When a purchase with the first pair \((g,v)\) is kept
in the amount \(c\), the distribution is updated: \(g\) is added to
the sets of the support, in the order of decreasing \(F(g\mid S)\),
until \(F(\mu)\) has grown by exactly \(2cv\). The amount is one,
except for a purchase to a tag of capacity \(c\) in the short
search (\cref{sec:upper}). The update moves a mass of at most
\(c\), because the sets with the largest marginal values come first
and the average marginal value is at least \(2v\). So the updates
of a step are a process as in \cref{lem:loss}, with \(\gamma=2\)
and the amounts \(c_a\). As in \cref{sec:valuetest} no
\(F(g\mid\mu)\) ever increases, and the test takes polynomial time.

The purchases that the step keeps form the row of its state. A
purchase of the amount \(c\) with the assigned value \(v\) counts
\(c/k(s,t)=256\,r^{\nu}cv\) in the counter \(\Theta\) of the step,
with the \(\nu\) of \cref{lem:one-purchase}. So when the step
returns, the member \(a\) of the row is chosen with the probability
\begin{equation}\label{eq:row-prob}
     P_a=\frac{c_av_a}{\sum_bc_bv_b},\qquad\text{where}\qquad
     \sum_bc_bv_b=\frac{\Theta}{256\,r^{\nu}}\;\ge\;\frac{E}{16\,r^{\nu}} .
\end{equation}

\begin{lemma}[A step with the test]\label{lem:step-test}
For a step with the test:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item \Cref{lem:one-purchase} holds, part~\textup{(b)} for the
comparisons that satisfy \eqref{eq:refusals}.
\item If all amounts are one, the row is \(2\)-feasible.
\item In every case, for every distribution \(\lambda\) on sets,
\begin{equation}\label{eq:light}
   P_a\le\frac{16\,r^{\nu}}{E}\,v_a\quad\text{for all }a,
   \qquad\text{and}\qquad
   \sum_{a\,:\,F(g_a\mid\lambda)<v_a}P_a\;\le\;\frac{16\,r^{\nu}}{E}\,F(\lambda) .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(b) is \cref{lem:loss}(a). For~(c), \cref{lem:loss}(b) with
\(d=1\) gives \(\sum c_av_a\le F(\lambda)\) over the same \(a\);
divide by the sum in \eqref{eq:row-prob}.

For~(a), nothing changes when the step returns. Suppose that it
fails. Besides the three kinds of paths in the proof of
\cref{lem:one-purchase}(b), set aside the paths whose first pair is
not admissible at the end. By \eqref{eq:refusals} for
\(\lambda=\mu\) their probability is at most
\[
    128\,F(\mu)=256\sum_ac_av_a=\Theta\,r^{-\nu}<(\theta+1)\,r^{-\nu} ,
\]
and with this term the bounds still add up to at most
\(4\,\kappa\,C_0\,\theta\,r^{-\nu}\). On a path that remains, the first
pair is admissible at the end, hence at every moment. So when the
end of its first purchase was examined, this purchase was among
those considered, and the proof goes on as before.
\end{proof}

A row with amounts below one need not be feasible. Let \(t>4\),
and let a row contain resources \(g_1,\ldots,g_t\) of which every
nonempty set is worth \(4v\), each of them starting a purchase to a
tag of capacity \(1/t\). All first pairs \((g_l,v)\) are admissible
in turn, since an update moves a mass of \(1/(2t)\) and
\(F(g_l\mid\mu)\) stays at \(2v\) or above. But this sublist of
\(t\) pairs is worth \(4v\), and its assigned value is \(tv\). What
\eqref{eq:light} says is that such entries have little probability
in the row: for \(\lambda\) concentrated on \(\{g_1\}\) it bounds their
total probability by \(64\,r^{\nu}v/E\).

\subsection{The test at a join}\label{sec:reduce-test}

The rows of an answer are made in two ways (\cref{sec:size}). A row
of a step in which all amounts are one is \(2\)-feasible by
\cref{lem:step-test}(b), and afterwards it is changed only by the
deletion of transitions, which leaves a sublist. These are the rows
of the slow search, of a leaf, of a search with exits, and of an
upper part before its last date. The other rows are those of the
last date of an upper part, where the step has kept purchases to
tags in amounts below one. Such a row need not be feasible, as we
just saw. But a join makes these rows anew by \cref{lem:size}: it
keeps few entries of a row, each with one completion, and it can
test them once more. (If all amounts of such a row happen to be
one, every sublist of it is \(2\)-feasible, and the second test
could be left out.)

\begin{lemma}[Whole rows]\label{lem:whole-rows}
In the joins of \cref{lem:join-normal,lem:marked-answer}, the
choices of \cref{lem:size} can be made so that in every row of the
last date the entries that are chosen form a \(1\)-feasible row.
\end{lemma}
\begin{proof}
Fix a row. Its entries are the purchases that a step with
\(\nu=16\) has kept. Let \((g_e,v_e)\) be the first pair of the
entry \(e\) and \(P_e\) its probability. By \eqref{eq:light}, for
every distribution \(\lambda\) on sets,
\begin{equation}\label{eq:light24}
   \sum_{e\,:\,F(g_e\mid\lambda)<v_e}P_e
   \;\le\;\frac{16\,r^{16}}{E}\,F(\lambda) .
\end{equation}
A completion finishes the purchase of its entry and keeps the first
pair (\cref{sec:stops}).

While the row is filled, keep a distribution \(\mu\) on sets, which
starts at the empty set. At every choice exclude the entries with
\(F(g_e\mid\mu)<v_e\). When a completion of an entry \(e\) is
chosen, update \(\mu\) as in \cref{sec:valuetest}, so that
\(F(\mu)\) grows by exactly \(v_e\). This is a process as in
\cref{lem:loss}, with amounts one and \(\gamma=1\). So the entries
that are chosen form a \(1\)-feasible row by \cref{lem:loss}(a),
also if a resource occurs in it several times.

It remains to show that the excluded entries have a probability of
at most \(\frac14\), as \cref{lem:size} requires. An entry of
increment \(p\) has the assigned value \(v_e=2^{-p}/256\)
(\cref{sec:rows-submodular}), and a completion that is chosen has
the mass \(r^{50}\,2^{-p}=256\,r^{50}v_e\). So, as long as the mass
\(S_z\) of the row is below one,
\[
    F(\mu)\;=\;\sum_{\text{chosen}}v_e\;=\;\frac{S_z}{256\,r^{50}}
    \;<\;\frac1{256\,r^{50}} .
\]
By \eqref{eq:light24} with \(\lambda=\mu\), the excluded entries
have probabilities of at most \(r^{-34}/(16E)\) in all. Here
\eqref{eq:light24} is used for a distribution that depends on the
choices made so far. This is allowed, because it holds for every
\(\lambda\).
\end{proof}

The lemma is the reason why \eqref{eq:light} was wanted. An entry
that the second test refuses was unlikely to begin with, because
the first test had already made the row pay for the value that its
entries share.

So every answer that a call of the main recursion returns has
\(1\)-feasible rows. A row of a step with amounts one is
\(2\)-feasible, and a row that a join has made is \(1\)-feasible by
\cref{lem:whole-rows}. For the rows of the trees that were kept
before, it holds by induction. Here it matters that a join copies
these trees and never combines the rows of two of them
(\cref{sec:size}): the union of two feasible rows need not be
feasible. The deletions of \cref{sec:reuse} keep sublists, and
dividing the probabilities of a row by their sum does not change
its assigned values. The other properties of an answer are not
affected, and neither is the count of the calls: the test is work
inside a call, polynomial in \(n\) and \(m\).

\subsection{The allocation}\label{sec:second-proof}

\begin{proof}[Proof of \cref{thm:second-submodular}]
The search is given, for every player, its first pairs with their
increments, and the oracles. By \cref{lem:step-test}(a) the proofs
of \crefrange{sec:prices}{sec:short-search} go through for the
comparisons with \eqref{eq:refusals}. So \cref{thm:search} holds in
this form: the search returns an answer with \(1\)-feasible rows,
or in every comparison with \eqref{eq:refusals} the cheap complete
paths have a probability of less than \((2L)^{-10}\).

Now follow \cref{sec:failed,sec:rounding,sec:batches,sec:final}.
\Cref{lem:obstruction} holds, because its comparison has
\eqref{eq:refusals} (\cref{sec:rows-submodular}). The tree of
\cref{lem:tree} keeps some transitions of every row that it
reaches. A sublist of a \(1\)-feasible row is \(1\)-feasible, and
the weights are those of the assigned values. \Cref{lem:batch} and
the count of the uses are unchanged. In the end every
representative has a \(1\)-feasible row of weight at least one,
with entries of weight at most \(1/(16Q)\). \Cref{lem:halving} asks
that distinct resources of a list are worth at least the sum of
their assigned values, and this is \eqref{eq:feasible} with
\(\gamma=1\). It gives every player a large resource, or small
resources of a value of more than \(1/(16Q\sigma)\) in the units
\(F_i\), that is, of more than \(T/(16Q\sigma)\). The ratio and the
running time are as before. The tests add polynomially many calls
of the oracles to every step and to every node of a tree.
\end{proof}

\paragraph{The second algorithm in one paragraph.}
The matching to large resources is fixed. A player without a large
resource buys small ones, and a purchase runs through the
homes of players who move to another of their large resources,
until it ends at a free resource or at a player who has to buy in
turn. A search from one buyer returns a distribution on such chains
of purchases, not a bundle. Below every beginning of a chain, a
resource that is reached some purchases later has at most its share
of the probability, up to a loss; this is what allows a chain to be
branched into bundles afterwards. Prices that rise with use enforce
the bound, and when a search fails they show what was in its way. A
slow search asks at every purchase who buys next, and its exponent
is the number of purchases. The fast search first collects
continuations at places further on and then looks for the way to
them, and where the tests at a place are not full it lets the
prices of the request that failed point to the next place. The
walks that arise are recorded in a graph and followed again with
marks, so that a choice among all buyers is needed only
\(O(\sqrt N)\) times along a chain of \(N\) purchases. A resource
is used polylogarithmically often, and one rounding at the end
makes the bundles disjoint. The ratio
\(n^\varepsilon\ge(\log n)^C\) absorbs this and the losses of the
search.

\clearpage
\part{Consequences}\label{part:cons}

Two sections close the paper. \Cref{sec:makespan} is about makespan
on unrelated machines: an allocation algorithm yields a schedule
when every machine has two processing times, and the hard instances
can be made sparse. \Cref{sec:transition} puts the algorithms and
the lower bounds side by side, ratio by ratio, and says what is
settled and what is open.

\section{Makespan}\label{sec:makespan}

A machine can make room for a long job by sending enough of its
short jobs elsewhere, and the machines that receive them may have
to do the same. On a layered graph these displacements form an
arborescence. \Cref{prop:sched} made this exact: the schedule
instance of \((G,K)\) has the optimal makespan
\(2K-\min\{K,\OPT(G)\}\). All our lower bounds for makespan come
from it (\cref{thm:four,thm:larger,cor:polylog,cor:constant}, and
\cref{sec:lists-cons}). This section adds the opposite direction,
in which an allocation algorithm produces a schedule, and two
refinements of the hard instances. Together they prove
\cref{thm:makespan}.

\subsection{A schedule from an allocation}\label{sec:slots}

Suppose that every machine has at most two distinct processing
times that are positive and finite. They may differ from machine
to machine. Let \(J\) be the set of the jobs, and fix a candidate
\(T\) for the makespan. On a machine \(i\) make, for each of its
positive finite times \(p\le T\), as many \emph{slots} of size
\(p\) as could be filled: \(\min\{|J|,\lfloor T/p\rfloor\}\). Let
\(S_i\le2T\) be the total size of the slots of \(i\). If all of
them were filled, the load of \(i\) would be \(S_i\), which may be
\(2T\). So some slots have to stay empty. The idea of Bamas et
al.~\cite[Appendix~C.1]{BLMRS24} is to let the machine itself be a
player of Santa Claus who must receive enough empty slots.

\begin{lemma}[Slots]\label{lem:slots}
Let a makespan instance with \(n\) jobs and machines be given in
which every machine has at most two distinct positive finite
processing times, and let \(T>0\). In polynomial time one can
construct an instance of Santa Claus with additive values, at most
\(n\) players and at most \(2n^2\) resources, such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item if there is a schedule of makespan at most \(T\), the optimum
of the instance is at least one;
\item from an allocation that gives every player a value of at
least \(1/\alpha\), for some \(\alpha\ge1\), a schedule of makespan
at most \((2-1/\alpha)\,T\) is obtained in polynomial time.
\end{enumerate}
\end{lemma}
\begin{proof}
A job that takes time zero on some machine is put there and
removed. The resources are the slots. For each remaining job \(j\)
there is a player with value one for every slot of size \(p_{ij}\)
on machine \(i\), for all machines \(i\). For each machine \(i\)
with \(S_i>T\) there is a player with value \(p/(S_i-T)\) for
every slot of size \(p\) on \(i\). All other values are zero.

(a) In a schedule of makespan at most \(T\), give every job a slot
of its size on its machine; there are enough of them. The slots
that stay empty on \(i\) have a total size of at least \(S_i-T\),
so the player of the machine has value at least one.

(b) A job with a positive value holds a slot. Schedule it in one
of its slots, that is, on the machine of that slot. On a machine
with \(S_i>T\) the player of the machine holds slots of a total
size of at least \((S_i-T)/\alpha\), and no job is scheduled in
them. So the load is at most
\[
   S_i-\frac{S_i-T}\alpha\;\le\;\Bigl(2-\frac1\alpha\Bigr)T ,
\]
because \(S_i\le2T\). On the other machines the load is at most
\(S_i\le T\).
\end{proof}

\begin{proof}[Proof of \cref{thm:makespan}, the algorithms]
If every job takes time zero on some machine, put it there; this
schedule is optimal. Otherwise the optimal makespan is positive. It
is the load of some machine, and a
load is a number \(ap+bp'\), where \(p\) and \(p'\) are the two
times of the machine and \(0\le a,b\le n\) are integers. Try all
positive numbers of this form as candidates \(T\). For each of them build the instance of
\cref{lem:slots}, run an algorithm for Santa Claus with ratio
\(\alpha\) on it, and turn the allocation into a schedule if every
job holds a slot. Return the best schedule found. For the candidate
that equals the optimum, parts~(a) and~(b) apply, so the result has
a makespan of at most \(2-1/\alpha\) times the optimum.

\Cref{thm:first} with \(b=0\) has \(\alpha=2^{16}\) and runs in time
\(m^{O(1)}n^{O(\log n)}\), which is \(n^{O(\log n)}\) here. For the
second statement let \((\log n)^C\le n^\varepsilon\le n\). An
instance of \cref{lem:slots} has \(n'\le n\) players. If
\(n'<(\log n')^C\), then \(n'\) is bounded, and the first algorithm
runs in polynomial time. Otherwise apply \cref{thm:second} with
\[
   \varepsilon'=\max\Bigl\{\varepsilon,\;
        \frac{C\log\log n'}{\log n'}\Bigr\}\;\le\;1 .
\]
Its ratio is \(O((n')^{\varepsilon'})
=O(\max\{(n')^\varepsilon,(\log n')^C\})=O(n^\varepsilon)\), and
its running time is
\(m^{O(1)}(n')^{O(1/\sqrt{\varepsilon'})}=n^{O(1/\sqrt\varepsilon)}\).
So \(\alpha=O(n^\varepsilon)\), and the ratio for makespan is
\(2-\Omega(n^{-\varepsilon})\).
\end{proof}

What makes a ratio below two possible is the bound \(S_i\le2T\),
and it comes from the two processing times. With three times on a
machine the slots may have the total size \(3T\). We do not know
whether a ratio \(2-\eta\) with a fixed \(\eta>0\) can be obtained
in quasipolynomial time for arbitrary processing times.

\subsection{Three machines for a job, and a given solution of the
configuration LP}\label{sec:sparse-machines}

In the schedule instance of \((G,K)\) a job of \(u\) may go to
every out-neighbour of \(u\), so a job may have many machines. And
one may ask whether a strong relaxation helps. For a target \(T\),
a \emph{configuration} of a machine is a set of jobs whose
processing times on that machine add up to at most \(T\). The
\emph{configuration LP} for \(T\) asks for nonnegative weights on
the configurations, of a total of at most one on every machine,
such that every job lies in configurations of a total weight of at
least one. Neither a restriction to few machines nor a solution of
this LP makes the instances easier.

\begin{proposition}[Sparse instances]\label{prop:sparse-machines}
Let \(G\) have height \(H\) and contain \(K^H\) paths from \(s\) to
distinct sinks that share no vertex except \(s\). In time
polynomial in the size of \(G\) and in \(K\) one can construct a
makespan instance with processing times in \(\{1,K,\infty\}\), in
which every job can be processed on at most three machines, and
whose optimal makespan is \(2K-\min\{K,\OPT(G)\}\). Its
configuration LP is feasible for the target \(K\) and for no
smaller target, and a solution for the target \(K\) is computed
along with the instance.
\end{proposition}
\begin{proof}
We first solve the configuration LP of the schedule instance of
\((G,K)\), and then replace the many machines of a job by a chain
of choices between two.

\proofparagraph{The LP for the schedule instance.}
The \(m_1=K^H\) paths are found by a flow with capacity one at
every vertex other than \(s\). Let the target be \(K\). At \(s\)
take one configuration of \(K\) of its jobs, with weight one. Send
the fraction \(1/m_1\) of each of the other \(K\) jobs of \(s\)
along each path. Then at a vertex of depth \(i\) on a path, jobs
of size \(K\) arrive with a total fraction of
\[
       x_i=\frac{K^i}{m_1} ,
\]
as we now check. Give every arriving job a configuration of its
own, with its fraction as the weight. If \(i<H\), give the
configuration of all \(K\) jobs of the vertex the remaining weight
\(1-x_i\). Then the fraction \(x_i\) of each of these \(K\) jobs is
not covered, and it is sent on along the path. So
\(x_{i+1}=Kx_i\), and \(x_H=1\) at the sink, which has no jobs of
its own. The paths share no vertex but \(s\), so these
prescriptions do not conflict. A machine on no path keeps its own
jobs. Every machine has weight at most one, and every job is
covered.

For a target below \(K\) no job of \(s\) can leave \(s\), and a
configuration of \(s\) has fewer than \(K\) jobs. So configurations
of total weight one cannot cover the \(2K\) jobs of \(s\).

\proofparagraph{Chains.}
Take a job of a vertex \(u\), and let \(v_1,\ldots,v_d\) be the
out-neighbours of \(u\). The job keeps its time one on \(u\). In
the place of its other machines it gets a single one, \(a_1\), the
first of \(d\) new machines \(a_1,\ldots,a_d\), on which it takes
time \(K\). The machine \(a_i\) has one job of its own, which takes
time \(K\) on \(a_i\), on \(v_i\) and, if \(i<d\), on \(a_{i+1}\).
So a job that arrives at \(a_i\) displaces the job of \(a_i\),
which goes to \(v_i\) or passes the choice on.

Consider a schedule of the new instance with a makespan below
\(2K\). If the original job is on \(a_1\), there is a sequence of
displacements that ends with a job of size \(K\) on some \(v_i\).
Put the original job on this \(v_i\) directly and forget the new
machines. No load of an old machine has grown. Conversely, to send
the job to \(v_i\), pass the displacement along the chain up to
\(a_i\) and then to \(v_i\); all other new jobs stay where they
are, and every new machine has the load \(K\). Both instances have
a schedule of makespan \(2K\), and the old optimum is at least
\(K\). So the two optima are equal, and \cref{prop:sched} gives the
value.

The chain carries fractions as well. Suppose that the LP solution
above sends the fraction \(f_i\) of the job to \(v_i\), and let
\(b_i=\sum_{l\ge i}f_l\). On \(a_i\) the arriving job gets a
configuration of its own with the weight \(b_i\), and the job of
\(a_i\) one with the weight \(1-b_i\). Of the job of \(a_i\) the
fraction \(f_i\) goes to \(v_i\), where it takes the place of the
original job in its configuration, and \(b_i-f_i=b_{i+1}\) goes to
\(a_{i+1}\). This is a solution of the configuration LP of the new
instance for the target \(K\). For a smaller target the jobs of
\(s\) cannot leave \(s\), as before. The new instance has
\(O(K(|V|+|E|))\) jobs and machines, and no job has more than three
machines.
\end{proof}

So the configuration LP has the value \(K\) also when the optimal
makespan is close to \(2K\). On these instances its integrality gap
approaches two, and by \cref{cor:sparse-machines} below the lower
bounds hold even when an optimal solution of it is given with the
input. A job has two different finite processing times, so the
instances are not instances of restricted assignment.

\paragraph{Where the paths come from.}
The graphs of \cref{thm:clique,thm:atsinks}, which are also the
graphs of \cref{sec:larger}, and those of \cref{sec:lists} have
\(K^H\) sinks and contain the additional paths, one to every sink.
These are the paths that the proposition asks for. To the graph of
\cref{thm:inner} add \(K^H\) paths of length \(H\) from \(s\) to new
sinks through new vertices.
An arborescence of degree at least two cannot use them, because
their inner vertices have one out-neighbour; and
\(K/\alpha\ge2\) in that theorem. If the graph has fewer than
\(K^H\) vertices, the formula is unsatisfiable. Otherwise the new
paths multiply its size by at most \(H+1\).

\begin{corollary}\label{cor:sparse-machines}
The lower bounds for makespan in \cref{thm:four}\textup{(4)},
\cref{thm:larger}\textup{(iii)}, \cref{cor:polylog,cor:constant}
and \cref{sec:lists-cons} hold for instances in which every job
has a finite processing time on at most three machines. They also
hold when a solution of the configuration LP for the smallest
feasible target is given with the input.
\end{corollary}
\begin{proof}
In each of these proofs replace the schedule instance of \((G,K)\)
by the instance of \cref{prop:sparse-machines}, for the graphs just
named. The optimal makespan is the same. The instance is larger
than \(G\) by at most a fixed polynomial, because \(K\) is at most
the number of sinks, and this is all that the proofs use of its
size. The solution of the configuration LP is computed from \(G\)
and \(K\) alone, whatever the case, so the reduction can hand it to
the algorithm with the instance.
\end{proof}

\begin{proof}[Proof of \cref{thm:makespan}, the lower bound]
Let \(0<\eta<1\) and \(\delta>0\) be fixed. \Cref{cor:constant}
with a constant \(\alpha>1/\eta\) excludes a
\((2-1/\alpha)\)-approximation, and hence a
\((2-\eta)\)-approximation, in time
\(n^{O((\log n)^{1-\delta})}\), for processing times in
\(\{1,K,\infty\}\).
\end{proof}

\section{Between the two exponents}\label{sec:transition}

The two algorithms differ in how often, along a chain of
displacements, they choose among all players. The second chooses
less often, and it pays for the overlap of its bundles with a
polylogarithmic factor in the ratio. This section puts together
what the algorithms and the lower bounds say, ratio by ratio.
Throughout \(L=\log n\), the valuations are monotone and
submodular, all algorithms are deterministic, and the lower bounds
assume fixed-power Weak ETH unless another hypothesis is named.

\subsection{Both algorithms at once}\label{sec:both}

\begin{corollary}\label{cor:both}
For every \(1/\log n\le\varepsilon\le1\) there are approximation
algorithms for Santa Claus with
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item the ratio \(2^{16}n^\varepsilon\) in time
\(m^{O(1)}n^{O(1/\varepsilon)}\), and
\item the ratio \(O\bigl(n^\varepsilon+(\log n)^C\bigr)\) in time
\(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\).
\end{enumerate}
Hence in time \(m^{O(1)}n^{O(t)}\), for \(1\le t\le\log n\), the
ratio
\begin{equation}\label{eq:budget-ratio}
   O\Bigl(\min\bigl\{\,n^{1/t},\;n^{1/t^2}+(\log n)^C\bigr\}\Bigr)
\end{equation}
is achieved.
\end{corollary}
\begin{proof}
Part~(a) is \cref{thm:first}. For~(b), if
\(n^\varepsilon\ge(\log n)^C\) this is
\cref{thm:second-submodular}. Otherwise let
\(\varepsilon_0=C\log\log n/\log n>\varepsilon\), so that
\(n^{\varepsilon_0}=(\log n)^C\). If \(\varepsilon_0\le1\), apply
the theorem with \(\varepsilon_0\). If not, \(n\) is bounded, and
the algorithm of~(a) for \(\varepsilon=1/\log n\) runs in
polynomial time. For \eqref{eq:budget-ratio} take
\(\varepsilon=1/t\) in~(a) and
\(\varepsilon=\max\{1/t^2,1/\log n\}\) in~(b).
\end{proof}

Read \eqref{eq:budget-ratio} as the budget \(t\) grows. At first
the second term is the smaller one, and it improves fast. At
\(t_1=\sqrt{L/(C\log L)}\) it has come down to \((\log n)^C\), and
there it stays. The first term reaches \((\log n)^C\) only at
\(t=L/(C\log L)=t_1^2\), and from there on it gives better ratios.
So between \(t_1\) and \(t_1^2\) a larger budget buys nothing with
our algorithms. Whether this plateau belongs to the problem is the
main question that the paper leaves open. The rest of the section
says what we know about it.

\subsection{Polylogarithmic ratios}\label{sec:polylog-ratios}

For a ratio \(\alpha=\alpha(n)\ge1\) let \(s(\alpha)\) be the
infimum of the numbers \(s\ge0\) for which some
\(O(\alpha)\)-approximation runs in time \(m^{O(1)}n^{O(L^s)}\).
This is the power of \(\log n\) in the exponent of \(n\). It is at
most one for every ratio, by \cref{thm:first}, and it does not
increase when the ratio does.

\begin{proposition}[The power of the logarithm]\label{prop:power}
Assume fixed-power Weak ETH.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em,itemsep=2pt,topsep=2pt]
\item \(s(\alpha)=1\) for every ratio \(\alpha=(\log n)^{o(1)}\), in
particular for every constant.
\item \(s(L^\eta)\ge\frac12\) for every fixed \(\eta>0\), and
\(s(L^\eta)=\frac12\) for \(\eta\ge C\).
\item For \(0<\eta<\frac18\),
\[
    s(L^\eta)\;\ge\;\max_{h\ge2}\;
        \frac h{h+1}\bigl(1-2(h-1)\eta\bigr)\;>\;\frac12 .
\]
\item \(s\bigl(2^{L^\beta}\bigr)=\frac{1-\beta}2\) for every fixed
\(0<\beta<1\).
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let \(\delta>0\). The first row of \cref{thm:lower} excludes
the ratio \(O(L^{\delta^2/8})\) in time
\(m^{O(1)}n^{O(L^{1-\delta})}\), and
\(\alpha\le L^{\delta^2/8}\) for large \(n\). So
\(s(\alpha)\ge1-\delta\).

(b) The lower bound is \cref{cor:polylog}. For \(\eta\ge C\) let
\(n^\varepsilon=L^\eta\), that is, \(\varepsilon=\eta\log L/L\).
\Cref{thm:second-submodular} gives the ratio \(O(L^\eta)\) in time
\(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\), and
\(1/\sqrt\varepsilon\le\sqrt L\).

(c) This is \cref{cor:smallpowers}. The term for \(h\) is positive
only if \(\eta<1/(2(h-1))\), which is the condition there. For
\(h=2\) the term is \(\frac23(1-2\eta)\), which is more than
\(\frac12\) exactly if \(\eta<\frac18\).

(d) Let \(\varepsilon=L^{\beta-1}\), so that
\(n^\varepsilon=2^{L^\beta}\). The second algorithm has the exponent
\(1/\sqrt\varepsilon=L^{(1-\beta)/2}\). \Cref{thm:larger} with
\(\xi=1-\beta\) excludes the exponent
\((1/\varepsilon)^{1/2-\delta}=L^{(1-\beta)(1/2-\delta)}\) for every
\(\delta>0\).
\end{proof}

The term for \(h\) in~(c) exceeds \(\frac12\) exactly if
\(\eta<1/(4h)\). As \(\eta\) decreases, larger \(h\) become useful,
and the bound tends to one: for \(\eta=\delta^2/8\) and
\(h=\lceil2/\delta\rceil\) it is more than \(1-\delta\), which is
how the first row of \cref{thm:lower} was proved.
\Cref{fig:power} shows the bound. For four ratios the proposition
reads as follows; a factor \(m^{O(1)}\) is omitted.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
Ratio & Time achieved & Time excluded, for every \(\delta>0\)\\
\midrule
constant, or \(L^{o(1)}\) & \(n^{O(L)}\) & \(n^{O(L^{1-\delta})}\)\\
\(O(L^{1/10})\) & \(n^{O(L/\log L)}\) & \(n^{O(L^{8/15-\delta})}\)\\
\(O(L)\) & \(n^{O(L/\log L)}\) & \(n^{O(L^{1/2-\delta})}\)\\
\(O(L^{C})\) & \(n^{O(\sqrt{L/\log L})}\)
   & \(n^{O(L^{1/2-\delta})}\)\\
\bottomrule
\end{tabular}
\end{center}
The times achieved are those of \cref{cor:both}, with
\(n^\varepsilon\) equal to the ratio.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=60cm,y=7cm,font=\small]
  \def\frontier{(0,1) (0.0000485,0.980583) (0.000132,0.968254)
    (0.000291,0.953488) (0.000505,0.939394) (0.000714,0.928571)
    (0.001087,0.913043) (0.001196,0.909091) (0.001323,0.904762)
    (0.001471,0.9) (0.001645,0.894737) (0.001852,0.888889)
    (0.002101,0.882353) (0.002404,0.875) (0.002778,0.866667)
    (0.003247,0.857143) (0.003846,0.846154) (0.00463,0.833333)
    (0.005682,0.818182) (0.007143,0.8) (0.009259,0.777778)
    (0.0125,0.75) (0.017857,0.714286) (0.027778,0.666667)
    (0.05,0.6) (0.125,0.5)}
  \fill[hair!55] (0,.43) -- plot coordinates {\frontier}
        -- (.165,.5) -- (.165,.43) -- cycle;
  \draw[navy,line width=.9pt] plot coordinates {\frontier}
        -- (.165,.5);
  \draw[teal,line width=.8pt,densely dashed] (0,1) -- (.165,1);
  \draw[slate,line width=.5pt] (0,.43) -- (0,1.05);
  \draw[slate,line width=.5pt] (0,.43) -- (.165,.43);
  \foreach \y/\l in {.5/{\frac12},.6/{\frac35},.8/{\frac45},1/{1}}
     {\draw[slate,line width=.4pt] (0,\y) -- (-.0015,\y);
      \node[anchor=east,inner sep=3pt] at (-.0015,\y) {\(\l\)};}
  \foreach \x/\l in {0/{0},.05/{\frac1{20}},.1/{\frac1{10}},.125/{\frac18}}
     {\draw[slate,line width=.4pt] (\x,.43) -- (\x,.418);
      \node[anchor=north,inner sep=3pt] at (\x,.418) {\(\l\)};}
  \fill[navy] (.1,.533333) circle (1.5pt);
  \node[anchor=south west,inner sep=2pt,text=navy] at (.1,.538)
       {\(\frac8{15}\)};
  \fill[navy] (.125,.5) circle (1.5pt);
  \node[text=slate] at (.02,.5) {excluded};
  \node[text=slate] at (.075,.82) {open};
  \node[anchor=south east,inner sep=2pt,text=teal] at (.165,1.005)
       {achieved by the first algorithm};
  \node[anchor=west,inner sep=4pt,align=left] at (.168,.5)
       {\(s=\frac12\) from \(\eta=C\) on,\\far outside the range shown};
  \node[anchor=north,inner sep=2pt] at (.0825,.33)
       {the power \(\eta\) of the ratio \(L^\eta\)};
  \node[anchor=south,inner sep=2pt] at (0,1.06) {\(s\)};
\end{tikzpicture}
\caption{The power \(s(L^\eta)\) of \(\log n\) in the exponent, for
the ratio \((\log n)^\eta\). Under fixed-power Weak ETH the powers
below the curve are excluded (\cref{prop:power}). The curve is the
upper envelope of the bounds of part~(c) and of the bound
\(\frac12\); its corners lie at
\(\eta=1/(2h(h+3))\), where the bounds for \(h\) and \(h+1\) agree.
The first algorithm achieves the power one for every \(\eta\), and
the second achieves \(\frac12\) from \(\eta=C\) on. Above the curve
and below these, nothing is known.}\label{fig:power}
\end{figure}

\paragraph{How to read this.}
In the first and in the last row of the table the power is known:
it is one, and one half. The running time is not known as
exactly. A constant ratio in time \(n^{O(L/\log L)}\), which is the
time that we have for a logarithmic ratio, is not excluded. And
\(s\) is an infimum: a proof that \(s(L)=\frac12\) would give, for
every \(\delta>0\), an \(O(\log n)\)-approximation in time
\(n^{O(L^{1/2+\delta})}\), and no more.

In the two middle rows the same algorithm is the best that we
have, and the lower bounds differ. Let \(\eta_*\) be the infimum
of the \(\eta\) with \(s(L^\eta)=\frac12\). By the proposition,
\[
       \tfrac18\;\le\;\eta_*\;\le\;C .
\]
The number \(\frac18\) is where our way of counting inner vertices
stops helping (\cref{sec:inner-cons}). We see no reason why the
truth should lie there. Nor do we know whether \(s(L^\eta)\) takes
a value strictly between \(\frac12\) and one for any \(\eta\).

\paragraph{A logarithmic ratio.}
The plateau is plainest for the ratio \(O(\log n)\). We have the
time \(m^{O(1)}n^{O(L/\log L)}\), and we do not know whether
\(m^{O(1)}n^{O(\sqrt L)}\) suffices. On the side of the lower
bounds, at this ratio only the distinctness of the leaves is
counted, and an improvement would have to check earlier choices
of a path without writing as many tables as \cref{sec:inner}
does. On the side of the algorithms the loss is the number of
times a resource is used. An \(O(n^\varepsilon/\varepsilon)\)-approximation
in time \(m^{O(1)}n^{O(1/\sqrt\varepsilon)}\) would be enough: take
\(\varepsilon=1/L\). Some loss of this kind is necessary. A ratio
\(O(\varepsilon^{-\eta}n^\varepsilon)\) in that time with
\(\eta<\frac18\) would give \(s(L^\eta)\le\frac12\), against
\cref{prop:power}(c).

\subsection{Larger ratios}\label{sec:larger-ratios}

For the ratios \(n^\varepsilon\ge(\log n)^C\) the second algorithm
has the exponent \(1/\sqrt\varepsilon\). How well this is matched
depends on how fast \(\varepsilon\) tends to zero.
\begin{itemize}
\item \emph{\(\varepsilon\le(\log n)^{-\xi}\) for a fixed
\(\xi>0\), and \(n^\varepsilon\) nondecreasing.} The exponent
\((1/\varepsilon)^{1/2-\delta}\) is excluded for every
\(\delta>0\) (\cref{thm:larger}). This contains the polylogarithmic
ratios from \(L^C\) on and the ratios \(2^{L^\beta}\) of
\cref{prop:power}(d). The exponent is known up to a factor
\((1/\varepsilon)^{o(1)}\).
\item \emph{\(\varepsilon\) tends to zero more slowly than every
power of \(1/\log n\),} as \(\varepsilon=1/\log\log n\) does. Here
we know only that the time is not polynomial. An algorithm with
such a ratio is an \(O(n^{\varepsilon_0})\)-approximation for every
fixed \(\varepsilon_0>0\), so \cref{cor:fixed} applies to it under
the hypothesis of that corollary; and if \(\varepsilon\) tends to
zero at a computable rate, \cref{sec:clique-cons} gives the same
unless \(\FPT=\Wone\). Our theorems exclude no exponent that grows
with \(n\). The reason lies in the hypothesis.
Fixed-power Weak ETH can only detect a saving of a fixed power of
\(\log n\) in the exponent of \(n\), and a smaller power of
\(1/\varepsilon\) is no such saving when \(1/\varepsilon=L^{o(1)}\)
(\cref{sec:balance}).
\item \emph{\(\varepsilon\) is a constant.} Then the question is
the degree of a polynomial. As \(\varepsilon\to0\) it is
\((1/\varepsilon)^{1/2\pm o(1)}\), under the fixed-power Weak
\(k\)-SUM hypothesis (\cref{cor:fixed}).
\end{itemize}

\subsection{One algorithm for every \texorpdfstring{\(\varepsilon\)}{epsilon}}%
\label{sec:one-algorithm}

Both algorithms take \(\varepsilon\) as an input. What exponent
such an algorithm can have depends on what is allowed in front of
\(n^\varepsilon\).

\paragraph{An absolute constant.}
Suppose that an algorithm achieves the ratio \(c\,n^\varepsilon\)
for every \(1/\log n\le\varepsilon\le1\), with an absolute constant
\(c\). At \(\varepsilon=1/\log n\) this is the constant ratio
\(2c\). So by the first row of \cref{thm:lower} its running time is
not \(m^{O(1)}n^{O((1/\varepsilon)^{1-\delta})}\), for any
\(\delta>0\). In this sense the exponent \(1/\varepsilon\) of the
first algorithm cannot be improved by a fixed power.

\paragraph{A polynomial in \(1/\varepsilon\).}
By \cref{cor:both}(b) the second algorithm has the ratio
\(O(\varepsilon^{-C}n^\varepsilon)\) for every
\(1/\log n\le\varepsilon\le1\): with \(x=\varepsilon\log n\),
\[
   \frac{(\log n)^C}{n^\varepsilon}
   =\varepsilon^{-C}\,x^C2^{-x}=O(\varepsilon^{-C}) .
\]
Its exponent \(1/\sqrt\varepsilon\) cannot be replaced by
\((1/\varepsilon)^{1/2-\delta}\), not even with factors
\(2^{(1/\varepsilon)^{O(1)}}\) in the ratio and in the time
(\cref{cor:uniform}). So a factor that is a sufficiently large
power of \(1/\varepsilon\) lowers the best power of
\(1/\varepsilon\) from one to one half, and no larger factor of
this kind lowers it further. For a constant \(\varepsilon\) every
such factor is a constant. Then two statements take the place of
this one: \cref{thm:psi} for one algorithm that is given
\(\varepsilon\), with arbitrary factors, and \cref{cor:fixed} for a
separate algorithm for every \(\varepsilon\), under the fixed-power
Weak \(k\)-SUM hypothesis.

\paragraph{A factor in the time instead.}
One can keep the absolute constant in the ratio and the square
root in the exponent, at the price of a factor in the running time
that depends on \(\varepsilon\) alone. Its size is known quite
closely.

\begin{corollary}\label{cor:prefactor}
For \(1/\log n\le\varepsilon\le1\) there is an
\(O(n^\varepsilon)\)-approximation for Santa Claus, with an
absolute implied constant, that runs in time
\[
   2^{O(\varepsilon^{-2}\log(2/\varepsilon))}\,
   m^{O(1)}\,n^{O(1/\sqrt\varepsilon)} .
\]
Under fixed-power Weak ETH the first factor cannot be replaced by
\(2^{O((1/\varepsilon)^{2-\delta})}\), for any fixed \(\delta>0\).
\end{corollary}
\begin{proof}
If \(n^\varepsilon\ge L^C\), use the second algorithm. Otherwise
\(\varepsilon L<C\log L\), hence
\(L=O(\varepsilon^{-1}\log(2/\varepsilon))\), and the first
algorithm runs in time
\[
   m^{O(1)}2^{O(L/\varepsilon)}
   =m^{O(1)}2^{O(\varepsilon^{-2}\log(2/\varepsilon))} .
\]
Conversely, with the smaller factor the choice \(\varepsilon=1/L\)
would give a constant ratio in time
\(m^{O(1)}2^{O(L^{2-\delta}+L^{3/2})}\), against the first row of
\cref{thm:lower}.
\end{proof}

\Needspace{17\baselineskip}
\subsection{What is open}\label{sec:open}

\begin{enumerate}[leftmargin=2.2em,itemsep=3pt,topsep=3pt]
\item \emph{The plateau.} Is there an \(O(\log n)\)-approximation
in time \(m^{O(1)}n^{O(\sqrt{\log n})}\), or at least one whose
exponent is \((\log n)^{1-\gamma}\) for some \(\gamma>0\)? More
generally, what is \(s(L^\eta)\) for \(0<\eta<C\), and where does
it reach \(\frac12\)?
\item \emph{Slowly decreasing \(\varepsilon\).} Is the exponent
\(1/\sqrt\varepsilon\) best possible, up to lower-order factors,
for ratios such as \(n^{1/\log\log n}\)? A lower bound would need a
hypothesis that sees savings smaller than a power of \(\log n\).
\item \emph{Lower-order factors.} Where the power is known, the
exponent is known up to a factor \(L^{o(1)}\), or
\((1/\varepsilon)^{o(1)}\). For a constant ratio, is
\(n^{o(\log n)}\) possible?
\item \emph{The constant.} The best ratio that quasipolynomial time
allows lies between \(2\) and \(2^{16}\) (\cref{sec:special}).
\item \emph{Makespan.} Is there a \((2-\eta)\)-approximation in
quasipolynomial time for arbitrary processing times
(\cref{sec:slots})?
\end{enumerate}

\clearpage
\appendix
\section{An encoding from first principles}\label{app:encoding}

\Cref{lem:short} took the identity \eqref{eq:identity} from Ball,
Podolskii, and Prior~\cite[Theorem~28]{bpp}. This appendix proves
the identity with longer words, of length \(\lambda^{o(1)}\) in
the place of \(2^{O((\log\log\lambda)^3)}\), and checks that this
is enough for every exponent in the paper. The construction
follows~\cite{bpp}, including the use of an error-correcting code
as in~\cite[Lemma~42]{bpp}. We give it in full so that no statement
of the introduction depends on that identity. The other outside
results stay: the reduction of \cref{sec:lists} takes its codes
from~\cite[Theorem~3.2]{www}.

\begin{lemma}[A weaker encoding]\label{lem:weaker}
Let \(\lambda\ge2\) and \(\mu=\lceil\log\lambda\rceil\). There is an
encoding for one query of tables of length \(\lambda\) with inputs
of length \(\ell+1\) and encodings of length \(O(\ell)\), where
\[
      \ell=2^{O(\mu/\log^{2}(\mu+2))} .
\]
The encoding contains the input, and all maps can be evaluated in
time \(2^{(\mu+1)^{O(1)}}\).
\end{lemma}

So \(\ell=\lambda^{O(1/(\log\log\lambda)^2)}\), which is
\(\lambda^{o(1)}\).

\begin{proof}
By the proof of \cref{lem:short} it suffices to establish
\eqref{eq:identity} for words of \(\ell\) bits: permutations
\(\pi_x\) of \(\{0,1\}^\ell\), a map \(m\) that does not depend on
\(S\), and functions \(A_S\) and \(B_S\), where \(B_S\) and \(m\)
have at most \(\ell\) coordinates. Pad the table and regard it as
a function \(S\colon\FF_2^\mu\to\FF_2\). All polynomials below are
multilinear polynomials over \(\FF_2\) in variables that take the
values zero and one.

\proofparagraph{Two words and a residual.}
The identity is easy if \(B_S\) may have a coordinate for every
monomial in \(\mu\) variables. Take the input \(\alpha\in\FF_2^\mu\)
and \(\pi_x(\alpha)=x+\alpha=\beta\), expand \(S(\beta+\alpha)\) in
the monomials of \(\beta\), and let \(m\) list the monomials and
\(B_S\) their coefficients, which are polynomials in \(\alpha\).
But there are \(2^\mu\) monomials. The aim is to get by with the
monomials of low degree, at the price of longer words.

The input word will be \((\alpha,e)\) and the permuted word
\((\beta,y)\), with \(\beta=x+\alpha\) and with lists \(e\) and
\(y\) of equal length that grow in stages. Throughout we keep
\begin{equation}\label{eq:weak-inv}
      S(x)=\Phi(\beta,y)+\Psi(\beta;\alpha,e) ,
\end{equation}
where \(\Phi\) is a polynomial in the permuted word and the
\emph{residual} \(\Psi\) is a polynomial in \(\beta\) and the
input word. At the start the lists are empty, \(\Phi=0\) and
\(\Psi=S(\beta+\alpha)\). A stage moves the terms of \(\Psi\) that
have a high degree in \(\beta\) into \(\Phi\), and it creates new
terms of lower degree. Once the degree of \(\Psi\) in \(\beta\) is
small, we have \(\Psi=\sum_\nu c_\nu(\alpha,e)\,\nu(\beta)\) over
few monomials \(\nu\). Then \eqref{eq:identity} holds with
\(A_S=\Phi\), with the list of the coefficients \(c_\nu\) as
\(B_S\), and with the list of the monomials \(\nu\) as \(m\).

\proofparagraph{One stage.}
Let \(\mu\) be large, and let
\[
   s=\Bigl\lceil\frac{\mu}{\lceil\log\mu\rceil^{3}}\Bigr\rceil
   \qquad\text{and}\qquad d_j=(j+1)\,\mu .
\]
Then \(s\ge16\). At the start of the stage \(j=0,1,\ldots\) every
monomial of the residual contains at most \(d_j\) bits of the
input word. For every \(i\in[\mu]\) and every product \(\Gamma\) of
at most \(\lceil16d_j/s\rceil\) distinct bits of the present input
word, the empty product included, the stage appends a new bit
\(e_{i,\Gamma}\) to the input word and the bit
\[
             y_{i,\Gamma}=e_{i,\Gamma}+\beta_i\,\Gamma
\]
to the permuted word. This rule does not depend on \(S\). For a
fixed \(x\) the map from the input word to the permuted word is
still a permutation: from \(\beta\) one recovers \(\alpha\), and
then the bits of each stage from those of the earlier stages and
from the bits \(y_{i,\Gamma}\).

Take a monomial of the residual whose degree \(p\) in \(\beta\) is
more than \(s\), say \(\beta_1\cdots\beta_p\) times a product of
\(d\le d_j\) bits of the input word. Divide these \(d\) bits as
evenly as possible into \(b=\lfloor p/8\rfloor\) groups, and let
\(\gamma_1,\ldots,\gamma_b\) be the products of the groups. As
\(b\ge p/16\), a group has at most \(\lceil16d_j/s\rceil\) bits, so
each \(\gamma_a\) is one of the products \(\Gamma\).

The permuted word contains
\(y_{i,\gamma_a}=\beta_i\gamma_a+e_{i,\gamma_a}\). If it contained
the products \(\beta_i\gamma_a\) themselves, the monomial could be
formed from it. When a product of bits \(y_{i,\gamma_a}\) is
expanded, every factor \(e\) that is taken loses a factor
\(\beta\). So the degree drops by a constant factor if all terms
with few factors \(e\), but at least one, cancel. A code arranges
this.

\proofparagraph{The code.}
There is a binary \(p\times b\) matrix \(C\) such that \(Cz\) has
at least \(p/8\) ones for every nonzero \(z\in\FF_2^b\). Choose
the columns one by one, each outside the balls of radius \(p/8\)
around the span of the earlier columns; these balls have fewer
than \(2^b\cdot2^{7p/8}\le2^p\) points in all. For
\(1\le l\le p\) let
\[
    Y_l=\sum_{a}C_{la}\,y_{l,\gamma_a}=\beta_l\,(C\gamma)_l+E_l,
    \qquad\text{where}\qquad E_l=\sum_{a}C_{la}\,e_{l,\gamma_a} .
\]
Let \(D(z)=\sum_Jd_J\prod_{l\in J}z_l\) be the polynomial that is
one on the ball of radius \(\lfloor p/32\rfloor\) around
\(C\mathbf 1\) and zero elsewhere. Two codewords differ in at
least \(p/8\) coordinates. So \(D(C\gamma)=\gamma_1\cdots\gamma_b\),
and \(D\) does not change when at most \(p/32\) coordinates of a
codeword are flipped.

Add to \(\Phi\) the polynomial
\begin{equation}\label{eq:weak-visible}
     \sum_{J}d_J\prod_{l\in J}Y_l\prod_{l\notin J}\beta_l ,
\end{equation}
which is a function of the permuted word. Substitute
\(Y_l=\beta_l(C\gamma)_l+E_l\) and collect the terms according to
the set \(I\) of the indices at which \(E_l\) is taken. This gives
\[
    \sum_{I\subseteq[p]}\ \prod_{l\in I}E_l
       \prod_{l\notin I}\beta_l\;\cdot
       \sum_{J'\subseteq I}D\bigl(C\gamma+\mathbf 1_{J'}\bigr) .
\]
To see the last factor, sum one monomial of \(D\) over the
\(2^{|I|}\) ways of flipping coordinates in \(I\). The sum vanishes
if a variable of \(I\) is missing from the monomial. Otherwise
each variable \(z_l\) with \(l\in I\) contributes
\(z_l+(z_l+1)=1\), and what remains is the monomial without the
variables of \(I\).

For \(I=\emptyset\) the term is
\(\beta_1\cdots\beta_p\,\gamma_1\cdots\gamma_b\), the monomial we
started with. For \(1\le|I|\le p/32\) the inner sum has an even
number of equal terms, and it vanishes. Every other term has lost
more than \(p/32\) factors \(\beta\). So \eqref{eq:weak-inv} is
maintained if the monomial is replaced in \(\Psi\) by the terms
with \(|I|>p/32\). Their degree in \(\beta\) is less than
\(31p/32\). The products \(\gamma_a\) contain only the \(d\) bits
of the monomial, and every \(E_l\) adds one bit of the input word
to a term, so a new term contains at most \(d+p\le d_{j+1}\) such
bits. The stage does this for every monomial of the residual of
degree more than \(s\) in \(\beta\).

\proofparagraph{The lengths.}
A stage lowers the largest degree in \(\beta\) above \(s\) by the
factor \(31/32\). The degree is at most \(\mu\) at the start, so
after \(O(\log\log\mu)\) stages the residual has degree at most
\(s\) in \(\beta\), and \eqref{eq:identity} follows as said. There
are at most \((\mu+1)^s=2^{O(\mu/\log^2\mu)}\) monomials \(\nu\). If
the input word has \(l_j\) bits before the stage \(j\), then
\[
    l_{j+1}\le l_j+\mu\,(l_j+1)^{\lceil16d_j/s\rceil},
\]
and \(\lceil16d_j/s\rceil=O(\log^3\mu\,\log\log\mu)\) in every
stage. Hence \(\log l_j\le(\log\mu)^{O(\log\log\mu)}\), which is
\(o(\mu/\log^2\mu)\). So the words and the vector \(B_S\) have a
length of \(2^{O(\mu/\log^2\mu)}\). Let \(\ell\) be the largest of
these lengths, and extend the words by unused bits. All polynomials
can be written out. They have \(2^{\mu^{O(1)}}\) monomials, which
bounds the time. For small \(\mu\) take the residual of the start
with all its \(2^\mu\) coefficients.
\end{proof}

\subsection{What changes in the reductions}\label{sec:weak-changes}

\paragraph{Answers at intermediate layers.}
In \cref{sec:inner} the tables have \(\lambda=wq\) bits with \(q\)
polynomial in \(v\). So \(\mu=O(\log v)\), the inputs have a length
of \(v^{o(1)}\), and the maps are evaluated in time
\(2^{(\log v)^{O(1)}}\). The bound \eqref{eq:inner-size} has the
factor \(v^{o(1)}\) already. Nothing changes in \cref{thm:inner} or
in its consequences.

\paragraph{Answers at the sinks.}
In \cref{sec:atsinks} a row is a table on \(\{0,1\}^k\) with \(k\)
about \(\log(v/r)\), and the string that is encoded has
\(\lambda=wq^k\) bits. Then \(\mu\) can be of the order of
\(\log^2v\), and \(\ell\) would not be \(v^{o(1)}\). So the grid is
changed to fewer coordinates with a larger range. For large \(v\)
let
\[
    k=\max\{1,\lceil\log\log v\rceil\},\qquad
    g=\max\bigl\{2,\lceil(v/r)^{1/k}\rceil\bigr\},
\]
and index the variables by \([r]\times[g]^k\). A row is a table of
bits on \([g]^k\), and \(P_y\) is its extension of degree less than
\(g\) in each variable. In \cref{sec:rows} put \(B_*=\max\{r,g\}\)
and \(\Delta=k(g-1)(J-1)\), which is now the bound on the degree of
\(P_y\) along the curve of that section. \Cref{lem:curve} and the
counts in the proof of
\cref{thm:atsinks} are as before, because they use the grid only
through \(B_*\), \(\Delta\) and \(k\).

Now \(g=v^{o(1)}\), a row has \(g^k\le2^kv/r\) bits, and
\(q=v^{O(1)}\). The strings have \(\lambda=wq^k\) bits, so
\(\mu=O(\log v\,\log\log v)\) and
\(\log\ell=O(\log v/\log\log v)\). Hence \(\ell=v^{o(1)}\),
\(\log K\le A\,v^{o(1)}\), and a vertex is described by
\((v/r+rA)\,v^{o(1)}\) bits. The logarithm of the construction time
has the same bound. This is \cref{thm:atsinks} with \(v^{o(1)}\) in
the place of \(2^{O((\log\log v)^3)}\). The proofs of
\cref{cor:half,lem:sizegap,thm:larger} use only that this factor is
\(v^{o(1)}\).

\paragraph{Lists.}
In \cref{sec:lists} the tables have
\(\log\lambda=O(\log t\log\log(4t))\). There the weaker encoding has
inputs of length \(2^{O(\log t/\log\log(4t))}=t^{o(1)}\). So
\cref{prop:transfer} holds with a function \(G(k)=k^{o(1)}\), and
this is all that the proofs of \cref{thm:fixed,cor:fixed} and of
\cref{thm:dst}(ii) use. Only the form of \(G\) in \cref{thm:psi} is
affected.

So no statement of the introduction depends on~\cite{bpp}. The
identity of that paper sharpens factors of lower order: in
\cref{thm:atsinks}, and in the function \(G\).

\section{Arborescences and Steiner trees}\label{app:steiner}

\Cref{sec:sinksonly} related a tree with a degree requirement and
capacities only at sinks to a tree of low cost per sink. This
appendix makes the relation precise, as two reductions between
approximation algorithms, one in each direction. Before that it
recalls the recursive greedy algorithm for directed Steiner tree.
By \cref{thm:dst} its exponent cannot be lowered by a fixed power,
in the ranges and under the hypotheses of that theorem.

The lower bound for directed Steiner tree in \cref{sec:larger} used
more than a gap in the degree: it used the number of sinks that can
be charged to every prefix. The reductions here work without that
information, with an approximation algorithm as a black box, and
they lose more. Throughout, \(\rho\ge1\) bounds the ratio of the
given algorithm on the instances that we construct, which have
polynomial size.

\subsection{The recursive greedy algorithm}\label{sec:dst-upper}

The following is the recursive greedy algorithm of Charikar et
al.~\cite{charikar}, with the height reduction of
Zelikovsky~\cite{zel} as corrected by Helvig, Robins, and
Zelikovsky~\cite{hrz}. With \(h=\lceil1/\varepsilon\rceil\) it gives
the ratio \(O(\varepsilon^{-3}t^\varepsilon)\) in time
\(n^{O(1/\varepsilon)}\), and with \(h=\lceil\log(2t)\rceil\) the
ratio \(O(\log^3(2t))\) in time \(n^{O(\log n)}\). We include the
proof because its first step is used again in \cref{prop:backward}.

\begin{proposition}[\cite{charikar,zel,hrz}]\label{prop:dst-upper}
For every integer \(h\ge1\), directed Steiner tree with \(t\)
terminals has a \(4h^3t^{1/h}\)-approximation in time \(n^{O(h)}\).
\end{proposition}
\begin{proof}
Work in the metric closure of the graph, and give every terminal a
new leaf at cost zero, so that terminals are leaves. A tree in the
closure may contain a vertex several times, with edges of length
zero between the copies; this lets all terminals have the same
depth. In the end the edges are expanded into cheapest paths, and
their union is pruned to an arborescence.

\proofparagraph{Height reduction.}
Suppose that \(m\) terminals remain to be connected, and let
\(q=\lceil m^{1/h}\rceil\). We show that there is a tree of height
\(h\) for these terminals of cost at most \(2hq\cdot\OPT\), where
\(\OPT\) is the cost of an optimal tree for all terminals.

List the remaining terminals in the order of a depth-first search
of an optimal tree. Divide the list into at most \(q\) intervals of
at most \(q^{h-1}\) terminals, each of these into at most \(q\)
intervals of at most \(q^{h-2}\) terminals, and so on down to
single terminals. Let the root represent the whole list, and let
every other interval be represented by the least common ancestor of
its terminals. Join the representative of every interval to those
of its subintervals.

Fix an edge of the optimal tree. The terminals below it are
consecutive in the list. The edge lies on the way from an interval
to a subinterval only if the interval meets these terminals and
also contains others. At most two intervals of one level do, and
each has at most \(q\) subintervals. The whole list is an exception
to this condition, but it has at most \(q\) subintervals as well.
So the edge is used at most \(2q\) times at each of the \(h\)
levels.

\proofparagraph{Density.}
The \emph{density} of a tree is its cost divided by the number of
terminals that it newly connects. For a vertex \(u\) define a
search \(A_h(u)\) as follows. \(A_1(u)\) returns the cheapest edge
from \(u\) to a terminal that is not connected yet. For \(h\ge2\),
\(A_h(u)\) tries every vertex \(u'\) as a child of \(u\). For each
\(u'\) it calls \(A_{h-1}(u')\) again and again, treating the
terminals of the trees returned so far as connected, until no
terminal can be reached. After each call it considers the tree that
consists of the edge \(uu'\) and the trees returned so far. It
returns the tree of the smallest density among all trees
considered.

We claim that the density of the tree returned by \(A_h(u)\) is at
most \(h\) times that of any tree of height \(h\) from \(u\). For
\(h=1\) this is clear. Let \(h\ge2\), and take a comparison tree.
One of its branches at the root, with the edge that enters it, has
a density no larger than that of the tree. Let \(u'\) be the child,
\(c_1\) the cost of the edge, \(c_2\) the cost below it, and
\(m_0\) the number of terminals of the branch. Follow the calls at
\(u'\) until they have connected at least \(m_0/h\) terminals.
Before each of these calls at least \(m_0(1-1/h)\) terminals of the
branch remain, and the part of the branch that reaches them costs
at most \(c_2\). By induction the call returns a density of at most
\[
      \frac{(h-1)\,c_2}{m_0(1-1/h)}=\frac{h\,c_2}{m_0} .
\]
At the end the edge \(uu'\) adds at most \(hc_1/m_0\) to the
density. The search has considered this tree, whose density is at
most \(h(c_1+c_2)/m_0\).

\proofparagraph{Conclusion.}
Call \(A_h\) at the root until all terminals are connected. When
\(m\) terminals remain, the two steps give a tree of density at
most
\(h\cdot2h\lceil m^{1/h}\rceil\,\OPT/m\le4h^2\,\OPT\,m^{1/h-1}\).
Since \(\sum_{m=1}^tm^{1/h-1}\le h\,t^{1/h}\), the total cost is at
most \(4h^3t^{1/h}\,\OPT\). The recursion has depth \(h\), and a
call makes \(O(nt)\) calls of the next depth.
\end{proof}

\subsection{From Steiner trees to capacities only at sinks}%
\label{sec:forward}

\Cref{lem:regroup} turns a tree that reaches many sinks at a low
cost into a tree of high degree. The difficulty is that we do not
know which sinks to ask a Steiner tree algorithm for. Copies of the
graph in which the same sinks stand for different terminals get
around this.

\begin{proposition}\label{prop:forward}
A deterministic polynomial-time \(\rho\)-approximation for directed
Steiner tree gives a deterministic polynomial-time
\(O(\rho\log(2\rho))\)-approximation for single-source layered MMDA
with capacities only at sinks.
\end{proposition}
\begin{proof}
Let \(m_1=|V_H|\), and let \(K\) be a degree for which there is a
solution; then \(t=K^H\le m_1\). Let
\[
     a=\lceil\log(8\rho)\rceil\qquad\text{and}\qquad
     d=\Bigl\lfloor\frac K{16\rho a}\Bigr\rfloor .
\]
If \(d<2\), a single path is within the factor claimed. Otherwise
give every edge that enters a vertex of a layer \(i<H\) the cost
\(d^{\,H-i}\), add a new edge of cost \(d^{\,H}\) that enters
\(s\), and let the edges that enter sinks cost nothing. A solution
of degree \(K\), trimmed, connects \(t\) sinks, and even if every
node pays for the edge that enters it, it costs at most
\[
       \sum_{i=0}^{H-1}K^{i}d^{\,H-i}\;\le\;\frac{t\,d}{K-d} .
\]

We know how many sinks this solution reaches, and not which. So
take \(m_1\) copies of the priced graph and a common set of \(m_1\)
terminals, indexed cyclically. In the copy \(j\) the sinks are
identified with the terminals after a shift of the indices by
\(j\). One common root is the tail of the new edges that enter the
copies of \(s\). Add also an edge of cost one from this root to
every terminal.

Every terminal is reached by the solution above in exactly \(t\) of
the copies. So of any set of terminals the copies cover the
fraction \(t/m_1\) on average. Choose a copy that covers at least
this fraction of the terminals not covered so far, and repeat.
After \(\lceil am_1/t\rceil\) choices at most \(m_1e^{-a}\)
terminals are left, and these are connected by their edges of cost
one. As \(K-d\ge15K/16\) and \(e^{-a}\le1/(8\rho)\), the cost is at
most
\[
     \frac{2am_1}{t}\cdot\frac{t\,d}{K-d}+m_1e^{-a}
     \;\le\;\frac{2m_1}{15\rho}+\frac{m_1}{8\rho}\;<\;\frac{m_1}\rho .
\]
So the approximation algorithm connects all \(m_1\) terminals at a
cost of less than \(m_1\). Prune its solution to an arborescence,
and assign every terminal to the copy through which it is reached.
A terminal that is reached by its edge of cost one pays for
itself. Hence in some copy the number of terminals assigned is
larger than the cost paid in that copy, the edge that enters its
source included.

In that copy an inner node at a depth \(i\) pays \(d^{\,H-i}\), for
the edge that enters it. This is the cost of a node in
\cref{lem:regroup}, and the costs add up to less than the number of
leaves. So the lemma gives a solution of degree \(d\) with
capacities only at sinks, and \(K/d\le32\rho a=O(\rho\log(2\rho))\).
The construction needs only the number \(d\). So we try all
\(2\le d\le m_1\) and a single path, and keep the best solution.
\end{proof}

\subsection{From arborescences to Steiner trees}\label{sec:backward}

In concurrent work Bamas, Laekhanukit, Li, and
Rohwedder~\cite{BLLR26} show that a polynomial-time
\(n^{o(1)}\)-approximation for Santa Claus with values in
\(\{0,1,\infty\}\) would give one for directed Steiner tree. With
\cref{prop:alloc}, the next proposition gives the same implication
for the instances in which the pairs of large value form a matching
that covers all players but one.

We use the algorithm for MMDA to connect a part of the remaining
terminals at a low cost per terminal. The height reduction above
gives a comparison tree of uniform degree. Its expensive edges can
be deleted at the loss of a constant factor in the degree, if the
bound on the cost of an edge is set layer by layer.

\begin{proposition}\label{prop:backward}
A polynomial-time \(\rho\)-approximation for single-source layered
MMDA gives a polynomial-time
\(2^{O(\sqrt{\log(2t)\log(16\rho)})}\)-approximation for directed
Steiner tree with \(t\) terminals.
\end{proposition}
\begin{proof}
Work in the metric closure, with terminals as leaves, as in the
proof of \cref{prop:dst-upper}. Suppose that \(m\) of the terminals
remain. We look for a tree whose cost per new terminal is at most
\(\phi\,\OPT/m\). Repeating this costs at most
\((1+\ln t)\,\phi\,\OPT\) in all, and the factor \(1+\ln t\) is
absorbed in the bound claimed. If \(m<16\rho\), a cheapest path to
one terminal will do, since it costs at most \(\OPT\) and
\(m\le2^{\sqrt{\log(2m)\log(16\rho)}}\).

\proofparagraph{A layered graph.}
Let \(q\ge8\rho\) and \(h\ge1\) be integers with \(q^h\le m\). Take
\(q^h\) of the remaining terminals, and apply the height reduction
with intervals of equal size. This gives a tree of height \(h\)
with \(q\) children at every inner node and a cost of at most
\(2hq\cdot\OPT\), the \emph{comparison tree}.

Build a graph with the layers \(0,\ldots,h\). Layer~\(0\) is the
root, layer~\(h\) consists of the terminals that remain, and every
layer in between has \(m\) copies of every vertex. A vertex of
layer \(i-1\) is joined to a vertex of layer \(i\) if the distance
between the two underlying vertices is at most
\[
          4hq\cdot\OPT\cdot(2/q)^{i} .
\]
If the comparison tree uses a vertex several times, each occurrence
gets a copy of its own. This is why an algorithm for MMDA with
capacities at all vertices can be used. Delete the vertices that
lie on no path from the root to layer \(h\); then all sinks are in
the last layer.

\proofparagraph{A tree of degree \(q/2\).}
Mark the head of every edge of the comparison tree whose cost
exceeds the bound for its layer. Give a node of depth \(i\) the
weight \((2/q)^i\). The marked nodes weigh less than \(\frac12\) in
all, because the tree costs at most \(2hq\cdot\OPT\); if
\(\OPT=0\), nothing is marked. A node is \emph{lost} if it is
marked, or if it is an inner node and fewer than
\(\lceil q/2\rceil\) of its children are not lost. A lost node that
is not marked has at least \(q/2\) lost children, which together
weigh at least as much as the node. By induction the marked nodes
below a lost node, the node included, weigh at least as much as the
node. The root has weight one, so it is not lost. Keeping
\(\lceil q/2\rceil\) children that are not lost at every node that
is reached gives an arborescence of degree \(\lceil q/2\rceil\) in
the layered graph: its edges obey the bounds, a layer needs at most
\(q^h\le m\) copies of a vertex, and the leaves are distinct.

\proofparagraph{One round.}
Run the algorithm for MMDA on the layered graph and trim its
solution to the degree \(d=\lfloor q/(4\rho)\rfloor\ge2\). All
sinks lie in layer \(h\), so the solution connects \(d^{\,h}\) new
terminals, at a cost of at most
\[
    \sum_{i=1}^{h}d^{\,i}\cdot4hq\cdot\OPT\cdot(2/q)^{i}
    \;\le\;4hq\cdot\OPT .
\]
For \(m\ge16\rho\) let
\[
   h=\Bigl\lfloor\sqrt{\log m/\log(16\rho)}\Bigr\rfloor
   \qquad\text{and}\qquad q=2^{\lfloor(\log m)/h\rfloor} .
\]
Then \(q\ge8\rho\), \(d\ge q/(8\rho)\) and \(m/q^h\le2^h\). So the
cost per new terminal is at most
\[
  \frac{4hq\cdot\OPT}{d^{\,h}}\;\le\;
  4hq\,(16\rho)^{h}\cdot\frac{\OPT}{m} ,
\]
and \(4hq(16\rho)^h=2^{O(\sqrt{\log(2m)\log(16\rho)})}\) by the
choice of \(h\), which balances \(\log q\) against
\(h\log(16\rho)\).

\proofparagraph{The parameters.}
The graph was defined by \(\rho\) and \(\OPT\), and neither is
known. Try all integers \(q\ge2\), \(h\ge1\) and \(1\le d\le q\)
with \(q^h\le m\). For fixed \(q\) and \(h\) the graph changes only
when the bound of some layer first admits some edge, so in the
place of \(\OPT\) it suffices to try zero and the numbers
\((q/2)^i\operatorname{dist}(u,v)/(4hq)\) for the finite distances
and \(1\le i\le h\). Skip a trial if the root is deleted or if the
solution cannot be trimmed to the degree \(d\). Among the trees
that remain and the cheapest paths to single terminals, take one of
the least cost per new terminal.
\end{proof}

The choice of the height balances two losses. A larger height
allows a smaller degree \(q\), which makes the comparison tree
cheaper, but the loss in the degree is taken at every one of the
\(h\) layers. So even a polylogarithmic ratio for MMDA gives only
the ratio \(2^{O(\sqrt{\log(2t)\,\log\log n})}\) for directed
Steiner tree in this way. The lower bounds of \cref{sec:larger}
avoid this loss, because they apply \cref{lem:steiner} to the
assignment of terminal paths to prefixes directly.

\section{Randomized algorithms; height and degree as parameters}%
\label{app:variants}

The lower bounds of Part~\ref{part:lower} are stated for
deterministic algorithms, and they measure the running time in the
size of the instance alone. Two questions remain. What do the
bounds say about randomized algorithms? And since the greedy search
takes time \(n^{O(H)}\) on a graph of height \(H\): can the height
be taken out of the exponent, or the degree, which bounds the
height? The constructions answer both questions as they stand.

\subsection{Randomized algorithms}\label{sec:randomized}

A reduction of Part~\ref{part:lower} uses an approximation
algorithm in one way. It constructs instances, runs the algorithm
on them, and accepts if some run returns a solution of a value that
no solution has when the answer is no. Whether an allocation, a
tree or a schedule is feasible, and what its value is, can be
checked in polynomial time. So the reduction never accepts wrongly,
whatever the algorithm returns. Only acceptance in the yes case
relies on the algorithm.

A randomized approximation algorithm has \emph{bounded error} if on
every instance, with probability at least \(\frac12\), it returns
within its time bound a feasible solution within its ratio. A
randomized algorithm for a decision problem has \emph{one-sided
error} if it accepts no instance for which the answer is no, and
accepts every other instance with probability at least \(\frac12\).

\begin{proposition}[Randomized algorithms]\label{prop:randomized}
Every lower bound of Part~\ref{part:lower} and of
Sections~\ref{sec:makespan} and~\ref{sec:transition} remains true
when it is read as follows. The approximation algorithm may be
randomized, either with bounded error, or returning a feasible
solution always and achieving its ratio in expectation. The
algorithms for 3-SAT, Clique, \(k\)-SUM, \(k\)-XOR and Partitioned
Subgraph Isomorphism, in the hypothesis or in the conclusion, are
randomized with one-sided error.
\end{proposition}

So \cref{thm:lower}, \cref{thm:dst}(i) and the lower bound of
\cref{thm:makespan} hold for randomized algorithms if fixed-power
Weak ETH is assumed for randomized algorithms with one-sided error,
and \cref{cor:fixed} holds under the fixed-power Weak \(k\)-SUM
hypothesis for such algorithms. In \cref{thm:fixed},
\cref{thm:dst}(ii) and \cref{thm:poly}, a randomized approximation
gives randomized algorithms with one-sided error for the list
problems and for Clique. A hypothesis for algorithms with one-sided
error asks more than the same hypothesis for deterministic
algorithms, and less than the one for algorithms that may err on
both sides.

\begin{proof}
\proofparagraph{Bounded error.}
Run the reduction with the randomized algorithm. As we said, it
accepts no instance wrongly. If the answer is yes, the proof names
one constructed instance on which a run within the ratio leads to
acceptance, and a run is within the ratio with probability at least
\(\frac12\). Where a reduction solves finitely many instances by
enumeration, it does so as before.

\proofparagraph{A ratio in expectation.}
We turn such an algorithm into one with bounded error. For a
maximization problem let \(X\) be the value of the solution
returned, with \(\E X\ge\OPT/\rho\). Since \(X\le\OPT\),
\[
    \frac{\OPT}{\rho}\;\le\;\E X\;\le\;
    \Pr\Bigl[X\ge\frac{\OPT}{2\rho}\Bigr]\cdot\OPT
       +\frac{\OPT}{2\rho} ,
\]
so \(X\ge\OPT/(2\rho)\) with probability at least \(1/(2\rho)\).
The best of \(\lceil2\rho\rceil\) independent runs has this value
with probability at least \(1-1/e\). For makespan with an expected
ratio of \(2-1/\rho\), let \(Y\) be the makespan returned and apply
the same computation to \(X=2\cdot\OPT-Y\). Again \(X\le\OPT\) and
\(\E X\ge\OPT/\rho\), so \(Y\le(2-1/(2\rho))\,\OPT\) with
probability at least \(1/(2\rho)\). For directed Steiner tree with
an expected cost of at most \(\rho\cdot\OPT\), the cost is at most
\(2\rho\cdot\OPT\) with probability at least \(\frac12\), by
Markov's inequality.

So the ratio \(\rho\), or \(2-1/\rho\), is achieved with bounded
error once it is replaced by \(2\rho\), or \(2-1/(2\rho)\), at the
price of \(\lceil2\rho\rceil\) runs. No statement is sensitive to
this. The ratios are given up to a constant factor, or as
\(n^{O(\varepsilon)}\), or as \(2-\eta\) for every fixed \(\eta\).
In every reduction the ratio is below the gap of the instance, and
the gap is at most \(K\), which the reduction knows and which is at
most the size of the instance. So \(2K\) runs suffice. This factor
is absorbed by every time bound of the form
\(m^{O(1)}n^{O(\,\cdot\,)}\), and \cref{prop:transfer} has the
degree in the form \(O(1+\deg(\varepsilon))\).
\end{proof}

\subsection{The height and the degree as parameters}%
\label{sec:parameters}

The greedy search runs in time \(n^{O(H)}\) (\cref{prop:greedy}),
and a tree of degree \(d\ge2\) has a height of at most
\(\log n/\log d\) (\cref{cor:height}). So the instances that take
long have a small degree and a large height. Can the height be
moved out of the exponent, into a running time \(f(H)\,n^{O(1)}\)?
Or the degree, into \(f(K)\,n^{O(1)}\)? The reduction from Clique of
\cref{sec:clique} excludes both unless \(\FPT=\Wone\). It applies
because its height depends on \(k\) alone, and because its degree
is a power of its gap with an exponent that depends on \(k\) alone.
What is missing is a way to trade degree for height.

\begin{lemma}[Stretching]\label{lem:stretch}
Let \(G\) be a layered graph of height \(H\) on \(n\) vertices, and
let \(K'\ge2\) and \(z\ge1\) be integers. Make every vertex \(u\)
outside \(V_H\) the root of a complete \(K'\)-ary tree \(T_u\) of
height \(z-1\) whose other vertices are new, and replace every edge
\(uw\) of \(G\) by edges from all leaves of \(T_u\) to \(w\). The
result is a layered graph \(G'\) of height \(zH\) with fewer than
\(K'^{\,z}n\) vertices. For every integer \(1\le d\le K'\) it has an
arborescence of degree \(d\) if and only if \(G\) has one of degree
\(d^{\,z}\), and the same is true of solutions with capacities only
at sinks. If \(z\ge2\), the source of \(G'\) has exactly \(K'\)
out-neighbours.
\end{lemma}
\begin{proof}
If \(u\in V_i\), put the vertices of depth \(j\) in \(T_u\) into
layer \(zi+j\) of \(G'\). The tree \(T_u\) has
\(1+K'+\cdots+K'^{\,z-1}<K'^{\,z}\) vertices.

Given an arborescence of \(G\), trim it to degree \(d^{\,z}\). At
each of its vertices \(u\) outside \(V_H\) choose a subtree of
\(T_u\) with \(d\) children at every inner vertex. It has
\(d^{\,z-1}\) leaves. Divide the \(d^{\,z}\) children of \(u\) into
groups of \(d\), and join each of these leaves to one group. This
is an arborescence of \(G'\) of degree \(d\).

Conversely, trim an arborescence of \(G'\) to degree \(d\), and let
\(u\) be one of its old vertices outside \(V_H\). The out-neighbours
of a vertex of \(T_u\) that is not a leaf are its children in
\(T_u\). So \(z-1\) steps below \(u\) the arborescence has
\(d^{\,z-1}\) leaves of \(T_u\), and their \(d^{\,z}\) children are
distinct out-neighbours of \(u\) in \(G\). Joining \(u\) to them,
for every such \(u\), gives an arborescence of \(G\) of degree
\(d^{\,z}\). For solutions with capacities only at sinks, the same
argument applies to the nodes of the solution in the place of its
vertices. The last statement holds because the out-neighbours of
\(s\) in \(G'\) are its children in \(T_s\).
\end{proof}

\paragraph{The graphs of \cref{sec:clique}.}
There the degree is \(K=RQ=J^{\,t}\) with \(J=2^{2p_0a}\lambda\), a
number that depends on \(k\) only, and the gap is \(2^g\) with
\(g=t/(128H)\). By the remark after the proof of \cref{thm:clique},
\(t\) may be any multiple of \(128H\) above the bound given in
\cref{sec:clique-graph}. If \(z\) divides \(g\), then
\[
    K=K'^{\,z}\quad\text{and}\quad
    \frac K{2^g}=\Bigl(\frac{K'}{2^{g/z}}\Bigr)^{z}
    \qquad\text{for}\qquad K'=J^{\,128Hg/z} .
\]
So by \cref{lem:stretch} the stretched graph \(G'\) has an
arborescence of degree \(K'\) in case~(a) of \cref{thm:clique}, and
in case~(b) it has no solution of degree \(K'/2^{g/z}\), even with
capacities only at sinks. It has \(n'<Kn\le n^2\) vertices, because
\(K^H\le n\).

\begin{corollary}[The height as a parameter]\label{cor:height-parameter}
Let \(f\), \(\psi\) and \(a\) be computable functions on the
positive integers, where \(a\) has rational values and
\(a(H)\to0\) as \(H\to\infty\). Suppose that an algorithm for
single-source layered MMDA runs in time \(f(H)\,n^{O(1)}\) on
graphs of height \(H\) and has the ratio
\(\psi(H)\,n^{a(H)/H}\). Then Clique is decided in time
\(f'(k)\,N^{O(1)}\) for a computable function \(f'\), and
\(\FPT=\Wone\). The same holds with capacities only at sinks.
\end{corollary}
\begin{proof}
Let \(H=\binom k2+2\), and let \(c\) be the constant of
\cref{thm:clique}, which we may take rational. Let \(z\) be the
least positive integer with \(a(zH)\le c/(4H^5)\), and put
\[
     \delta=\frac{c}{2zH^4\log^2(2H)} .
\]
Since \(\log(2H)\le H\), we have \(a(zH)/(zH)\le\delta/2\). Take
for \(t\) the least multiple of \(128Hz\) that is above the bound
of \cref{sec:clique-graph} and satisfies
\(2^{tH\delta/2}>\psi(zH)\). The last condition is a lower bound on
\(t\) that can be computed from \(k\). So \(\lambda t\) is at most
\(8\lceil\log N\rceil\) plus an amount that depends on \(k\) only,
and \(G\) and its stretch \(G'\) by the factor \(z\) are
constructed in time \(2^{O(\lambda t)}=f_1(k)\,N^{O(1)}\).

By \cref{thm:clique} and \(n'\le n^2\),
\[
    \frac gz\;\ge\;\frac{c\,\log n}{zH^4\log^2(2H)}
    \;\ge\;\delta\log n' ,
\]
so the gap of \(G'\) is at least \(n'^{\,\delta}\). The ratio of the
algorithm on \(G'\), whose height is \(zH\), is at most
\(\psi(zH)\,n'^{\,\delta/2}\), and this is less than
\(n'^{\,\delta}\) because \(n'\ge K^H\ge2^{tH}\). So the algorithm
returns a degree above \(K'/2^{g/z}\) in case~(a), which is
impossible in case~(b). Its running time is \(f(zH)\,n'^{\,O(1)}\),
and \(z\) depends on \(k\) only.
\end{proof}

A single path is within the factor \(n^{1/H}\) of the optimum, by
\cref{cor:height}. So in time \(f(H)\,n^{O(1)}\) the exponent
\(1/H\) of this trivial ratio cannot be improved by more than a
constant factor unless \(\FPT=\Wone\), while the time \(n^{O(H)}\)
of the greedy search
gives a constant ratio.

\begin{corollary}[The degree as a parameter]\label{cor:degree-parameter}
Let \(f\) be a computable function, and let \(\alpha\ge1\) and
\(0<\eta<1\) be constants. Suppose that an algorithm, given a
layered graph with one source and an integer \(K\), runs in time
\(f(K)\,n^{O(1)}\) and returns an arborescence of degree at least
\(K/\alpha\) whenever one of degree \(K\) exists. Then Clique is
decided in time \(f'(k)\,N^{O(1)}\) for a computable function
\(f'\), and \(\FPT=\Wone\). The same holds
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item for solutions with capacities only at sinks;
\item for an \(\alpha\)-approximation for Santa Claus with values
in \(\{0,1,K\}\) in time \(f(K)\,(n+m)^{O(1)}\);
\item for a \((2-\eta)\)-approximation for makespan with processing
times in \(\{1,K,\infty\}\) in time \(f(K)\,n^{O(1)}\).
\end{enumerate}
In these instances the optimum is at most \(K\), and at most
\(2K\) for makespan, so it may take the place of \(K\) as the
parameter.
\end{corollary}
\begin{proof}
Let \(b\) be an integer with \(2^b>\max\{\alpha,1/\eta\}\). Take for
\(t\) the least multiple of \(256Hb\) above the bound of
\cref{sec:clique-graph}. Then \(g\) is a multiple of \(2b\), and
\(z=g/b\ge2\). The stretch \(G'\) by the factor \(z\) has
\[
       K'=J^{\,128Hb} ,
\]
which depends on \(k\) and \(b\) only, although \(z\) grows with
\(N\). In case~(a) it has an arborescence of degree \(K'\), and in
case~(b) no solution of degree \(K'/2^b\), which is less than
\(K'/\alpha\). The construction takes time \(f_1(k)\,N^{O(1)}\), as
before. So the algorithm, run on \(G'\) and \(K'\), distinguishes
the two cases in time \(f(K')\,n'^{\,O(1)}\). No solution of \(G'\)
has a degree above \(K'\), not even with capacities only at sinks,
because \(G'\) has \(K^H=K'^{\,zH}\) sinks.

For (ii) and (iii) take the allocation instance and the schedule
instance of \((G',K')\). By \cref{prop:alloc} the optimum is \(K'\)
in case~(a), since the source of \(G'\) has \(K'\) out-neighbours,
and below \(K'/2^b\) in case~(b). By \cref{prop:sched} the optimal
makespan is \(K'\) in case~(a) and more than
\((2-2^{-b})K'>(2-\eta)K'\) in case~(b), and it never exceeds
\(2K'\).
\end{proof}

The corollary is about one algorithm for all degrees. It gives
nothing for a fixed degree, since the degree \(K'\) of the proof
grows with \(k\).

\begin{proposition}[Both parameters]\label{prop:both-parameters}
Whether a layered graph of height \(H\) has an arborescence of
degree \(K\) rooted at \(s\) can be decided in time
\(f(H,K)\,n^{O(1)}\) for a computable function \(f\).
\end{proposition}
\begin{proof}
Let \(\tau=1+K+\cdots+K^H\). The nodes of the complete \(K\)-ary
tree of height \(H\) are called \emph{positions}. A trimmed
arborescence of degree \(K\) puts a vertex at every position. When
one fills the positions from the leaves upwards, the difficulty is
that two subtrees must not use the same vertex. We prescribe to
every position a different pattern on a few bits of the names of
the vertices.

Let the vertices be distinct binary strings of length
\(\ell=\lceil\log n\rceil\). Any \(\tau\) distinct strings differ
pairwise on some set of at most \(\tau-1\) coordinates. To see
this, start with the empty set, and as long as two of the strings
agree on the set, add a coordinate on which they differ. Every
addition increases the number of different restrictions, and there
are at most \(\tau\).

For every set \(B\) of at most \(\tau-1\) coordinates and every
injective map \(\varphi\) from the positions to \(\{0,1\}^B\),
compute a set \(S_x\) of vertices for every position \(x\), from
the leaves upwards. If \(x\) has depth \(i\), then \(S_x\) consists
of the vertices \(v\in V_i\) whose restriction to \(B\) is
\(\varphi(x)\) and that have an out-neighbour in \(S_y\) for every
child \(y\) of \(x\). Accept if \(s\) lies in the set of the root
for some \(B\) and \(\varphi\).

If this happens, put \(s\) at the root, and for every child \(y\)
of a position \(x\) put at \(y\) an out-neighbour in \(S_y\) of the
vertex at \(x\). Vertices at different positions differ on \(B\),
so this is an arborescence of degree \(K\). Conversely, the
vertices of a trimmed arborescence of degree \(K\) are \(\tau\)
distinct strings. Let \(B\) be a set on which they differ pairwise,
and let \(\varphi(x)\) be the restriction to \(B\) of the vertex at
\(x\). Then the vertex at every position \(x\) lies in \(S_x\).

There are at most \((\ell+1)^\tau\) sets \(B\) and at most
\(2^{\tau^2}\) maps \(\varphi\) for each of them. Finally
\((\ell+1)^\tau\le f_0(\tau)\,n\) for a computable \(f_0\), because
\(x^\tau\le2^x\) for \(x\ge\max\{16,\tau^2\}\).
\end{proof}

With capacities only at sinks the same proof works with patterns
for the \(K^H\) leaves alone. So the two corollaries cannot be
combined: each parameter alone leaves the problem hard, and with
both the tree that is sought has bounded size.

\section{Index of notation}\label{app:notation}

Each part of this paper keeps the letters of its subject, so several
letters mean different things in different parts. This index lists
the symbols and the words that are used beyond the place where they
are introduced, with that place. The lists follow the order of the
paper: what is used throughout, \cref{sec:trees}, the three main
parts, and the constants of Part~\ref{part:second}. What lives
inside one proof is not listed.

\newcolumntype{Y}[1]{>{\raggedright\arraybackslash}p{#1}}

\subsection{Throughout}\label{sec:index-global}

{\small
\begin{longtable}{@{}Y{.23\linewidth}Y{.52\linewidth}Y{.19\linewidth}@{}}
\toprule
Symbol & Meaning & Introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
\(\Pl,\ \Rs;\ n,\ m\) & the players and the resources; their numbers.
  For a graph \(n\) is the number of vertices, for makespan the
  number of jobs and machines together
  & \cref{sec:intro,sec:paths}\\
\(v_{ig}\); \(f_i\) & the value of the resource \(g\) for the player
  \(i\); the valuation of \(i\) when values are submodular
  & \cref{sec:intro,sec:submodular}\\
\(\OPT\); \(\OPT(G)\) & the optimum of an instance; the largest degree
  of an arborescence of \(G\)
  & \cref{sec:intro}, \cref{def:mmda}\\
\(\varepsilon\) & the ratio is written \(n^\varepsilon\), with
  \(1/\log n\le\varepsilon\le1\); it may depend on \(n\)
  & \cref{sec:results}\\
\(C\) & the absolute constant of the second algorithm, which needs
  \(n^\varepsilon\ge(\log n)^C\). With an index, as in \(C_0\), it is
  another constant
  & \cref{thm:alg,thm:second}\\
\(\delta\); \(\xi\) & in the lower bounds: the power by which an
  exponent cannot be lowered; the range
  \(\varepsilon\le(\log n)^{-\xi}\). In Part~\ref{part:second},
  \(\delta\) is a number, see below
  & \cref{thm:lower}\\
\(\alpha\) & an approximation ratio; in the lower bounds the gap, so
  that the degree \(K/\alpha\) is excluded
  & \cref{sec:paths}\\
\(T\) & a target: a value that is tried for the optimum
  & \cref{sec:values,sec:target,sec:trial}\\
\(K\) & the degree that is asked of a tree, and the large value of
  the instances made from a graph; in Part~\ref{part:lower} also the
  number of counted choices of a step
  & \cref{sec:translate}\\
\(H\) & the height of a layered graph; in Part~\ref{part:second} the
  horizon, the number of purchases of a complete path
  & \cref{sec:paths,sec:search-thm}\\
\(L\) & \(\lceil\log n\rceil\) in Part~\ref{part:second}, and
  \(\log n\) in \cref{sec:transition}. Logarithms are binary
  & \cref{sec:allocation,sec:transition}\\
\end{longtable}
}

\subsection{Trees}\label{sec:index-trees}

{\small
\begin{longtable}{@{}Y{.23\linewidth}Y{.52\linewidth}Y{.19\linewidth}@{}}
\toprule
Symbol or word & Meaning & Introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
\(G\); \(V_0=\{s\},\ldots,V_H\) & a layered graph and its layers;
  \(s\) is the source, and the vertices of \(V_H\) are the sinks
  & \cref{sec:paths}\\
path; \(\pend(p)\), \(|p|\), \(p\preceq q\) & a directed path from
  \(s\); its last vertex; its number of edges; \(p\) is a prefix of
  \(q\)
  & \cref{sec:paths}\\
\(\Ch(p)\), \(\Desc_j(p)\) & the extensions of \(p\) by one edge and
  by \(j\) edges; with \(\Tr\) as an index, those that lie in \(\Tr\)
  & \cref{sec:paths}\\
\(\Tr\); degree \(d\); trimmed & an arborescence, given by its paths
  from \(s\); every vertex outside \(V_H\) has at least \(d\)
  children; exactly \(d\)
  & \cref{sec:paths}\\
\(U\) & a set of vertices; in the greedy search the blocked ones
  & \cref{obs:ends}, \cref{alg:greedy}\\
\(b_i\) & the number of children of a node of depth \(i-1\) in the
  lemma on stopping a tree, where a node of depth \(j\) weighs
  \(\prod_{i\le j}(2/b_i)\)
  & \cref{lem:stop}\\
capacities only at sinks; \(\remh(x)\) & a tree mapped to \(G\) whose
  leaves go to distinct sinks, while other vertices may be used
  several times; the number of layers below the image of the node
  \(x\)
  & \cref{sec:sinksonly}\\
\(a_i\); \(A\) & the terminal paths assigned to a prefix of length
  \(i\) end in at most \(a_iK^{H-i}\) sinks; in the reductions
  \(a_i=2^{-A}\)
  & \cref{lem:charging}, \eqref{eq:gap-degree}\\
allocation instance, schedule instance & the instances of Santa
  Claus and of makespan that are made from \((G,K)\)
  & \cref{sec:translate}\\
\end{longtable}
}

\subsection{The first algorithm}\label{sec:index-first}

{\small
\begin{longtable}{@{}Y{.23\linewidth}Y{.52\linewidth}Y{.19\linewidth}@{}}
\toprule
Symbol or word & Meaning & Introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
large, unit, small resource; \(\Lg(i)\) & a resource is large for
  \(i\) if it is worth at least \(T\) to \(i\) (\cref{sec:unit}),
  and from \cref{sec:values} on if it is worth more than
  \(T/2^{16}\); a unit resource has the value one; the set of the
  large resources of \(i\)
  & \cref{sec:unit,sec:values}\\
one source; candidate & all players but at most one can be matched
  to large resources; a player such that all others can be matched
  & \cref{sec:unit,sec:unit-setting}\\
feasible set \(S\) & a set of players such that some allocation
  gives every player outside it one large resource and every player
  in it small resources worth the target
  & \cref{def:unit-feasible}, \cref{sec:values}\\
\(M\); \(A\) & a matching of players to large resources, from which
  a search starts; the players that it matches
  & \cref{sec:unit-requests,sec:failures}\\
large request \(\beta_i\); small request; \(B\) & a request that
  accepts every large resource of \(i\); a request for one
  resource; the large requests of the players of \(A\)
  & \cref{sec:unit-requests}\\
independent; circuit; \(\rk\) & requests that can be matched to
  distinct resources that they accept; the one minimal dependent
  set of \(J+e\) when \(J\) is independent and \(J+e\) is not; the
  rank
  & \cref{sec:unit-requests}\\
\(q\), \(D\), \(p\) & in \cref{sec:unit}: a bundle of the search has
  \(q=4d\) unit resources, a bundle of the comparison \(D=16d\), and
  weights fall by the factor \(p=8d\) per depth. From
  \cref{sec:values} on \(p=1024\)
  & \cref{sec:unit,sec:values-analysis}\\
layer; \(E_j\), \(E_c\); state & a copy of the resources: one for
  every depth in \cref{sec:unit}, one for every pair of a scale and
  a depth afterwards; the independent set of requests of a layer;
  these sets together
  & \cref{sec:unit-search,sec:layers,sec:search}\\
scale \(\ell\), depth \(j\); \(w_a(\ell,j)\), \(\pi\) & the two
  indices of a layer \(c=(\ell,j)\): the sum of the exponents of the
  assigned values along a chain, and its length; the weight
  \(2^{-\ell}a^{-j}\) of the layer, and \(\pi=w_{1024}\)
  & \cref{sec:layers,sec:values-analysis}\\
\(I\), \(I^{+}\); far & \(\max\{3,\lceil\log n\rceil\}\) and
  \(17I+\lceil\log m\rceil\): a search starts at a layer of
  \(\{0,\ldots,I\}^2\), and all requests lie in
  \(\{0,\ldots,I^{+}\}^2\); a layer of a scale above \(17I\)
  & \cref{sec:layers}\\
layered allocation; \(Y_c\), \(Z_c\); root, replacement bundle & what
  a successful search leaves: a root bundle for the player searched
  for, and for every layer the set \(Y_c\) of the large requests
  that gave way, each with a replacement bundle, and the set \(Z_c\)
  of the small requests
  & \cref{def:unit-layered}, \cref{sec:layers}\\
\(\sigma\), \(F_i\); entry; assigned value & \(\sigma=2^{13}\) and
  \(F_i=\sigma f_i/T\): values in units of \(T/2^{13}\); an entry of
  a small bundle is a resource with an assigned value
  \(2^{-k(e)}\), for additive values about half the value of the
  resource
  & \cref{sec:assigned}\\
comparison list; value test & a list with assigned values that is
  made from the small resources of a player of a feasible set; the
  test that decides whether a resource may enter a bundle with a
  proposed value
  & \cref{sec:assigned,sec:valuetest}\\
\(\tau\); \(\Delta\) & a bundle of the search weighs less than
  \(\tau\) times its call; the requests that a call leaves weigh at
  most \(\Delta=\tau/(1-\tau)\) times the call. In
  Part~\ref{part:second}, \(\Delta\) is another number, see below
  & \cref{sec:values-analysis}\\
\(\alg{Merge}\); time; current segment & the procedure that brings
  the requests of all layers into one copy of the resources; the
  layer of a request and the depth of a bundle; the entries of an
  active bundle that are kept at present
  & \cref{sec:unit-merge,sec:merge}\\
\(x\); separating vector \(\zeta\) & a number \(x_i\in[0,1]\) for
  every player, the estimate of who is to live on small resources;
  a vector with \(\zeta\cdot(\ind_S-x)\ge1/256\) for every feasible
  set \(S\)
  & \cref{sec:estimate}, \cref{def:separating}\\
group \(\Gamma\); grouped problem & a set of players of which one is
  to receive a small bundle, whichever the search finds; large
  resources or small bundles for the players of \(A\), and one
  further small bundle in every group
  & \cref{sec:estimate}, \cref{def:grouped}\\
task; \(w(\ell,j)\), \(\lVert\mathcal C\rVert\) & a group with a
  starting layer; its weight \(2^{-\ell}z^{-j}\) with \(z=128\), and
  the weight of a set \(\mathcal C\) of tasks
  & \cref{sec:tasks}\\
\(\alg{Search}\); \(\alg{Trim}\), \(\alg{Augment}\) & the search for
  a set of tasks; the two procedures by which the results of several
  searches are fitted together
  & \cref{sec:search-tasks,sec:trim,sec:augment}\\
\(b\) & the parameter of the tradeoff: every player gets the value
  \(\OPT/2^{16+b}\), in a time with the exponent
  \(O(1+\log n/(b+4))\)
  & \cref{thm:first}\\
\(\mu\); \(F(\mu)\), \(F(g\mid\mu)\) & for submodular valuations: the
  distribution on sets of resources that a call keeps for the value
  test; the expected value of a set drawn from it, and the expected
  marginal value of \(g\)
  & \cref{sec:valuetest}\\
\end{longtable}
}

\subsection{The lower bounds}\label{sec:index-lower}

{\small
\begin{longtable}{@{}Y{.23\linewidth}Y{.52\linewidth}Y{.19\linewidth}@{}}
\toprule
Symbol or word & Meaning & Introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
yes case, no case; gap \(\alpha\) & if the source instance has a
  solution, the graph has an arborescence with \(K\) children
  everywhere; otherwise it has none of degree \(K/\alpha\)
  & \cref{part:lower}\\
tuple; step; witness & a vertex of a graph that is described by
  rules; the rule that leads from one layer to the next; the choices
  that are fixed for an edge of a path
  & \cref{sec:steps}\\
counted choice; copy index; response & one of the exactly \(K\)
  choices of a step; an index that fills a step up to \(K\) choices;
  what a path writes besides: a table, a message, answers
  & \cref{sec:steps}\\
\(\mu\); \(\ell\) & a fraction of the counted choices; a number of
  consecutive steps. Below a prefix the paths in question end at no
  more than \(\mu K^\ell\) vertices
  & \cref{sec:steps}, \eqref{eq:fraction}\\
encoding for one query; \(\Enc_S(\omega)\); \(\Out_{x,c}\) & the
  record of a table \(S\) that is made with the auxiliary input
  \(\omega\); the output for the address \(x\) and the answer \(c\),
  which takes half as many values when the answer is wrong
  & \cref{def:encoding}\\
\(\lambda\); \(\kappa\); \(p_0\) & the length of a table; the length
  of an input; the number of inputs with which a table is encoded
  for one queried bit
  & \cref{def:encoding}, \cref{sec:encoding}\\
release & to keep only the input of an encoding, when its question
  is not asked
  & \cref{sec:encoding}\\
report; \(Y_c(\omega)\) & a string of answers to several queries; the
  joint output for the report \(c\)
  & \cref{lem:report}\\
\(v\); \(c_F\) & the number of variables and the number of clauses
  of the formula \(F\)
  & \cref{sec:balance,sec:atsinks}\\
\(r\) & the number of steps in which a path writes its tables:
  pairs of positions in \cref{sec:clique}, rows of an assignment
  afterwards
  & \cref{thm:clique,thm:atsinks}\\
\(A\); \(g\) & the paths assigned to a prefix reach only the
  fraction \(2^{-A}\) of the sinks below it; the gap of a
  construction is \(2^g\)
  & \cref{thm:atsinks,thm:clique}, \cref{sec:height}\\
\(R\) & the number of choices of the auxiliary inputs in one step
  & \cref{sec:clique-graph,sec:atsinks-graph}, \eqref{eq:reps}\\
additional paths & one path from \(s\) through new vertices to every
  tuple of the last layer, so that the graph has \(K^H\) sinks in
  both cases
  & \cref{sec:clique-graph}\\
\([b]\); grid; \(B_*\) & the set \(\{0,\ldots,b-1\}\); a product of
  such sets whose points index the variables; its largest side
  & \cref{sec:count}\\
\(\FF_q\), \(w\); assignment polynomial \(P\) & the field of the
  tests, with \(w=\lceil\log q\rceil\) bits for an element; the
  polynomial of low degree that extends an assignment from the grid
  & \cref{sec:count}\\
sum-check; \(s_0\); honest message & the protocol that verifies that
  no clause is violated; the number of its rounds; the message that
  the assignment polynomial itself gives
  & \cref{sec:count}\\
row; curve; degree test & the part of an assignment that a path
  writes in one step; the curve through the query points of all
  repetitions; the requirement that the answers of a row along a
  curve are the values of a polynomial of low degree
  & \cref{sec:rows}\\
table, block, group, subblock; kept table; selection & in
  \cref{sec:inner}: the values of a polynomial in one variable; a
  block of level \(t\) consists of groups of \(3r\) subblocks of
  level \(t-1\); a table of which a record is kept; the step that
  chooses the group that is kept and tests the later ones
  & \cref{sec:inner-graph}\\
consistent; correct; sound & a group whose last \(2r\) subblocks
  agree with the interpolant of its first \(r\); an answer that is
  the value of the polynomial of its table; a block in which every
  selected group is consistent
  & \cref{sec:inner-poly}\\
\(k\)-SUM, \(k\)-XOR; \(M\); \(\sigma_{\rm sum}\),
  \(\sigma_{\rm xor}\); \(\deg(\varepsilon)\) & the two problems on
  \(k\) lists; the size of a list; the least exponents \(\sigma\)
  with an algorithm of time \(O_k(M^\sigma)\); the least degree of a
  polynomial-time \(O(n^\varepsilon)\)-approximation
  & \cref{sec:results,sec:lists}\\
\end{longtable}
}

\subsection{The second algorithm}\label{sec:index-second}

The words come in the order in which the part introduces them.

{\small
\begin{longtable}{@{}Y{.23\linewidth}Y{.52\linewidth}Y{.19\linewidth}@{}}
\toprule
Symbol or word & Meaning & Introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
home, owner, free, buyer & the resource matched to a player; that
  player; a resource that is not matched; a player who is to get a
  bundle of small resources
  & \cref{sec:purchases}\\
purchase; first resource; gate & a resource that is small for the
  buyer, followed by the moves of owners to other large resources,
  up to a home or a free resource; where it starts; a resource on it
  & \cref{sec:purchases}\\
path; date; time & a sequence of purchases; the \(j\)-th purchase
  has the date \(j\); a buyer at time \(i\) has \(i\) purchases
  behind it
  & \cref{sec:purchases}\\
increment \(p\); \(D_j\), \(D(i,j)\), \(K(i,j)\) & a purchase of
  increment \(p\) is allowed the probability \(2^{-p}\);
  \(D_j=\sum_{a\le j}p_a\), \(D(i,j)=D_j-D_i\),
  \(K(i,j)=2^{D(i,j)}\)
  & \cref{sec:comparison}\\
cell; label & the pair \((j,D_j)\) of a purchase; a gate with the
  cell of the purchase on which it is visited
  & \cref{sec:comparison}\\
comparison; \(P(p)\); numerator & a tree of purchases with
  probabilities that obeys \eqref{eq:honest} below every initial
  part; the probability of the initial part \(p\); with the
  numerator \(\kappa\) the right side of \eqref{eq:honest} is
  \(\kappa/K(i,j)\)
  & \cref{def:comparison}, \cref{sec:later}\\
\(u\); \(r\); \(N\) & the unit of progress; the unit of loss,
  \(r=2^u\); a bound on the number of purchases of a path
  & \cref{sec:search-thm}\\
horizon \(H\); complete; \(J\) & the search looks for paths of
  exactly \(H\) purchases, which are called complete; \(J=H+1\)
  & \cref{sec:search-thm}, \cref{lem:one-purchase}\\
price \(w_y\); cost; cheap & a number for every label; the sum over
  the labels of a purchase; a path is cheap if no purchase of it
  costs more than one
  & \cref{sec:search-thm}\\
answer; state; \(P_h[y]\) & a distribution on complete paths, given
  by a diagram; a buyer with a cell; the probability that the walk
  from the state \(h\) visits the label \(y\)
  & \cref{def:answer,def:answer-later}\\
rate \(k(i,j)\); \(\tilde k(i,j)\) & \(K(i,j)\,r^{-100(j-i)}\), the
  rate of an answer; \(K(i,j)\,r^{-16(j-i)}\), the rate of the short
  search
  & \cref{def:answer}, \cref{lem:short-search}\\
\(\mathcal W\); inherited cost; \(\beta_s\) & the list of the price
  vectors of a call; the cost in the sum of these vectors; the cost
  that a purchase of an answer from time \(s\) may have in each of
  them
  & \cref{sec:later}, \cref{def:answer-later}\\
load \(h_y(P)\) & \(k(t,j)\,P[y]\): the share of its allowance at
  \(y\) that the answer \(P\) uses
  & \cref{sec:raising}\\
toll \(\pi\); end; \(\Theta\), \(\theta\) & prices on the labels of
  the purchase that a step makes; a home or a free resource with a
  cell; the counter of a step and its threshold
  & \cref{sec:one-purchase}\\
upper part; tag \(f\); capacity \(s_f\) & the part of a path up to a
  gate where it stops; a possible stop; the path may stop at \(f\)
  with probability at most \(s_f/k\)
  & \cref{sec:stops}\\
proposal, test, full, move & the place where a call proposes to
  join; the collection of continuations there; a test that has
  collected as many as it needs; the change to a gate of the first
  expensive purchase after a test that is not full
  & \cref{sec:proposals}\\
attempt; node; mark; walk & the construction of one graph of moves;
  a proposal in this graph; a gate of a path at which a proposal was
  made; the sequence of the proposals met along a path
  & \cref{sec:proposals,sec:nodes}\\
cutoff; crossing & the progress \(uB\) up to which a walk is
  followed; the walk reaches it
  & \cref{sec:proposals,sec:nodes}\\
normal, supplementary test; return & the two kinds of test; after a
  full supplementary test the walk goes on to a normal test at the
  same gate
  & \cref{sec:proposals,sec:high}\\
unrestricted call; marked search; leaf & a call that begins an
  attempt from one buyer; a call that is given a graph and the last
  node of the walk; a call with at most \(W\) purchases left
  & \cref{sec:proposals,sec:hit}\\
requirement & a condition on the paths for which a call must
  account if it fails; for a marked search, a walk that the path
  continues up to its crossing
  & \cref{sec:calls}\\
interior, permitted cells; \(\alg{Cont}\); \(Z_{\rm int}\) & the
  cells on which a search with exits works; those in which it hands
  a path over; the subroutine that it calls there; the sum of
  \(P(p)\) over the interior initial parts
  & \cref{lem:exits}\\
\(h\); \(d_1\) & for an unrestricted call at time \(v\): the date
  \(v+G\) of the first proposal; the date \(v+2G\) at which the
  progress decides between its two cases
  & \cref{sec:calls}\\
account \(Z\); \(\Gamma_d\) & the weighted sum of the probabilities
  of the initial parts of a set of paths; the factor
  \((1+1/J)^{12J-d}\) of the failure guarantee
  & \cref{sec:account}\\
level \(\ell\); score; initial, retired & an integer that rises with
  every move; \(s_e\,r^{\ell}/K(v,t)\) for a node \(e\); a node of
  the first proposal, a node of positive level
  & \cref{sec:nodes}\\
counter \(b_t\); high, low date; decorated cell; bin & \(b_t>0\)
  marks a date just after fast progress, which is called high; a
  cell with its counter; the nodes of one kind of test, one level
  and one decorated cell
  & \cref{sec:high}\\
continuation; trial & the rest of a purchase from a gate, followed
  by an answer; one round of requests of a test
  & \cref{sec:ceilings}\\
\(w_{ay}\); \(\bar w_{ay}\); \(A\), \(A_{aj}\), \(d_a\) & the private
  prices of a test for the index \(a\); the ceilings that a bin
  shares; the number of trials of a full test and the two factors
  that slow the prices down
  & \cref{sec:ceilings,sec:test-params}\\
\(\bar h_{ey}\); \(g_{eay}\) & the loads of the mixture of a full
  test; the part of them that was collected above half the ceiling
  & \cref{sec:ceilings}\\
\(\theta_{ef}\) & the weight of an edge of the graph of moves
  & \cref{sec:moves-rule}\\
sparse subgraph; \(P_{\rm old}\), \(P_{\rm new}\) & a subgraph with
  few edges at every node; the probabilities of having crossed, in
  the graph and in a subgraph drawn from the list
  & \cref{lem:sparse}\\
hit; probe; paid walk; stoppable & the node up to which a marked
  search follows the walk; a call for the set of ends near a gate;
  the route kept when a probe succeeds; a purchase that can be
  rerouted to the end of a paid walk
  & \cref{sec:hit,sec:probes}\\
exponent of a branch & the logarithm to the base \(n\) of the
  product of the numbers of children along a branch of calls
  & \cref{sec:work}\\
tree; entry; completion; mass & a diagram in which every state is
  reached by one transition; at a join, a purchase to a tag; one of
  the continuations at the tag; what a chosen completion counts in
  its row
  & \cref{sec:size}\\
short answer; external, internal vector; band & what the short
  search returns; the price vector of its input, and those that it
  adds; the cells with one value of \(\lfloor D/(uG)\rfloor\)
  & \cref{sec:short-setting}\\
record; pass; group; fixed prices & what the preparation of a band
  stores at a buyer; one round of tests at the homes of a cell; the
  ends tried by a trial that failed; the list of the call that
  prepared the band
  & \cref{sec:records}\\
fresh, covered call; \(w^0\); supply \(\lambda_z\); supplied & a call
  for one buyer; a call for a set of buyers that one failed trial
  covers; the vector of that trial; \(w^0_z\) plus the vectors of
  the earlier dates; a purchase whose homes have a supply of at
  least one
  & \cref{sec:fresh-covered}\\
mass \(\|F\|_i\); window; stop & the prices of a date weighted by
  the allowances, seen from a cell of date \(i\); the \(G\) dates
  that a covered call treats; a tag with a continuation
  & \cref{sec:short-probes,sec:probes}\\
\(\alg{Up}\); amount & the search for an upper part by steps alone;
  a purchase to a tag \(f\) is kept in the amount \(s_f\)
  & \cref{sec:upper}\\
assigned value; first pair; \(\gamma\)-feasible; admissible & for
  submodular values: the value \(v=2^{-e}\) at which a small
  resource starts a purchase; the pair \((g,v)\); a row whose
  sublists are worth at least \(\gamma\) times their assigned
  values; a first pair that passes the test of a step
  & \cref{sec:rows-submodular,sec:step-test}\\
\end{longtable}
}

\subsection{The constants of the second algorithm}%
\label{sec:index-constants}

All of them are fixed in terms of \(n\), \(m\), \(\varepsilon\) and
the horizon \(H\). The constant \(C\) of \cref{thm:second} is chosen
so large that \(u\ge C_1\log(2L)\) for a large absolute constant
\(C_1\). This is the convention of \cref{sec:search-thm}: every fixed
power of \(2L\) that occurs is below a small power of \(r\). It is
used in the form of explicit inequalities, for example
\(2G\,r^{-4}<\Delta\) in \cref{sec:account}, \(2C_0\le r\) in
\cref{sec:records}, and \(300\,E\,J^2C_3^2\le r^2\) in
\cref{sec:budget}.

{\small
\begin{longtable}{@{}Y{.16\linewidth}Y{.34\linewidth}Y{.25\linewidth}Y{.17\linewidth}@{}}
\toprule
Constant & Value & What it is & Introduced in\\
\midrule
\endhead
\bottomrule
\endfoot
\(u\), \(r\), \(N\)
  & \(\lfloor\varepsilon\lfloor\log n\rfloor/4096\rfloor\),
    \(2^u\), \(\lceil L/u\rceil\)
  & units of progress and of loss; the most purchases of a path
  & \cref{sec:search-thm}\\
\(C_{\rm vis}\), \(Q\), \(\sigma\)
  & \(64L^2\), \((2L)^{12}\), \(r^{1024}\)
  & visits of a label in one tree; uses of a resource in all; the
    weight of a row is \(\sigma\) times its value
  & \cref{sec:trial}\\
\(\beta_s\); \(\beta\); \(C_0\)
  & \((2H+4-s)(2L)^{80}\); \(\beta_0\); \(4J(\beta+1)\)
  & the cost allowed for a purchase of an answer; the cost of a
    continuation that is kept
  & \cref{def:answer-later}, \cref{sec:ceilings}\\
\(\omega_0\); \(\omega_1\)
  & \((2nm)^{-4}\); \((2nm)^{-10^4}\)
  & the first value of a price or a toll; of a private price or a
    ceiling, which is kept a multiple of \(\omega_1^2\)
  & \cref{sec:raising,sec:ceilings}\\
\(E\); \(\kappa\); \(\kappa'\)
  & \((2L)^4\); \((2L)^{20}\); \(\kappa(1+(20J+4)E)\)
  & the loads of the answers kept add up to at most \(E\) at a
    label; numerators of comparisons
  & \cref{lem:prices,lem:short-search}, \eqref{eq:kappa-prime}\\
\(\theta\)
  & \(16E\); \(16E^2\) in \(\alg{Up}\)
  & the amount that a step collects
  & \cref{sec:one-purchase,sec:upper}\\
\(q\), \(G\), \(B\), \(W\)
  & \(\lceil N^{1/4}\rceil\), \(q^2\), \(8q^3\), \(8192B\)
  & the four lengths
  & \eqref{eq:lengths}\\
\(\chi\)
  & \(1+J^{-2}\)
  & an answer from time \(s\) keeps the reserve
    \(\chi^{-s(j-i)}\)
  & \cref{sec:calls}\\
\(\delta\); \(\Delta\)
  & \((2L)^{-20}\); \(\delta^4/(100J)\)
  & the discount of an outstanding requirement; what one change of
    search may lose
  & \eqref{eq:account}, \eqref{eq:allowance}\\
\(\ell_0\)
  & \(\lceil200L/u\rceil\)
  & the initial nodes have the level \(-\ell_0\)
  & \cref{sec:nodes}\\
\(\Lambda\); \(M_t\); \(A_t^*\)
  & \(16J^2\); \(r^{1000B+16(t-v)}k(v,t)\); \(r^4M_t\)
  & the parameters of a supplementary test
  & \cref{sec:test-params}\\
\(\eta\); \(R_1\)
  & \(\Delta/(10^5(\ell_0+1))\); \(\lceil100\,\eta^{-6}\rceil\)
  & the accuracy and the sampling rate of the sparse subgraphs
  & \cref{sec:sparse-proof}\\
\(R\); \(h_\tau\)
  & \(r^{50}\); \(R\,2^{-p}\)
  & at a join, the mass of a chosen completion of increment \(p\)
  & \cref{lem:size}\\
\(D_{\rm c}\); \(C_3\)
  & \(r^{16B}\); \(8C_0\)
  & the divisor of the tests of a band; the growth of the supply
    per date
  & \cref{sec:records,sec:budget}\\
\end{longtable}
}

\clearpage
\phantomsection
\addcontentsline{toc}{part}{References}\label{sec:refs}

\end{document}